\documentclass[11pt,a4paper]{article}
\ifdefined\pdfcompresslevel\pdfcompresslevel=9\fi
\ifdefined\pdfobjcompresslevel\pdfobjcompresslevel=3\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[top=27mm,bottom=27mm,left=26mm,right=26mm,headheight=15pt,headsep=8mm,footskip=14mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,microtype,booktabs,array}
\usepackage{fancyhdr,xcolor,enumitem}
\definecolor{ink}{HTML}{000000}
\definecolor{accent}{HTML}{000000}
\definecolor{quiet}{HTML}{222222}
\usepackage[bookmarksnumbered=true,pdfencoding=auto,hidelinks,pdfhighlight=/N,bookmarksdepth=2]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Sorting X+Y in Quadratic Time},pdfauthor={Yanqiao Chen and Mingxuan Yin},pdfsubject={Algorithms for sorting pairwise sums in a unit-cost exact arithmetic model},pdfkeywords={X+Y sorting, randomized algorithms, derandomization, real RAM}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\allowdisplaybreaks
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\runningpart}{Contents}
\setlist[enumerate]{leftmargin=2.0em,itemsep=0.22em,topsep=0.4em,parsep=0pt}
\makeatletter
\renewcommand{\l@section}[2]{\addpenalty{\@secpenalty}\vskip .64em plus .06em\relax\begingroup\@dottedtocline{1}{0pt}{2.3em}{#1}{#2}\endgroup}
\renewcommand{\l@part}[2]{\ifnum\c@tocdepth >-2\relax
  \addpenalty{-\@highpenalty}\addvspace{1.15em plus .2em}
  \begingroup\bfseries\color{ink}\@dottedtocline{0}{0em}{2.3em}{#1}{#2}\endgroup
  \nobreak\fi}
\makeatother
\title{\bfseries Sorting \(X+Y\) in Quadratic Time}
\author{Yanqiao Chen\qquad Mingxuan Yin\\[.25em]
\normalsize Southern University of Science and Technology (SUSTech)}
\date{}
\begin{document}
\pdfbookmark[0]{Sorting X+Y in Quadratic Time}{titlepage}
\maketitle
\vspace{-1.5em}
\begin{abstract}
Given two lists of \(n\) arbitrary real numbers, we seek to order all
\(n^2\) indexed pairs by their sums, retaining ties in lexicographic
index order. We propose a Las Vegas algorithm with expected running
time \(O(n^2)\) and a deterministic algorithm with worst-case running
time \(O(n^2)\). Both bounds include preprocessing and the cost of
writing the output.

The randomized algorithm uses alternative representations of a sum
to predict how rapidly its interval in the sorted order shrinks.
An independent sample guides the search. We also give tail bounds
and a variant that uses fewer random bits. The deterministic
construction derives a hierarchy of intervals from ordered differences,
selects anchors using discrepancy bounds, and uses witnesses from
failed searches to refine subsequent predictions.

The bounds assume unit-cost exact addition, subtraction and comparison
on real registers. In particular, we use these registers to pack many
integer fields into a single integer of polynomial bit length and
add such integers in one operation. Addressing and word operations
use \(\Theta(\log n)\)-bit words. The bounds do not cover a model
that charges for every word of a packed integer.
\end{abstract}

\section*{Overview of the results}
\renewcommand{\arraystretch}{1.18}
\noindent%
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lll@{}}
\toprule
Construction & Time on a fixed input & Statement\\
\midrule
Las Vegas & \(\Theta(n^2)\) in expectation & Theorem~\ref{r:thm:quadratic}\\
Tail bound & \(O_a(n^2)\) with probability \(\ge 1-n^{-a}\) & Theorem~\ref{r:thm:tail}\\
Limited randomness & Same tail, \(n\,\poly(\log n)\) fresh bits & Theorem~\ref{r:thm:bits}\\
Deterministic & \(\Theta(n^2)\) in the worst case & Theorem~\ref{d:thm:dq-main}\\
\bottomrule
\end{tabular*}\par
\renewcommand{\arraystretch}{1}\par\medskip

\noindent
Here \(a>0\) is fixed. Section~\ref{sec:model} specifies the arithmetic
model. Part~I gives the randomized construction. Section~\ref{sec:bridge}
identifies the arguments reused in Part~II and the additional steps
needed for derandomization.
\clearpage
\pdfbookmark[0]{Contents}{contents}
\tableofcontents
\clearpage
\renewcommand{\runningpart}{Common preliminaries}
\bookmarksetup{startatroot}
\section{The problem and the common model}\label{sec:common}
Let \(X=(x_1,\ldots,x_n)\) and \(Y=(y_1,\ldots,y_n)\) be lists of
arbitrary reals. A \emph{record}, also called a token, is an index
pair \(z=(i,j)\). Set \(s(z)=x_i+y_j\). We return the permutation
of all \(N=n^2\) records in lexicographic order of
\[
                    \big(s(z),i,j\big).
\]
Even if every value coincides, the output has \(N\) entries.
Consequently the time for writing it is \(\Omega(N)\).

The total-time question appears as Problem~41 in the Open Problems
Project~\cite{topp}. The comparison bounds of Fredman~\cite{fredman}
and Lambert~\cite{lambert} and the linear decision tree results of
Kane, Lovett and Moran~\cite{klm} motivate the distinction between
the number of tests and the work of choosing and executing them.
We include preparation of lookup tables, all failed searches and
recoveries, and the cost of producing the permutation.

\subsection{Arithmetic, words and random bits}\label{sec:model}

Use exact real registers containing the inputs, zero, one and
results of additions or subtractions. A real addition, subtraction,
copy or comparison costs one, independently of the magnitude of
its arguments. In particular a register may contain an integer
of polynomially many bits. There is no unit-cost conversion
from a real to an integer, division of reals, floor of a real
or multiplication of two reals. Multiplication by a known
integer of $b$ bits costs $O(b+1)$ by binary doubling and
addition. Dyadic formulas in real comparisons can be cleared
of denominators. For an integer-valued real of a known bit
bound its binary expansion can be recovered one bit at a time
by comparisons with powers of two and subtraction. Whenever
used, this cost and formation of those powers are included.

Use also a word RAM with $\Theta(\log(2n))$-bit words, supporting
integer arithmetic including multiplication, shifts, Boolean
operations, comparisons and indirect addressing. Integer fields
of $O(\log(2n))$ bits use a constant number of words. We use a
polynomial address range with only accessed cells charged, and
include initialization of touched entries. For example, a
sparsely initialized table can use a dense list of its current
keys and test each proposed reverse pointer against the list
length and the stored key, before reading a value. Registers
and addresses are separate types. All large integers used as
addresses have $O(\log(2n))$ bits. This is an arithmetic time
bound and carries no corresponding claim for the bit cost of
arbitrary-precision reals.

\paragraph{Conventions.}
Logarithms are binary. The parameter $w$ is the local word scale specified below.
All powers of $w$ used as counts have fixed rational exponents.
Apply the indicated integer rounding, or round upwards where
unspecified. They can be computed by binary search using fixed
integer powers. Dyadic probabilities can be rounded as specified
in the constructions. Real quantities such as entropy, logarithms
of true class sizes and eigenvalues appearing only in the analysis
are never numerical primitives. The notation $\poly(w)$ denotes
a polynomial of fixed degree and $\widetilde O$ suppresses factors
polynomial in $w$. Constants, symbols for temporary matrices
and local parameters are scoped to their constructions. We prove
costs for sufficiently large $n$ and use direct comparison sorting
on a bounded initial range. Rounding a fixed positive threshold
may be absorbed by an explicitly slack constant. Radix sorting
$M$ keys of $O(w)$ bits uses $O(M+n)$ deterministic operations
with digits of $\lfloor w/2\rfloor$ bits. All tabulation costs
below are for construction by the algorithm.

\paragraph{Integer division on words.}
For precision about the instruction set, the ordinary
integer operations on $O(w)$ bits can even dispense with
a separate division instruction. Fix a constant $c$ such
that the two unsigned operands $x,y$ are less than $2^{cw}$,
with $y>0$. Take $b=\lfloor w/16\rfloor$. Precompute bit lengths
on $b$-bit fields and the integers $\lfloor 2^{2b}/a\rfloor$
for $2^{b-1}\le a<2^b$, using binary long division during
table construction. The cost is $2^b\poly(w)$. Find the
bit length $\ell$ of $y$ by checking its constantly many
fields, put $v=2^{-\ell}y$, $a=\lfloor 2^b v\rfloor$, and
initialize $h=2^{-b}\lfloor 2^{2b}/a\rfloor$. Then
$1/2\le v<1$ and $|1-vh|\le 3\cdot 2^{-b}$.
Each update $h\gets h(2-vh)$ squares the error $1-vh$.
A fixed number of updates depending only on $c$ reduces its
absolute value below $2^{-cw-2}$ for large $w$. All dyadics
in this argument are computed exactly as integers and binary
exponents using $O(w)$ bits, since the number of updates is
constant. Truncate $2^{-\ell}xh$ to an integer by a shift.
Its distance before truncation from $x/y$ was below $1/4$,
so a product comparison and adjustment by at most one give
the quotient. Signed division is obtained by handling the
signs and the remainder separately. This also specifies
constant-time integer logarithms rounded down.

\paragraph{Randomness and notation.}
Part~I charges each fresh random bit individually. Uniform discrete
choices may use rejection, subject to the clocks specified in each
construction. Part~II uses no random bits. Probability distributions
there count witnesses or specify averages that the algorithm bounds
deterministically. Put
\[
 w_{\rm R}=\lceil\log_2 n\rceil,\qquad
 w_{\rm D}=\lceil\log_2(2n)\rceil=w_{\rm R}+1.
\]
The local symbol \(w\) stands for \(w_{\rm R}\) in Part~I and
\(w_{\rm D}\) in Part~II. We keep the distinction in the definitions
of the thresholds and use the local \(w\) in shared subroutines.
For bounded input sizes we sort directly. Parameters such as \(H\)
and \(K\) are local to the construction defining them.

\subsection{What a search must certify}\label{sec:shared-search}
On an appropriate set \(V\) of records consider partitions
\(\mathcal P_0,\ldots,\mathcal P_L\) into intervals of the indexed
order restricted to \(V\). The root consists of \(V\), and every
partition refines its predecessor. A final level can separate
equal sums by their original indices. Let \(C_t(z)\) denote the
class of \(z\) at level \(t\), and let \(S\subseteq V\) be an
ordered set of \emph{anchors}. The following properties underlie both
algorithms.

\paragraph{The available information.}
Write \(m_t=|C_t(z)|\). For disjoint intervals of levels \((a,b]\),
\[
    \sum_{(a,b]}\log_2\frac{m_a}{m_b}
       \le \log_2\frac{|V|}{m_L}\le 2w .
\]
Insert the missing intervals to telescope the sum. The same
calculation holds with anchor counts as long as the denominators
are positive. Thus a path can have few large decreases, but locating
them individually by scanning all \(L\) levels could already exceed
the time available. A jump to zero anchors must be handled by an
order test or an empty class, since its logarithm is undefined.

\paragraph{What can be checked cheaply.}
Let \(g(z)\) be the number of anchors strictly preceding \(z\).
Write the anchors as \(v_1<\cdots<v_m\) with two formal sentinels
\(v_0=-\infty,\ v_{m+1}=+\infty\). For any proposed integer
\(e\in[0,m]\) and integer tolerance \(W\ge0\), set
\(l=\max(0,e-W)\) and \(h=\min(m,e+W)\). Then
\[
     |g(z)-e|\le W
       \quad\Longleftrightarrow\quad
     v_l<z\ \text{ and }\ z\le v_{h+1}.
\]
The weak upper comparison includes the case where \(z\) is itself
an anchor. The equivalence follows by counting the anchors before
\(z\). All finite comparisons use the full indexed order.
Part~I uses this certificate to assemble interleaved buckets.
Part~II needs a stronger answer, the first class whose anchor count
is small, because a failure also supplies data for later queries.

\paragraph{A split with missing information.}
Each operand may carry a short list of marked levels. A record marks
a level when either operand does. If every pair of surviving records
that first differ at a given level has at least one marked endpoint,
then at any one split there is at most one child containing an
unmarked survivor. Two distinct such children would witness a
violating pair. The two parts use different methods to establish
this premise and to learn the relevant child. Neither method
assumes that deletion of the exceptional records is free.

\paragraph{Verification versus time.}
A proposed final output can always be checked in \(O(N)\) time.
Mark each pair once in a table, reject invalid or repeated indices,
check the length, and compare consecutive records. This certifies
a permutation in the required order. The cost of obtaining it
requires separate arguments. In Part~I the analysis bounds the
expected cost of unsuccessful work. In Part~II failed subproblems
must admit a deterministic charge even when future requests depend
on every earlier failure.

\subsection{A small example with equal sums}\label{sec:example}
Take \(X=(0,2,2)\) and \(Y=(0,1,2)\). The indexed order below
shows why an estimate of the number of preceding anchors and
an exact class lookup are different answers. Bold indices mark
four anchors. The last row counts only anchors strictly to the left.
\begin{center}
\small
\setlength{\tabcolsep}{4.4pt}
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}l*{9}{c}@{}}
\toprule
Record & \(\mathbf{(1,1)}\)&\((1,2)\)&\(\mathbf{(1,3)}\)&
\((2,1)\)&\(\mathbf{(3,1)}\)&\((2,2)\)&\((3,2)\)&
\(\mathbf{(2,3)}\)&\((3,3)\)\\
Sum & 0&1&2&2&2&3&3&4&4\\
\(g\) & 0&1&1&2&2&3&3&3&4\\
\bottomrule
\end{tabular}
\end{center}
For \(z=(2,1)\), the second anchor precedes \(z\) and the third
follows it, although all three sums equal two. With tolerance
\(W=1\) the estimate \(e=1\) is accepted. The estimate \(e=0\)
is rejected because its upper test would require
\(z\le v_2=(1,3)\). Comparing just the numerical sums would
accept this false estimate.

For a class lookup, take the root, then the partition by value,
then singletons. Along the path of \(z\) the class sizes are
\(9,3,1\) and the anchor counts are \(4,2,0\). With a cutoff
of one anchor, the first qualifying class is the singleton \(\{z\}\), which has no anchors. Its immediate parent has two anchors.
A rule that stops only on a count equal to one would never stop.
This illustrates the role of the terminal comparison and the need
to permit an empty anchor interval in Section~\ref{d:sec:verify}.
These small thresholds illustrate the definitions only.

\paragraph{Order of the proofs.}
Part~I gives the full randomized schedule in
Section~\ref{r:sec:guide}. It first solves the local sorting
problem and then constructs the candidates that reduce the full
order to local sorts. The proof of the expected bound is in
Section~\ref{r:sec:assembly}. Part~II begins with the changes to
this schedule and ends with the removal of the private-list
hypotheses. The two parts share the common order, the cost model
and the projection algorithm of Section~\ref{r:sec:basis}.

\clearpage
\renewcommand{\runningpart}{Part I \enspace Randomized sorting}
\part{The randomized algorithm}\label{part:random}
\section{A Las Vegas algorithm for indexed sums}\label{r:sec:main}
We first construct a randomized solver. Throughout this part
\(w=\lceil\log_2 n\rceil\) and \(N=n^2\). The computation uses the
model of Section~\ref{sec:common}. Every random choice is made
after fixing the input.

\begin{theorem}[Proposed Las Vegas bound]\label{r:thm:quadratic}
For every pair of length-\(n\) real lists, the algorithm of
Part~I returns the indexed order with zero error in expected
\(\Theta(n^2)\) total time.
\end{theorem}
\paragraph{What must be computed.}
Comparison sort a uniform sample of $N/2^{w^{0.03}}$ records,
up to rounding. The surviving members of this sample, after
a specified small deletion, are called anchors. Suppose the
number of anchors preceding each record were known up to
$2^{O(w^{0.095})}$. Such an estimate can be certified by
two exact comparisons. Except for a small number of records
charged to deleted anchors, grouping by the estimate gives
buckets of size at most $2^{O(w^{0.1})}$. Alternating buckets
are already in relative order. The two operations we need are sorting small prescribed groups
and locating records relative to the anchors. The first is proved before the second.

\paragraph{How the search is shortened.}
For each depth the name of a record is given by adding two
precomputed dyadic numbers, reducing modulo one and keeping
leading bits. The names describe nested intervals of the true
order on a large valid set. A depth can be examined in constant
time, but there can be linearly many depths. We seek a prefix
where the remaining drop of log class size to the last large
class is only $O(w^{0.09})$. This suffices even if the next
split has a very large number of children. The construction
uses the following facts.
\begin{enumerate}
\item For a set of private depth lists we can perform many
short probes in packed batches. A trained search through
sampled pivots uses these probes to sort groups of size
$2^{O(w^{0.1})}$. See Theorem~\ref{r:thm:fresh-subexp}.
\item A third independent operand gives a code of total
information at most $3w$. Estimating the information of
intervals by sampling alternative representations gives two
kinds of forecast tables. Each table has only
$n^2/2^{\Omega(w^{0.04})}$ entries. See
Lemma~\ref{r:lem:boot-intervals}. The code need never be built.
\item Cutting where several forecasts each have sufficient
mass yields $O(w^{0.005})$ positions, identified in every
forecast, with total fingerprint length $O(w)$. The tables
can afford enumeration of all short descriptions of such
positions. An independent pilot sample teaches anchors which
positions to store. Proposition~\ref{r:prop:scale-refine} uses
longest matching prefixes of packed strings to reduce the
remaining loss in a bounded number of rounds.
\item Lemma~\ref{r:lem:fresh-finish} and
Section~\ref{r:sec:assembly} give the final rank estimates,
certification, and the total time bound. A final comparison
verification and a timeout guarantee correctness on all
outcomes of every randomized preprocessing step.
\end{enumerate}

\paragraph{Two refinements.}
Theorem~\ref{r:thm:tail} selects the shared random choices by
simulating the algorithm on a few sampled records or groups.
Theorem~\ref{r:thm:bits} additionally bounds the number of
independent coins. Both modify the running time analysis and
keep the exact verification. Sections~\ref{r:sec:amplify}
and~\ref{r:sec:bits} are not needed for the expectation bound.

\paragraph{Reading the numerical proofs.}
Sections~\ref{r:sec:private-scales}--\ref{r:sec:phase} prove the private-list theorem and implement the
signed forests, numerical projections and scalar names used in
Section~\ref{r:sec:fresh-unconditional}. Parameters local to a lemma are reset when entering
another construction. When using rational powers of $w$ in
integer parameters one may compute the indicated ceilings by
integer comparisons. All logarithms of counts used in the
algorithm are rounded by bit length or by equivalent power-of-two
tests. Probabilities involving laws on triples and exact
real-valued information are used only for proofs. Whenever
a dyadic Bernoulli probability $2^{-a}$ is tested separately
for each record, read random bits up to the first one or until
$a$ zeros. The expected number of bits is less than two per
test.

\subsection{The randomized algorithm at a glance}\label{r:sec:guide}
The following is the expectation version. The implementation
batches the same operation over all active records. A query
produces at most a fixed constant number of candidates throughout.
The notation $V$ for the valid set, $\tau$ for a last heavy depth,
and the aggregate code probabilities occur in the analysis only.
\begin{enumerate}
\item Sort each input, retaining original indices for all tie
comparisons. Use sorted input positions for the grid-neighbor
operations. Choose and sort the sample $S_0$ of density
$\rho\simeq 2^{-w^{0.03}}$. Construct its forward graph,
all numerical projections and the surviving sorted anchors $S$.
Construct the private lists for these scales once.
\item Repeat the following $200$ times with fresh randomness,
retaining tentative estimates but postponing individual binary
search fallbacks.
\begin{enumerate}
\item Generate scalar names at a common random resolution.
Make three forecast tables for each orientation by sampling
anchor spans and their representations. Prepare marker menus
and the direct grid-neighbor candidates.
\item Use an independent pilot to place registrations on
anchors. Build the prefix dictionary and singleton table.
Choose the independent lane coefficients after registration.
For every record start at the root with budget $3w$.
Find the common cuts and perform a longest-prefix lookup.
Recurse in the open gaps and witness suffixes specified by
Proposition~\ref{r:prop:scale-refine}. Return the deepest saved
anchor, together with the separate grid candidates.
\item Recover each proposed anchor interval by sweeping adjacent
agreement links. For a short interval use the anchor's rank.
For a long interval train and search a spaced set of pivots.
Use the full anchor child order one level below the agreement
found by this search to estimate the rank.
\end{enumerate}
\item For each record check its proposed ranks by exact
comparisons against the ordered anchors. Accept any estimate
within tolerance $M_*^3$. Use binary search on complete misses.
\item Bucket by the accepted ranks at width $4M_*^3$.
Use comparison sorting for oversized buckets and
Theorem~\ref{r:thm:fresh-subexp} for all other buckets together.
Concatenate the even buckets, concatenate the odd buckets,
and merge these two sequences.
\end{enumerate}

Check the output permutation and its exact adjacent comparisons.
On global failure, timeout at $Nw$ steps or unsuccessful
verification use full comparison sorting. Individual incorrect
predictions are handled locally as described in the proofs.
For the empty scale sequence use the majority case of
Section~\ref{r:sec:resolution}. Sections~\ref{r:sec:amplify} and~\ref{r:sec:bits}
give the changes to this schedule for the stronger bounds.
\clearpage
\section{Sorting prescribed groups under scalar hypotheses}\label{r:sec:conditional}
Write $N=n^2$ and $w=\lceil\log_2 n\rceil$ for sufficiently large
$n$. Work with exact addition, subtraction and comparison of reals
and standard operations, including multiplication and bit operations,
on $\Theta(w)$-bit words, with polynomial addressing. Count
independent random bits individually.
\begin{theorem}\label{r:thm:groups}
Suppose disjoint groups of tokens $(i,j)$, $1\le i,j\le n$,
of size at most $w^C$ each, are given, for a fixed $C$.
Assume the following data.
\begin{enumerate}
\item There is a constant-time exact total order. For ordinary
tokens within each group, the order admits nested convex
classes at $L=O(n)$ numerical depths. Their names are
\[
 P_t(i,j)=\lfloor Q((A_t(x_i)+A_t(y_j)+\rho_t)\bmod 1)\rfloor
\]
with $Q=2^q$, $78w\le q\le 80w$, and given constant-word dyadics modulo one.
We require circular separation greater than ten code units
at every numerical depth strictly after a first disagreement.
The depth-$L$ classes are exactly equal sums. Ties are resolved by indices
at an artificial final level. Ordered child keys can be obtained
in constant time given a common member of the parent.
\item Each input index supplies one sorted list of at most
$w^a$ numerical depths, for a fixed $a$. For any two ordinary
tokens in a common group that disagree at some numerical depth,
one of their four lists contains the first disagreement.
The complement of the ordinary set contains at most $B\le N/w$
tokens. Its identity may be unknown.
\end{enumerate}
Then we can sort the tokens of every group in zero-error
expected total time $O(N)$.
\end{theorem}
Section~\ref{r:sec:fresh-unconditional} constructs these data
on the full grid outside a small exceptional set.
We give two alternative proofs of
the final short-list step. Only the insertion proof uses a
dynamic integer set theorem.
\section{Gathering short values at arbitrary private positions}
\label{r:sec:fresh-gather}
Let $w=\lceil\log_2 n\rceil$ and $N=n^2$. All polynomial
bounds in $w$ below have fixed exponents. The word machine
permits arithmetic and bit operations on $\Theta(w)$-bit words.
Initialization and construction of all tables are included.

\begin{lemma}[Gathering by private lists]\label{r:lem:fresh-gather}
There are $n$ lists $L_i$ of length at most $w^a$ each, for
a fixed $a>0$, with entries in $[T]$, $T=O(n)$. For each
$t\in[T]$ and $j\in[n]$ a $b$-bit value $B[t,j]$ is available
in constant time. Put $b,k\ge1$ and suppose
\[
                k(b+\log w)\log^2 w=O(w).
\]
Each of $O(N)$ queries gives indices $i,j$ and a packed
sequence of up to $k$ positions in $L_i$, each position using
$O(\log w)$ bits. All queries can be answered deterministically
in $O(N)$ total time, returning for each query the packed values
\[
                    B[L_i[e],j]
\]
in the specified order of its positions $e$. Positions may be
arbitrary, with repetitions. The pairs $(i,j)$ need not be
distinct. One may simultaneously return $b$-bit values
depending only on $(i,e)$.
\end{lemma}

\begin{proof}
Pad all requests to $k$ positions using an additional dummy
position with value zero. Values depending only on $(i,e)$
can be inserted into each list for $(i,e)$ when sending
requests below.

\paragraph{Packed work on a small collection.}
A local record has $d=O(b+\log w)$ bits, for a constant number
of payloads and identifiers of size $\operatorname{poly}(w)$.
Take the largest power of two $\nu$ such that $\nu d\le\epsilon w$
for a sufficiently small fixed $\epsilon>0$. We may assume large
$n$, so $d=o(w)$ and $\nu=\Theta(w/d)$. Pack $\nu$ adjacent
records per word. For any $X=\operatorname{poly}(w)$ records
we can sort by a fixed selection of their fields in
\[
                 O\big((1+Xd/w)\log^2 w\big)
\]
time. Pad to a power of two and use a bitonic sorting network.
Each of its $O(\log^2 w)$ layers compares positions whose indices
differ in one specified bit, with direction determined by the
stage and indices. At distance below $\nu$ a word transforms
by itself. At distance at least $\nu$ aligned pairs of words
transform together. One lookup implements either transformation.
Its arguments include at most $2\epsilon w$ record bits and
$O(\log w)$ bits of local control, including the layer and word
indices. The same bounds permit scans of such words that copy
the latest source payload into following request records. A
lookup takes the current word and the incoming payload, and
returns the transformed word and outgoing payload. Likewise
one can insert or strip a common identifier, translate between
field layouts, or concatenate and cut packed runs in constant
time per touched word. All tables can be constructed in
$2^{2\epsilon w+o(w)}\operatorname{poly}(w)=o(n)$ time by
explicit simulation. Constants can be reduced to fit the
available word size.

\paragraph{Grouping the requests.}
Let $D$ be a power of two between $w^{a+4}$ and $2w^{a+4}$.
Group queries by pair $(i,j)$ using radix sorting, retaining
their output indices. First set aside pairs of multiplicity
greater than $D$. For each such pair, process the queries
in batches of $D$, allowing a short last batch. In each
batch enumerate all
$|L_i|+1$ source values once. Expand the packed query sequences
into local records tagged by batch position, lane and list
position. Sort by list position, sources first, scan to copy
each source into its requests, and sort the requests back by
batch position and lane. Each expansion and final packing takes
$O(1)$ per query since $kd=o(w)$. A pair of multiplicity $m>D$
costs $O(m)$ in all, since it uses $O(m/D)$ batches, each of
cost
\[
       O\big(D+(1+Dkd/w)\log^2 w\big)=O(D).
\]

For the remaining queries, number copies of each pair locally
from $1$ to at most $D$. Partition the column indices $j$ into
consecutive chunks of $D$ columns, allowing a short last chunk.
Each query is identified within its row and chunk by its local
column number and copy number. A row and chunk have at most
$D^2$ queries. For each $t$ group its list occurrences
\[
                    \{(i,e):L_i[e]=t\}
\]
in arbitrary order into groups of $D$ occurrences, allowing
one short last group per $t$. There are
$O(T+n(w^a+1)/D)=O(n)$ groups altogether, including the dummy
source. Store the group and local occurrence number for each
$(i,e)$ once. Every local index now used has $O(\log w)$ bits.

\paragraph{Routing to the sources and back.}
Process each row and column chunk. In each query expand the
$k$ packed positions by tagging them with the local column,
copy number and lane, in constant time per query. Sort all
these records by position $e$ within $L_i$. This produces one
packed run per occurrence $(i,e)$ for the chunk. Its endpoints
can be found by binary searches in $O(\log w)$ time per
occurrence, since the local sorted array has polynomial length
in $w$ and individual packed fields have constant-time access.
Forward the run to its group for that same chunk, replacing
$e$ by the occurrence's local number in the group. Store only
one header of full words per occurrence and chunk. The copy
and relabeling cost is linear in the packed length plus one
per run. In particular, no full-word array index travels with
each request.

A group and chunk receive at most $D^3 k$ records. All concern
one $t$. Generate a source record for each column $j$ of the
chunk, holding $B[t,j]$. Sort by local column with sources first
and scan to supply the values. Sort the replies by local
occurrence number and send back one packed run per occurrence,
using its stored header. The cuts can again use $O(\log w)$
time per occurrence. At the original row and chunk sort the
replies by local column, copy and lane, then pack the output for
each query and use its previously retained destination index.
All local sorting, scans and transfers use records of the claimed
size. In particular an occurrence number in the group uniquely
determines its row and position, even when the list repeats
a level.

\paragraph{Total work.}
The headers, endpoint searches and per-collection overhead take
\[
  O\big(n(w^a+1)\lceil n/D\rceil\log^2 w\big)=O(N)
\]
time. There are $O(n)$ groups and $n$ columns, so generating
the source records takes $O(N)$ time. There are $O(Nk)$ local
request records over all collections, each passed through a
constant number of sorts and scans. Their packed processing takes
$O(Nkd\log^2 w/w)=O(N)$ time. The original queries themselves
are read and written only a constant number of times. This
proves the lemma.
\end{proof}

\begin{corollary}[Sparse adaptive batches]\label{r:cor:fresh-sparse}
Fix the lists and source table. The same gathering is possible
in $R$ successively chosen batches if there are $O(N)$ queries
in total and
\[
              (k+R)(b+\log w)\log^2 w=O(w).
\]
Each batch permits an arbitrary new multiset of pairs and
arbitrary new positions. The time over all batches is $O(N)$.
\end{corollary}
\begin{proof}
Keep the source records of every group and chunk prepacked
after a single $O(N)$ initialization. In a batch of $m$ queries
the input and output, including radix grouping of pairs, cost
$O(m+n)$. High-multiplicity pairs use only $O(m)$ work by
the per-pair bound in the proof. Scanning the prepacked source
records in every group for the other queries costs only packed
work, even if they are all scanned. Thus the time for the
batch, after initialization, is at most
\[
  O\left(m+n+n(w^a+1)\lceil n/D\rceil\log^2 w+
     (N+mk)\frac{(b+\log w)\log^2 w}{w}\right).
\]
The $N$ term inside the last parentheses counts dense sources
and the $mk$ term counts routed requests. Summation gives
$O(N)$ since $D\ge w^{a+4}$, $R=O(w)$, and $\sum m=O(N)$.
The same bound holds with group-specific prepacked source
replies. The source preparations are independent of the
subsequently chosen query triples and positions.
\end{proof}

\paragraph{Adaptive rounds for a fixed layout.}
For an unchanged multiset of query pairs, prepack the source
records in each group and chunk, including the sources in
batches of high-multiplicity pairs. Prepack the local column
and copy numbers as well. After $O(N)$ initialization, a round
of \emph{one} position per query with packed $O(b+\log w)$-bit
states in this layout takes
\[
 O\left(\frac{N(b+\log w)\log^2 w}{w}
     + n(w^a+1)\lceil n/D\rceil\log^2 w\right)
\]
time. In this form the rounds keep the packed order by row,
chunk and local query index. Updates using only the short
state and response can be done by the same small tables for
fixed word operations. One does not unpack between rounds.
Thus $k$ adaptive rounds are possible under the lemma's bound
when the state stays in this layout. This does not assume an
arbitrary permutation between different layouts for free.

\subsection{Exact short replies to comparison queries}
\label{r:sec:fresh-exact-carries}
At a list position $(i,e)$ with $t=L_i[e]$, consider comparing
a row threshold $A(i,e)$ to a column value $B(t,j)$, both
possibly of $\Theta(w)$ bits. For each source group sort its
at most $D$ row thresholds together with \emph{all} $n$ column
values for its $t$. The sort takes $O(n+D)$ time by word radix
sorting. There are $O(n)$ groups. Store the rank of each
threshold among the thresholds, and for each column the number
of thresholds preceding that column. Both fields use
$O(\log w)$ bits. These two numbers determine the comparison.
For strict and non-strict comparisons use both side precedences
at equal values, with arbitrary index tie breaking within a side.
This handles any number of equal occurrences, even when all
operands are identical. Group-dependent column replies are valid
in Lemma~\ref{r:lem:fresh-gather}: each occurrence always sends
its requests to its assigned group. In the high-multiplicity
case use the group stored with the position. Thus even
full-word threshold comparisons can be gathered exactly in
parallel when one operand depends only on $(i,e)$.

\subsection{Short fingerprints of sums modulo one}
\label{r:sec:fresh-carries}
Let $U_t(x),V_t(y)\in[0,1)$ be dyadic numbers on an $O(w)$-bit
grid supplied in constant time. A shift per level may be included
in $U_t(x)$ modulo one. Let $Q=2^W$, $W=O(w)$, and define
\[
       P_t(x,y)=\left\lfloor
           Q\big((U_t(x)+V_t(y))\bmod1\big)\right\rfloor .
\]
These floors extract bits from word data.
Choose odd $r_t\in[0,Q)$ and integral $s_t\in[0,Q)$,
and for $1\le b\le W$ write
\[
     H_t(P)=\left\lfloor
      ((r_tP+s_t)\bmod Q)/2^{W-b}\right\rfloor .
\]

\begin{lemma}\label{r:lem:fresh-carries}
Under the size conditions of Lemma~\ref{r:lem:fresh-gather},
or Corollary~\ref{r:cor:fresh-sparse} for fixed source tables,
each of $O(N)$ queries specifies $(i,x,y)$ and $k$ packed
positions in $L_i$. We can supply the $k$ packed values
$H_t(P_t(x,y))$ for the requested $t=L_i[e]$ in $O(N)$
time in the following senses.
\begin{enumerate}
\item If $x=i$ or $y=i$, the calculation is deterministic and
exact for arbitrary choices of queries and multipliers.
\item For arbitrary triples, condition on the unshifted operand
tables, the lists and the multiset of query triples. In this
conditional law let $U_t(x)=(U^0_t(x)+\rho_t)\bmod 1$, where
$U^0_t$ is the fixed unshifted table and $\rho_t$ is uniform on
a dyadic grid in $[0,1)$ of mesh at most $2^{-W}w^{-a-F-5}$.
Let $s_t$ be uniform modulo $Q$, independent of all shifts and
multipliers in this law. The expected number of queries with
any flagged position, even among all
positions of their lists, is at most $N/w^F$. Here $F>0$ is
any fixed constant, and unflagged answers are exact. The chosen
positions within each list need not be independent of the
randomness.
\end{enumerate}
If $r_t$ is uniform odd, the collision probability for two
fixed distinct $W$-bit words under $H_t$ is at most $2^{1-b}$.
\end{lemma}

\begin{proof}
Write $QU_t(x)=A+\alpha$ and $QV_t(y)=B+\beta$ with integral
$A,B$ and fractions in $[0,1)$. Put $D_0=2^{W-b}$. Then
\[
  P_t(x,y)=(A+B+c)\bmod Q,\qquad c=[\alpha\ge 1-\beta].
\]
For $u\in\{0,1\}$ write
$(r_t(A+u)+s_t)\bmod Q=a_uD_0+\alpha_u$
and $r_tB\bmod Q=b_0D_0+\beta_0$, with remainders below $D_0$.
The answer is
\[
       (a_c+b_0+[\alpha_c\ge D_0-\beta_0])\bmod 2^b .
\]
All three possible comparisons separate into one operand of
each side. All products and reductions on these $O(w)$-bit
integers take constant time using a constant number of words.
For $x=i$ or $y=i$, Section~\ref{r:sec:fresh-exact-carries}
handles the comparisons. Gather the high parts in the same
way as the other replies. A table on $O(k(b+\log w))=o(w)$
bits performs all lane comparisons, selections and modular
additions, producing the exact values.

For arbitrary triples, run Lemma~\ref{r:lem:fresh-gather}
separately on the pairs $(i,x)$ and $(i,y)$, returning to
the original query order after each application. Gather
the high parts, and the first
$u_0=\lceil(a+F+5)\log_2 w\rceil$ fractional bits of
$\alpha,\beta$ and of $\alpha_u/D_0,\beta_0/D_0$. When a
fraction uses fewer bits it is supplied exactly. Decide a
comparison whenever the intervals specified by the supplied
bits force the answer, flagging ambiguities. For the second
comparison use only the needed value of $c$. The first comparison
can be ambiguous only if $Q(U_t(x)+V_t(y))$ is within
$2^{1-u_0}$ of an integer. By the independent shift this has
probability $O(2^{-u_0})$ for any fixed triple and list position,
including equality on the fine grid. For the second comparison
condition on the first operands and $r_t$. If
$D_0\le2^{u_0}$, the answer is exact. Otherwise
$(\alpha_c+\beta_0)\bmod D_0$ is uniform on the integral
residues by the independent shift $s_t$, giving the same
$O(2^{-u_0})$ bound for ambiguity. Union over at most $w^a$
positions per query and linearity of expectation prove the
claim even with repeated queries. The extra fields have only
$O(\log w)$ bits, and the final lane operations again fit the
table bound.

Finally, for distinct $P,P'$ write $P-P'=2^s h$ with $h$ odd
and $s<W$. Then $r_t(P-P')\bmod Q$ is uniform over the odd
multiples of $2^s$ modulo $Q$. Collision requires circular
distance strictly below $D_0$ from zero. It is impossible
for $2^s\ge D_0$. Otherwise at most a fraction $2D_0/Q$
of possible residues qualify. This estimate is for fixed
words before the multiplier is chosen.
\end{proof}

\paragraph{Alternative rank bound for a full grid.}
For $x=i,y=j$ one can also sort all $n$ operand occurrences
of both sides at each $t$ by the desired comparison, placing
one side first at ties as required. Partition into blocks of
$\lceil n/w^{a+F+3}\rceil$ ranks. The $O(\log w)$-bit block
numbers give the exact comparison when different. At each
list position at most $\lceil n/w^{a+F+3}\rceil$ columns
against its fixed row can lie in the same block, even in an
arbitrarily large equality class. Thus at most $N/w^F$
distinct grid pairs can be ambiguous over all their positions.
This count alone does not bound query multiplicities.
\section{Batched longest common prefixes}
\label{r:sec:packed-lcp}

Use the original phases $A_t,\rho_t$ and $Q=2^{q}$, $78w\le q\le 80w$, where
$w=\lceil\log_2 n\rceil$ and $N=n^2$. We use the following slight
strengthening of the scalar separation event. For every pair of
valid tokens with first unequal name at numerical level $t_*$,
\begin{equation}\label{r:eq:lcp-far}
   \operatorname{dist}_{Q}(P_t(u),P_t(v))>10
           \qquad (t>t_*).
\end{equation}
Here $\operatorname{dist}_q$ is circular distance modulo $q$.
This is included as a hypothesis. Section~\ref{r:sec:resolution} derives the stronger separation used in the final algorithm.

\begin{lemma}[Packed prefix queries]\label{r:lem:packed-lcp}
Condition on fixed phase tables satisfying \eqref{r:eq:lcp-far}
on the valid tokens. Each operand $a$ has a sorted private list
$M_a$ of at most $w^c$ levels for some fixed $c$. For every pair of valid tokens
under consideration assume that either the sums are equal or
their first unequal numerical level is in at least one of the
four lists. Fix a family $\mathcal F$ of possible such pairs
before the randomness of this lemma. For any fixed $C>0$ there
is a procedure with the following properties.
\begin{enumerate}
\item It answers $O(N)$ pairs in $O(w^{1/100})$ adaptive batches
in $O(N)$ total time, including initialization. Other pairs may
be submitted as well, subject to the same total query bound,
with unrestricted answers.
\item For every fixed pair in $\mathcal F$ the probability that
its answer would be incorrect is at most $w^{-C}$. This bound
concerns the pair whether or not it is submitted. In particular,
the expected number of distinct erroneous pairs from $\mathcal F$
is at most $|\mathcal F|w^{-C}$, even if the choice of which
pairs to submit depends on earlier answers.
\end{enumerate}
The answer gives the first unequal level and hence the longest
common prefix. Equal sums are handled by one exact comparison.
Any final level distinguishing token indices can be handled
directly.
\end{lemma}

\begin{proof}
Put
\[
 R_t(x_i)=\lfloor Q((A_t(x_i)+\rho_t)\bmod 1)\rfloor,\qquad
 R_t(y_j)=\lfloor Q A_t(y_j)\rfloor .
\]
For $u=(i,j)$ some carry $\epsilon_t(u)\in\{0,1\}$ satisfies
\[
        P_t(u)\equiv R_t(x_i)+R_t(y_j)+\epsilon_t(u)
                  \pmod Q .
\]
Choose a single uniform odd integer $\beta$ modulo $Q$,
independently of all data fixed in the lemma. Put
$B=\lceil(C+c+10)\log_2 w\rceil$ and $D_0=2^B$.
For $z$ integral define
\[
      H(z)=\left\lfloor
         D_0\frac{(\beta z\bmod Q)}{Q}
                 \right\rfloor .
\]
The table $H(R_t(a))$ has $O(nL)=O(N)$ entries of $B$ bits
and takes constant time per entry. Store also $H(1)$.
For $u=(i,j)$ and $v=(k,\ell)$ set
\[
  Z_t=R_t(x_i)+R_t(y_j)-R_t(x_k)-R_t(y_\ell).
\]
Test approximate equality by checking whether, for some
$e\in\{-1,0,1\}$,
\[
 \operatorname{dist}_{D_0}\big(
 H(R_t(x_i))+H(R_t(y_j))-H(R_t(x_k))-H(R_t(y_\ell))+eH(1),0
 \big)\le5 .
\]
No knowledge of the two carries is required. Each rounded term
has error below one, so true equality always passes. If the
true names have distance greater than $10$, then
$Z_t+e$ is nonzero modulo $Q$ for all three choices. For a
nonzero residue $z$ let $2^a$ be its largest power-of-two
divisor. Then $\beta z$ is uniform on the odd multiples of
$2^a$ modulo $Q$. A pass for this choice implies
\[
          \operatorname{dist}_Q(\beta z,0)
                  \le 10Q/D_0.
\]
For radius $r_0<2^a$ the probability of distance at most $r_0$
is zero. Otherwise at most $2r_0/2^a$ multiples can qualify
out of $Q/2^{a+1}$ possible residues. Thus a false pass has
probability at most $120/D_0$ after the union over carries.

Fix a pair with unequal sums and the required private-list
coverage. Union over all at most $4w^c$ entries of its lists
strictly later than $t_*$. By \eqref{r:eq:lcp-far}, except with
probability at most $480w^c/D_0\le w^{-C}$ all these entries
give approximate inequality. Entries before $t_*$ always give
equality. At $t_*$ either answer is allowed. The predicate
therefore has a single transition on every list, and the
probability estimate holds for all possible probes of this
pair simultaneously.

Search each list for its first approximate inequality, using
a sentinel after the last position if none occurs. Retain
that position and its immediate predecessor when present,
discarding sentinels. A list containing $t_*$ contributes
$t_*$ to these candidates regardless of the answer there.
Test the at most eight candidates by the full exact names
and return the earliest genuine inequality. If no candidate
works return an arbitrary answer. When the predicate has the
specified behavior this procedure is exact.

To implement the searches put $k_0=\lfloor w^{1/8}\rfloor$.
In each step probe at most $k_0$ evenly spaced positions to
reduce the remaining interval by a factor of order $k_0$,
finishing by direct probes when at most $k_0$ positions remain.
This takes $O(1+c)$ steps, even on malformed predicates if each
step chooses just one interval. Each step for one list uses
four calls to Lemma~\ref{r:lem:fresh-gather}, one for each
operand's values at the identical private positions. This is
why arbitrary multiplicities of the list and operand pair are
allowed. The packed fields and probe positions in one query
use $O(k_0(B+\log w))=o(w)$ bits. Tables indexed by these fields,
$H(1)$ and the current interval endpoints compute all tests and
the next probe positions in constant time. Exhaustive simulation
builds the tables in $2^{o(w)}$ time. The sparse-batch bound
in Corollary~\ref{r:cor:fresh-sparse} applies because the source table is fixed
and $(k_0+w^{1/100})(B+\log w)\log^2 w=O(w)$.
A single multiplier is reused. For each fixed pair the bad
event was defined over its entire lists, independently of any
search path or submitted subset. Linearity of expectation now
proves the assertion for the adaptive sequence.
\end{proof}

\paragraph{Application to small groups.}
For disjoint groups fixed before $\beta$ is drawn, each of size
at most $w^a$, all valid covered within-group pairs form a
family of size at most $Nw^a$. The expected number of tokens in
groups containing any erroneous valid covered pair is at most
$Nw^{2a-C}$. Thus $C$ may absorb any prescribed fixed polynomial
cost in $w$ for repairing an affected group. Groups containing
previously exceptional tokens are charged separately, at most
$w^a$ tokens per such exception. The argument requires no
independence between the answers within a group.
\section{Reducing polynomial-size groups to small groups}
\label{r:sec:scale-poly-groups}

Write $N=n^2$ and $w=\lceil\log_2 n\rceil$. Assume that the tokens have
a constant-time exact total order, including the index tie rule.
A fixed set of at most $B$ tokens may be exceptional. On the other
tokens assume the nested names $P_t$ form interval classes, from one
root at time zero to singletons at a terminal time. A split of time
$t$ distinguishes children at depth $t$ of a class at depth $t-1$.
The full names take constant time to read. Given one common member
of a parent, word keys for the children are available in constant
time and respect their order. The first split of any two ordinary
tokens is marked by one of them. The marks of a token are the union
of a constant number of its sorted operand lists, each of length at most
$w^a$, with $O(n)$ lists in total. All time and key identifiers
have $O(w)$ bits.

We use the following two batch operations.
\begin{enumerate}
\item For $O(N)$ requested pairs, return their longest common prefix
depths in $O(N)$ expected time. For each fixed ordinary pair the
error probability is at most $w^{-10}$. Randomness is fresh after
fixing the batch. A stronger inverse-polynomial bound works as well.
\item For each token one can request packed short hashes of its
names at up to $w^{1/100}$ specified positions of each of its own
lists. Such a batch costs $O(N)$ time. The short hashes have
$O(\log w)$ bits, with any sufficiently large fixed constant.
They agree with the corresponding hashes of individually evaluated
names. Unequal names at a common time collide with probability
at most $w^{-D}$ for any desired fixed $D$.
\end{enumerate}
There is no requirement that different errors be independent.
We may use a separate random hash with the same bounds on the
time identifiers. For example, on $s=O(w)$ bits multiply by a
uniform odd $s$-bit integer modulo $2^s$ and take the high $b$
bits. For a nonzero input difference with $2$-adic valuation $v$,
its product is uniform on residues of valuation $v$.
A collision requires circular distance less than $2^{s-b}$
from zero, giving probability at most $2^{1-b}$. Very short inputs
may simply be kept.

\begin{lemma}[Reduction to groups of size $w^{1/100}$]
\label{r:lem:scale-poly-groups}
For fixed $C>0$, let disjoint groups of at most $w^C$ tokens each
be given, of total size at most $N$. In a constant number of batch
stages they can be reduced to disjoint groups of size at most
$w^{1/100}$. Sorting the latter groups suffices to finish all the
original sorts by linear concatenation. The expected cost outside
the small-group sorts is
\[
             O\bigl(N+B w^{3/1000}\log w\bigr).
\]
In particular this is $O(N)$ for $B\le N/w$. The reduction is
zero-error, including on exceptional tokens.
\end{lemma}

\begin{proof}
Set $k=2^{\lfloor(\log_2 w)/1000\rfloor}$ and $r=k^3$. Each
stage sets aside the groups of size at most $k^{10}\le w^{1/100}$.
In each larger group of size $m$ choose $k$ uniform distinct
pivots, followed independently by $r$ uniform training draws with
replacement from the entire group. A partial shuffle and rejection
sampling in a range of size $m$ use $O((k+r)\log w)$ expected
bit operations since $m\le w^C$. The pivots are sorted by
exact comparisons. All steps below are batched over all active
groups of this stage.

\paragraph{Pivot tree and defaults.}
Use the first common-prefix batch for the adjacent pivot pairs.
For correct answers on ordinary pivots the minimum such depth on
a consecutive interval is the common depth of the whole interval,
by convexity. Split at all minimum links, giving children at time
one greater than this minimum, and recurse in the child intervals.
Direct scans take $O(k^2)$ time per group. This gives the compressed
pivot trie with at most $k-1$ internal vertices. Even for malformed
answers the same construction terminates if depths are first clipped
to the range from zero to one less than the terminal time.

At a split of time $t$, say a token follows a child if it agrees
at depth $t$ with that child's representative pivot. Among training
draws that follow a child without marking $t$, choose the child
of any such draw as default. If there is no such draw, choose
any child. When pivots and training draws are ordinary and the
tree is correct, all ordinary unmarked followers of this split
follow the same child, since two different children would violate
the marking property. Test list membership by binary search and
use full scalar names for these training tests. Summed over
the training draws and the tree this takes $O(rk\log w)$ time,
since the total degree is $O(k)$.

\paragraph{Intersecting the split times with the private lists.}
Assign a lane to each internal vertex, repeating a time if it
occurs at different vertices. Hash its time into $O(\log w)$ bits.
For each private list precompute a table indexed by every packed
sequence of up to $k$ such short codes. The output in each lane is
a position of the corresponding time in this list, or an absent
flag, using short codes for the match. Break ambiguities arbitrarily.
Each position occupies $O(\log w)$ bits. Building every table by
direct scans takes
\[
       n\,2^{O(k\log w)}\operatorname{poly}(w)=o(N)
\]
time. Hence each query obtains all its requested positions in
constant time. By the gathering operation it gets the packed
name hashes at all its marked pivot times. If several lists mark
a time, take any of their answers. No probe of a time from
another token's private list is needed.

The tree topology, the default choices and the short name of each
child at its parent's split time together take $O(k\log w)=o(w)$
bits per group. Given these and the packed answers with their
mark flags, a universal table returns a pivot leaf. The simulated
walk starts at the root. At a marked split take the unique child
matching the name hash if there is one. At an unmarked split take
the default child. If a marked match is absent, take any leaf below
the current vertex and stop. Arbitrary ambiguities can be resolved
by the first child. All tables for combining lanes and simulating
the walk take $2^{O(k\log w)}\operatorname{poly}(w)=o(N)$ time
to construct by explicit simulation. Across any fixed group the
number of time identifiers and names under consideration, including
all list entries and all names at pivot splits for every member,
is polynomial in $w$. Using fresh hashes after the pivot tree
is fixed, the probability of any harmful collision in the group
is at most $w^{-10}$ by a union bound with sufficiently large $D$.

\paragraph{Placement and verification.}
Skip the pivots themselves. For any ordinary query whose unmarked
followed edges are all defaults, with ordinary pivots and correct
tree and hash data, the chosen leaf $v$ attains its largest depth
of agreement with any pivot. Indeed through this depth every
followed split has taken the correct edge. A later step may
take any edge below the matched prefix.

Use a second fresh common-prefix batch on each query $z$ and its
chosen pivot $v$. Put $t=1+\operatorname{lcp}(z,v)$ and retrieve
the interval of pivot leaves agreeing with $v$ through $t-1$.
If it has no split at $t$, a comparison with $v$ places $z$ before
or after this whole interval. Otherwise use the ordered child key
of $z$ relative to one fixed pivot in the parent to find its
predecessor among the child keys. A correct deepest agreement
precludes equality with a child. The predecessor gives the exact
insertion gap. This description also covers a disagreement in the
interior of a compressed edge.

For the implementation give each pivot leaf the terminal time
plus one as its vertex label, and each internal vertex its split
time. List for each pivot leaf all its ancestors including itself,
their labels and their leaf intervals in $O(k^2)$ total work per
group. A batched lower bound at $t$ on the chosen leaf's list
gives the first vertex with label at least $t$. Its interval is
the desired one and equality tests the split case. A second
batch gives the predecessors among child keys. Radix sorting
on the group, list and word key, with appropriate tie rules,
and scanning suffice in each batch. The total size is $O(N)$.
Unexpected values are clipped or assigned an arbitrary gap,
and every proposed gap is checked against its neighboring pivots
by the exact total order. On failure use binary search among
the pivots in $O(\log k)$ comparisons. Thus all placements are
correct regardless of the success assumptions.

\paragraph{Expected correction cost.}
Condition on the current groups. In a group containing $e$
exceptional tokens, a pivot or training occurrence is exceptional
with probability at most $(k+r)e/m$ in total. Charge all $m$
queries for correction on that event. With ordinary pivots,
any error among the adjacent common-prefix answers has probability
at most $k w^{-10}$ by conditioning on the pairs.
Charge the whole group on a hash collision as well.

For each true pivot split let $p$ be the fraction of the group
consisting of ordinary unmarked followers of some child there.
If there are any, they all follow the same child. The expected
number of such followers when the training misses all of them is
\[
                 mp(1-p)^r\le m/(r+1).
\]
This bound conditions only on the chosen ordinary pivots and uses
the original independent training distribution. Any contamination
of the training set was already charged separately. Summing over
splits costs at most $km/(r+1)$ potential corrections. Finally
the second common-prefix batch uses fresh randomness after its
pairs are chosen, so contributes at most $mw^{-10}$ expected
errors on ordinary pairs. Allowing corrections also for all $e$
exceptional queries, the expected additional work in this group is
\[
       O\left(\left((1+k+r)e+mk w^{-10}+\frac{km}{r+1}\right)
                 \log(2k)\right).
\]
All other local preparation besides the batched operations costs
$O(m+k^2+rk\log w)=O(m)$ since $m>k^{10}$.

\paragraph{Shrinkage.}
Partition into the verified insertion gaps, saving each pivot
between its neighboring gaps. An insertion gap of more than
$m/\sqrt k$ members misses a specified run of
$\lceil m/\sqrt k\rceil$ consecutive positions for some starting
position. Sampling without replacement and taking a union bound
give probability at most $m\exp(-\sqrt k)$ for this event.
If such a gap occurs, finish its group by ordinary comparison
sorting. This extra cost has expectation $O(m)$ because
$m\le w^C$ and $k=\Theta(w^{1/1000})$. All other new groups have
shrunk by a factor at least $\sqrt k$. Thus after a number of
stages bounded by a constant depending only on $C$, all unsorted
groups have size at most $k^{10}$. Store the gaps and pivots
by contiguous subranges of an output array. After one batched
small-group sort, assembling the saved orders takes $O(N)$ time.
Each stage has disjoint groups and at most $B$ exceptional tokens.
Summing the bounds gives the stated result.
\end{proof}

\section{Sorting short lists by incremental insertion}
\label{r:sec:micro}
We first sort prescribed disjoint groups of size at most
$k_0=\lfloor w^{1/100}\rfloor$ in our ordered hierarchy.
Ties have a terminal time marked by all tokens. We assume the
phase and separation properties above. We require the marking
property in groups without exceptions. Use
Lemma~\ref{r:lem:fresh-carries}, Corollary~\ref{r:cor:fresh-sparse}
and Lemma~\ref{r:lem:packed-lcp} for $O(k_0)$ adaptive batches
of $O(N)$ total queries, sharing fixed sources and estimating
errors simultaneously over all pairs in each prescribed group.

Use the dynamic integer set theorem of
P\u{a}tra\c{s}cu and Thorup~\cite{pt} only in its small-set case:
on a word RAM with multiplication a set of $O(w^{1/100})$
word integers supports insertion and rank in constant time
and linear space. The universe here is $[O(n)]$. A
most-significant-bit operation can use shared tables on chunks
of $\lfloor w/4\rfloor$ bits.

\begin{lemma}\label{r:lem:micro}
The groups of size at most $k_0$ can be sorted with zero error
in expected time $O(N+B k_0\log w)$ if at most $B$ tokens
are exceptional. The identity of these tokens need not be known.
\end{lemma}
\begin{proof}
Within a group process its tokens in the input order. Maintain
the compressed trie of the inserted tokens, without ordering
its child lists yet. Every vertex has a short index. For each
split store its time, its children's short name hashes at that
time, and a designated child or an unset flag. The designation
is made only on witnessing a token in this parent not marking
the split. All such witnesses choose the same child, since
otherwise two unmarked tokens first differ there. We need not
designate immediately when such a witness already exists.
Keep a representative in each subtree, for example its earliest
insertion. Existing subtrees therefore need no recomputation
of representatives.

Store all full times, token identifiers and representatives
in separately addressable arrays. Also keep a packed description
with local indices, the topology, ranks of split times among
the distinct current split times, short hashed times, short
child hashes, and the current designations. Here and below short
fields have $O(\log w)$ bits. This description takes
$O(k_0^2\log w)=o(w)$ bits even with redundant fields. Any
operation specified below on a bounded number of such short
descriptions, including any tree traversal using only these
fields, can be tabulated in $2^{o(w)}\poly(w)=o(n)$ time by
direct simulation. New splits use the dynamic integer set
to find the rank of their time. The rank suffices to update
all other ranks by a single table lookup. Split times already
present in a different branch are inserted only once.

Choose a time hash by odd multiplication and truncation as
in Lemma~\ref{r:lem:fresh-carries}, on a word fitting all times.
For each private list, tabulate on every sequence of at most
$k_0$ short time hashes the matching positions in the list,
or absence, resolving ambiguous matches arbitrarily.
This takes $n2^{o(w)}\poly(w)=o(N)$ work. For the next record
$z$ obtain in one lookup per list the positions of all current
split times it marks. Gather at those positions the short name
hashes of $z$. The short child hashes already stored are from
the same functions. Index ties are handled by a hash of the
token index pair. For now suppose that all these lookups give
the correct equality decisions, that all requested common
prefixes are correct, and the group contains no exception.

\paragraph{Walking without testing compressed edges.}
An empty trie acquires its first leaf immediately. Otherwise
simulate a walk starting at the root. At a split of time $t$
marked by $z$, take the matching child if it exists. At an
unmarked split with a designation take that child. Stop at
a leaf, at a missing marked child, or at an unmarked split
with unset designation. The entire walk up to this stop
is one table lookup. It does not inspect agreement along
compressed edges. Take the stored representative $v$ below
the stop. Request the true common length $h$ of $z$ and $v$.

If the stop is an unset split of time $t$ and $h\ge t-1$,
then $z$ really is a member of its parent. Compute its
time-$t$ hash by one scalar evaluation. If its child exists,
designate that child and resume the walk from it. Otherwise
insert a new leaf at this split and designate it.
Every resumption creates a permanent designation.

In every other case the first disagreement with $v$ at
$t'=h+1$ is the insertion split. Indeed at any split where $z$
still belongs to the actual parent, every taken edge must
match it. This follows from the hash comparison or the
unmarked-witness rule. A failure prior to the stop must
therefore have occurred inside a compressed edge, possibly
above the first split. All descendants of that edge agree
there. If the failure is at the stop itself it is a missing
child. No existing path can agree farther in either case.
Use the rank of $t'$ and the packed topology to locate the
edge or split on the path to $v$. Add the leaf and, if needed,
a split vertex with unset designation and an old-child name
obtained from $v$. The new leaf's name at its split uses $z$.
Both values are computed directly. Only a constant number
of full-word entries change. The topology and short fields
are updated together by a table.

A group of $m$ records has at most $m-1$ split vertices and
thus fewer than $2m$ walks including all resumptions. Advance
one walk per active group per round. Store active groups in
an array, compacting it after each round to avoid rescanning
finished groups. Each round uses a bounded number of batches.
The total exceeds neither $O(k_0)$ rounds nor $O(N)$ individual
walks. At the end order all children by one batched radix sort
on parent identifiers and exact child keys with a common parent
reference, then traverse. This takes linear total work.

For a fixed group of size at most $k_0$ the union of private
lists and all possible first disagreement times has polynomial
size in $w$. Condition on the group before choosing the short
hashes. Union bound over those times, the records in the
group and all pairs, including possible common prefix queries,
choosing sufficiently large constants in the hash lengths and
in Lemma~\ref{r:lem:packed-lcp}. The probability of any relevant
error for this group is at most $w^{-5}$. This includes
collisions with private list entries not used in the actual
walk. Impose the walk and space caps above, using only valid
indices and rejecting malformed states. Test the permutation
and adjacent order in each group, using local indices to
detect duplicates. Comparison sort any rejected group at
cost $O(m\log w)$. Groups containing exceptional tokens
have total size at most $Bk_0$. All other groups have expected
recovery cost $O(Nw^{-5}\log w)$ together. This proves the
lemma.
\end{proof}
\section{Finishing the small groups by halving}
\label{r:sec:fresh-tiny}

Assume the same names, ordered child keys and private lists as
for the reduction to small groups. A valid pair of ordinary
tokens has its first disagreement marked by at least one
endpoint. Include the terminal index time in all lists. All
logarithms are to base two. Write $M=\lfloor w^{1/100}\rfloor$.

\begin{lemma}\label{r:lem:fresh-tiny}
Let disjoint groups of at most $M$ tokens each have total size
at most $N$. Suppose at most $B$ tokens are exceptional. The
small groups can be sorted with zero error in expected time
\[
                       O(N+B M^2).
\]
The groups are fixed before choosing the short hashes and
the randomness of Lemma~\ref{r:lem:packed-lcp}.
\end{lemma}

\begin{proof}
For each original group of size $m>1$ take a uniform subset of
$p=\lceil m/2\rceil$ pivots. Apply the same rule recursively
\emph{only to the pivots}, stopping at a singleton. Work
bottom up in parallel across all groups. At a recursive step,
the pivots are already sorted. Insert the other tokens into
the gaps between pivots, sort each gap by comparisons, then
concatenate. The pivot selection along one chain uses $O(m)$
expected bit operations: uniform random $m$-bit strings can
be mapped to an exactly uniform subset by discarding the trailing
incomplete block of integers of length strictly below $\binom mp$
and reducing accepted integers modulo $\binom mp$.
The acceptance probability is at least $1/2$ and tables for
all such maps use $2^{O(M)}\operatorname{poly}(w)$ time.
Reading the selected elements takes $O(m)$ operations. Over
all steps along the chain the group sizes sum to $O(m)$.

\paragraph{Data for a step.}
For the moment assume ordinary tokens and no errors in the short
hashes or prefix queries, as specified below. Construct the
compressed pivot trie from the sorted pivots and their adjacent
common prefix depths in linear time. Use a stack of the internal
vertices on the last leaf path in increasing split times. For a
new leaf with common depth $d$ with its predecessor, pop times
greater than $d+1$. If time $d+1$ is not exposed, insert this
split above the last subtree below the exposed vertex, or above
the old root if the stack is empty. Append the new leaf as its
last child. Convexity gives the prefix depth of an interval as
the minimum adjacent depth there, proving this construction.
Every vertex is pushed and popped at most once. The case of
one pivot uses a single leaf. Store the subtree leaf intervals.

Number the vertices and encode the topology, split times and
child names at the respective splits in $O(m\log w)$ bits,
using short hashes of $O(\log w)$ bits for times and names.
The hash of a name is only compared at a common time. For
each private list prepare a table indexed by every packed
sequence of at most $M$ short time hashes. It supplies a
presence flag and a position in that list for every lane,
using equality of time hashes and breaking any ambiguity
arbitrarily. There are $O(n)$ private lists, and the total
construction time by direct scans is
$n2^{O(M\log w)}\operatorname{poly}(w)=o(N)$.
The packed split-time sequence of a trie, with one lane per
internal vertex, is shared by all its tokens. Thus each token
obtains its mark mask and requested positions in constant
time. Lemma~\ref{r:lem:fresh-carries} supplies the corresponding
short hashes of the query's own names at all its marked
pivot times. Use the same hash on individually evaluated child
names. Terminal names and any special first level are handled
directly.

At each pivot vertex use as default the child of any descendant
pivot not marking the split. If none exists use any child.
In one scan of the pivots, each pivot supplies a packed vector
with the index of its child at each unmarked ancestor and zero
elsewhere. This vector is obtained by table lookup on the topology,
leaf number and mark mask. Retain the first nonzero index in
each lane, also by a table. Every universal table used below
on a constant number of packed vectors requires only
$2^{O(M\log w)}\operatorname{poly}(w)=o(N)$ time and space by
direct simulation. In particular no table is addressed by a
sequence of $M$ full-word keys.

\paragraph{Correcting a wrong default.}
Each nonpivot query $z$ starts at the root. From the current
vertex a table simulates the following walk using the packed
topology, defaults, child hashes, query mark mask and query
name hashes. At a marked split take the child with matching
hash if it exists. If absent, stop at any descendant pivot
leaf. At an unmarked split use the default. This produces one
pivot leaf $v$ in constant time. Use a common-prefix batch on
the resulting pairs $(z,v)$. Let $t=1+\operatorname{lcp}(z,v)$.

Test whether there is a pivot split at $t$ on the path to $v$
and a child of this split agreeing with $z$ at $t$. A table
lookup on the topology, the leaf number and the short hash
of $t$ identifies the split, if present. One full evaluation of
$P_t(z)$ and its short hash, followed by a table lookup on the
child hashes, identifies the matching child if it exists.
If so, resume the walk at that child in the next batch.
Otherwise finish this query and save $(v,t)$.

At the start of each walk the current subtree contains every
pivot of maximum agreement with $z$. On resumption the query
has matched the chosen child at its parent's split time. Agreement
farther along the compressed edge is still unknown.
For example, take a group of five with pivots
$\mathtt{010},\mathtt{011},\mathtt{100}$ and nonpivots
$\mathtt{000},\mathtt{001}$. At depth $t=1,2,3$ use $32$
times the integer value of the first $t$ bits as the name.
These names satisfy separation and can be realized on distinct
rows of a single column by putting each name divided by $Q$
in the corresponding row table and using zero column and shift.
Let all records except the query $\mathtt{000}$ mark all
three numerical times, with the query marking none of them.
Taking the root's $1$ branch by default first gives $\mathtt{100}$.
Correction selects the $0$ child, whose pivots share
$\mathtt{01}$ and split at time three. The query already differs at
time two. Either descendant now gives the maximum agreement
of one, and the test at time two finds no pivot split.

In general the invariant holds initially at the root. If the child test succeeds,
the walk took a wrong edge at the split of time $t$. It could
only have done so at an unmarked vertex, since a matching
marked child would have been taken. The matching child contains
all best pivots. Resuming there never repeats the failed split.
If the test fails, no pivot agrees through time $t$, since
every pivot agreeing through $t-1$ lies in the same parent as
$v$. Thus $v$ attains maximum agreement, including when this
agreement ends within a compressed edge.

\paragraph{Finishing a step.}
For each finished query identify the first vertex on the path
to $v$ whose label is at least $t$, where an internal label
is its split time and a leaf label is the terminal time plus
one. This requires no packed predecessor on long time words.
The following implementation suffices.
Radix sort all vertex labels and query times in the batch by
group and decreasing value, vertices first at ties. Scan each
group with a one-word mask of the vertices already seen.
A table using the topology, mask and $v$ returns the shallowest
seen ancestor, allowing the leaf itself. Its subtree interval
is exactly the parent interval agreeing through $t-1$.
If its label exceeds $t$, comparison with $v$ places $z$
before or after that interval. Otherwise compute the ordered
child key of $z$ relative to a fixed representative of the
parent. A second batched radix sort by parent and full key
finds the predecessor among child keys, giving the insertion
gap. Each pivot edge occurs only once in that sort.
These two radix scans are done once per recursive step,
after all repeated walks. In particular neither scan is
repeated for a corrected default.

\paragraph{Charging the repeated walks.}
Fix the tokens at the current step before choosing the pivots.
Consider the compressed trie of \emph{all} these tokens.
For each of its at most $m-1$ internal vertices $v$ let $u_v$
be the number of descendants not marking its split time.
All these descendants lie in one child, by the marking
property. If any of them is sampled as a pivot, the default
at this vertex, whenever the pivot trie retains it, must be
that child. Thus the total number of wrong-default corrections
is at most
\[
             \sum_v u_v\,\mathbf 1[
                 \text{none of these }u_v\text{ tokens was chosen}].
\]
Each missed-set probability is at most
$(1-p/m)^{u_v}\le 2^{-u_v}$. Since $u\,2^{-u}\le1$,
the expected total number of corrections is $O(m)$.
This estimate permits a query to fail at many successive
ancestors. It does not charge a full tree scan per failure.

The gaps have linear expected comparison-sort cost as well.
A particular run of $\ell$ consecutive positions contains
no pivot with probability at most $2^{-\ell}$. The expected
number of pivot-free intervals is at most
$\sum_{\ell\ge1} m2^{-\ell}\le m$. A gap of size $g$ contributes
$g(g+1)/2$ such intervals, enough even for quadratic comparison
sorting within that gap.

\paragraph{Batches and errors.}
At any one step a query takes at most $p$ walks, since each
correction descends strictly. Use only the unfinished queries
in subsequent walks, maintaining them by linear compaction.
At equal recursive depth from the original groups the largest
current size is at most $\lceil M/2^j\rceil$ at depth $j$.
The total number of batches over the bottom-up schedule,
including the prefix batches for constructing the pivot tries,
is $O(M)$. The full-key radix scans cost an additional
$O(n\log(2+M))$ for initialization across all steps.
The sparse-batch bounds of Corollary~\ref{r:cor:fresh-sparse}
and Lemma~\ref{r:lem:packed-lcp} therefore apply. For clarity,
if the total number $Z$ of queries is random, their proofs
give $O(N+Z)$ time: each batch has at most $N$ queries,
and only its term linear in the actual batch size accumulates
to $O(Z)$. All other terms sum to $O(N)$ over $O(M)$ batches.

For each original group, all ordinary within-group pairs
are fixed before the prefix randomness. Choose the exponent
in Lemma~\ref{r:lem:packed-lcp} so that the probability of any
error on these $O(M^2)$ possible pairs is at most $w^{-10}$.
For an ordinary group all possible true split times are among
the first disagreements of its pairs. Together with all times
in the group's private lists there are polynomially many in $w$.
There are also only polynomially many names of its members at
these times. Choosing the constants in the short hash lengths
sufficiently large, a union bound over distinct times and
distinct names at each time bounds any harmful collision in
the group by $w^{-10}$. This argument fixes the entire family
in advance, allowing adaptive queries. Use independent randomness
for pivot selection. No independence of errors within a group
is needed.

Cap walks at the stated count, clip invalid indices, and reject
inconsistent tree constructions. Verify each completed original
group for permutation and exact adjacent order, using direct
comparison sorting on any failure. Even on arbitrary errors
a group of size $m$ uses $O(m^2)$ local work and prefix queries,
including its recursive steps and fallback. The expected charge
over ordinary groups for the two error events is $O(NMw^{-10})$.
At most $B$ original groups contain an exceptional token, so
their charge is $O(BM^2)$. The successful ordinary groups
take $O(N)$ expected work by the preceding estimates.
This proves the lemma.
\end{proof}
\section{Completing the conditional group sorter}
\begin{proof}[Proof of Theorem~\ref{r:thm:groups}]
Use Lemma~\ref{r:lem:scale-poly-groups} with the above phase
hashes and batched prefix procedure, using fresh independent
randomness at each stage. Condition on the resulting small
groups and use Lemma~\ref{r:lem:micro} or Lemma~\ref{r:lem:fresh-tiny}.
Since $B\le N/w$, all extra terms are $O(N)$.
Concatenate the verified results in the stored gap orders.
Each stage verifies its own comparisons or resulting order,
so the answer is always correct.
\end{proof}
\section{Constructing the data for prescribed groups}
\label{r:sec:fresh-unconditional}

\begin{theorem}\label{r:thm:fresh-unconditional}
Fix $C>0$. Given two arbitrary real lists $X,Y$ of size $n$
and any disjoint groups of indexed sums $(i,j)$, each group
of size at most $w^C$, one can sort every group by sum and
then by indices in zero-error expected $O(n^2)$ total time.
One need not supply scales, private lists, or any representation
of the reals beyond the comparison--addition model.
\end{theorem}

No order of the groups is assumed. If their concatenation order
is also given and the groups are consecutive in the desired
order, this finishes the full sort. Sections~\ref{r:sec:resolution}--\ref{r:sec:fresh-finish}
supply the global search and reduction to ordered buckets.

The construction uses a sparse explicit list of comparisons.
Random sampling will give one hierarchy valid on nearly the entire
grid. Sections~\ref{r:sec:forest}--\ref{r:sec:phase} give the numerical subroutines.
Below $\widetilde O$ hides fixed powers of $w$.

\subsection{An ordered graph tolerant of vertex deletions}
\label{r:sec:fresh-reliable}

The following elementary version of a reliable one-dimensional
spanner uses independent random edges in dyadic intervals. Let
$w=\lceil\log_2 n\rceil$.

\begin{lemma}\label{r:lem:fresh-reliable}
Given $0\le k\le n^2$ positions in order, one can generate
$O(k w^2)$ forward edges in $O(k w^3)$ time. Except with
probability at most $n^{-20}$, they have the following property
simultaneously for every set $D$ of deleted positions.
One can list a superset $D^+$ of at most $64|D|$ positions
in $O(k)$ time such that every two positions $i<j$ outside
$D^+$ are joined by a strictly increasing path avoiding $D$.
Internal vertices of the path may belong to $D^+\setminus D$.
\end{lemma}

\begin{proof}
Include every forward edge of index difference at most $128$.
For each power of two $s\le k$, partition the positions into
consecutive cells of length $s$, ignoring any short last cell.
For every pair of distinct cells at index distance at most $128$
in this partition draw $4096sw$ independent uniform pairs of
positions, one endpoint in each cell, and orient the edges forward.
Duplicates are harmless. Given subsets of the two cells, each
of size at least $s/8$, the probability of missing their product
is at most $\exp(-64sw)$. There are at most $4^s$ choices of
subsets per cell pair and $O(kw)$ cell pairs altogether. A union
bound gives the desired success probability for hitting all these
products. The time includes $O(w)$ random bits per edge.

Consequently, for any power of two $m\ge32$, consider two
disjoint ordered intervals of length $m$ whose union spans at
most $4m$ positions. Every two subsets of the respective intervals,
each of size at least $3m/16$, have an edge between them.
Indeed with $s=m/32$ the incomplete cells at the ends of
either interval cost at most $2s=m/16$ positions. A full
cell in each interval then has subset density at least $1/8$.
Their cell indices differ by at most $128$, as required.

Include a position $i$ in $D^+$ if some nonempty interval starting
at $i$ or ending at $i$ contains at least a $1/32$ fraction of
deleted positions. For the starting condition, take its leftmost
qualifying index, select one witnessing interval, and resume after
that interval. These disjoint witnesses cover all qualifying
indices, with total length at most $32|D|$. Reverse the order
for the ending condition. Both tests admit a linear scan using
prefix sums of $32\mathbf{1}_D-1$ and suffix maxima, once in
each direction.

For every $i\notin D^+$, at least $3m/4$ positions in any
existing interval of power-of-two length $m$ starting at $i$
are reachable from $i$ by forward paths avoiding $D$. Here
$i$ itself is reachable. The claim holds directly for lengths
up to $32$. Suppose it holds for $m\ge32$ and consider length
$2m$. The first half has at least $3m/4$ reachable positions.
If the second half had fewer, more than $m/4-2m/32=3m/16$
of its positions would be undeleted and unreachable. An edge
from the reachable set contradicts this. The reverse reachability
statement for intervals ending at $j\notin D^+$ follows symmetrically.

For $i<j$ outside $D^+$ take the largest power of two $m$ at
most $(j-i+1)/2$. If $m<32$ use the direct edge. Otherwise
the first and last $m$ positions of $[i,j]$ are disjoint and
span fewer than $4m$ positions. An edge connects the forward
reachable set to the backward reachable set, proving the claim.
\end{proof}

In applications the positions are sorted tokens. Along a forward
path from $u$ to $v$ each edge gap is at most $|s(u)-s(v)|$.
At any threshold at which all such edges have the exact projected
difference, telescoping yields the exact projected difference
for $u,v$ as well. Only the original deleted set $D$ needs to be
avoided in applying the edge guarantee.

\subsection{Signed components for explicit comparisons}
\label{r:sec:fresh-explicit}

Write $s(i,j)=x_i+y_j$. For a comparison of $u=(i,j)$
and $u'=(k,\ell)$ put $F=s(u)-s(u')$ and $g=|F|$.
Use the parameters
\[
 H=2^{\lfloor49w/100\rfloor},\qquad
 R=4(w+4),\qquad K=8^R\le 2^{14w}.
\]

\begin{proposition}\label{r:prop:fresh-explicit}
For any explicit list of $M_0\le N$ comparisons the signed
components described below can be obtained in
$\widetilde O(M_0+nH^2+n^2/H)$ time, with $r=\widetilde O(n/H)$
seed variables. The free components have size at most $H$.
One can list $O(nH^2w^2)$ exceptional tokens so that each
listed comparison avoiding them cancels at every threshold
$t\ge Kg$ in the final graph. Additional edges obey the
certificate conditions of Section~\ref{r:sec:forest}.
\end{proposition}

\begin{proof}
A literal is either
sign of an input variable. At threshold $t$ identify endpoints
of edges of weight at most $t$ and also their negatives.
A class meeting its own negative is identified with zero.
Classes outside zero are free and come in opposite pairs,
receiving opposite formal labels from a distinct basis direction
per pair. Zero is anchored and has label zero. A comparison
cancels when its formal sum vanishes. Thresholds always refer
to completed batches of equal weights.

All seed variables are anchored from time zero. For current
primary seeds, let $S$ contain both signs and zero. The cloud
of values $u+p$ for literals or zero $u$ and $p\in S$ induces
an edge identifying $u,u'$ at weight $|u+p-u'-q|$ for each
two cloud occurrences $u+p,u'+q$. Consecutive edges of the
sorted cloud suffice by telescoping along the sorted order.
Start with no primary seeds. Retain earlier edges and seeds
over $R$ rounds of additions. Initially and after each round,
for every inclusion-minimal free component larger than $H$
over all thresholds, anchor one member as an auxiliary seed.
Such components are disjoint by laminarity, requiring $O(n/H)$
seeds per step. Additional anchoring leaves all other free
components unchanged.

List as exceptional every token whose two
variables ever lie in a common free component pair in any of
the $R+1$ completed graphs. For each graph and fixed first
variable all such partners lie in its largest free component
or its opposite, costing $O(nH(R+1))$ exceptions. For any
remaining comparison each free component pair contains at most
two of its roles $x_i,y_j,-x_k,-y_\ell$. Failure of cancellation
therefore implies an isolated role, meaning one with nonzero
label and no opposite label among the other roles.

A free component has size class $m$ for $m$ a power of two
and size in $[m,2m)$. Use one highest class for anchored
literals. In round $a+1$, $0\le a<R$, compare the old graph
at $t=8^a g$ to the new one at $8t$. Every role changes class
at most $w+3$ times. If a comparison fails to cancel at $Kg$,
some round has all four classes unchanged and the old comparison
still fails. Fix such a round. Choose an isolated role $v$ of
minimum class $m$ among isolated roles. Let $b$ be its mate at
the same token, $c$ the role on the same input side at the
other token, and $d$ the remaining role. Thus $|v+b+c+d|=g$.
Let $W$ be the largest old component of $v$ in class $m$.
For any of $b,c,d$ of old class at least $m$ at $t$, its
negative lies outside $W$. Otherwise joining its distinct
component to that of $v$ would produce size at least $2m$
or anchoring.

\paragraph{Direct certificates for a smaller pair.}
This step is particularly simple for an explicit comparison.
If any other role has smaller class than $m$, minimality makes
it part of an opposite pair. Such a pair must lie at different
tokens, so it is $b,c$ or $b,d$. Write it as $b,p$ and let
$q$ be the remaining role, of class at least $m$. Add the edge
identifying $v,-q$ at weight $t_e=t$ with equation
\[
                 v-(-q)+b-(-p)=d_e,\qquad |d_e|=g\le t_e .
\]
The sources $b,-p$ are together in an old free component of
size less than $m$ at $t$. Both targets have old class at
least $m$ there. Store this source certificate for the offset.
Since $v$ is isolated, $-q$ is outside its old component.
The new identification either anchors $v$ or gives it size
at least $2m$, contradicting stability. This rule is
implemented by scanning the explicit list for all four choices
of $v$ at their actual thresholds in each round. The old merge
tree, with binary lifting or a sorted sweep, gives the needed
component tests in $\widetilde O(M_0+n)$ time beyond building
the graph.

\paragraph{All three other classes at least $m$.}
At each round, group the explicit comparisons with the indicated
old conditions by choice of role and index $v$ and class $m$,
without testing future stability. Specifically, $v$ is isolated
at its old threshold, is in the specified free size class, and
the other three roles have classes at least $m$. Thus the negative
of each of these three roles is outside the same $W$ as above.
Occurrences are identified by their input indices within their
respective roles, even for repeated input values.
For each such list sort by
increasing actual $t=8^a g$ and greedily match $b$ against the
ordered pair $(c,d)$, using occurrence identities. Skip an edge
if either side has been matched. Stop at $2H^2$ matching edges
or upon exhaustion. List the tokens $(v,b)$ and $(c,d)$ of
every matching edge as exceptional, restoring original indices.
These cover all scanned comparisons, including skipped ones.

If the cap is reached, form a simple bipartite graph on role
$b$ and the disjoint union of roles $c,d$. For each matching
edge insert either $(b,c)$ or $(b,d)$, choosing a right vertex
of degree below $H$. Skip only if both are saturated. The $b$
occurrences are distinct. If fewer than $H^2$ edges could be
inserted, fewer than $H$ vertices would be saturated in either
right role, allowing fewer than $H^2$ skipped edges since the
$(c,d)$ pairs are distinct. This contradicts the matching size.
Retain the first $H^2$ inserted edges and request a seed hit
on this graph. Its maximum degree is at most $H$.

An uncovered comparison in this list occurs after the scanned
prefix. Each generating matching edge thus had threshold at
most the comparison's $t$. On hitting an edge let $p,q$ be the
selected seed occurrences and $u$ the remaining one among the
generating $b,c,d$. The cloud values $v+p,-u-q$ differ by at
most $t$. Their identification joins $v$ to $-u$ by $8t$.
But $-u\notin W$ and its old class at $t$ is at least $m$,
since these conditions held at the earlier threshold.
If $v$ retained its class, its old component at $8t$ would
lie inside $W$, separate from the old component of $-u$.
Joining them would anchor $v$ or give size at least $2m$.
This contradiction proves the required cancellation, including
when $g=0$.

\paragraph{Hitting and accounting.}
There are $O(nw)$ requested graphs per round. Use the greedy
hitting procedure below with at most
$n$ left and $2n$ right choices per fixed role pattern. Repeatedly
choose the left vertex exposing the greatest number of previously
unexposed right neighbors across graphs having fewer than $H/2$
such neighbors so far. With $q$ graphs active there are at least
$qH^2/2$ edges to unexposed neighbors, giving a gain at least
$qH^2/(2n)$. Each graph accrues at most $3H/2$ before retirement,
so $O(n/H)$ choices halve the number of active graphs. Greedily
hit the resulting neighbor sets on the right, each of size at
least $H/2$, using $O((n/H)w)$ choices. Make the underlying
variables of both selections primary seeds, even if distinct
roles refer to the same variable. Heap updates can delete each
edge once when its right endpoint is exposed or its graph
retires. The second stage has the same incidence bound.

The matchings use balanced trees on occurrences and pairs.
Signed sweeps and merge trees use smaller-to-larger relabeling
and record a merge vertex at each actual change, including
conflicts. A literal is relabeled in a free merge $O(w)$ times,
since each such relabeling at least doubles its component size.
It moves to zero at most once. All round counts and size classes contribute
only powers of $w$, and each $(v,m)$ and role incurs $O(H^2)$
exceptions per round. The resulting costs are
$\widetilde O(M_0+nH^2)$ for the explicit work and
$\widetilde O(n^2/H)$ for cloud sweeps, proving the proposition.
\end{proof}

\subsection{Projecting just the sampled edges}
\label{r:sec:fresh-project}

Take a uniform sample of $k=\lceil N/w^{C_0}\rceil$ distinct
tokens with $C_0$ a sufficiently large fixed integer.
The first $k$ steps of a random shuffle take $O(N+kw)$
expected time, counting random bits by rejection sampling.
Sort the sample in the exact total order. Build the forward
graph of Lemma~\ref{r:lem:fresh-reliable} and apply
Proposition~\ref{r:prop:fresh-explicit} to its
$M_0=O(kw^2)$ comparisons. Write $D$ for the sampled tokens
among the listed exceptions. In particular
\[
              |D^+|\le 64|D|=O(nH^2w^2).
\]

We use Section~\ref{r:sec:forest} for the signed forests,
stored offsets and addition circuit. Their hypotheses are that
a certified edge of weight $t_e$ has sources together in an old
free component of size less than its parameter $m$ by $t_e$,
and that both targets have old class at least $m$ by $t_e$.
These were checked above. The ordinary cloud edges use only
primary shifts. Retain earlier cloud edges, sorting ties by
round of introduction so the old identifications through the
certificate weight have already occurred. Thus the same forest
expansion applies without any change in size bounds.

Specifically write $z$ for the seed vector and $d$ for all
retained residuals. If the formal image of a four-term form
$F$ vanishes at threshold $t$, the final forest gives
\[
         F=a_F^\top z+c_F^\top d,\qquad
         \|a_F\|_1+\|c_F\|_1\le n^5 ,
\]
where $2a_F,2c_F$ are integral and $c_F$ vanishes on residuals
of activation weight above $t$. Each
retained residual has magnitude at most its own weight.
For each
forward edge avoiding $D$, store the single equation
\[
       q_F^\top y=q_F^\top z,\qquad q_F=2a_F,\qquad u_F=Kg
\]
with activation weight $u_F$. The preceding expansion applies
at $u_F$ by Proposition~\ref{r:prop:fresh-explicit}. Hence
$\|q_F\|_2\le n^6$ and
$|q_F^\top z|\le 2(1+n^5)u_F\le n^6u_F$. Each row is implicit
in its four input occurrences. These are exactly the row and
evaluation conditions in Section~\ref{r:sec:basis}.

Extract the chronological basis by that section, with at most
$M_0$ rows to scan. At a threshold $T$ use the minimum-norm
solution for the active prefix, zero free roots and all
residuals of weight at most $T$, setting the rest to zero.
Write $s^*(u,T)$ for the sum of the projected coordinates
of token $u$. Each forward edge avoiding $D$ has its difference
preserved at $T\ge Kg$. For two sampled tokens $u,u'$ outside
$D^+$ use a forward path avoiding $D$. All its gaps are at
most $g=|s(u)-s(u')|$, so telescoping proves
\begin{equation}\label{r:eq:fresh-local}
 T\ge Kg\quad\Longrightarrow\quad
 s^*(u,T)-s^*(u',T)=s(u)-s(u').
\end{equation}

Use the \emph{original} sorted sample to define the scales. Repeatedly
choose the largest remaining positive consecutive gap $m_h$,
delete all remaining gaps at least $2^{-30w}m_h$, and use
$T_h=2^{20w}m_h$. The same argument gives $L=O(n)$ selected
scales and $T_{h+1}<2^{-30w}T_h$. Indeed the chosen gaps have
distinct subset sums and are integral forms of $\ell_1$ norm
at most four on $2n$ variables, so
$2^L\le2^{2n}\binom{2n+4L}{2n}$. For any positive gap $g$
between two sample tokens, the largest intervening consecutive
gap $e$ obeys $e\le g\le N e$. Its deleting representative
therefore gives the cover
\begin{equation}\label{r:eq:fresh-cover}
               2^{-50w}T_h\le g\le 2^{-18w}T_h
               \quad\text{for some }h.
\end{equation}

\subsection{Extending the sample guarantee to the grid}
\label{r:sec:fresh-extension}

\begin{lemma}\label{r:lem:fresh-extension}
Except with probability $O(n^{-20})$, there are at most
$N/w^4$ tokens to discard from the full grid such that every
remaining pair satisfies \eqref{r:eq:fresh-local} at all selected
scales $T=T_h$, and \eqref{r:eq:fresh-cover} if $g>0$.
These discarded tokens need not be found.
\end{lemma}
\begin{proof}
Fix the real input before the independent sample. There are at
most $\exp(O(nw^2))$ possible descriptions of all selected scales
and the exact projections there. To see this, encode the $O(n)$
retained edges per forest over $O(w)$ rounds. Ordinary edges
refer to a constant number of literals and zero. A certified
edge refers to its targets, sources and historical forest.
Store seed choices, signs, forest order and the last scale at
which each residual is retained, allowing an empty interval.
These require $O(w)$ bits per item. The residual values are
fixed by the input and literal references. The circuit and
all coefficients are therefore determined. Each selected
scale is specified by two token indices. For the chronological
basis, record the at most $r$ selected comparisons and the
last active scale for each, determining all exact minimum-norm
solutions. This description is before rounding or random
phases. No arbitrary real value needs to be encoded.

For each fixed description, define a graph on the $N$ tokens
joining pairs that violate either condition. If it has a
matching of more than $N/(2w^4)$ edges, fix one independently
of the sample. With independent token sampling of probability
$k/N$, the number of fully sampled matching edges is binomial
with mean $\Omega(N/w^{2C_0+4})$. This dominates the deterministic
cap $O(nH^2w^2)$ on $|D^+|$ since $1+2(0.49)<2$. The probability
of at most that cap many fully sampled edges is
$\exp(-\Omega(N/w^{2C_0+4}))$ by Chernoff's inequality.
Conditioning on sample size $k$ raises this probability by
at most $N+1$, since $k$ is a mode of its binomial distribution.
A union bound over the descriptions still costs $o(n^{-20})$.
This permits arbitrary dependence of the realized description
on the chosen sample and the forward graph.

On the success event of Lemma~\ref{r:lem:fresh-reliable}, every
sampled violating edge for the realized description touches
$D^+$, precluding the large matching just considered.
The endpoints of a maximal matching thus cover all violations
with at most $N/w^4$ tokens.
\end{proof}

\subsection{Producing the data for the group algorithm}

\begin{proof}[Proof of Theorem~\ref{r:thm:fresh-unconditional}]
Use Section~\ref{r:sec:residues} to compute the projected
residue table. Its input bounds follow from the same forest
expansion, chronological row estimates and geometric scale
separation established above. In particular, the basis work
has bound
\[
 \widetilde O\bigl(M_0+nr+r^{3.5}+r^{(5+\log_2 7)/2}\bigr).
\]
All terms other than $M_0$ have strict exponent slack, since
$r=\widetilde O(n^{0.51})$ and
$0.51(5+\log_2 7)/2<2$. The forest work has strict slack
in $nH^2$ and $n^2/H$. Choose $C_0$ sufficiently large to
absorb all fixed powers of $w$ multiplying $M_0=O(kw^2)$.
The residue computation costs $O(N)$ by Section~\ref{r:sec:residues}, using
$L=O(n)$ and the same sparsity of the retained forest terms.

Condition on a successful realization of
Lemma~\ref{r:lem:fresh-extension}. For all remaining tokens
together use Section~\ref{r:sec:phase} up to its scalar-name
lemma. The two hypotheses used there are precisely
\eqref{r:eq:fresh-cover} and exact preservation when
$g\le2^{-14w}T_h$, the latter from
\eqref{r:eq:fresh-local} since $K\le2^{14w}$. Fresh random
phases give the names, nested convex classes, ordered child
keys and first-disagreement bounds
\[
             2^{-91w}T_h<g\le 2^{-18w}T_h
\]
except with probability $O(n^{-7})$. The required separation
of later names follows from the same proof. In the nonlocal
case the anti-concentration calculation excludes circular
phase distance below $24/Q$. In the local case, if the first
disagreement was at $h$ and $t>h$, the phase displacement in
bin units has magnitude at least
$Qg/(16T_t)>2^{19w}/16$ before the negligible residue error.
The local displacement before multiplication by $Q$ is less
than $1/4$. Thus in either case bin rounding leaves circular
distance greater than ten. For an empty scale list the cover
implies that all remaining sums are equal, so the terminal
index time suffices.

Apply the private-scale theorem in Section~\ref{r:sec:private-scales}
with parameters $A=4,F=12$, using fresh randomness. Its list
guarantee covers every first disagreement outside a further
$N/w^4$ tokens except with probability $n^{-12}$. Sort the
lists, remove duplicates, and use the terminal index time
as prescribed. All these data take $O(N)$ work and the union
of the two exceptional sets has size at most $N/w$. Invoke
Theorem~\ref{r:thm:groups} with fresh randomness on the given
groups. There is no need to recognize either exceptional set.

For a zero-error bound retain the original groups, cap the
whole candidate procedure at $Nw$ operations, reject malformed
states, and verify each completed order and permutation by exact
tests in $O(N)$ time. On failure comparison sort the original
groups in $O(Nw)$ time. On the success events the expected
uncapped cost, weighted by their probability, is $O(N)$ by
the preprocessing bound and the uniform conditional bound of
Theorem~\ref{r:thm:groups}. Thus timeout on these events costs
only $O(N)$ in expectation by Markov's inequality.
The remaining events have probability $O(n^{-7})$, and even
charging $O(Nw)$ on them preserves the expected bound.
\end{proof}

\subsection{Keeping the sampled anchors inside the valid set}
\label{r:sec:fresh-strong-transfer}

We record a strengthened form of the sample-to-grid transfer
for the explicit ordered comparison graph. Its two improvements
are a polynomial saving on the exceptional count and simultaneous
validity of every surviving pilot record.

\begin{lemma}\label{r:lem:fresh-strong-transfer}
In the full-grid construction take the uniform sample density
$\rho=n^{-o(1)}$ no larger than the sufficiently small inverse
power of $w$ in that construction. This includes
$\rho=\Theta(2^{-w^{0.03}})$. The valid set on which the scale cover and exact local
projection hold may be chosen to have at most $n^{1.995}$
omissions and to contain \emph{every} sample member outside
the explicitly listed deletion shadow. This holds except with
probability $O(n^{-20})$. The same choice may then be used in
the independent random phase construction.
\end{lemma}
\begin{proof}
For clarity recall the bounds used in the transfer. On the
fixed input there are at most $\exp(O(nw^2))$ possible exact
projection and scale descriptions. Each defines a graph of
all violating grid pairs. For the realized description, all
sampled violating edges are covered by the explicitly listed
sample shadow of size $J_0\le n^{1.98+o(1)}$, by the ordered
graph lemma. For each description having a matching of more
than $n^{1.99}$ edges fix one such matching. Its expected
number of sampled edges under independent sampling of density
$\rho$ is at least $n^{1.99-o(1)}$. The probability of at
most the shadow cap is $\exp(-n^{1.99-o(1)})$ by Chernoff's
inequality, with at most a factor $N+1$ to condition on the
sample size. Union over the descriptions. For each of the other
descriptions fix a vertex cover $B$ of size at most $2n^{1.99}$
by the endpoints of a maximal matching.

For every such $B$ and every $U\subseteq B$ consider the
set $\Gamma(U)$ of neighbors of $U$. If its size exceeds
$n^{1.995}/2$, then except with probability
$\exp(-n^{1.995-o(1)})$ it contains more than the cap on
$J_0$ sampled records. The union bound over descriptions
and $2^{2n^{1.99}}$ choices of $U$ still costs $o(n^{-20})$.
For the realized description let $U$ be the members of $B$
in the surviving sample. All sampled neighbors of $U$ are
in the deletion shadow, since the surviving sample is an
independent set. Thus $|\Gamma(U)|\le n^{1.995}/2$.
Removing $(B\setminus U)\cup\Gamma(U)$ leaves an independent
set with the claimed size and all the desired anchors.
\end{proof}
\section{Sorting larger groups by training and packed prefix search}
\label{r:sec:fresh-subexp}

We use the gathering and packed prefix lemmas and the algorithm
for prescribed polynomial-in-$w$ groups. They will only be called
with fresh randomness, after fixing the groups on which the
operation is needed.

\begin{theorem}\label{r:thm:fresh-subexp}
Let $N=n^2$ and $w=\lceil\log_2 n\rceil$. Given disjoint groups
of tokens of size at most $M=2^{Cw^{1/10}}$ each, for a fixed
$C$, suppose the scalar names, ordered child keys and later
separation of names hold on all but $E$ tokens. Let each
token mark the union of two sorted private lists of depths
of length at most $q=w^a$ each, one list for its row index
and one for its column index. Use the name representation
and ordering conventions of Theorem~\ref{r:thm:groups}.
After ignoring at most $B$ additional records, for any pair
of scalar-valid records in a common group with different sums,
one endpoint marks the first unequal numerical level. Assume $E\le n^{1.995+o(1)}$ and $B\le N/w^8$.
Then all the given groups can be sorted with zero error in
expected time $O(N)$.
\end{theorem}

\begin{proof}
Deduplicate each private list and add the terminal index
time to it, increasing the bound by one when necessary. Call a scalar-valid token
outside the $B$ additional exceptions \emph{regular}. We
analyze groups containing only scalar-valid tokens. The groups
containing any of the other $E$ tokens have total size at most
$ME$. Enforce the size bounds in every construction, reject
malformed states and check all final group permutations and
adjacent orders. On a rejected group use comparison sorting.
Even $ME\operatorname{poly}(w)=o(N)$ is affordable for these
groups. Batches shared across groups use separate group
identifiers. We give the estimates including initialization.

Choose a sufficiently large fixed integer $A$, depending on
$a$ and the preprocessing exponents below. Send groups of size
at most $w^{A+4}$ directly to the polynomial-in-$w$ group
algorithm. In a larger group of size $m$, choose
$p=\lceil m/w^A\rceil$ distinct uniform pivots. Sort these
by comparisons. Construct their compressed trie using adjacent
common lengths from binary search on the scalar names. The
classes are convex, so the common depth of any consecutive
interval equals the minimum of its adjacent common lengths.
Joining the adjacent links in decreasing order of common
depth and contracting equal depths gives the tree. A vertex
with split time $t$ represents the parent at depth $t-1$.
A leaf can be labeled by one plus the terminal time.

Retain an explicit vertex also for every parent of a pivot
mark, even if there is only one actual child. This takes
$O(p(q+1))$ vertices. To construct it, locate each request
on a pivot path by binary lifting in the original tree,
sort the requests on each compressed edge, and coalesce
duplicates. This includes the initial unary chain above the
first branching. Store the sample leaf interval and the split
time at every vertex. These operations cost
$p\operatorname{poly}(w)$ including all sample preparation.

\paragraph{Training one preferred symbol at each explicit vertex.}
At the parent of a split of time $t$ the possible symbols
are its actual pivot children and a single extra symbol
$\bot$, pooling all other children. A query visits this
vertex if it agrees with its parent through $t-1$, and takes
its own symbol there. A departure to $\bot$ ends the visited
path. There is no symbol constraint at a suppressed unary
depth. For a regular query every visited unmarked vertex
has a uniquely prescribed symbol common to all such regular
queries at that vertex. Indeed two differing symbols imply
a first disagreement there.

Start with arbitrary preferred symbols. On a training record,
change only the first visited unmarked vertex where its symbol
is not preferred, setting the preference to that symbol. Call
such a change a mistake. If there are $u$ explicit internal
vertices, after any training sequence of length $r$ there are
at most $u+2b$ mistakes, where $b$ of the occurrences in the
sequence are not regular. At each vertex the first correction
from a regular record can be charged to the vertex. Every
later regular correction there requires an intervening change
by a nonregular record. Each record changes at most one
preference.

Take $r=\lceil p(q+1)w^{10}\rceil$ independent uniform training
draws with replacement. Freeze the state immediately before a
uniform random one of these draws. It suffices to sample the
stopping index in advance and stop just before that draw.
Say a query is consistent if it takes the preferred symbol at
every unmarked visited vertex in the frozen state. Conditional
on the pivot set, its expected number of inconsistent records
in the whole group is at most
\[
                        mu/r+2B_m ,
\]
where $B_m$ is the number of nonregular records in the group.
Indeed the state before each training draw is independent
of that draw, so the average expected mistake probability is
exactly the expected fraction inconsistent in the frozen state.
This argument does not require the pivots to be regular.

To process a training occurrence, comparison binary search
locates its neighboring pivots. One of them attains the
greatest agreement by convexity, or the record itself is a
pivot. Compute this depth $h$ by binary search on the names,
including the terminal index level. A pivot agrees with itself
through that level. On the path to a maximizing pivot, the edges
taken through time $h$ are exactly the followed actual symbols.
If an internal vertex on the path has time $h+1$, the training
symbol there is $\bot$. Use binary lifting for this last test.
For the earlier symbols store on the tree edges flags for
nonpreferred actual children. Along paths continuing to a
largest subtree child, keep segment trees of the flags in
time order. A root-to-leaf path meets $O(w)$ such paths by
halving on other edges. Locate the first flag through time
$h$ by range searches, skipping any marked one, at most
$2q+2$ skips per occurrence. Membership in a private list
uses binary search. Then check the final $\bot$ visit if
necessary. A change updates at most two flags. Thus training
costs $(p+r)\operatorname{poly}(w)$ regardless of tree height.

\paragraph{Two dictionaries per dyadic time interval.}
Use the complete binary subdivision of a power of two
covering the positive depths, clipped to the terminal depth.
For a dyadic interval $I=[a,b]$, a start entry at a
depth-$(a-1)$ pivot class exists if some pivot below it
visits an explicit vertex of time in $I$. Store an end
entry for every distinct depth-$b$ pivot class contained
in such a start class. Keys use the interval and the
corresponding scalar name. These rules refer to all explicit
vertices, including the unary ones.

To build the entries, for every actual outgoing edge of an
explicit vertex and each of the $O(w)$ intervals containing
its time, insert the start and end keys of a descendant pivot
of that edge. This generates exactly the stated entries.
Indeed, inside a start class every pivot path visits some
explicit vertex of time in $I$. Otherwise its divergence
from a witnessing path would itself be an explicit split
in $I$, or it would have visited the witnessing vertex.
For each required end class choose a path to one of its
leaves and its last explicit vertex of time in $I$. Any
representative below the outgoing edge used on this path
gives its end key. There are $O(p(q+1)w)$ generated entries
before sorting and deduplication.

Each entry represents a verified pivot class at its indicated
depth. Store the first vertex strictly after that depth on
its path, found by binary lifting. This is the lower endpoint
of the compressed edge if the depth is interior to the edge.
For every such vertex store the continuation by preferred
symbols. When it reaches $\bot$ at time $t_0$, record $t_0$
and any pivot leaf below the stopping vertex. Otherwise record
its final pivot leaf and set $t_0=+\infty$. A bottom-up scan
suffices. Include the analogous information for the constant
root prefix.

\paragraph{Searching one private list.}
For a query $z$ let $h$ be its greatest agreement depth with
a pivot. We first find a verified prefix depth $d\le h$ after
which no marked actual edge is followed. Start with depth zero
and always retain the deepest verified prefix. Process each
list separately, starting with all its times in a candidate
set $S$. The invariant is that every marked explicit vertex
from this list with time in $(d,h]$ on the matching path
has its time in $S$.

For $|S|\ge2$ choose a dyadic interval $I=[a,b]$ containing
between $|S|/3$ and $2|S|/3$ candidates. Descend the interval
tree through its more populated child until the count is at
most $2|S|/3$. The preceding count was greater than that
threshold, giving the lower bound. Test both keys for $z$.
\begin{enumerate}
\item On an end hit verify the prefix through $b$ and keep
only candidates greater than $b$.
\item On a start miss remove $S\cap I$.
\item On a start hit and an end miss verify through $a-1$
and retain only $S\cap I$.
\end{enumerate}
A start miss excludes a followed explicit vertex anywhere
in $I$. In the third case the dictionary rule forces $h<b$,
since every pivot end below the matching start was inserted.
Thus the invariant holds and each step reduces the count by
a factor at most $2/3$. For a singleton use the corresponding
one-time end table and then finish. Empty lists are immediate.
For each supplied list precompute all possible remaining sets,
with the next test and its three successors. This gives a
ternary tree of depth $O(\log w)$ and polynomial size in $w$.
A verified prefix from one list can only increase the retained
depth, so after both searches the claimed property holds.

\paragraph{Executing many search steps in one batch.}
Put $b_*=\lceil w^{1/8}\rceil$ and $k_*=\lfloor w^{1/16}\rfloor$.
Use local indices of vertices, dictionary entries and ranks
of entry depths within their group. All fit in $O(b_*)$ bits
since $\log_2 m\le Cw^{1/10}$. Hash the interval identifiers
and the names at each level to $b_*$ bits by odd multiplication
and truncation, leaving smaller fields exact when convenient.
Choose these hashes with fresh randomness after the pivots
and training. Include a bit distinguishing start and end.
For a fixed group, the total number of interval identifiers
and names potentially compared, over every query and every
possible node of its two ternary trees and all stored
dictionary keys, is $m\operatorname{poly}(w)$. Thus except
with probability at most $w^{-10}$ all relevant comparisons
are exact, by the collision estimate in
Lemma~\ref{r:lem:fresh-carries} and a union bound. The bound
uses $w^{1/10}=o(b_*)$ and does not condition on the outcomes
of the searches.

Take $d_*=\lfloor\log_3(k_*/3)\rfloor$. At a current ternary
tree vertex, the next $d_*$ generations contain at most $k_*$
tests altogether. Request every possible test before knowing
which branches will be used. For each original private list
form an extended list containing the start and end depths
of all tests in its polynomial-size ternary tree. This is
still a private list of polynomial length. For each possible
current vertex precompute the packed positions of all tests
in this portion of the tree and their short interval identifiers.
Build these tables by direct scans in
$n\operatorname{poly}(w)$ time. For the constant root and
terminal depth use separate hashes. Compute the latter
on the full word of token indices once per query and
place the resulting short fields by table lookup. Use
Lemma~\ref{r:lem:fresh-carries} on both sides to obtain the
short scalar-name hashes. The list owner is one of the two
operands. Thus the exact version with both carries applies.
The size condition holds since
$k_*(b_*+\log w)\log^2 w=o(w)$.

Within each group send the tests to their dictionaries as
follows. Expand each query into at most $2k_*$ records with
short keys, local query number and lane number. Append the
dictionary entries as source records, with the local rank
of the verified depth and the local identifier of the
continuation as payload. Sort on the key, sources first,
then scan to copy the most recent source payload on exact
key equality, otherwise returning a miss. Sort replies back
by local query number and lane number. Use a field for
the access type so that padding requires no special key.
Additions of local identifiers and packings into consecutive
runs cost $O(1)$ per query since $k_* b_*=o(w)$.

For detail, there are
\[
   X=O(mk_*+p(q+1)w)=O(mk_*)
\]
records of $D=O(b_*)$ bits. The packed bitonic implementation
of Lemma~\ref{r:lem:fresh-gather} applies also here. Its
$O(\log^2 X)$ layers each transform individual packed words
or aligned word pairs. Local control now uses $O(\log X+
\log w)=o(w)$ bits. With packed capacity $\epsilon w$ bits
and small fixed $\epsilon$, simulation of all transformations
and scans takes $2^{2\epsilon w+o(w)}\operatorname{poly}(w)$
initialization time. The time in this group is
\[
       O\big((1+XD/w)\log^2 X\big)=O(m),
\]
using $1/16+1/8+2/10<1$ and $m>w^{A+4}$.
A table on $O(k_* b_*)=o(w)$ bits takes the packed local
tree pattern and the results of all tests. It returns the
next descendant number among the local vertices and the
deepest verified reply, ignoring unused branches.
Precompute the descendant map for each possible initial
vertex of each private tree. The query then updates its
search state and its best verified depth in constant time.
There are only $O(1)$ such batches since $d_*=\Omega(\log w)$.

\paragraph{Finding the first level outside the sample.}
For a nonpivot query $z$, let $t=h+1$, using the exact
greatest agreement depth $h$ for analysis. Suppose that
the query is regular and consistent and the preceding
hashes are correct on the group. Let $v,t_0$ come from
the preferred continuation at the deepest verified prefix.
Then $v$ agrees with $z$ through $h$ and $t_0\ge t$.
Indeed each explicit actual edge followed after that prefix
through time $h$ is unmarked by the query. At these vertices
its symbol is preferred. At a suppressed time every pivot
extending its parent takes the same child.

If $t_0$ is finite, test the two exact conditions
\[
          P_{t_0-1}(v)=P_{t_0-1}(z),
          \qquad P_{t_0}(v)\ne P_{t_0}(z),
\]
using the constant root and terminal conventions.
On success use $t_0$ as $t$. If $z$ marks $t$, its first
difference with $v$ is a marked pair, even if $v$ is not
regular. Otherwise, suppose that some regular pivot agrees
through $h$. This pivot must mark $t$ by the pair promise,
so the vertex at time $t$ is explicit. Its symbol for $z$
is $\bot$ and is preferred by consistency. Thus $t_0=t$
and the exact test succeeds. Consequently when the test
does not succeed and some regular pivot agrees through $h$,
the query and $v$ satisfy the hypothesis of
Lemma~\ref{r:lem:packed-lcp}. After fixing all these pairs,
run that lemma with fresh randomness in one batch.
The expected number of errors on the required pairs is
at most $N/w^{10}$, over all groups.

If no regular pivot agrees through $h$, at least one
neighboring pivot in the exact order is nonregular, by
convexity. Let $R=\lceil2w^{A+2}\rceil$. The probability
of an interval of $R$ consecutive records without a pivot
is at most
\[
                  m\exp(-Rp/m)\le m\exp(-2w^2).
\]
Outside this event a nonregular pivot is a neighbor of at
most $2R$ nonpivot records. Hence the expected number of
queries chargeable to such pivots is at most
$2R(p/m)B_m+m^2\exp(-2w^2)=O(w^2B_m)+O(m/w^{10})$.
This count does not require independence of the training
and the spacings.

\paragraph{Locating and verifying the gaps.}
For each query with candidate $t,v$ obtain the maximal
interval of pivots containing $v$ agreeing through $t-1$.
Process all groups' queries and the adjacent pivot links
in decreasing time by radix sort. A link's time is one
plus the common depth of its endpoints. At each time merge
its links before answering queries. Relabel the leaves of
the smaller component by the larger component identifier.
The total relabeling time per group is $O(p\log p)$, and
the component at each query is read in constant time.
Maintain the leaf interval and the minimum link time in
the component, using infinity for singletons. Each
nonsingleton interval after a complete equal-time batch
is a node of the original branching trie. Identify the
node by its minimum-time link's lowest common ancestor,
stored when building the trie.

If that minimum time exceeds $t$, all pivots in the
interval take the same child at $t$. Comparison with $v$
places $z$ before or after the entire interval when the
prediction is correct. Otherwise the minimum is $t$.
Use the ordered child keys of this branching vertex with
a common representative of its parent class. Radix sort
the queries and one source for every actual child by group,
vertex and key. A predecessor scan gives the gap between
the appropriate child intervals. There is no equal key
for a correct nonpivot prediction in this case, since
no pivot agrees through $t$. All invalid candidates can
be assigned arbitrary gaps. For each query verify its gap
by exact comparison to the bracketing pivots, treating
the outer gaps in the natural way. A failure is repaired
by ordinary binary search in $O(w)$ time.

Across scalar-valid groups, the expected number needing
repair is
\[
               O(N/w^{10}+w^2B).
\]
This follows by adding the inconsistencies, the nonregular
queries, possible charges to nonregular pivot neighbors and
the two hashing error bounds. In groups containing a
scalar-invalid token we can charge all records for repair.
All costs so far are $O(N)$ in expectation. In particular
sampling, comparisons, and the preparations with bound
$(p+r)\operatorname{poly}(w)$ are paid for by choosing $A$
large enough. Their polynomial factors depend only on
the private list exponent and fixed elementary operations,
including the $O(w)$ cost for drawing each random index
in expectation by rejection. Uniform distinct pivots
can for example be generated by a partial shuffle.

Sort all gaps of size at most $R$ together with all
previously deferred small groups by
Theorem~\ref{r:thm:groups}, with fresh randomness.
The exceptional count $B+E$ is at most $N/w$ for large $n$.
The cost of comparison sorting larger gaps is $O(N)$
in expectation by the spacing bound, since even sorting
the entire group costs $O(mw)$. Insert the pivots between
the sorted gaps. This yields the exact total order.
\end{proof}

\begin{corollary}\label{r:cor:fresh-subexp}
For unrestricted real inputs and the same word model, any
given disjoint groups of size at most $2^{Cw^{1/10}}$ can
be sorted in zero-error expected time $O(N)$.
\end{corollary}
\begin{proof}
Use the full-grid preprocessing in the proof of
Theorem~\ref{r:thm:fresh-unconditional}, with the strengthened
transfer of Lemma~\ref{r:lem:fresh-strong-transfer}. In the
private-scale theorem choose $A=10,F=12$. The exceptional
counts then satisfy Theorem~\ref{r:thm:fresh-subexp}. Use
the same $Nw$ cap, verification and comparison fallback
as in Theorem~\ref{r:thm:fresh-unconditional}.
\end{proof}
\section{Randomizing the resolution of a common scalar hierarchy}
\label{r:sec:resolution}
To avoid a lookahead in the three-operand code below, we allow
a bounded number of neighboring names at one end of an interval
estimate. A random resolution ensures that this change costs
little for a fixed target in at least one of a constant number
of attempts.

Use the full-grid construction of Section~\ref{r:sec:fresh-unconditional}
with Lemma~\ref{r:lem:fresh-strong-transfer}. For the global
algorithm take the original sample size to be
$\lceil N2^{-\lceil w^{0.03}\rceil}\rceil$ and write $\rho$ for
its actual density. This change from an inverse polynomial in
$w$ preserves the proof. All sample work bounds only improve.
In the transfer every fixed power of $\rho$ is $n^{-o(1)}$,
so the same strict exponent inequalities hold.
Write $S$ or $A$ for the surviving anchors, the original sample
minus the explicit shadow, with $|S|=(1-o(1))\rho N$.
Freeze the projections and an analytical valid set $V$
containing $S$ before choosing any resolutions. By
Lemma~\ref{r:lem:fresh-strong-transfer} the number $E$ outside
$V$ satisfies $E\le n^{1.995}$, including in the empty-scale
case. We never test membership in $V$.
If $L=0$, the cover implies all valid values are equal.
Find the majority value by cancelling unequal values in
pairs. Scan the original index pairs in lexicographic order to
list all ties at this value. Comparison sort the exceptions
and merge the two lists. The result is always verified.

\paragraph{Scalar choices.}
In each attempt choose one integer $q$ uniformly from
$\{78w,\ldots,80w\}$ and put $Q=2^q$. This resolution is
common to all numerical depths in the attempt. Use fresh
multipliers and shifts as in Section~\ref{r:sec:phase},
writing the scalar name as
\[
 P_t(i,j)=\left\lfloor Q\left((U_t(i)+V_t(j))\bmod1\right)\right\rfloor .
\]
Here the shift can be included in $U_t$. The letter $V_t$
denotes a column table, distinct from the valid set $V$.
The scalar proof works up to constants, as we detail next.

If the true absolute gap $g$ of two valid records is at most
$2^{-14w}T_t$, then the phase difference at $t$ is within
$2^{-290w}$ modulo one of $\alpha_t$ times the signed gap, with
$1/(16T_t)\le\alpha_t\le1/(4T_t)$. For larger gaps the
nonlocal calculation of Section~\ref{r:sec:phase} excludes phase distance
at most $200/Q$ with failure probability $O(2^{-28w})$
per pair and depth, since $2^{50w}/Q\le2^{-28w}$.
Failure of the boundary margin $2^{-90w}$ has probability
$O(2^{-10w})$ per token and depth. With probability
$1-O(n^{-7})$ the stated properties all hold. Hence names are
nested and convex on $V$, with centered integer child keys.
Equality at $t$ implies $g\le17T_t/Q$. Conversely
$g\le2^{-91w}T_t$ implies equality there. For any pair first
separated at $t$,
\[
             2^{-91w}T_t<g\le 2^{-18w}T_t .
\]
Indeed a larger gap would have a covering scale at an earlier
depth. At all strictly later levels the two integer names have
circular distance greater than $100$. In the local case their
unrounded separation in bin units is at least
$Q2^{-61w}/16$ up to the negligible error, and in the other
case one uses the nonlocal bound. Moreover records equal at
$b$ have unrounded phase distance at all $t<b$ at most
$2^{-20w}/Q$, by $T_b/T_t<2^{-30w}$ and the local estimate.

\begin{lemma}[Padding at a target]\label{r:lem:resolution}
For $z\in V$ let $m_t$ be the size of its class in $V$ and
$m_t^+$ the number in its parent within circular integer
distance $12$ of its name, with both root counts $|V|$.
Set $B=\lceil w^{0.047}\rceil$. For each fixed $z$, except
with probability $O(w^{-0.04})$, we have simultaneously
\[
                  \log(m_t^+/m_t)\le B\qquad (0\le t\le L).
\]
This is conditional on the fixed valid set and projections
before the fresh random choices.
\end{lemma}
\begin{proof}
Let $M(r)$ be the number of valid records at absolute value
distance at most $r$ from $z$. On scalar success
\[
 M(2^{-91w}T_t)\le m_t\le m_t^+
               \le M(2^{9-q}T_t).
\]
The last inequality follows from the local estimate since the
unrounded difference has magnitude at most $13/Q$ modulo one,
and a nonlocal difference is impossible. Call $t$ dangerous
if the log ratio of the two outer counts with $q=78w$
exceeds $B$. These bands are disjoint on the distance line
by the spacing of scales. Thus at most $2w/B$ levels are
dangerous. They are fixed independently of the new parameters.

Put $e=6\lceil\log w\rceil$. For any chosen $q$, the probability
that $z$ lies within $2^{-e}$ bin units of a boundary at some
dangerous level is $O(w2^{-e})$ by the uniform shifts. Otherwise
at every such level we have $m_t\ge M(2^{-q-e}T_t)$ by the
local estimate. For all sufficiently large $w$,
\[
 \sum_{q'=78w}^{80w}\sum_{t=1}^L
 \log\frac{M(2^{9-q'}T_t)}{M(2^{-q'-e}T_t)}
                         \le (e+10)\log |V|.
\]
Indeed any positive distance belongs to bands from only one
level and to at most $e+10$ translates at that level. Sum the
jumps of $\log M$ with these multiplicities. As $q$ is uniform,
the probability of seeing any one summand greater than $B$ at
this $q$ is $O((\log w)/B)$. Including the scalar and margin
errors proves the result. The argument concerns a single target
and does not take a union bound over all targets.
\end{proof}

\section{Predicting class sizes at many depths}
\label{r:sec:forecast}
\subsection{Anchor counts and prototype sampling with unknown exceptions}
\label{r:sec:tries-anchor}

Use $N=n^2$, $w=\lceil\log_2 n\rceil$ and the exact order of the indexed
sums, with ties broken by the two indices. All logarithms are binary.
We assume an unknown valid set $V$ missing $E\le n^{1.995}$ records.
On $V$ there are $L=O(n)$ nested convex scalar names $P_t$, $0\le t\le L$,
with a constant root. Within a parent the children occur in the order
of their centered cyclic keys, and their keys lie in an arc of length
less than half the modulus $Q$. We can test a name at a specified depth
in constant time. There are no requirements on these answers outside $V$.
For $z\in V$ let
\[
 m_t(z)=|\{z'\in V:P_t(z')=P_t(z)\}|,
 \qquad m_0^+(z)=m_0(z)=|V|.
\]
For $t\ge1$ let $m_t^+(z)$ count all records in the same parent in $V$
whose integer names at $t$ have circular distance at most $12$ from
$P_t(z)$. The padded class used in this count is convex and lies
between the exact child and its parent under inclusion. In particular
both count sequences are nonincreasing. We use the padded loss
$h_*(a,b;z)=\log(m_a(z)/m_b^+(z))$ for $0\le a<b\le L$.

Suppose a uniform sample of density $\rho$, with
$w^5\le\rho^{-1}=n^{o(1)}$, is already in exact order. Sampling may be independent per
record or of a fixed size $\rho N$. A known subset $A$ of the sample,
called the anchors, lies in $V$, with at most $D_0=n^{1.98+o(1)}$
original sample members deleted. The names, $V$, and the deletions can
depend arbitrarily on the sample. We use the event that every order
interval of length at least $K_0w/\rho$ contains between $0.99$ and
$1.01$ times its expected number of original sample members. A union
bound over at most $N^2$ intervals and the binomial or hypergeometric
Chernoff bounds give this event with probability at least $1-n^{-12}$
for a sufficiently large absolute $K_0$. The interval event may be
imposed before any choices depending on the sample.

\begin{lemma}\label{r:lem:tries-pilot}
Write $c_t(z)$ and $c_t^+(z)$ for the numbers of anchors in the exact
and padded classes of $z$. Except for a set of $O(E+D_0/\rho)$
records, the two staircases
\[
 X_t(z)=\lfloor\log\max(1,c_t(z))\rfloor,
 \quad
 Y_t(z)=\lfloor\log\max(1,c_t^+(z))\rfloor
\]
approximate $\log m_t(z)$ and $\log m_t^+(z)$ within
$\Delta_0=C_0(\lceil\log(1/\rho)\rceil+\lceil\log w\rceil)$
simultaneously at every depth, for an absolute $C_0$. In particular
$X_t\le Y_t\le X_{t-1}$ for $t\ge1$, and $X_a-Y_b$ estimates
$h_*(a,b;z)$ within $2\Delta_0$ simultaneously.
The following two count bounds hold for every record outside
the same exceptional set. If the true count is at least
$K_0w/\rho$, the anchor count is between $0.9$ and $1.1$ times $\rho$
times the true count. At every depth, for either type of class,
the anchor count is at most $1.1$ times $\rho$ times the true count
plus $O(w)$. The two staircases of a queried record can be
reported in $O(w^3)$ time using $O(w)$ changes of value. On an invalid
record the procedure still obeys these time and size bounds.
\end{lemma}

\begin{proof}
In the analysis exclude every position in any order interval having at
least $1/100$ fraction of invalid positions or $\rho/100$ fraction of
deleted sample members. For a set of $e$ marks and a threshold $a$,
all intervals with mark density at least $a$ together cover at most
$4e/a$ positions. Indeed a position in one of these intervals starts or
ends an interval with mark density at least $a/2$, by splitting the
witness at this position. Select disjoint witnesses by taking the
leftmost qualifying start, proceeding after its witness, and repeat
in reverse for ends. This proves the asserted exclusion bound.

Take the full order span of either class of an unexcluded position.
All valid positions in that span belong to the class. Both deleted
sample members and invalid records have the indicated small densities.
For a span of length $\ell\ge K_0w/\rho$ with true count $m$
and anchor count $c$, we have $0.99\ell\le m\le\ell$ and
$0.98\rho\ell\le c\le 1.01\rho\ell$. These inequalities give
both relative bounds even for sample-dependent deletions.
A shorter span has length $O(w/\rho)$ and hence $O(w)$ original
sample members by extending it to the interval threshold. Rounding
its anchor count up to at least one gives the asserted logarithmic
error there as well.

At a given depth, find the two neighboring anchors of the query by
exact order searches, including the query itself when present. If
neither neighbor belongs to the requested class then it has no
anchor. Otherwise two binary searches from a matching neighbor find
the endpoints by convexity, using scalar tests. Each count costs
$O(w)$. Binary search on depth for each of at most $2w+1$ integer
logarithm thresholds gives the claimed running time. For arbitrary
answers on an invalid record, cap each binary search by its prescribed
number of iterations and retain a nonincreasing staircase, using the
zero staircases on inconsistent results, including any failure of
$X_t\le Y_t\le X_{t-1}$.
\end{proof}

\paragraph{A sparse family of occurrences.}
Fix a threshold $H=n^{o(1)}$ exceeding $w^5/\rho$.
At a depth $t$ along an anchor path let $a_t=c_t$ be its exact
anchor count. Take the root and every positive-depth class with
\[
        a_t\ge\rho H/2,\qquad
        \lfloor\log a_t\rfloor<\lfloor\log a_{t-1}\rfloor
\]
as occurrences. They are specified by class and depth. Each anchor
path meets at most $R=2w+2$ occurrences. They can be listed by
Lemma~\ref{r:lem:tries-pilot} or by scanning a compressed anchor trie.
There are $O(RN/H)$ occurrences, since the total anchor incidence
is at most $R|A|$. For an occurrence $v$ let $C_v$ be the unknown
true class in $V$, and define its accessible span $I_v$ to be the
closed order interval between its first and last anchors, including
every full-grid record there. Write $J_v$ for the full order span
of $C_v$. The $I_v$ are nested or disjoint, allowing coincident
intervals at different depths. Every position is in at most $R$
intervals $J_v$. Its nearest preceding valid record, including the
position itself when valid, belongs to all the classes concerned.
Along the corresponding path all counted changes of the integer
logarithm decrease it by at least one.

\begin{lemma}\label{r:lem:tries-span}
The total length of the omitted ends satisfies
\[
 \sum_v |J_v\setminus I_v|
       =O\left(\frac{RNw}{\rho H}+\frac{RD_0}{\rho}\right).
\]
For every unexcluded $z$ let $\tau=\max\{t:m_t(z)\ge H\}$ and let
$r$ be the latest occurrence depth on its path with $r\le\tau$.
Then $\log(m_r(z)/m_\tau(z))=O(1)$. Outside the omitted ends $z$
belongs to the accessible span of this occurrence.
\end{lemma}
\begin{proof}
Each of the at most two omitted end intervals contains no anchor,
since every anchor in $J_v$ belongs to $C_v$. Its length is therefore
$O(w/\rho)$ plus at most $2/\rho$ times its number of deleted sample
members. Sum using the occurrence and overlap bounds. For the second
assertion, the logarithms of the exact anchor counts rounded down
at $r$ and $\tau$ agree, as all intervening counts exceed the
occurrence cutoff. Apply the relative estimate of
Lemma~\ref{r:lem:tries-pilot} at the two endpoints.
\end{proof}

\paragraph{Drawing and accessing a span.}
A uniform full-grid record and an independent uniform index in $[R]$
realize each occurrence draw, with probability $|I_v|/(RN)$ for $v$
and a null draw on unused probability. The spans containing the
record are the occurrences common to its immediate preceding and
following anchors, including the record itself in both directions
when present. Return a null draw for a missing neighbor or excess
index. These lists and their span endpoints are obtained by the
searches of Lemma~\ref{r:lem:tries-pilot} applied to anchors. Even a
record outside $V$ can be used as the initial draw, since finding
these two neighbors uses only exact comparisons. Each row intersects
a given span in a contiguous interval of sorted columns with endpoints
found by two binary searches. The resulting counts give all row
degrees, their sum $|I_v|$, and uniform representations by prefix
sums. The work per occurrence and $J$ representations is
$O(nw+w^3+Jw)$ in expectation, with exact uniform integer sampling by
rejection. For each representation $(i',l')$ and every opposite
index $j$, the pair $(i',j)$ has its two staircases available by
Lemma~\ref{r:lem:tries-pilot}, for $O(Jnw^3)$ further time. The column
operation is symmetric.
\subsection{An aggregate code at the actual endpoints}
\label{r:sec:tries-padded}

We use the notation of Section~\ref{r:sec:tries-anchor}. In the row
orientation write the unrounded phase as
$\{U_t(i)+V_t(j)\}$, absorbing the fixed scalar shift into the first
summand, so $P_t(i,j)=\lfloor Q\{U_t(i)+V_t(j)\}\rfloor$.
Braces denote fractional part. The column orientation interchanges
the two input lists. The scalar hypotheses used below are the
following, only for pairs of valid records.
\begin{enumerate}
\item Equality at $b$ implies circular distance at most
$2^{-20w}/Q$ between unrounded phases at every $t<b$.
\item Records with different names at $b-1$ have integer names
at $b$ of circular distance greater than ten.
\end{enumerate}
The argument is conditional on these scalar data. The auxiliary
code and its probabilities need never be computed.

Take independent uniform indices $i,l,j$ in $[n]$. Call $(i,l)$ the
prototype record and $(i,j)$ the target. Choose shifts $\theta_t$
and let
\[
 Z_t=\left\lfloor Q\{U_t(i)+V_t(l)+V_t(j)+\theta_t\}\right\rfloor,
 \qquad C_t=(Z_1,\ldots,Z_t).
\]
Use empty $C_0$. There exist shifts for which every indicated phase
at every triple and depth is farther than $2^{-20w}/Q$ from a bin
boundary. Uniform shifts have failure probability
$O(n^3 L 2^{-20w})$. Fix successful shifts. Thus if $(i,l)$ is valid,
its name at $b$ and the index $j$ determine $C_{b-1}$. The symmetric
statement holds for a valid target and the index $l$.

For any value of the triple define two adjacent-symbol sets, with
arithmetic modulo $Q$,
\begin{align*}
 \Gamma_t^v&=P_t(i,l)+\lfloor Q\{V_t(j)+\theta_t\}\rfloor+\{0,1\},\\
 \Gamma_t^x&=P_t(i,j)+\lfloor Q\{V_t(l)+\theta_t\}\rfloor+\{0,1\}.
\end{align*}
Both contain $Z_t$, by integer addition with one carry. Let $B_k(S)$
be the circular integer neighborhood of radius $k$ of a nonempty
set of bins $S$. We also write $B_k(z)$ for a singleton center.
For a fixed triple define the following cylinders on aggregate
sequences $C'_L$, with entries $Z'_t$,
\begin{align*}
 N_t &= \{ C'_{t-1}=C_{t-1},\ Z'_t\in B_2(Z_t)\},\\
 M_t^v &= \{ C'_{t-1}=C_{t-1},\ Z'_t\in B_3(\Gamma_t^v)\},\\
 M_t^x &= \{ C'_{t-1}=C_{t-1},\ Z'_t\in B_2(\Gamma_t^x)\}.
\end{align*}
Use the whole space at $t=0$. Let $\nu$ be the law of the aggregate
sequence on the uniform full triple product. For $0\le a<b\le L$ put
\[
 D^v(a,b)=\log\frac{\nu(N_a)}{\nu(M_b^v)},\qquad
 D^x(a,b)=\log\frac{\nu(N_a)}{\nu(M_b^x)} .
\]
The superscripts label the two views of the same triple.

\begin{lemma}\label{r:lem:tries-padded}
We have $0\le D^v(a,b)\le D^x(a,b)$. Both costs are superadditive
on intervals $(a,b]$ and sum to at most $3w$ over any family of
disjoint intervals. For valid prototype records $D^v(a,b)$ is
determined by $P_b(i,l)$ and $j$. For valid targets $D^x(a,b)$ is
determined by $P_b(i,j)$ and $l$.
\end{lemma}

\begin{proof}
The two adjacent-symbol sets meet, so each is within one bin of
the other. Thus
$N_t\subseteq M_t^x\subseteq M_t^v\subseteq N_{t-1}$.
These inclusions give all the cost inequalities by taking logarithms
and telescoping. Every cylinder contains its original triple, of
probability $n^{-3}$, proving the budget. For either valid record
its indicated data determine $C_{b-1}$ and the corresponding
$\Gamma_b$. Since $a<b$, this determines the entire numerator and
denominator of the required cost.
\end{proof}

\begin{lemma}[All intervals simultaneously]\label{r:lem:tries-kraft}
For every $B>0$,
\[
 \Pr\left[(i,j)\in V,\quad
  \exists\,0\le a<b\le L:\
       h_*(a,b;(i,j))>D^v(a,b)+B\right]
        \le (3w+1)2^{1-B}.
\]
The same bound holds conditional on $(i,j)\in V$.
\end{lemma}

\begin{proof}
Fix $l$ and use uniform targets in $V$. The code law $\nu$ remains
the original unconditioned law. Define
\[
 K_t=\{ C'_{t-1}=C_{t-1},\ Z'_t\in\Gamma_t^x\},
 \qquad k_t=-\log\nu(K_t),
\]
with the whole space at $t=0$. Since $K_t$ is determined by the
true target class at $t$ and $l$, so is $k_t$. Along a target path
the $K_t$ are nested and $0\le k_t\le 3w$. Also $K_t\subseteq N_t$.

If $(a,b]$ violates the claimed comparison, choose
$s=\lfloor k_a\rfloor$ and let $r$ be the first depth with $k_r\ge s$.
Then $r\le a$ and
\[
             \nu(K_r)<2\nu(K_a)\le 2\nu(N_a).
\]
For fixed $s$ the first crossing classes are disjoint in $V$. Fix
one such class $A_0$ at depth $r$ and condition the uniform target
to be in $A_0$.

Consider each descendant target class $c$ at depth $b>r$. Write
$c^+$ for its padded class in its own parent. It lies entirely
in $A_0$. Define
\[
  U_c=\{ C'_{b-1}=C_{b-1},\ Z'_b\in B_4(\Gamma_b^x)\},
  \qquad q_c=\nu(U_c)/\nu(K_r).
\]
This cylinder is well defined from $c,l$. It is contained in
$K_r$, since it uses the exact preceding aggregate sequence.
It contains $M_b^v$ of every target in $c$, even if its associated
prototype record is invalid. A violation with this crossing and
endpoint therefore implies
\[
 \frac{|c^+|}{|A_0|}\le\frac{m_b^+}{m_a}
    <2^{-B}\frac{\nu(M_b^v)}{\nu(N_a)}
    \le 2^{1-B}q_c .
\]

Process all classes satisfying this last strict bound in order of
increasing endpoint depth. On selecting $c$, cover all targets in
$c^+$ and skip every later class contained there. This covers every
possible violation for the fixed crossing. The selected cylinders
$U_c$ are disjoint. Indeed consider $c,d$ at depths $b\le b'$.
If $b=b'$, intersection requires their $\Gamma_b^x$ neighborhoods
of radius four to meet. Their initial symbols, hence their $P_b$
names, differ by circular distance at most nine. If $b<b'$, the
later cylinder fixes $Z_b$ exactly, lying in the adjacent-symbol
set for the ancestor of $d$ at $b$. Intersection again gives
distance at most nine between the names at $b$. By the second
scalar hypothesis these records have a common parent at $b-1$.
Consequently $d$ lies in $c^+$ and would have been skipped.
This proves disjointness. The summed conditional target mass is
at most $2^{1-B}\sum_c q_c\le2^{1-B}$ over selected classes.
Sum over first crossing classes at fixed $s$ with their probabilities,
then over $s=0,\ldots,3w$, and average over $l$. This proves both
forms of the claim.
\end{proof}

\paragraph{Adaptive interval choices.}
For a valid target $z=(i,j)$ let
$\overline D_z(a,b)=\mathbf E_l D^x(a,b)$, using $l$ uniform on $[n]$.
This nonnegative superadditive cost sums to at most $3w$ on
disjoint intervals. Its value is common to the entire true class
$P_b(z)$.

\begin{lemma}\label{r:lem:tries-cover}
For any $\gamma>0$ there is a family of at most $1+3w/\gamma$
intervals, each of cost below $2\gamma$, such that every interval
with $\overline D_z(a,b)<\gamma$ lies in one of them. In particular let $k$ independent
experiments, for this fixed target, each output an index $l$ or a
null value. Suppose the probability of output in any $S\subseteq[n]$
is at most $\kappa |S|/n$ for each experiment. The probability
that all outputs are nonnull and there exists an interval with
$\overline D_z(a,b)<\gamma$ but $D^x(a,b)\ge u$ in all $k$ experiments
is at most
\[
             (1+3w/\gamma)(2\kappa\gamma/u)^k
             \qquad (u>0).
\]
The interval may be selected after all experiments.
\end{lemma}

\begin{proof}
Write $\overline D_z(a,b)=q(b)-p(a)$ where
$p(a)=\mathbf E_l[-\log\nu(N_a)]$ and
$q(b)=\mathbf E_l[-\log\nu(M_b^x)]$. Both functions are
nondecreasing and take values in $[0,3w]$. Group the low-cost
intervals by $\lfloor p(a)/\gamma\rfloor$. Take the earliest
start and latest end in each nonempty group. In group $h$ the
earliest start has $p(a)\ge h\gamma$ and the latest end has
$q(b)<(h+2)\gamma$, as required. For each realized index the
cost $D^x$ is monotone under inclusion, so it suffices to test
these covering intervals. Markov's inequality under uniform $l$,
the domination assumption, independence and a union bound give
the second assertion.
\end{proof}
\subsection{Simultaneous forecasts from sampled representations}
\label{r:sec:boot-intervals}

The forecasting argument uses the accessible spans of
Section~\ref{r:sec:tries-anchor}. A sampling procedure never needs the
unknown validity test. We state the hypotheses on the analytic codes
to distinguish the estimate required on a target from the estimate
required on its sampled representatives.

Write $z=(i,j)$, $I=(a,b]$, and
\[
 h_z(I)=\log(m_a(z)/m_b(z)),\qquad
 h_*^z(I)=\log(m_a(z)/m_b^+(z)).
\]
All functions of intervals have value zero on the empty interval.
A nonnegative interval function $D$ is called superadditive here if
$D(I)\ge\sum_\nu D(I_\nu)$ for disjoint subintervals $I_\nu$ of $I$.
Such a function is monotone under inclusion. The padded loss $h_*^z$
has this property since $m_b^+\ge m_b$ at every interior cut. The loss
$h_z$ is additive.

\paragraph{Analytic hypotheses.}
In Section~\ref{r:sec:tries-padded} these hypotheses follow from
the two aggregate codes $D^v$ and $D^x$. We write the conditioning
parameters as subscripts. The formulation is for the row orientation. The column
orientation uses the same hypotheses after interchanging the inputs.
For a fixed valid class $C$ of $(i,l)$ at depth $r$ and a fixed
opposite index $j$, suppose there is a nonnegative superadditive cost
$D^v_{C,j}$ on subintervals of $(0,r]$, of total at most $3w$.
It must be common to all the representations $(i,l)\in C$.
There is a second cost $D^x_{z,l}(I)$ for which the value at $(a,b]$
depends on the target only through its valid class at depth $b$.
The second cost is nonnegative and superadditive on $(0,L]$, of
total at most $3w$. Whenever $(i,l)\in C$ and $z=(i,j)$ is valid, use
\begin{equation}\label{r:eq:boot-transfer}
 D^v_{C,j}(I)\le D^x_{z,l}(I)\qquad (I\subseteq(0,r]).
\end{equation}
Let $B=\lceil w^{0.047}\rceil$. For all but a fraction $\varepsilon$
of the uniform triples $(i,l,j)$ with validity required for $(i,l)$
and $(i,j)$, assume that along the path of $(i,l)$
\begin{equation}\label{r:eq:boot-padding}
 h_*^{(i,j)}(I)\le D^v_{C,j}(I)+B
\end{equation}
holds simultaneously for every valid class $C$ at its depth $r$ and
every $I\subseteq(0,r]$. Fractions here count bad triples divided by
$n^3$. A failure of \eqref{r:eq:boot-transfer} on the same exceptional
set is also allowed. The following additional condition will be used
only for the \emph{target} $z$ through its last heavy depth
$\tau=\max\{t:m_t(z)\ge H\}$, in the form
\begin{equation}\label{r:eq:boot-target}
       \log(m_t^+(z)/m_t(z))\le B\qquad(0\le t\le\tau).
\end{equation}
We never multiply the cost of violating \eqref{r:eq:boot-target}
by the number of sampled representatives. The codes and the condition
\eqref{r:eq:boot-target} need not be computable.

\paragraph{Parameters.}
Fix a positive integer constant $d$. We use the following choices, with integer
rounding as appropriate, and $R=2w+2$ as in the occurrence construction.
\begin{align*}
 H&=2^{\lceil w^{0.08}\rceil},&
 K&=2^{\lceil w^{0.04}\rceil},&
 p&=\lceil n/K\rceil,\\
 \eta&=w^{-d-3},&
 W&=\lceil K w^{30}/\eta\rceil,&
 J&=\lceil w^{2d+20}\rceil .
\end{align*}
Use $\rho=2^{-\lceil w^{0.03}\rceil}$ up to constant factors, with the upper density bound of
Section~\ref{r:sec:tries-anchor}. A larger $H=n^{o(1)}$ also suffices.
Write $E_0=E+D_0/\rho$ with the
notation of Section~\ref{r:sec:tries-anchor}.

\begin{lemma}[Uniform interval forecasts]\label{r:lem:boot-intervals}
Fix the labels, anchors and other data satisfying the preceding pilot
guarantees and analytic hypotheses. One can prepare $p$ tables, each
indexed by the $n$ columns, and one table index or null for each row,
in expected time $O(pn\operatorname{poly}(w))$. The entry for $z=(i,j)$
specifies an integer nonnegative superadditive interval function $F_z$
of total at most $3w$. A null selection has function zero.
With the exception of an expected fraction
\begin{equation}\label{r:eq:boot-exception}
 O\left(w^{-d-2}
       +\frac{R(J+1)}{\eta}\left(\varepsilon+\frac{E_0}{N}\right)
       +\frac{KE}{N}+\frac{Rw}{\rho H}\right)
\end{equation}
of the grid, the following assertions hold.
\begin{enumerate}
\item For each nonnull selection there is an auxiliary index $l$ with
\[
                 F_z(I)\le D^x_{z,l}(I)
                         \qquad(I\subseteq(0,L]).
\]
For every fixed $z$ and every set $S$ of indices, the probability
of a nonnull, unexceptional selection with $l\in S$ is at most
$8R|S|/(\eta n)$. Independent copies have independent outcomes
conditional on the fixed data.
\item At a target satisfying \eqref{r:eq:boot-target}, either
\begin{equation}\label{r:eq:boot-cover}
        h_z(I)\le F_z(I)+w^{0.05}\qquad(I\subseteq (0,\tau])
\end{equation}
or one of two explicitly accessible surrogate columns $j'$ has
$(i,j')\in V$ with the same valid class as $z$ at its last occurrence
depth $r_*\le\tau$. In this case $h_z((r_*,\tau])=O(1)$.
The two possible $j'$ depend only on $j$ and are drawn from a set
of $O(p)$ columns.
\end{enumerate}
Each table entry has a representation of size $\operatorname{poly}(w)$
from which the function can be evaluated or its successive threshold
crossing times listed in $\operatorname{poly}(w)$ time. Additional
preprocessing of $2^{o(w^{0.04})}$ operations per entry is affordable
within $O(N)$ total time. The same assertions hold for the column
orientation.
\end{lemma}

\begin{proof}
\noindent\textbf{Selecting a deep accessible span.}
For each occurrence $v$ of depth $r_v$ write $M_v=|I_v|$ and
$d_i(v)=|\{l:(i,l)\in I_v\}|$. These counts include any invalid
records in the span. Draw $p$ independent proposals by the procedure
of Section~\ref{r:sec:tries-anchor}. Each has probability $M_v/(RN)$
of being $v$. In each row give a proposal of type $v$ weight zero
unless $0<d_i(v)/M_v\le1/W$. In this latter case call it eligible
and round the ratio down to a power of two as its weight. A null
proposal always has weight zero. Choose the largest depth $r$ such
that proposals of depth at least $r$ have total weight at least
\[
                         \lambda=\frac{p\eta}{8Rn}.
\]
In this tail choose a proposal in proportion to its weight. If
no tail qualifies, select null. Sorting the proposals by depth and
scanning each row suffices. The rounded weights have a common
power-of-two denominator of $O(w)$ bits since the positive ratios
are at least $1/N$. Random integer sampling by rejection gives the
claimed expected running time.

For a fixed row, consider the deterministic tail count
\[
        A_i(r)=\sum_{\substack{v\ \mathrm{eligible\ in\ row}\ i\\
                                  r_v\ge r}}d_i(v).
\]
Whenever $A_i(r)\ge n\eta$ the expected total proposal weight in
that tail is at least $p\eta/(2Rn)$. Each summand is bounded by
$1/W$, so the probability of dropping below $\lambda$ is
$\exp(-\Omega(Wp\eta/(Rn)))$, by the bounded-variable Chernoff
bound.
A union bound over $O(nL+n)$ row-depth pairs costs
$o(n^{-10})$ in probability. For each row the union of the
eligible spans in all tails with $A_i(r)<n\eta$ contains fewer than
$n\eta$ records of that row, by taking the first such depth.
We may exclude these records at cost $\eta$ in fraction.

Take an unexcluded target with the pilot guarantees. Let $v_*$ be
the last occurrence through $\tau$, and $r_*=r_{v_*}$.
By Lemma~\ref{r:lem:tries-span}, excluding omitted ends costs
$O(Rw/(\rho H)+RD_0/(\rho N))$ in fraction. Thus $z\in I_{v_*}$.
If $v_*$ is eligible for its row, our choice has depth at least
$r_*$. Otherwise
\[
              d_i(v_*)>M_{v_*}/W\ge \rho H/(2W)>2K
\]
for all sufficiently large $w$. In the sorted column order take the
grid of positions $1,1+K,1+2K,\ldots$ and the final position $n$.
Use the nearest grid positions on either side of $j$, including $j$
itself if present. Since $I_{v_*}$ cuts the row in an interval, it
contains at least one of these two candidates. Every fixed grid
position is a candidate for at most $2K+1$ target positions in its
row. Hence excluding all targets with any invalid candidate costs
$O(KE/N)$ in fraction. A candidate in the span is now valid, as
required in the surrogate alternative.

\noindent\textbf{The law of a selected representation.}
For each proposed span $I_v$, independently prepare $J$ independent
uniform representations $(i_k,l_k)$ from that span. These may be
shared by all rows selecting this proposal. Row selections are made
independently of the representations. For analysis only, if row $i$
chooses a proposal of type $v$, draw $l$ uniformly from its $d_i(v)$
positions of this row, independently of all prepared representations.
For fixed $i,v,l$ with $(i,l)\in I_v$, the probability of selecting
$v$ and this index $l$ is at most
\begin{equation}\label{r:eq:boot-dom}
 \frac{p M_v}{RN}\,\frac{d_i(v)}{M_v\lambda}\,
 \frac{1}{d_i(v)}
                   =\frac{8}{n\eta}.
\end{equation}
Indeed the deterministic lower bound on the denominator applies to
every selected occurrence, including repeated proposals of the same
span. Each grid position is in at most $R$ spans. Summing gives the
asserted bound for $l\in S$ even before any exclusions. In independent
copies take these auxiliary draws independently too.

For the joint law, average also over $i,j$ drawn uniformly from the
whole input. For any event $\mathcal E$ specified by the selected type $v$,
the indices $i,l,j$ and its representations, counted only when
the selection is nonnull,
its probability is bounded by
\begin{equation}\label{r:eq:boot-experiment}
 \frac{8}{\eta}
 \sum_v\frac{M_v}{N}
 \Pr_{v}\left[\mathcal E(v,i,l,j,(i_k,l_k)_{k=1}^J)\right].
\end{equation}
Here $\Pr_v$ draws $j$ uniformly and the $J+1$ pairs
$(i,l),(i_1,l_1),\ldots,(i_J,l_J)$ independently and uniformly
from $I_v$. This follows from \eqref{r:eq:boot-dom} since after
conditioning on the selected occurrence the representation law
is unchanged. The comparison in \eqref{r:eq:boot-experiment} lets us
apply exchangeability before paying the selection bias.

Each of the $J+1$ pairs has the same marginal law in this experiment.
Since $\sum_v\mathbf1_{I_v}(i,l)\le R$, the total cost of any invalid
pair $(i_k,l_k)$, any failed pilot guarantee for $(i_k,j)$, or any
failure of \eqref{r:eq:boot-padding} or \eqref{r:eq:boot-transfer} on
$(i_k,l_k,j)$, including $k=0$ with $(i_0,l_0)=(i,l)$, is
\[
       O\left(\frac{R(J+1)}{\eta}
                  \left(\frac{E_0}{N}+\varepsilon\right)\right).
\]
Every surviving $(i_k,l_k)$ belongs to the same true class $C_v$ at
depth $r_v$ because the valid points between the two anchor endpoints
belong to $C_v$.

\noindent\textbf{Simultaneous comparison on all intervals.}
Fix $v,j$ in the comparison experiment. Write $D=D^v_{C_v,j}$ and
$r=r_v$. Greedily partition $(0,r]$ from the left into maximal
successive intervals of $D$-cost at most one, using a singleton
when the next single position already has cost greater than one.
Every pair of consecutive pieces has union of cost greater than one.
Grouping consecutive pairs disjointly shows that there are at most
$6w+1$ pieces. This partition depends only on $v,j$, and is used
only in the analysis.

For any fixed union $I'$ of consecutive whole pieces the $J+1$
numbers $h_*^{(i_k,j)}(I')$, $0\le k\le J$, are exchangeable.
For this comparison alone set the value to zero on invalid inputs.
The event that the zeroth value is strictly greater than every
other value has probability at most $1/(J+1)$, even with ties.
A union bound over $O(w^2)$ possible unions and
\eqref{r:eq:boot-experiment} cost in total
\[
               O\left(\frac{Rw^2}{\eta(J+1)}\right)
                        =O(w^{-d-2}).
\]
This calculation was made before discarding invalid representations
or imposing the target condition.

Suppose now that \eqref{r:eq:boot-target} holds. Let $I$ be any interval
through depth $\min(r,\tau)$. Retain only its whole pieces, obtaining
$I'$, possibly empty. At most two nonempty partial pieces were
removed. Each partial piece has $D$-cost at most one because a
singleton can never be only partially retained. By
\eqref{r:eq:boot-padding} and \eqref{r:eq:boot-target}, the true target
loss on each such fragment is at most $1+2B$.
By additivity of $h_z$, applying the exchangeable comparison at $I'$
and monotonicity of the padded loss of the representatives gives
\begin{align}
 h_z(I)&\le 2(1+2B)+B+h_*^z(I')\notag\\
       &\le 2+5B+\max_{1\le k\le J} h_*^{(i_k,j)}(I).
                                                \label{r:eq:boot-compare}
\end{align}
Only the target needs an estimate of the difference between the
exact and padded losses.

\noindent\textbf{Constructing the tables.}
At a proposal of type $v$ and opposite index $j$ form the staircases
$X^k,Y^k$ of Lemma~\ref{r:lem:tries-pilot} for $(i_k,j)$.
On nonempty intervals $I=(a,b]\subseteq(0,r]$ compute
\[
 G(I)=\max\left\{0,\ \max_{1\le k\le J}(X^k_a-Y^k_b)-2B\right\},
 \qquad
 F(I)=\max_{\pi}\sum_{I'\in\pi}G(I'),
\]
where the maximum ranges over all partitions into consecutive
nonempty subintervals. Extend $F$ by intersecting its argument with
$(0,r]$, and replace it by zero if its total exceeds $3w$.
It is superadditive by concatenating partitions and filling gaps
with pieces of nonnegative cost.

For an unexceptional selection the pilot errors in estimating
$h_*^{(i_k,j)}(I)$ are $O(\log(1/\rho)+\log w)=o(B)$.
Therefore \eqref{r:eq:boot-padding} gives $G(I)\le D(I)$ and
superadditivity gives $F(I)\le D(I)$ through $r$. The reset is never
needed on such a selection. Inequality~\eqref{r:eq:boot-transfer} and
monotonicity of $D^x$ extend the upper bound to all intervals, even
beyond the depth of the proposal.
If $v_*$ is eligible and \eqref{r:eq:boot-target} holds, then
\eqref{r:eq:boot-compare} gives
$h_z(I)\le F(I)+2+8B$ through $\min(r,\tau)$. Here $r\ge r_*$,
and by Lemma~\ref{r:lem:tries-span} the uncovered tail through $\tau$
has true loss $O(1)$. Consequently \eqref{r:eq:boot-cover} follows by
additivity for sufficiently large $w$. The ineligible case was
covered by the surrogate argument. All exclusions in the proof
give \eqref{r:eq:boot-exception}.

Finally, it suffices to compute $F$ on a polynomial number of
boundary types. Group the integer boundaries $0,\ldots,r$ by the
joint vector $(X^k_t,Y^k_t)_{k=1}^J$. These groups are consecutive
and number $O(1+Jw)$ since both staircases are nonincreasing.
Each $G(a,b)$ depends only on the types of its two endpoints and
is zero when the types agree, using $X^k_t\le Y^k_t$. A partition
with repeated types can have consecutive repetitions suppressed,
and every strictly increasing sequence of intermediate types
between the two endpoints can be realized. Dynamic programming over
the ordered types therefore computes the exact partition maxima
in $\operatorname{poly}(w)$ time per entry. Including the endpoints
of each type suffices for threshold searches. This proves the
resource bounds without iterating over the $L$ numerical depths.
\end{proof}
\subsection{When one coordinate can be replaced by a grid neighbor}
\label{r:sec:grid-surrogate}
The alternative in Lemma~\ref{r:lem:boot-intervals} requires no
forecast search. We implement all its possibilities, with the
same anchors as in that lemma. Use $K=2^{\lceil w^{0.04}\rceil}$
and the two column neighbors in the grid there. Rows are symmetric.

\begin{lemma}\label{r:lem:surrogate}
In $O(N)$ time the grid procedure emits a constant number of
candidate pairs $(t,v)$ per record $z$, with $v$ an anchor.
Suppose $z$ satisfies the anchor count estimates through
$\tau$. If a valid neighbor $z'=(i,j')$ of $z=(i,j)$ agrees
through $r_*\le\tau$, where $h_z((r_*,\tau])=O(1)$, and
$c_\tau(z)\ge0.9\rho H$, one of these pairs has
$v\in C_t(z)$ and $t\ge r_*$. Here agreement is on the
numerical levels only.
\end{lemma}
\begin{proof}
For each grid surrogate $z'$ find its two neighbors among
the anchors by binary search in true order, using the surrogate
itself if present. Compute the numerical agreement lengths with
these neighbors by binary search and retain a maximizing neighbor
$v$ and its length $b$. This costs $O((N/K+n)w)=O(N)$; arbitrary
behavior on invalid surrogates is confined to a bounded number of
search steps. For a valid surrogate, convexity implies that $b$
is the greatest agreement depth with any anchor. In the stated
case there is such an anchor through $r_*$.

It remains to recover the agreement length $a$ of $z,z'$ in
constant time for each of the full-grid queries. The true gap
is $|y_j-y_{j'}|$, common to the entire column pair. There are
only $O(n)$ candidate column pairs. For a zero gap use $a=L$.
For a positive gap find all $t$ with
\[
       2^{-91w}T_t<|y_j-y_{j'}|\le 2^{-18w}T_t .
\]
The tests can be made by binary searches and charged real
doublings in $O(w^2)$ time per column pair. There are at most
four such times by scale spacing. For two valid records the
first mismatch is among them, and exact scalar probes therefore
recover $a$. Use any bounded default if a search is inconsistent.
Return $(\min(a,b),v)$. Under the hypothesis both lengths are
at least $r_*$ and the prefix is matched. Preprocessing the gap
tables takes $O(nw^2)$. This proves the lemma.
\end{proof}
\section{Common cuts from independent forecasts}
\label{r:sec:common-cuts}

This section gives a refinement operation on one open interval of
levels. It also explains how to obtain a word of fingerprints at
all the selected cuts. Its hypotheses concern the forecasts and
single-level names. The letters $R,B,T,K$ are local to this
section. In particular $B$ bounds the final additive forecast error.
All conclusions about the true log drops apply
only where the forecast bounds hold.

\subsection{The cuts}

Use integer levels $1,\ldots,L$, with $L\le n^{O(1)}$. For one
record let $h$ be a nonnegative additive mass on the levels. The
application uses the logarithm of the ratio of the class sizes
before and after an interval. Take a fixed positive number of
forecasts $F_\sigma$, each defined on integer intervals, zero on the
empty interval, nonnegative and superadditive on concatenated
intervals. Assume
\[
 F_\sigma([1,L])\le Cw,\qquad
 h(I)\le F_\sigma(I)+B .
 \tag{C1}\label{r:eq:common-upper}
\]
The second condition may be restricted to all intervals in a
prefix of levels. Outside it the forecasts are still defined and
satisfy the other hypotheses. Superadditivity and nonnegativity
imply monotonicity under containment. We use
\[
 k=\lceil w^{0.005}\rceil,\quad B=O(w^{0.05}),\quad
 \Delta=\max\{\lceil R/k\rceil,\lceil w^{0.09}\rceil\},
 \qquad \lceil w^{0.09}\rceil\le R\le Cw .
\]
Start at $R\ge\max_\sigma F_\sigma([1,L])$ and replace $R$ by
$\Delta$ at each refinement until reaching the lower cutoff.
This takes a bounded number of refinements. These particular
powers allow ample room in the word calculations.

For each forecast and each threshold $\Delta$ make a global list
of markers. Start with $p=0$. Take the earliest $t>p$ with
$F_\sigma((p,t])\ge\Delta$, stopping if none exists. Mark $t$,
marking it twice if $F_\sigma(\{t\})\ge\Delta$, and set $p=t$.
A double marker has two distinct ordinal positions.
The list has length at most $2Cw/\Delta$. Assume that evaluating
the forecast, comparing it to a threshold
and rounding its singleton values up take $\operatorname{poly}(w)$
time. Binary searches construct its lists in polynomial time in $w$.

An interval with two or more markers of one forecast has that
forecast mass at least $\Delta$. For two distinct consecutive
markers it contains the whole interval charged to the second,
and a double marker by itself suffices. An interval with no
markers has mass below $\Delta$ by the earliest-choice rule.
An interval with at most one marker therefore splits into at most
three intervals of mass below $\Delta$ in that forecast. Use
the parts strictly before and after the possible marker, and
its singleton. The singleton cannot be a double marker.

\begin{lemma}[Common cuts]\label{r:lem:common-cuts}
Consider an open interval $J$ of integer levels between two
known boundaries, allowing $0,L+1$ as outer boundaries.
Suppose that for one forecast, called the reference forecast, $J$ is the
union of at most three consecutive intervals of forecast mass
at most $R$. With $O(k)$ markers in all, one can specify
$O(k)$ distinct cuts in $J$ with the following properties.
\begin{enumerate}
\item
Each cut $c$ has a witness $[a,b]\subseteq J$ with
$a\le c\le b$ and $F_\sigma([a,b])\ge\Delta$ for every
forecast. For $a=b$ take $c=a$. Otherwise $c$ is the last
position of the left child of the smallest binary subdivision
cell containing $[a,b]$. Use a common power-of-two padded
universe of levels. The cut is a singleton position or an
ancestor boundary of a retained marker of \emph{each} forecast.
\item
In each open gap between successive cuts, including the two
outside gaps in $J$, one forecast has at most one marker.
The same is true of each $(c,b]$. In either case the interval
splits into at most three parts of that forecast mass below
$\Delta$, and its true mass is at most $3(\Delta+B)$ wherever
\eqref{r:eq:common-upper} applies.
\item
For cuts $c$ in increasing order let $p$ be the preceding cut
or the left boundary of $J$. Upper bounds $a_c$ for $h((p,c])$
can be supplied with
$\sum_c a_c=O(R+kB)$. The same budget includes
the open gap after the last cut. The bound on each $h((p,c])$
applies when this interval lies in the prefix on which
\eqref{r:eq:common-upper} holds. Singletons of arbitrarily large
forecast mass relative to $\Delta$ are allowed.
\end{enumerate}
The cut and gap assertions also apply in any prefix of $J$
if one keeps just the cuts with witnesses ending in the prefix.
Extra cuts in the prefix can only shorten the gaps.
\end{lemma}

\begin{proof}
All lists here refer to threshold $\Delta$. The reference forecast has at
most $K=6\lceil R/\Delta\rceil+3=O(k)$ markers in $J$.
Indeed in each of the three pieces, all distinct marker times after
the first charge disjoint contained intervals of mass at least
$\Delta$. A first double marker can be charged against its
own singleton, disjoint from the other charged intervals.
A first single marker may be left uncharged. This gives
at most $2R/\Delta+1$ positions per piece.

Keep all the reference markers in $J$. For each such marker at $x$
keep in each other list the last two ordinal positions at or
before $x$ in $J$ and the first two at or after $x$ in $J$,
using all that exist. Do not count any ordinal twice. This
retains only $O(k)$ positions. Call an interval \emph{marked}
if it contains at least two ordinal positions of every list.
For every subinterval of $J$ the retained lists give exactly
the same markedness as the full lists. Indeed, if the full
condition holds, take any reference marker in the interval.
Two positions of another list on one side of it are witnessed
by the two closest on that side. Otherwise the closest positions
on opposite sides witness the condition. This argument includes
ties. More generally, to identify a list with at most one
full marker in an unmarked interval, use the reference list if it has
no marker there. If it has a marker, any retained list with
at most one marker there also has at most one full marker.

Take \emph{all inclusion-minimal marked subintervals} $[a,b]$
of $J$. Each has both endpoints at retained markers. Their
left endpoints are distinct, so there are $O(k)$ such intervals.
Use the cuts in the statement, merging repeated cuts and
keeping a witness with smallest right endpoint. The binary
cell contains a retained marker of each list. For a nonsingleton
witness it has markers in both children, and hence $a\le c<b$.
The interval $(c,b]$ is a proper subinterval of the witness
and is unmarked. Any marked interval contained in an open gap
would contain a minimal marked interval and therefore one of
the cuts, a contradiction. The same argument in a prefix uses
only witnesses ending in that prefix. The rule for duplicate
cuts preserves this assertion.

Write $F_{\rm ref}$ for the reference forecast.
For a cut $c$ whose singleton is unmarked use
$a_c=\lceil4(\Delta+B)\rceil$, bounding the open gap and
then the singleton by a forecast without a double marker there.
For a marked singleton use
\[
 a_c=\lceil 3\Delta+4B\rceil+
             \lceil F_{\rm ref}(\{c\})\rceil .
\]
All marked singleton contributions before rounding sum to at
most $3R$ by superadditivity within the three pieces.
Include $3(\Delta+B)$ for the last open gap. The number of
cuts is $O(1+R/\Delta)$ even on the final step. Thus these
bounds sum to $O(R+kB)$ since $\Delta=O(R)$. This sharper
count avoids requiring $k\Delta=O(R)$ at the last step.
\end{proof}

\subsection{Finding the common cuts in constant time}

Here we specify how a query accesses the marker lists, without
assuming that every list fits in a word. Use
$T=2^{\lfloor w^{0.04}\rfloor}$. For each forecast independently
use one of the following two indexing schemes
\[
             (r_\sigma(i),j)
       \quad\hbox{or}\quad
             (i,c_\sigma(j)).
\]
Each map has at most $(n/T)\operatorname{poly}(w)$ images and
is fixed before this preprocessing. Maps need not have small
joint image. A \emph{trajectory} denotes one individual list
system indexed in this way. Each has the above marker lists
for the bounded number of thresholds and the rounded singleton
masses on them. A trajectory's menu contains its marker times,
their immediate successors, the boundaries in $[1,L]$ of all
their binary ancestors, and the two outer boundaries. Store a
sorted menu and give each position a local index. All these sizes are polynomial in $w$.
A boundary can be passed to the next refinement by giving
a \emph{single} trajectory and one local index. Even when
the numerical level takes $\Theta(w)$ bits, its local index
has $O(\log w)$ bits.

\begin{lemma}[Simultaneous marker access]\label{r:lem:common-gather}
After the trajectories are supplied, $O(N)$ preprocessing
allows the refinement in Lemma~\ref{r:lem:common-cuts} in constant
time per record and per open interval whose two boundaries
are each given by an index in any one trajectory. The query
also specifies a reference forecast meeting the three-piece
hypothesis. The result gives the sorted cuts as
local indices in every trajectory, the widths, the order of
all retained markers and witness ends, and a local index
for each witness end and its immediate successor in a
trajectory providing that marker. For each full open gap and
each witness suffix $(c,b]$ it identifies a forecast with at
most one marker there. Any one numerical cut can be read in
constant time. For any preassigned constant $A$, outside one
exceptional set of expected size $O(N/w^A)$ all adaptive
calls have correct marker access. The running-time bound holds for
every choice of the random bits.
\end{lemma}

\begin{proof}
An individual trajectory may be preprocessed in time
$2^{o(w^{0.04})}$ in addition to the polynomial costs of
obtaining its lists. Indeed the sum over trajectories is then
$O((N/T)\operatorname{poly}(w)2^{o(w^{0.04})})=o(N)$.
For each trajectory tabulate all descriptors of
$O(k^3)$ requests with $O(\log w)$ bits per request.
Their length is $O(k^3\log w)=o(w^{0.04})$. For the present
lemma each requested answer also has $O(\log w)$ bits.
The table at each descriptor returns all answers packed
together. Requests may include local list positions, local
menu indices, ranks of the two boundaries in a marker list,
and the menu position of a specified ancestor boundary of one
marker. They may also request the prefix tests below.
The descriptor bound includes the cost of tabulating the
answers by direct computation in polynomial time in $w$
per descriptor.

For a level number of $d_0=O(w)$ bits make fingerprints of
each of its initial bit strings, including the length in the
choice of hash. Use $D\lceil\log_2 w\rceil$ fingerprint bits
for a sufficiently large constant $D$. For example, multiply
the integer prefix by a common uniform integer modulo $2^m$
and take the top fingerprint bits, with $m$ at least $d_0$
plus the fingerprint length. The difference of the products
of distinct prefixes of the same length is uniform on the
multiples of $2^v$ modulo $2^m$, where $v$ is the exponent
of two in their difference. Equality of their top bits
requires a circular difference less than a bin width.
Its probability is at most $2^{1-D\lceil\log_2 w\rceil}$.
The multipliers are chosen after fixing the trajectories.
For a fixed record there are only polynomially many positions
and prefix lengths across all its menus. A union bound
ensures all required comparisons are exact except with
probability $O(w^{-A})$. No independence between later probes
is required. On this event the algorithm can compare any
two menu positions and find their binary common prefix length
as follows. Probe $k$ equally spaced candidate lengths in
the current search interval, taking all lengths when fewer
remain. Refine the interval of possible longest common lengths
using the answers. This takes $O(1+\log_k w)=O(1)$ rounds.
One more probe gives the individual bits at a first difference.
The common length determines the depth of the smallest binary
cell containing two distinct level positions, using zero-based
leaf numbers on the padded universe. The level encoding uses
these leaf numbers consistently, with the two outer boundaries
handled separately.

We perform $O(k^2)$ such comparisons in parallel in a constant
number of rounds, using the tables with $O(k^3)$ probes per
trajectory and round. All short data at any round, including
the descriptor to be prepared for the next round, total
$O(k^3\log w)=o(w)$ bits. A universal lookup table on this
state can perform any of the following polynomial-time-in-$w$
calculations on packed data. Its construction uses
$2^{o(w)}\operatorname{poly}(w)$ time. The table uses only
the short data and the constant choices of parameters. It
does not inspect the trajectory arrays. Invalid states can
return a failure indication, and the stipulated numbers of
rounds and fields are capped even on a collision.

For each of the two supplied boundary indices, find its
lower and upper ranks in the marker lists of \emph{all}
trajectories. At each step of a $k$-way search, compare
the boundary position in its own menu with the tested
positions in another menu by the above prefix procedure.
No copy of that boundary in the second menu is needed.
This takes a constant number of rounds on polynomial-length
lists and gives the ranks of the first and last positions
in the open interval. Read the at most $K$ positions of the
reference forecast. For each reference position
search the other lists for the first ordinal at least that
position and the last at most that position. These are
simultaneous $k$-way searches on polynomial-length lists.
There are $O(1)$ search rounds with $O(k^2)$ comparisons
per round. The necessary predecessor and successor ordinals,
including their neighbors, follow from the two ranks,
clipped to the original open interval.

Obtain the order and common lengths among all retained positions
by one further parallel comparison batch. The universal table
can now enumerate the minimal marked intervals, including their
multiplicities and witness endpoints. At each nonsingleton
witness use the common length of its endpoints. Every list
provides a marker in the witness, so the corresponding ancestor
of that marker supplies the local index of the same cut.
At a singleton use the marker directly. Retrieve the resulting
indices and compare the cut positions in one last batch,
sorting and coalescing them and obtaining their order relative
to all retained markers. This permits the gap and width
calculations in the preceding proof. In particular the table
can select a largest witness end in any initial segment of
the output and return its local successor index. A forecast
with at most one marker in a witness suffix also works on
any subinterval of that suffix. When a marked singleton
occurs every list has a retained marker bearing its rounded
forecast mass. The output consists of $O(k)$ indices and
short integers and occupies $o(w)$ bits. Each list access
has been to an individual trajectory. This is why no joint
prototype map is needed. After conditioning on all the trajectories,
a union bound over all menu positions of each fixed record applies
to every comparison made in any sequence of refinements, including
comparisons involving cuts computed in earlier rounds.
\end{proof}

\subsection{Exact wide fingerprints at the selected levels}

We next allow the total size of the requested answers to be
$O(w)$ bits, with arbitrary field lengths. For clarity write
one scalar name in the form
\[
 P_t(i,j)=\left\lfloor Q_t
       \big((U_t(i)+V_t(j))\bmod1\big)\right\rfloor,
 \qquad 1\le Q_t\le 2^{O(w)}.
\]
Each $Q_t$ is a word integer and may vary with $t$. The two
operand phases are word dyadics in $[0,1)$ available by scalar
access. A shift may be incorporated in either phase.

\begin{lemma}[Wide fingerprints]\label{r:lem:common-hash}
Choose one forecast of each indexing form in
Lemma~\ref{r:lem:common-gather}, using its trajectory at the
queried record. Given $O(k)$ common levels
by their menu indices in both trajectories, arbitrary positive
field widths $b_s$ totaling $O(w)$, and lane identifiers from
a fixed polynomial in $w$ range, $O(N)$ preprocessing suffices
to obtain in constant time the packed values
\[
  \operatorname{top}_{b_s}
       \left((\alpha_s P_{t_s}(i,j)+\beta_s t_s+\gamma_s)
                               \bmod 2^m\right)
   \tag{C2}\label{r:eq:common-hash}
\]
for all the lanes. Here $\operatorname{top}_b$ takes the leading
$b$ of $m$ bits, $m=O(w)$ is fixed, each $b_s\le m$, and the triples of integer
coefficients are arbitrary and fixed in advance of this
preprocessing. The same formula is used on sample records
with the \emph{numerical} time and name. This evaluation is
exact for all such requests, including adaptive ones.
\end{lemma}

\begin{proof}
Use maps $r,c$ of the two chosen forecasts. Partition
each fiber of $r$ into parts of size $T$ with at most one
short final part per fiber, making
$O((n/T)\operatorname{poly}(w))$ parts. Do the same for $c$.
On a block of one row part and one column part the row $i$
has a menu specified by $(i,c(j))$, independent of the
particular column in the block. The column $j$ has a menu
specified by $(r(i),j)$, independent of the particular row.
There are at most $2T$ such individual menus per block.
For a given level include only row and column occurrences
whose respective menus contain the level. Grouping the
occurrences by level and sorting within groups takes
$T\operatorname{poly}(w)$ time per block, also allowing a
polynomial number of choices of lane and width. No product of
the two menu sizes per query record is formed.

Fix $t$ and write $Q=Q_t$. Form $QU_t(i)=X+u$, $QV_t(j)=Y+v$
with $X,Y$ integral and $0\le u,v<1$. Thus
\[
   e=[u\ge 1-v],\qquad d=[X\ge Q-Y-e],\qquad
   P_t(i,j)=X+Y+e-dQ.
\]
The first test and the two possible second tests can be made
from ranks in sorted lists of the participating occurrences
at the level. For each comparison sort the left quantities
and right thresholds together, placing right thresholds
first on equality. Each rank takes $O(1+\log T)=O(w^{0.04})$
bits. For each of the four possible $(e,d)$ write
\[
  Z_i=(\alpha_s(X+e-dQ)+\beta_st+\gamma_s)\bmod 2^m,
   \qquad Z_j=\alpha_s Y\bmod2^m .
\]
For the desired top $b$ bits of their sum, the only further
carry is
\[
  [\,Z_i\bmod 2^{m-b}\ \ge\
              2^{m-b}-(Z_j\bmod 2^{m-b})\,].
\]
Again use sorted ranks, now for each lane and width and each
of the four cases. These ranks and the leading $b$ bits of
the operands suffice. The construction is also valid for
$b=m$.

At each individual menu in the block tabulate all descriptors
of $O(k)$ local positions with lanes and widths, restricting
the total width to the stated bound. This uses
$2^{O(k\log w)}=2^{o(w^{0.04})}$ descriptors per menu.
Each stores the packed ranks and the packed leading bits for
all cases. Rank data use $O(kw^{0.04})=o(w)$ bits, and the
leading bits take $O(w)$ bits. The overall time over blocks
is bounded by
\[
  O\left((n/T)^2\operatorname{poly}(w)\,
               T\,2^{o(w^{0.04})}\right)=O(N).
\]
Two table queries supply both operands. A universal table
on the short data performs all tests, giving the case and
carry bit for each lane. Lay out each field with a zero
guard bit. Masks for the choices, the low-bit carries and
the final guard clearing are determined by the short data
and are returned by the same table. Select the fields by
bit operations, then add the two packed operands and the
carry vector. A field of $b$ bits overflows by at most one
bit, so the guards isolate the fields. These operations
work on a constant number of words, with a fixed number
of operations to propagate any carries across word boundaries.
Finally remove the guards if desired. Any permutation or
selection of $O(w)$ bits specified by the short data is
available in constant time by splitting input and output
into a constant number of chunks of at most $w/8$ bits each. For
each input and output chunk pair, tabulate its partial
contribution using the short data and just that input chunk.
Combine the contributions by bitwise OR. Such tables cost
$2^{w/8+o(w)}\operatorname{poly}(w)$ operations.
\end{proof}

For independent uniform coefficients in separate lanes,
a comparison of two fixed \emph{distinct} pairs $(t,P_t)$
in one lane collides with probability at most $2^{1-b}$
at width $b$, provided $m$ exceeds the maximum input field
length by at least the maximum output width. Indeed, vary
the coefficient of one unequal component and condition
on the others. The modular difference is uniform on a
coset of multiples of $2^v$, with $v$ at most the maximum
input field length. A collision requires a circular difference
strictly less than $2^{m-b}$. This proves the bound even
when the times differ and the names happen to agree.
For fixed pairs in distinct lanes the bounds multiply.
This last probability assertion concerns fixed comparisons.
For adaptive use one must separately justify independence
or count a family of possible comparisons before the
coefficients are drawn.
\section{Registering times on anchor paths}\label{r:sec:register}
\subsection{Which times a sampled path needs to know}
\label{r:sec:scale-stamps}

Let $V$ denote the set on which the scalar names $P_t$ are nested and
convex, and let $S\subseteq V$ be the surviving, ordered anchor sample.
Write
\[
 C_t(z)=\{v\in S:P_t(v)=P_t(z)\},\qquad c_t(z)=|C_t(z)|.
\]
For $z\in V$ these anchor intervals shrink with $t$. Use a constant
root $C_0=S$. Write $\rho$ for the original sample density,
$H=2^{\lceil w^{.08}\rceil}$, and use the registration
threshold $\tau_S=\lceil \rho H/2\rceil$. The target prefix
ends at $r(z)=\tau=\max\{t:m_t(z)\ge H\}$, where $m_t(z)$
counts all members of the class in $V$. We use $c_t(z)$ for
the count in the full surviving anchor sample, including
anchors omitted from particular registration lists.
Use $|S|=O(\rho N)$, $|S|\ge\tau_S$ and
$\rho=\Theta(2^{-w^{.03}})$. In particular
$\rho w^{Ck}=o(1)$ for each fixed $C$ and $k=\lceil w^{.005}\rceil$.
Call a time sample-heavy for $z$ if $c_t(z)\ge\tau_S$.
Throughout this subsection an interval $[a,b]$ includes both
ends. We use $F([a,b])$ for the cost assigned to the levels
$a,\ldots,b$, equivalently $F((a-1,b])$.

A query will need cut times $t$ recognizable on sampled paths.
For each such cut the construction also supplies a witness interval
$I=[a,b]$ containing $t$. For a nonsingleton witness, $t$ is the
midpoint cut of the smallest binary dyadic cell containing $I$.
For a singleton it is the time of the singleton. Pad the universe of
levels on the right to a power of two. More generally the proof
allows the midpoint cut of any dyadic ancestor of $I$.
The sampled path is required to know $t$
only if it agrees with the query through $b$. Knowledge through $t$
alone need not suffice.

\begin{lemma}[Common candidate times]\label{r:lem:scale-envelope}
Suppose a fixed orientation supplies three conditionally independent
prototype selections for each query $z$, with auxiliary indices
$l_1,l_2,l_3$. Condition on the common data defining the codes,
labels and anchor sample. Apart from separately charged failures, each
selection, on its usable outcomes, satisfies
\[
 \Pr(l_s\in A,\ \text{usable})\le \Lambda |A|/n
 \quad(A\subseteq[n]),\qquad \Lambda=w^{O(1)}.
\]
It suffices that these bounds hold for independent trials containing
the usable outcomes, before any simultaneous forecast tests.
For a successful nonnull selection the forecast cost of every
interval reached is at most the right-hand three-operand code
cost $D^x_{z,l_s}(I)$ plus $B=O(w^{.05})$. A null selection
has zero cost everywhere and cannot supply a large forecast.
For any fixed $A_0>0$, outside a further probability $O(w^{-A_0})$
per query, consider \emph{any} interval $I=[a,b]$ reached by the
three selections. If $F_s(I)\ge\Delta$ in all three,
$\Delta\ge w^{.09}$, then
every anchor in $C_b(z)$ has $t$ in a fixed set of at most
$P=w^{O(1)}$ candidate times attached to that anchor.
The sets are only used in the proof. The assertion also holds for a
constant union of orientations.
\end{lemma}

\begin{proof}
For one auxiliary index $l$, use the measure
\[
 d_{z,l}(u)=D^x_{z,l}((0,u])-D^x_{z,l}((0,u-1]).
\]
Superadditivity of the code shows that $d_{z,l}$ is nonnegative,
has total at most $3w$, and its mass on any interval bounds the
code cost on that interval from above. Moreover all the masses
through $b$ are the same for two good tokens agreeing at $b$,
since each code prefix is determined by that prefix's label and
$l$. Write $\mu_z(u)=\mathbb E_l d_{z,l}(u)$ for uniform $l$.
If $\mu_z([a,b])\ge\gamma=w^{-g_0}$, each $v\in C_b(z)$ satisfies
$\mu_v([a,b])\ge\gamma$. Give anchor $v$ the midpoint cuts of all
dyadic cells $J$ with $\mu_v(J)\ge\gamma$, including the time itself
for a singleton. The total of $\mu_v(J)$ over all cells is
$O(w^2)$ by summing over the depths of the binary tree. Hence these
sets have size $O(w^2/\gamma)$.

For the probability bound it is essential to allow the witness
interval to depend on the selections. Fix $z$. We give
$O(w/\gamma+1)$ tests, each a nonnegative function of $l$ of
uniform mean $O(\gamma)$, such that for every interval with
$\mu_z([a,b])<\gamma$ one test majorizes its code cost
\emph{pointwise} for all $l$. Delete the positions of mass
greater than $\gamma$, and within each remaining run form
consecutive blocks greedily, ending one when its mass first
reaches $\gamma$. Keep the last incomplete block as well.
There are $O(w/\gamma+1)$ blocks, each of mass at most $2\gamma$.
An interval of mass below $\gamma$ intersects at most two
consecutive blocks in its run, since a complete interior block
would already cost at least $\gamma$. Use the sums of $d_{z,l}$
on each block and its next block in the same run as the tests.

For each fixed test, by Markov's inequality the probability that
one usable selection has test value at least $\Delta-B\ge1$ is
$O(\Lambda\gamma)$. Independence gives a total probability
$O((1+w/\gamma)(\Lambda\gamma)^3)$ for some test to pass that
threshold in all three trials. Taking $g_0$ sufficiently large proves
the lemma. No conditioning on the success of the forecasts is
needed. Their failures are charged separately.
\end{proof}

\begin{lemma}[Learning times with unequal witness endpoints]
\label{r:lem:scale-learn}
Fix all proposed reports before drawing an independent pilot.
Each token proposes at most $q=w^{O(1)}$ reports $(t,b)$ with
$t\le b$. A report for a good token $z$ at a sample-heavy $b$ is
\emph{supported} if $t$ belongs to the candidate set of
\emph{every} anchor in $C_b(z)$. No algorithm to test support is
assumed. Suppose a proposed report list can be constructed in
$\operatorname{poly}(w)$ time per pilot token.
For any fixed $A_0>0$ there is an $O(N)$ expected time procedure
placing a list of $\operatorname{poly}(w)$ registered times at
each anchor. Apart from $O(Nw^{-A_0}+J_0/\rho)$ tokens and events
of probability $O(n^{-10})$, every supported report of a good token
is registered on every anchor of its interval except for a common
set of dropped anchors, and every sample-heavy interval of that token
retains at least half its anchors. Here $J_0=D_0$ is the number of
deletions from the original uniform sample. The original order is
fixed before that sample is drawn.
\end{lemma}

\begin{proof}
Write $\epsilon=w^{-e_0}$ for a sufficiently small inverse
polynomial to be chosen. Use a fresh Bernoulli pilot of dyadic
rate $p$ between $2^{-w^{.02}-1}$ and $2^{-w^{.02}}$.
Set $d_p=\lceil w^{.02}\rceil$ and $p=2^{-d_p}$. Read up
to $d_p$ fresh bits per token, stopping at the first one.
Include the token if all $d_p$ bits are zero. The expected
number of bits read per token is less than two.
For a sampled token $z$ and a report $(t,b)$ find its insertion
position by binary search in the true anchor order. Test the
neighboring anchors for agreement at $b$, including $z$ itself
if present. Drop a report with no such match. From a matching
anchor find the endpoints of that anchor's class by two binary
searches using equality of scalar labels. Keep the report only
if the interval size is at least $\tau_S$. For $z\in V$ this
finds its class whenever the class is nonempty, by convexity.
The same procedure on every token defines a
fixed report assignment for all tokens, including any spurious
ones. Each retained interval is an actual anchor class, so the
intervals are laminar even across different depths.

Group by $t$ and the bucket $\ell=\lfloor\log_2 c\rfloor$ of the
anchor interval size $c$. Within each group distinct intervals
form disjoint chains ordered by inclusion. Indeed two incomparable
descendants in a single interval in this bucket would require
$2^{\ell+1}$ anchors. Identify repeated intervals. In each chain
scan from larger to smaller, counting all reports seen so far,
with their multiplicity. At the first interval for which the
cumulative number reaches
\[
                          p\epsilon 2^\ell/\rho
\]
register $t$ on that entire interval and stop scanning the chain.
These instructions use only the sampled reports. The threshold
is constant throughout a bucket, so checking just at observed
intervals gives the same registrations as checking at every
interval where any token could have reported.

For every possible interval in these chains, let $u$ be the
number of grid reports there and on its ancestors in the same
group. Its pilot count is a sum of independent random variables
bounded by $q$, of total mean $pu$. By the multiplicative
Chernoff bound after scaling by $q$, whenever
$u\ge2\epsilon 2^\ell/\rho$ the threshold is reached by this
interval except with probability $\exp(-\Omega(p\epsilon H/q))$.
The intervals and reports are fixed before this pilot. There are
only polynomially many tests in $n$, and the failure probability
after a union bound is $O(n^{-10})$.

In a given chain use its smallest interval with a missed
supported report, if any. All missed supported reports there
and higher up the chain total less than
$2\epsilon 2^\ell/\rho$. Every anchor in that chosen interval
has $t$ in its candidate set. Summing its size over the chains
costs at most $P|S|$ per bucket, since at fixed $t$ the chains
are disjoint. The total number of missed supported reports is
therefore $O(\epsilon wP N)$. Choose $e_0$ to make this
$O(Nw^{-A_0})$.

There is no validity requirement on the other reports. Except
with probability $O(n^{-10})$ the pilot has at most $2pN$
tokens. Each registration interval of size $c$ consumes at
least $p\epsilon c/(2\rho)$ pilot reports, and none of these
reports is charged twice. Thus even with spurious reports the
sum of the lengths of all registration intervals is
$O(\rho Nq/\epsilon)$. Drop the anchors with more than
$w^{A_0+2}q/\epsilon$ registrations. Their total number is
$O(\rho Nw^{-A_0-2})$.

To bound the resulting losses, use uniform concentration of the
original sample on all intervals in the true order of length
at least $\tau_S/(4\rho)$. With failure probability $O(n^{-10})$ each
such interval has between $\rho/2$ and $2\rho$ times its length
in sampled tokens. Rounding these cutoffs by a constant does
not matter. A sample-heavy anchor class containing a good query spans,
together with the query, an interval of length at least $\tau_S/(4\rho)$,
since a smaller span could be extended to that length and would
still have fewer than $\tau_S$ sampled tokens. Every surviving
sample token in this span belongs to the class. If at least half
the anchors of the class were dropped, the span has at least
$\rho/4$ times its length in dropped or originally deleted
sample tokens. The union of all such spans has length
$O(Nw^{-A_0-2}+J_0/\rho)$. For example, greedily take disjoint
spans in decreasing length. Each rejected span lies in the
threefold enlargement of a chosen one, and the sum of chosen
lengths is bounded by the deletion count divided by $\rho/4$.
This proves the claimed bound without assuming that the reports
or the scalar hierarchy are independent of the original sample.

The pilot search and the sorting of its reports cost
$O(pN\operatorname{poly}(w))$ in expectation. Sorting by $t$,
bucket, left endpoint and then decreasing right endpoint suffices
to process the chains. Expanding the registrations costs
$O(\rho Nq/\epsilon)$ on the size event, which is $O(N)$
when $\rho$ is exponentially small in a positive power of $w$.
One can abandon the construction on a failed pilot size test.
\end{proof}

\paragraph{Application to the forecast tables and registrations.}
For the branch using forecasts take three independent copies
of Lemma~\ref{r:lem:boot-intervals} in each orientation.
For the word operations regard their tables as fixed.
Each copy has at most
$1+\lceil n/2^{\lceil w^{0.04}\rceil}\rceil$ images including
null. Thus the indexing requirement of
Lemma~\ref{r:lem:common-gather} holds for each copy.
The functions are integer, nonnegative and superadditive of
total at most $3w$, with the required computational bounds.
Use $R=3w$ initially and $B=\lceil w^{0.05}\rceil+2$ in
\eqref{r:eq:common-upper}. On a target where all six forecasts
satisfy \eqref{r:eq:boot-cover}, the hypotheses on the true mass
hold through $\tau$. Excluding also the exceptional records of
Lemma~\ref{r:lem:tries-pilot}, for $t\le\tau$ we have
$0.9\rho m_t\le c_t\le1.1\rho m_t$, since $\rho H\gg w$. The same upper bound
therefore applies to the log losses of anchor counts,
using the two extra units included in $B$.
The separate grid-surrogate branch covers the alternative
in Lemma~\ref{r:lem:boot-intervals}. In particular no lower bound on
the coverage of a null forecast is assumed.

The first call uses the outer boundaries $0,L+1$.
After a call every open gap and every $(c,b]$ for its
chosen witness has the three-piece property at the new scale,
as does any subinterval of either. For a prefix of proposed
cuts, let $d$ be the largest of their witness ends and let
$x$ be the last cut in the prefix. If $c$ is a cut attaining
$d$, then $(x,d]\subseteq(c,d]$. The next call can therefore
use the smaller forecast of that witness suffix on $(x,d]$.
Each ordinary cut has an index in all six menus, and $d+1$
is the successor of a retained marker in one menu. These
indices suffice by Lemma~\ref{r:lem:common-gather}.
No truncation to the unknown horizon is needed for such calls.
At every threshold there are $O(1+R/\Delta)$ fields, so the
total width stays $O(w)$ after adding $O(\Delta+B+\log w)$
bits per field, $O(w)$ extra bits at the first field, and
multiplying by a fixed constant.
The names of the present construction have $Q_t\le2^{80w}$
and word dyadic operands, so Lemma~\ref{r:lem:common-hash}
applies. In particular, none of these estimates requires
all the moduli to agree.

The reports required for Lemma~\ref{r:lem:scale-learn} can be
fixed before drawing its pilot. For every token, every actual cut
$c$ and witness $[a,b]$ of a correct refinement have both
$c$ and $b$ in the union of the trajectory menus, since $b$
is a marker. One may simply propose all pairs $(c,b)$ in that
union with $1\le c\le b\le L$. The number of pairs and the
time to generate them for a sampled token are polynomial in $w$.
An actual witness has $F_\sigma([a,b])\ge\Delta\ge w^{0.09}$
in all six forecasts. In particular no selection is null
on such a witness. For probability estimates apply the selection
law of Lemma~\ref{r:lem:boot-intervals} conditional only on the
common data preceding the independent selections. On the successful events of
Lemmas~\ref{r:lem:boot-intervals} and~\ref{r:lem:scale-envelope},
each such report whose witness ends within the target prefix
is supported. The proof of Lemma~\ref{r:lem:scale-learn}
allows all other proposals to be spurious. This avoids
conditioning the learning sample on later choices of cuts,
fingerprints, or search paths.
\subsection{A dictionary for full prefixes at private times}
\label{r:sec:scale-dictionary}

A query submits one string. The stored strings are compared to its
prefixes. It never has to specify a subset of a sampled path's
unknown list of registrations.

\begin{lemma}[A batch of prefix searches]\label{r:lem:scale-dictionary}
Suppose each anchor has a list of $w^{O(1)}$ registered times.
Use $\Delta\ge\lceil w^{.09}\rceil$, $B=O(w^{.05})$, and
$G=\lceil 8(\Delta+B+1)\rceil$. A query supplies
$m=O(k)$ increasing times $t_1,\ldots,t_m$ and positive integer
budgets $a_1,\ldots,a_m$ satisfying
$\sum_i(a_i+G)=O(w)$. The query has the packed fingerprint access
of Lemma~\ref{r:lem:common-hash} at these times.
The empty prefix is always available. A nonempty prefix of
length $j$ qualifies if it meets all three conditions below.
\begin{enumerate}
\item $c_{t_j}(z)\ge\tau_S$.
\item $c_{t_{i-1}}(z)/c_{t_i}(z)\le 2^{a_i}$ for $2\le i\le j$.
\item At least $2^{-G}c_{t_j}(z)$ anchors in $C_{t_j}(z)$ have
all the times $t_1,\ldots,t_j$ registered.
\end{enumerate}
There is an $O(N)$ expected time procedure for $O(N)$ queries.
For $z\in V$ the returned length is at least as large as any
qualifying prefix. For $z\notin V$ only the resource bounds
are required. For a fixed $z\in V$, except with probability $2^{-\Omega(G)}$
the returned length is zero or its \emph{last} time and scalar
name agree exactly, in which case the corresponding true anchor
interval $C_{t_j}(z)$ is returned and has size at least $\tau_S$.
The probability statement holds for queries and registration
lists fixed before drawing the fingerprints.
\end{lemma}

\begin{proof}
For each anchor, remove duplicate registrations and enumerate
all increasing lists of at most $O(k)$ registered times, with
all budgets up to the stated total bound. This takes
$w^{O(k)}$ operations per anchor, including polynomial factors
in $w$. Group the entries by the exact numerical list of times,
the budgets, and the terminal anchor class at the last time.
An anchor class is represented by its two endpoint ranks.
Earlier classes are determined by nesting. Class sizes and endpoints
at any required time on an anchor path are available by binary
search in the ordered sample. Each group counts distinct anchors
with all the given registrations. Retain it once if the three
conditions hold with its own anchor counts and its group size.
The lists may have more than one word before taking fingerprints.
Ordinary comparison sorting, including all their bits, still costs
$|S|w^{O(k)}=O(N)$. All retained groups and support counts are
determined before hashing.

Put $\bar a_1=a_1+2w$ and $\bar a_i=a_i$ for $i>1$.
With $t_0=0$ the gap bound using $\bar a_i$ now holds also
at the first lane, since $|S|\le 2^{2w}$. This costs $O(w)$
bits and avoids any need for a known left boundary class.
Encode lane $i$ by a presence bit, its budget in a fixed length
binary field, and a fingerprint of $(t_i,P_{t_i})$ of length
$b_i=4(\bar a_i+G)$ bits. Use independent lanes of
Lemma~\ref{r:lem:common-hash}, with a sufficiently large constant
times $w$ modulus bit length. A collision of distinct pairs in a
lane has probability at most $2^{1-b_i}$. Include the time in
the fingerprint even when different queried times happen to have
the same scalar name. The budget determines the fingerprint width,
so each lane can be parsed from the preceding ones and the
presence and budget bits. For queries, placing the short fields
among the packed fingerprints takes constant time by the chunk
tables in the same lemma. The total key length is $O(w)$.

Each retained group describes a prefix interval in the order
of fixed-length bit strings, padding a query by zeros after its
last lane. A missing lane cannot match a present one because
of the presence bit. Sort interval starts, ends and query keys
by radix sorting. Prefix intervals are nested or disjoint.
For equal endpoints place starts before queries and ends after
queries. At a common start open shorter prefixes first, and
at a common end close longer prefixes first. Coalesce identical
prefixes, retaining one representative. A stack now returns
a longest matching prefix for each query in linear time.
For $z\in V$ every supporting anchor at the last time agrees
with $z$ at all earlier times by nesting. Thus a qualifying
prefix always generates a match. Coalescing cannot decrease its
length.

It remains to check that a spurious match at the \emph{last}
lane is unlikely. Fix the query and a stored length $j$.
Only groups with the same first $j$ budgets can match. Suppose
a matching candidate has an incorrect terminal pair. Let
$i<j$ be the last index with an exact time and name match,
or put $i=0$ if none exists. Agreement at $i$ puts every
supporting anchor of the candidate inside $C_{t_i}(z)$,
with the root convention for $i=0$. The candidate's own
gap tests show that it has at least
\[
      c_{t_i}(z)\,2^{-G-\sum_{u=i+1}^j \bar a_u}
\]
supporting anchors there. Every anchor contributes to at most
$w^{O(k)}$ groups. Thus for fixed $i,j$ the number of
possible candidates is at most
\[
 w^{O(k)}\,2^{G+\sum_{u=i+1}^j \bar a_u} .
\]
If the preceding exact-match class is empty there are no such
candidates. All $j-i$ pairs in the suffix are different from
the corresponding query pairs. Their independent collisions
have probability at most
\[
 2^{(j-i)-4\sum_{u=i+1}^j(\bar a_u+G)} .
\]
Multiply the two bounds and sum over $i<j\le m$. Since
$k\log w=o(G)$ the result is $2^{-\Omega(G)}$. Earlier
inexact matches do not matter when the terminal pair is exact,
because that pair identifies the required anchor interval.
\end{proof}

\subsection{Refinement through the last heavy prefix}
\label{r:sec:scale-refine}

For $z\in V$ abbreviate $r=r(z)$ and define the target loss
on its heavy prefix by
\[
 h((a,b])=\log_2(c_a(z)/c_b(z)),\qquad 0\le a\le b\le r .
\]
When the forecasts apply to the logarithm of the true class
ratio, constant-factor accuracy of both anchor counts adds
only $O(1)$ to $B$ in \eqref{r:eq:common-upper}. We take
$r=\tau$, the last true depth with $m_\tau(z)\ge H$,
and $\tau_S=\lceil\rho H/2\rceil$. By
Lemma~\ref{r:lem:tries-pilot}, $c_\tau(z)\ge0.9\rho H$
on the required event.

\begin{proposition}[Localization by registrations]\label{r:prop:scale-refine}
Use the common cut, access and fingerprint hypotheses of
Lemmas~\ref{r:lem:common-cuts}, \ref{r:lem:common-gather}
and~\ref{r:lem:common-hash}. Suppose the forecast inequalities
hold through $r=\tau$ for all six tables and the sample counts
there are at least $\tau_S$. Suppose that the three selections
in one orientation obey Lemma~\ref{r:lem:scale-envelope} through
that prefix. Under these hypotheses the forecast search below
produces a time $t$, one
matching anchor and the interval $C_t(z)$, with
\[
 c_t(z)\ge\tau_S,\qquad
 \log_2\bigl(c_t(z)/c_r(z)\bigr)\le O(w^{.09}).
\]
A returned $t>r$ is allowed and only improves the count ratio.
Every nonempty return still passes the sample threshold
$c_t(z)\ge\tau_S$ in its own right.
The additional expected number of exceptional records is
$O(Nw^{-A_0}+J_0/\rho)$ for any fixed $A_0$, assuming that the
access procedures use corresponding error bounds. The total
expected cost is $O(N)$ for the grid.
\end{proposition}

\begin{proof}
The root problem uses the open interval $J=(0,L+1)$ and
$R=Cw$ bounding the forecasts. A subproblem consists of
an open interval $J$ and the budget $R$ in
Lemma~\ref{r:lem:common-cuts}, with a forecast for which $J$
splits into at most three parts of forecast cost at most $R$.
The forecast can be supplied by the preceding cut calculation.
Only levels of $J$ at or before $r$ count toward the target.
The algorithm does not know $r$.

When $R=\lceil w^{.09}\rceil$, stop. The target loss on this
interval is at most $3(R+B)$ by monotonicity, even when $r$
cuts through one of the three parts. Otherwise use the cuts
$t_1<\cdots<t_m$ of Lemma~\ref{r:lem:common-cuts}, with
their budgets $a_i$ and witnesses $[u_i,b_i]$.
Here $\Delta=\max\{\lceil R/k\rceil,\lceil w^{.09}\rceil\}$.
The bound $m=O(1+R/\Delta)$ gives $mG=O(w)$.
Submit the whole string to Lemma~\ref{r:lem:scale-dictionary}.
Write $j$ for the returned length. Save the returned interval
and time when $j>0$. For $j=0$ use the left boundary of $J$
as a temporary position $p$, and otherwise put $p=t_j$.
This temporary position need not have a matching anchor.

For the moment assume every needed registration at heavy
witness endpoints succeeds after dropping the anchors of
Lemma~\ref{r:lem:scale-learn}. If a prefix of length $i\ge1$
has $d_i=\max_{s\le i} b_s\le r$, it qualifies for lookup.
Indeed its terminal count is large and the actual ratios pass
all the budget tests. For an index $s\le i$ attaining $d_i$,
the interval $(t_i,d_i]$ is contained in $(t_s,b_s]$.
Consequently
\[
 \log_2(c_{t_i}/c_{d_i})\le3(\Delta+B).
\]
Every anchor in $C_{d_i}$ outside the common dropped set has
all $i$ required registrations. At least half the anchors of
this class remain, giving at least $2^{-G}c_{t_i}$ supporting
anchors. This also explains why no extra cost proportional to
the number of earlier delayed registrations appears.

If $j=m$, make a single recursive call for the open gap
between $p$ and the right boundary of $J$. This includes
the case $m=0$. If $j<m$, let $x=t_{j+1}$ and
$d=d_{j+1}$. Since the next longer prefix did not qualify,
$d>r$. Make the following calls, omitting empty intervals.
\begin{enumerate}
\item Recurse on $(p,x)$.
\item Test the singleton $x$ by the direct lookup described below.
\item Recurse on $(x,d]$, that is, the open interval $(x,d+1)$.
\end{enumerate}
The first interval is a gap. The last is contained in the
witness suffix $(t_s,b_s]$ for an index attaining $d$.
Each therefore has a forecast with at most one marker,
giving the required decomposition for the next budget
$R'=\Delta$. This forecast can be identified from the
retained markers in Lemma~\ref{r:lem:common-cuts}. The maximum
endpoint $d$ and this identification are functions of the
retained order and the returned length. A boundary $d+1$
is specified by the local index for the successor of the
retained marker $d$ in a trajectory that supplies it.
The one-source boundary procedure of
Lemma~\ref{r:lem:common-gather} provides its ranks in the other
trajectories. A cut boundary already has an index in each menu.
Search each nonempty child. The calls may reuse the lane
coefficients, since the bound below covers all possible calls.
The use of the extra
first-lane budget in Lemma~\ref{r:lem:scale-dictionary} is
what permits the second child to start even when $x$ has no
confirmed anchor. Only the part of the parent after $p$ needs
further coverage. All its levels at or before $r$ lie in the
specified calls, since $d>r$ when the next cut is missing.

The direct lookup stores every sample-heavy pair $(x,P_x)$
at which $c_{x-1}/c_x\ge2$, with its anchor interval.
There are $O(w)$ such positions on any anchor path. To
construct the table, binary search for every change of the
integer part of $\log_2 c_t$ along that path and test the
actual ratio. Each large drop is found, including a drop
crossing many integer thresholds. Use anchor binary searches
for the counts. Construction takes $|S|\operatorname{poly}(w)$
time. A batch of direct queries takes linear time by radix
sorting the exact keys. A missed singleton within the true
prefix costs less than one in target loss.

The number of rounds is bounded by an absolute constant, since
$k\ge w^{.005}$ and each nonterminal round replaces $R$ by
$\max\{\lceil R/k\rceil,\lceil w^{.09}\rceil\}$.
There are at most two recursive children per call, hence also
a constant total number of calls per query. Save every returned
anchor interval, include the root at level zero, and choose the
one with largest returned time. On the event that each nonempty
return is exact at its last lane, these are true agreements.
If the largest time is at most $r$, the loss remaining after it
is bounded by the sum of the stopping losses and missed
singleton costs. To see this, follow any remaining level down
the recursion. It is after every saved time and hence reaches
a stopping interval or a missed singleton. Additivity of
the target loss gives $O(w^{.09})$ in total.

It remains to justify the registration and probability
assumptions under these adaptive calls. Before sampling the
registration pilot, define the report list of a token by
exploring the above recursion for \emph{every possible} returned
length $j=0,\ldots,m$ in each call, without performing a
dictionary lookup. In every potential call report $(t_i,b_i)$
for each of its cuts. Evaluate the scalar version of the
forecast and marker operations on these pilot tokens. The
branching factor is $O(k)$ and the depth is constant, so
the report bound $q$ and the per-token work are polynomial
in $w$. A fixed number of choices of forecasts is harmless.
Apply the simultaneous candidate-time bound and
Lemma~\ref{r:lem:scale-learn} to these fixed reports.
Every needed report with $b_i\le r$ is supported, outside
the stated exceptions. All other reports are allowed to be
arbitrary.

Finally draw the independent fingerprint coefficients after
the registration lists are fixed. The number of possible
queries for each token is polynomial in $w$ even before any
lookups are answered. Thus a union bound on the collision
probabilities of Lemma~\ref{r:lem:scale-dictionary} is
$w^{O(1)}2^{-\Omega(w^{.09})}$ per token. Use the same
fixed-family reasoning for the access procedures, choosing
any inverse-polynomial error exponents with room for the
polynomial number of potential calls. Execute just the
actual calls in batches by recursion depth. This completes
the time and exception bounds.
\end{proof}

\subsection{Optional simplification using two forecasts}
\label{r:sec:common-two}
For the registration procedure and prefix search, two forecasts suffice,
one of each orientation. This permits \emph{deterministic} simultaneous
marker access. The construction of the forecasts and other stages of
the algorithm still use randomness.

\begin{lemma}[Two orientations suffice]\label{r:lem:common-two}
Take one independent copy of Lemma~\ref{r:lem:boot-intervals} in each
orientation. The conclusion of Lemma~\ref{r:lem:scale-envelope} holds
for witnesses of Lemma~\ref{r:lem:common-cuts} on these two forecasts.
The conclusion of Lemma~\ref{r:lem:common-gather} then holds for every
record, without an exceptional set or random bits in marker access.
\end{lemma}
\begin{proof}
For the first assertion, use both views of the aggregate code, with
row and column orientations indicated by superscripts $1,2$.
Their auxiliary variables $l_1,l_2$ range over the two summand lists
respectively. In the notation of Lemma~\ref{r:lem:scale-envelope} use
\[
 \mu_z(u)=\mathbf E_{l_1} d^1_{z,l_1}(u)
             +\mathbf E_{l_2} d^2_{z,l_2}(u),
\]
where both expectations are uniform on their respective domains.
The total is at most $6w$. Equality of scalar names at $b$ determines
the same masses through $b$ in both views. The candidate argument
on dyadic ancestors thus applies unchanged. For each of the
$O(1+w/\gamma)$ low-mass block pairs in that proof, the uniform
expected mass in each separate view is at most $4\gamma$.
Hence the probability of two usable selections with large costs on
a common interval of $\mu_z$-mass below $\gamma$ is at most
\[
       O\big((1+w/\gamma)(\Lambda\gamma)^2\big).
\]
Here the two proposals and auxiliary draws are conditionally independent
given the same scalar and anchor data. The bound precedes any exclusions
for forecast failures. This is $O(w^{-A_0})$ upon choosing
$\gamma=w^{-g_0}$ sufficiently small. The supported reports and
registration estimates therefore apply with only these two forecasts.

For the second assertion use the row and column blocks of the proof of
Lemma~\ref{r:lem:common-hash}. In each block the records jointly use
at most $2T$ individual menus. At each prefix length of the $O(w)$-bit
level identifiers, sort the prefixes of all positions in these menus,
assigning equal ranks to equal prefixes. This costs
$T\operatorname{poly}(w)$ per block, with ranks of
$O(\log T+\log w)=O(w^{0.04})$ bits. Include the two outer boundaries
by special codes. Use the ranks in place of the short random hashes of
Lemma~\ref{r:lem:common-gather}. As there are only two orientations,
all positions accessed by a single query belong to the same block.
A descriptor requesting $O(k^3)$ prefixes still has
$O(k^3\log w)=o(w^{0.04})$ bits, since it uses local indices and
lengths, independent of the lengths of the replies. The packed answers
now require $O(k^3w^{0.04})=o(w)$ bits, so the universal state tables
still have construction cost $2^{o(w)}\operatorname{poly}(w)$.
The block tables cost
$O((n/T)^2\operatorname{poly}(w) T 2^{o(w^{0.04})})=o(N)$ in total.
All prefix comparisons and therefore all marker accesses are exact.
\end{proof}
All uses of three selections in one orientation for registration can
thus be replaced by the two independent selections across orientations.
No other step of the prefix search requires further copies. The
first-lane padding and independent lane coefficients remain as in
Lemma~\ref{r:lem:scale-dictionary}.
\section{From a residual log drop to the full order}
\label{r:sec:fresh-finish}

The last heavy level need not be known to the algorithm.
A single earlier anchor class suffices if the remaining log
drop to that level is small. We give the reduction including
the cost of inaccurate candidates.

Let $S$ be the ordered anchors, all scalar-valid, obtained by
deleting $D_0\le n^{1.98+o(1)}$ records from an original uniform
sample $S_0$ of density $\rho=\Theta(2^{-w^{0.03}})$, where $\rho w=O(1)$.
Use a fixed sample size $\rho N$. We write
\[
 C_t(z)=\{v\in S:P_t(v)=P_t(z)\},\qquad c_t(z)=|C_t(z)|
\]
for valid $z$. Counts here use all of $S$ even if a candidate
procedure omits some anchors from its own dictionaries.
Use depth zero for the root and depth $L$ for equality of
the real sums. Let
\[
                M_*=2^{\lceil w^{0.095}\rceil}.
\]
Assume the scalar conditions of Theorem~\ref{r:thm:fresh-subexp}
with at most $E\le n^{1.995+o(1)}$ invalid records. The
names must give nested convex classes on the entire valid
set in the true indexed order. We call
a valid record regular if it is outside the additional
private-list exception set. We use one private list per operand
as in that theorem, with the first-disagreement guarantee
between any two regular records in the full grid.
The numerical modulus can be any $Q=2^q$ with $78w\le q\le80w$.
The packed comparisons and prefix hashes used in
Theorem~\ref{r:thm:fresh-subexp} only require a power of two of
$\Theta(w)$ bits. In particular all truncated hash widths in
those operations are $o(w)$.
We use the following two bounds
on this additional set and its intersection with $S$:
\begin{equation}\label{r:eq:fresh-small-sample}
              B\le N/w^{12},\qquad B_S\le 2\rho N/w^{12}.
\end{equation}

\paragraph{Uniformity of the private-list exceptions on the sample.}
For the construction from the full grid, these two bounds hold
with the high success probability of the private-scale theorem
with $A=12$ and, say, $F=12$, apart from an additional probability
$o(n^{-12})$. This remains true when the scales were obtained
from the sample itself. To see this, fix the input and consider
each possible sequence of scales and each possible output of
the bounded private lists. There are
$\exp(n\operatorname{poly}(w))$ such descriptions. Indeed
each of $O(n)$ scales is specified by a consecutive gap between
two indexed sums and the fixed scale factor. Each of the $2n$
lists contains at most $\operatorname{poly}(w)$ indices.
For each description form the graph on all records joining
pairs for which some scale in the private-scale band is absent
from all four operand lists. If there is a vertex cover of size
at most $N/w^{12}$, fix one by a deterministic rule.
On success of the private-scale theorem such a cover exists
for the realized description. Every first unequal numerical
depth for a valid pair lies in that band, so this cover is
an adequate additional exception set. For each fixed cover
the probability that the original sample contains more than
$2\rho N/w^{12}$ of its members is
$\exp(-\Omega(\rho N/w^{12}))$ by a hypergeometric tail bound.
The union bound proves \eqref{r:eq:fresh-small-sample}, since
$\rho=n^{-o(1)}$ and $S\subseteq S_0$.
No cover has to be computed.

We also use the event that every interval $J$ in the exact
indexed order of length at least $C_0 w/\rho$ contains at
least $\rho |J|/2$ members of $S_0$. Its failure probability
is at most $n^{-12}$ by the same tail bounds and a union bound
over order intervals, taking $C_0$ sufficiently large.
In particular, for every order interval,
\begin{equation}\label{r:eq:fresh-span}
 |J|=O\left(\frac{w+|S\cap J|+|(S_0\setminus S)\cap J|}{\rho}\right).
\end{equation}

\begin{lemma}[Residual refinement]\label{r:lem:fresh-finish}
Suppose the above hypotheses hold, including the two sample
bounds and the order-interval event. Each record $z$ is supplied
with a bounded constant number of candidate pairs $(t,v)$,
where $v\in S$ and $0\le t\le L$. Let
$\tau=\max\{a:m_a(z)\ge H\}$ on the valid set, with
$H=2^{\lceil w^{0.08}\rceil}$. A sufficient candidate for
a scalar-valid record has $v\in C_t(z)$ and either
$c_t(z)\le M_*^3$, or $t\le\tau$ and
\begin{equation}\label{r:eq:fresh-residual}
 c_\tau(z)\ge 16c_t(z)/M_*,
 \qquad \tau=L\quad\text{or}\quad c_{\tau+1}(z)\le M_* .
\end{equation}
If at most $U$ scalar-valid records have no sufficient
candidate, one can sort all the records with zero error in
expected time $O(N+Uw)$. The algorithm does not use $U$,
$\tau$, the identity of a sufficient candidate or any of the
exception sets. A bounded number of distinct scalar hierarchies
may be used, with the same anchors, valid set and private-list
guarantee. Each candidate is then interpreted in its own
hierarchy, including the definition of $\tau$.
\end{lemma}

For example, outside the exceptions of the anchor count
estimate, a matching candidate at $t\le\tau$ with
$\log_2(m_t(z)/m_\tau(z))=O(w^{0.09})$ suffices. Indeed
$c_\tau\ge0.9\rho H$ and
$c_{\tau+1}\le1.1\rho H+O(w)$ when $\tau<L$, and the
relative estimate at $t$ and $\tau$ transfers the ratio.
Any matching candidate deeper than $\tau$ has small count
in this situation.

\begin{proof}
Write $g(z)$ for the number of anchors strictly preceding $z$
in the exact indexed order. Store exact ranks for all
anchors themselves. We will obtain an estimate of $g(z)$
for every other record, with certified absolute error at most
$M_*^3$. It suffices to obtain such an estimate on all but
an expected $O(U+N/w)$ records before certification.

Run the following refinement separately for each hierarchy,
until the certification step. Given the input and $S$, the
true indexed order and $g(z)$ are fixed across all hierarchies.
First recover the
anchor interval of the given representative
at depth $t$ for every candidate. Compute adjacent anchor
agreement depths by binary search and sweep these links
together with all requests in decreasing depth. Merge before
answering at the same depth. Convexity and the minimum of
adjacent agreement depths give precisely the intervals.
As in Theorem~\ref{r:thm:fresh-subexp}, radix sorting, direct
component identifiers and relabeling the smaller component
cost $O(N+|S|\log |S|)=O(N)$ altogether. Ignore malformed
pairs. Denote the size returned by $c$. If $c\le M_*^3$,
use the number of anchors preceding $v$ as the estimate.
For a matching class the query's true rank lies between
the ranks immediately outside its anchor interval, so the
error is at most $c$.

\paragraph{Static pivot sets for larger classes.}
Number anchors from one. For $c>M_*^3$ round $c$ up to a
power of two $D$, so $D/2<c\le D$. Partition the anchor
order into blocks of length $D$, possibly truncating the
last one. Use the block containing the left endpoint of the
returned interval together with the next block when present.
These two blocks contain that whole interval. Group the
requests by $D$ and the first block number by radix sorting,
using $O(N)$ time over all scales together.
For each such pair of blocks make a single static pivot set.
Select anchors at spacing $s=D/M_*$ within the combined
blocks, choosing a uniform offset in $\{0,\ldots,s-1\}$
independently of the data so far. The same pivot set serves
all requests to this block pair at this value of $D$.
There are at most $2M_*$ pivots in it. The number of sets
at scale $D$ is $O(|S|/D)$ because $D<2|S|$ whenever
used. The total size of the sets is $O(|S|/M_*^2)$ by
geometric summation. Each sufficient large candidate
has a pivot agreeing with $z$ through $\tau$, since the
interval $C_\tau(z)$ lies in the combined blocks and has
length at least $16c/M_*>s$.

\paragraph{Searching the static sets.}
For each set order its requests arbitrarily and split them
into batches of $M_*^2$, allowing one short final batch.
Each batch uses its own copy of
the same pivots. Over all batches the sum of the copied
pivot counts is
\[
              O\bigl(|S|/M_*^2 + N/M_*\bigr).
\]
Thus a polynomial in $w$ per copied pivot is affordable.
Use the search in Theorem~\ref{r:thm:fresh-subexp} through
the step finding the first level outside the pivots. Its
required output here is a pivot $v'$ maximizing agreement
and the agreement depth $h$. We explain the changes for
these prescribed pivot sets.

All pivots are scalar-valid. For a batch of $m$ requests
and $p$ pivots, train on the uniform distribution of
\emph{requests}, taking $\lceil p(q_{\rm list}+1)w^{10}\rceil$ draws,
where $q_{\rm list}$ bounds the length of an operand list. Every request
is for a nonanchor. Treat any inconsistent computation on an
invalid training record by dropping its update or making
at most one change at an explicit vertex. Bound all searches
by their prescribed sizes, keeping the preferred symbols in
their allowed alphabets. The proof with at most one change
per occurrence still bounds the expected number of inconsistent
regular requests by $O(m/w^{10})+2b$, where $b$ counts the
nonregular requests, including those on invalid records.
Indeed a regular request visits its exact path and always
causes a change if it is inconsistent. The changes from all
other records cost at most twice their number in the training
sequence in the mistake bound.

The same packed searches work with these batch sizes. The
number $X$ of records in a local sort is
$O(mk_*+p(q_{\rm list}+1)w)$ and $\log(2+X)=O(w^{1/10})$.
The proof of Theorem~\ref{r:thm:fresh-subexp} therefore gives
time $O(m+p\operatorname{poly}(w))$ per batch in addition
to the common $O(N)$ preparations. All large gathers are
batched across the sets. The hash comparison error is at
most $w^{-10}$ per batch using fresh hashes after fixing
the pivots and training in every batch. An error may affect
the batch but cannot influence another batch's requests.
Use a fresh packed prefix call for all remaining pairs after
fixing them. Just as in that theorem, apart from inconsistencies
and hash errors, a regular request has the required
$v',h$ whenever some maximizing pivot is regular.
The total expected number of errors charged so far is
$O(N/w^{10}+B+E)$, since each record has only a constant
number of requests. Empty pivot sets, if encountered, can
give arbitrary estimates.

\paragraph{Charging nonregular pivots.}
Consider sufficient large candidates for which no pivot
maximizing agreement is regular. At least one maximizing
pivot is a neighbor of the query in the ordered pivot
set by convexity. If its anchor number is $a$, then
$|g(z)-a|\le s+1$. Indeed the true rank of a matching
query lies inside the combined blocks or immediately at
their boundary. The gaps between pivots have length $s$
in the anchor order, and the same upper bound holds at
each truncated end.

For each nonregular anchor number $a$ let $J_a$ be the
order interval of records with $|g(z)-a|\le s+1$. This
interval contains $O(s)$ anchors. At a fixed $D$ each
anchor belongs to at most two block pairs. Its probability
of being selected in one of them is at most $2/s$ irrespective
of the number of request batches. By \eqref{r:eq:fresh-span}
the expected number of affected requests at this scale is
at most
\[
 O\left(\frac{1}{s\rho}
      \sum_{a\ {\rm nonregular}}
        \big(s+w+|(S_0\setminus S)\cap J_a|\big)\right)
   = O\big((B_S+D_0)/\rho\big).
\]
Each deleted sample record belongs to at most $2s+3$ of
these intervals, and $s\ge M_*^2>w$. We used the fixed
constant bound on the number of requests of each record.
Over all $O(w)$ scales the expected cost in affected
requests is $O(w(B_S+D_0)/\rho)=O(N/w^{10})$.
This argument uses the original sets before copying them
for the packed searches.

\paragraph{Refinement against all anchors.}
For any remaining sufficient large candidate with correct
$v',h$, we have $h\ge\tau$. In particular $v'$ agrees with
$z$ through $h$. Set $u=h+1$ and use the terminal index split
at $L+1$. By \eqref{r:eq:fresh-residual}, the number of
anchors agreeing with $z$ through $u$ is at most $M_*$.
At the terminal split it is zero since $z$ is a nonanchor.
Although no pivot agrees at $u$, there may be other anchors
that do.

Recover the interval of $v'$ at $h$ by the decreasing
depth sweep, this time using all anchors. At a branching
vertex of time $u$ use the common ordered child keys for
all its children and requests. Find the last strictly
preceding child by a radix sort and scan as in
Theorem~\ref{r:thm:fresh-subexp}. Use as the estimate the
number of anchors before the start of this interval plus
the cumulative sizes of the strictly preceding children.
An equal child contributes no more than $M_*$ error.
If no branching vertex occurs at $u$ within the interval,
the whole interval takes a single child. The query takes
another child since $v'$ differs from it at $u$.
One exact comparison with $v'$ thus places the query on
the appropriate side of the entire interval. This handles
the large candidates in $O(N)$ additional time. Bad
requests still give at most one estimate each and have no
effect on the replies to good requests.

\paragraph{Certification and final sorting.}
Set $W_*=M_*^3$. Given an estimate $e\in[0,|S|]$ it takes
two exact comparisons to check
\[
                      e-W_*\le g(z)\le e+W_*.
\]
Use anchors of numbers $e-W_*$ and $e+W_*+1$ when these
numbers are in range. Test every estimate, regardless of
its source. Use any passing estimate. On a complete miss
find $g(z)$ by comparison binary search in $O(w)$ time.
The preceding estimates show that the expected number of
complete misses is at most $U+O(N/w)$, giving total
expected time $O(N+Uw)$ so far. In particular any bounded
number of independent attempts to generate candidates
can be combined by this test before any binary searches.
No independence of the refinement errors is needed.
All their expectations can be summed after fixing the
candidate data from every hierarchy.

Bucket records by $\lfloor e/(4W_*)\rfloor$, using the
certified estimate or true rank as $e$. Buckets whose
indices differ by at least two are already in their correct
relative order. Indeed the true anchor ranks of records in
the later bucket strictly exceed those in the earlier one.
For a bucket of index $j$, all its records lie in the
order interval with
\[
       (4j-1)W_*\le g(z)\le (4j+5)W_*.
\]
This span contains $O(W_*)$ anchors and these spans have
bounded overlap. By \eqref{r:eq:fresh-span}, buckets larger
than $C_1 W_*/\rho$ for a sufficiently large fixed $C_1$
contain in total only $O(D_0/\rho)$ records. More precisely
each such bucket has size bounded by a constant times the
number of deleted sample members in its span divided by
$\rho$. Sort these large buckets by comparisons at cost
$O(wD_0/\rho)=o(N)$. Sort the remaining buckets together
by Theorem~\ref{r:thm:fresh-subexp} with any one fixed hierarchy, using fresh randomness,
since $C_1W_*/\rho=2^{O(w^{0.095})}$ and \eqref{r:eq:fresh-small-sample}
suffices. Finally concatenate the sorted even buckets in
order, do the same for the odd buckets and merge the two
ordered sequences by exact comparison. This completes the
proof.
\end{proof}
\section{Expected running time and zero error}
\label{r:sec:assembly}
\begin{proof}[Proof of Theorem~\ref{r:thm:quadratic}]
We use the following parameters together. Numbers in exponents of
$w$ are absolute constants, not adjustable functions of the input.
\[
\begin{array}{c|c}
 \text{quantity} & \text{choice up to specified rounding}\\ \hline
 \text{anchor sampling rate }\rho & 2^{-w^{0.03}}\\
 \text{prototype divisor } K & 2^{w^{0.04}}\\
 \text{padding and code allowance} & \lceil w^{0.047}\rceil\\
 \text{forecast tolerance} & w^{0.05}\\
 \text{true heavy count }H & 2^{\lceil w^{0.08}\rceil}\\
 \text{branch parameter } k & \lceil w^{0.005}\rceil\\
 \text{last refinement threshold} & \lceil w^{0.09}\rceil\\
 \text{residual parameter }M_* & 2^{\lceil w^{0.095}\rceil}\\
 \text{group size exponent} & w^{0.1}
\end{array}
\]
All local polynomial costs have fixed degrees. In particular
the forecast stage may take $d=16$ in
Lemma~\ref{r:lem:boot-intervals}. Take $A_0=12$ in the
registration bounds. The exponent in the marker hash comparisons
can be increased after the fixed menu and recursion bounds are
known. The registration cap is chosen after the number of
potential reports has been bounded. It does not enlarge the
marker menus. The enumeration costs
$w^{O(k)}$ per anchor and $2^{o(w^{0.04})}$ per individual
forecast entry are respectively absorbed by $1/\rho$ and $K$.

\paragraph{Shared preparation.}
Use the ordered sample and exact projections of
Section~\ref{r:sec:resolution}. For the numerical scales run
the procedure in Section~\ref{r:sec:private-scales} with $A=12,F=12$,
sort the resulting lists and include the index time. The
procedure does not need to identify its exceptional set.
All attempts share the same scales, anchors, valid set for
analysis, and private lists. Include among the global success
events the ordered sample guarantees, the stronger transfer,
the uniform private-cover and interval bounds in
Section~\ref{r:sec:fresh-finish} and Lemma~\ref{r:lem:tries-pilot}.
All except the list procedure are either established by the
projection construction or simultaneous statements on the
original sample. The list guarantee is conditional on the scales
and uses fresh randomness. The total work is $O(N)$ in expectation.

\paragraph{One attempt.}
Generate a scalar hierarchy as in Section~\ref{r:sec:resolution}.
Use the anchor count estimates of Lemma~\ref{r:lem:tries-pilot}
and the analytic bounds of Lemmas~\ref{r:lem:tries-padded}
and~\ref{r:lem:tries-kraft}. In particular
$\varepsilon\le(3w+1)2^{1-\lceil w^{0.047}\rceil}$ in
Lemma~\ref{r:lem:boot-intervals}. The expected count charged by
\eqref{r:eq:boot-exception} is $O(N/w^{10})$, since exponential
decay in a fixed positive power of $w$ dominates any
polynomial in $w$. In particular
$KE/N$ and $(E+D_0/\rho)/N$ each have a strict power saving
in $n$. Here $E_0=E+D_0/\rho$ as in the forecast estimate.

Run three independent forecast tables per orientation. Include
the four grid proposals of Lemma~\ref{r:lem:surrogate} as candidates.
For a target satisfying the padding bound in
Lemma~\ref{r:lem:resolution}, outside the charged exceptions, either
one of these proposals gives agreement through $r_*$ or all
six forecasts cover the whole prefix through $\tau$.
In the latter case use the common cuts, registration procedure
and prefix searches of Proposition~\ref{r:prop:scale-refine}. Include
the root among possible returns. The proof uses the three copies
on just one side for the common candidate-time bound, and at
least one table from each side for the wide fingerprints.
Choose the pilot after fixing
the forecasts, and fingerprint salts after learning the lists.
The bounds apply to all potential calls for a given record.
The expected number of additional exceptions can be taken to
be $O(N/w^8)$, including accesses, missed reports and the
count estimates. All operations in this paragraph are performed
whether or not the particular guarantees hold.

In either case some candidate $(t,v)$ has $v\in C_t(z)$ and
either $t>\tau$ or
$\log(c_t(z)/c_\tau(z))=O(w^{0.09})$. For the grid case use
the $O(1)$ loss after $r_*$ from Lemma~\ref{r:lem:tries-span}
and constant-factor count estimates. For a deeper candidate
the count at $\tau+1$ is at most $1.1\rho H+O(w)$ if this
level exists. The same estimate applies in the shallower case,
and $2^{O(w^{0.09})}< M_*/16$ for all sufficiently large $w$.
The candidate is sufficient for Lemma~\ref{r:lem:fresh-finish}.

\paragraph{Combining the attempts.}
Make $200$ attempts using fresh scalar choices. For a fixed valid
target, conditional on the shared preprocessing, the probability
of failing the padding condition in every attempt is at most
$(O(w^{-0.04}))^{200}=O(w^{-8})$. In this estimate declare a
failed scalar construction a failed padding attempt as well.
No conditioning on a favorable realization of all the new
scalar choices is necessary. Sum over targets. Charge the
other exceptions of all attempts by addition, without requiring
independence between records or between stages. Hence on the
global success events, the expected number $U$ of valid records
without any sufficient candidate, weighted by the probability
of those events, is $O(N/w)$.

Keep each attempt's candidate with its own numerical hierarchy.
Apply the rank-estimation part of Lemma~\ref{r:lem:fresh-finish}
separately for each attempt, through production of its estimates.
The true anchor ranks have the same meaning across attempts since
the surviving sample is unchanged. Certify all proposed estimates
and perform the binary-search fallback only for records with no
passing estimate. Thus the bound $O(N+Uw)$ applies to the union
of candidates. The final bucket sorting may use any one successful
hierarchy on the common valid set, for example the first on the
global event of success of all scalar constructions. Use fresh
randomness after the buckets have been determined. No test of
the global event is needed.

\paragraph{Guarantee on all random choices.}
Enforce all bounds on indices, table lengths, numbers of recursive
calls and bit fields. Failed predictions on individual records
may give no candidate. The proof accounts for these in $U$.
Fallback on the entire instance is reserved for a global failure,
a timeout, or an unsuccessful final verification. In particular
the code does not abandon the entire calculation on one incorrect
probabilistic lookup. For all auxiliary events charged as global
failures, including failure of any of the scalar constructions,
the sum of the probabilities is $O(n^{-\Omega(1)})$.
Where an internal comparison fallback has already been included
in a lemma, keep its stated cost.

Cap the whole proposed computation at $Nw$ operations. Verify
that the result is a permutation by an $N$-entry array and check
its adjacent comparisons, including index ties. If a global
failure is detected, the cap is reached, or verification fails,
use ordinary comparison sorting on the entire input in $O(Nw)$
time. On the global success events the uncapped procedure
returns the correct order, and the expectation of its cost
times the indicator of these events is $O(N)$ by the bounds
above. The probability of a timeout on these events is therefore
$O(1/w)$ by Markov's inequality. Outside them even the full
capped and fallback cost contributes $o(N)$ in expectation.
The final algorithm always returns the exact answer and costs
$O(N)$ in expectation. Writing the indexed permutation takes
$\Omega(N)$ operations.
\end{proof}

\paragraph{Scope.}
This theorem uses randomness to bound the running time. Its
worst-case clock together with fallback sorting costs $O(Nw)$.
Part~II gives a separate argument for removing the remaining
factor of $w$ in the worst case. Both parts use exact real
registers and integer words together.
In particular, representing the real operations by unrestricted
bit strings at unit cost in a bit-complexity model is not a
consequence of this theorem. The large thresholds in the proof
are for an asymptotic result.
\section{Quadratic time with high probability}
\label{r:sec:amplify}
A common set of multipliers can affect all queries, and even among
correct scalar data a single resolution can be unfavorable for many
records at once. We select shared random choices using small
validation samples. The large batched computations are performed
only for the selected choices.

\begin{theorem}[Proposed tail bound]\label{r:thm:tail}
For each fixed $a>0$ there is a zero-error algorithm in the model
of Section~\ref{r:sec:main} which, on every fixed input, returns the
entire indexed order in $O_a(N)$ time except with probability
at most $n^{-a}$. It takes $O_a(N)$ expected time and
$O_a(Nw)$ worst-case time.
\end{theorem}

\subsection{Selecting shared random choices at low cost}
Here an independent trial is conditional on the input and the data
fixed before this selection step. It may use the original sample
and dense numerical tables already built.

\begin{lemma}[Selecting a trial]\label{r:lem:pilot-conversion}
Consider blocks indexed by $i$, with positive integer weights
$m_i\le n^{o(1)}$ of total $M=\sum_i m_i=O(N)$.
A trial draws global data $G$ and then uses separate local
random choices $\xi_i$ independent across blocks given $G$.
Let $X_i=X_i(G,\xi_i)$ be nonnegative integer charges with
\[
 X_i\le W m_i,\qquad W=\operatorname{poly}(w),
 \qquad {\bf E}\sum_i X_i=O(N).
\]
One can also use no local randomness. Suppose the following
operations are available.
\begin{enumerate}
\item Generate the global data needed for simulation in
$O(N/w^4)$ operations per trial.
\item For any specified block, draw fresh local choices and
evaluate its charge in $n^{o(1)}$ operations.
\end{enumerate}
Then $O(N)$ preparation suffices to select a trial so that,
on using fresh local choices in the actual execution,
$\sum_i X_i=O(N)$ except with probability $O(n^{-4})$.
This includes generation and simulation but excludes executing
the selected trial. One may add a separate $O(n^{-5})$ probability
of exceeding generation or simulation caps across all trials,
by coupling to the original draws until an abort.
\end{lemma}
\begin{proof}
Take $M'$ to be the smallest power of two at least
$\max(M,N)$, so $N\le M'=O(N)$. Add a dummy outcome for
the extra weight and use zero score there. Prefix sums and
binary search generate independently sampled blocks with
probabilities $m_i/M'$, using $O(w)$ random bits and operations.
For an ordinary sample use the score $\lceil X_i/m_i\rceil$.
The mean $f(G)$ of the rounded score is at most $W+1$, and
$\mathbf E_G f(G)=O(1)$ by hypothesis.
Generate $\lceil12w\rceil$ independent trials.
For each take $\lceil (W+1)^2 w^2\rceil$ independent samples,
with replacement and fresh local choices on each draw, even
when a block is drawn repeatedly.
Hoeffding's inequality bounds the probability of error above one
in an empirical mean by $2\exp(-2w^2)$. By Markov's inequality,
with probability at least $1/2$ a given $f(G)$ is at most
twice its unconditional mean. Except with probability
$2^{-\lceil12w\rceil}$ at least one trial has this property.
On simultaneous estimation success the trial of least empirical
mean has $f(G)=O(1)$. No hidden constant is needed in the
selection rule. The total cost for generating trials and
simulating polynomially many blocks in $w$ is $O(N)$.

Draw independent actual local choices after selection.
The conditional expected sum is at most $M'f(G)=O(N)$.
The sum of squared ranges is at most
$W^2M\max_i m_i\le Nn^{o(1)}$. Hoeffding bounds the probability
of exceeding that mean by $N$ by $\exp(-n^{2-o(1)})$.
This also permits deterministic local scores.
\end{proof}
\subsection{Selecting a family of forecasts by testing anchor counts}
\label{r:sec:highprob-forecast}

We apply Lemma~\ref{r:lem:pilot-conversion} to the cost of missing
all useful initial candidates. One global trial consists of an
ensemble of $200$ scalar attempts and their candidate procedures,
through the grid and dictionary lookups. It stops before the
rank-estimation part of Lemma~\ref{r:lem:fresh-finish}. The anchor
sample and its explicit deletions are the same in all trials.

\paragraph{An observable test.}
In one attempt let $M=M_*$ be the parameter of
Lemma~\ref{r:lem:fresh-finish}. For a valid record $z$ put
$r'=\max\{a:0\le a\le L,\ c_a(z)>M\}$, leaving $r'$ undefined
if the set is empty. We call a proposed pair $(t,v)$ adequate if
\begin{equation}\label{r:eq:adequate}
 \begin{gathered}
    0\le t\le L,\qquad v\in S,\qquad P_t(v)=P_t(z),\\
    c_t(z)\le M^3\quad\text{or}\quad
    \bigl(r'\text{ exists},\quad t\le r',\quad
                        M c_{r'}(z)\ge16c_t(z)\bigr).
 \end{gathered}
\end{equation}
The counts refer to the attempt's own scalar hierarchy and the
entire surviving anchor sample. Every sufficient candidate in
Lemma~\ref{r:lem:fresh-finish} is adequate. Indeed if $c_t>M^3$,
\eqref{r:eq:fresh-residual} gives $c_\tau\ge16c_t/M> M$ and either $\tau=L$
or $c_{\tau+1}\le M$, so $r'=\tau$.

Conversely, the proof of Lemma~\ref{r:lem:fresh-finish} applies to
adequate candidates with $r'$ in place of $\tau$. For a large
candidate, the matching interval at $r'$ has length at least
$16c_t/M$, so the same spacing guarantees a matching pivot. At
one level past the maximum pivot agreement, the anchor count
is then at most $M$, by the definition of $r'$ or by the terminal
index split for nonanchors. These are the only uses of the last
heavy level in that refinement. Small candidates already qualify.
All of this remains valid when the attempts use different scalar
names, since the refinement of a candidate uses its own attempt.

On a test record, evaluate \eqref{r:eq:adequate} by binary searches
as in Lemma~\ref{r:lem:tries-pilot}. Count anchors at a specified
depth by finding the neighboring anchors in the exact order and
the endpoints of a matching interval. Binary search on depth for
$r'$ using the monotonicity of the counts. The total work per
test is $\operatorname{poly}(w)$. On invalid records use the same
bounded searches with deterministic conventions for inconsistent
answers. For the size $c_t$ of a proposed candidate, first
check the ranges, anchor membership and equality in
\eqref{r:eq:adequate}, rejecting a failed check. Then use the size
of the anchor interval of $v$ at $t$. This equals $c_t(z)$ for
a valid query and agrees with the downstream choice of small
or large request even for an invalid query. This defines a test
on every record, without finding $V$.

\paragraph{Sharing the large scalar table.}
Choose the multipliers $\lambda_t$ only once after the projection
construction and before the independent trials. Construct the
unshifted coordinate tables $A_t$ once in $O(N)$ work. In the
nonlocal estimate of Section~\ref{r:sec:resolution}, exclude circular
phase distances at most $200/2^{78w}$, for all relevant pairs and
depths. The estimate is uniform over all resolutions since the
unshifted phase difference uses only the multipliers, and the
shifts cancel. The union bound costs
$O(n^5 2^{-28w})=O(n^{-23})$ in probability.
Condition on this shared success and the earlier full-grid
guarantees. In each attempt choose a fresh resolution $q$ and
fresh scalar shifts as in Section~\ref{r:sec:resolution}. Apply
a shift at the time of each scalar access. The remaining boundary
margin failure has probability $O(n^{-7})$ per attempt, even
conditional on the shared data. The proof of
Lemma~\ref{r:lem:resolution} uses only this margin, the local
estimates, the nonlocal exclusion and the independent choices of
$q$ and the shifts. Thus its $O(w^{-0.04})$ bound per fixed target
holds under the same conditioning. In particular the probability
of failing that target's padding requirement on all $200$
attempts is $O(w^{-8})$, counting a boundary failure against
the corresponding attempt as well.

\paragraph{A sparse registration pilot.}
To avoid an $N$-record scan in each trial, replace the Bernoulli
pilot of Lemma~\ref{r:lem:scale-learn} by a fresh uniform subset
of exactly $s=\lceil N2^{-\lceil w^{0.02}\rceil}\rceil$ records,
using $s/N$ in its thresholds. For clarity, the weighted report
counts have precisely their original Bernoulli law conditional on
pilot size $s$, when the Bernoulli rate is $s/N$. Conditioning
costs at most a factor $N+1$ in the tail probability because
$s$ is a binomial mode. The original tail at each required
threshold is exponentially small in
$(s/N)\epsilon H/q_{\rm rep}$, with $\epsilon$ an inverse
polynomial in $w$ and $q_{\rm rep}$ the polynomial report bound.
This exponent exceeds any fixed power of $w$. The same
simultaneous guarantee follows, with no size overflow possible.

Generate this subset in a balanced search tree, initially empty.
For $j=N-s+1,\ldots,N$ draw an integer uniformly in $[j]$.
If already present, insert $j$ instead. Inductively the current
set of size $a$ after step $j$ is uniform among $a$-subsets of
$[j]$. Each possible result arises from $a$ equally probable
pairs of a predecessor subset and a drawn integer. This costs
$s\operatorname{poly}(w)$ operations and bits with the rejection
cap below.

\paragraph{Preparation cost and simulation.}
Make all candidate-generation choices in the order used in the
expectation proof, with fresh randomness in every trial. In
particular the reports are defined before drawing their pilot
and the wide fingerprints are chosen after registration.
Store the resulting global data before processing any full-grid
query batch. The following bounds are for one trial, absorbing
the constant number of attempts. We write $k=\lceil w^{0.005}\rceil$
and $K=2^{\lceil w^{0.04}\rceil}$.
\begin{itemize}
\item The resolution and shifts take $n\operatorname{poly}(w)$
work. The grid candidates and forecast tables use
$O((n+N/K)\operatorname{poly}(w))$ preparation by
Lemmas~\ref{r:lem:surrogate} and~\ref{r:lem:boot-intervals}. For the
grid procedure the preparation stores the anchor neighbors,
agreement lengths for the surrogates, and the short list of
possible differing times for each column or row pair. It need
not materialize grid answers for all targets.
\item The marker and wide-fingerprint tables of
Lemmas~\ref{r:lem:common-gather} and~\ref{r:lem:common-hash} can be
prepared in $(N/K)2^{o(w^{0.04})}$ operations, besides the
shared small lookup tables. Indeed the block size
$2^{\lfloor w^{0.04}\rfloor}$ is within a factor two of $K$,
and the grouping in each block inspects only levels in its menus.
The remaining universal tables cost $2^{w/8+o(w)}$ or
$2^{o(w)}$ as in those proofs. Sort the occurrences in a
block by comparisons and retain the compact per-menu arrays
and directly indexed descriptor tables of those constructions.
This avoids any dense initialization over all levels per block.
Polynomial factors in $w$ in preparation are harmless.
\item The registration pilot, expanded registrations, direct
singleton lookup and prefix dictionaries cost
$O(s\operatorname{poly}(w)+\rho N w^{O(k)})$. This includes
sorting and storing the dictionary keys separately by length,
with a fixed representative for each identical key. Use the
same representative, for instance the one from the least
group in the original deterministic ordering, in all searches.
\end{itemize}
Every displayed preparation cost is $o(N/w^a)$ for any fixed
$a>0$. In all discrete uniform draws allow $100w$ attempts
using the minimum sufficient number of bits and rejecting unused
codes. Each draw succeeds per attempt with probability at least
$1/2$. Even allowing $n^3$ draws per trial, the probability
of a rejection overflow is $O(n^{-90})$. The cost estimates
include this polynomial overhead. Impose the stated local size
bounds and the $N/w^4$ trial preparation cap. They are respected
on the good events for all sufficiently large inputs. A global
preparation overflow can be assigned a failed test on every
record. Use bounded deterministic defaults for malformed local
states, charging individual failures only to the affected queries.

The effect of the batch procedures on one record can now be
simulated without the other queries. Run the actual marker and
fingerprint probes, including their chosen coefficients and
tie conventions. In Lemma~\ref{r:lem:scale-dictionary}, test each
of the $O(k)$ possible prefix lengths by binary search for its
exact encoded key in the stored dictionary of that length.
The longest hit gives exactly the answer of the batch sweep.
Direct singleton probes are ordinary binary searches. Neither
search needs to know other queries. Use the same deterministic
bounds checks and conventions as in the batched execution, so
even an erroneous hash result is simulated as it will be used.
The number of recursive calls is bounded by an absolute constant.
The total simulation and testing cost per record is therefore
$\operatorname{poly}(w)$. Only test records need the individual
searches. In the selected ensemble the full query batches still
take $O(N)$ time.

\paragraph{The selection guarantee.}
Use one unit-weight block for each grid record. Its local cost
is $w$ if none of the ensemble's candidates passes
\eqref{r:eq:adequate}, and zero otherwise. There are no local
random choices. For scalar-valid records, the padding estimate
above, \eqref{r:eq:boot-exception} and Proposition~\ref{r:prop:scale-refine}
give an expected $O(N/w^8)$ records lacking a sufficient
candidate, with the choices $d=16$ and $A_0=12$ of
Section~\ref{r:sec:assembly}. This follows by adding the errors
other than padding over all attempts. The test of equality with
the anchor name is already part of sufficiency. Any invalid records contribute at most $wE=o(N)$
to the sum. A whole-trial failure of probability $O(n^{-7})$
can contribute at most $Nw$ on its occurrence. Thus the expected
sum of local costs is $O(N)$ conditional on the shared success.

Lemma~\ref{r:lem:pilot-conversion} now gives, with failure probability
$O(n^{-4})$, a selected ensemble with at most $O(N/w)$ records
missing all adequate candidates. For the selected ensemble to be
used in rank refinement we also require scalar success. A union
bound over all $O(w)$ trials and all their scalar attempts costs
only $O(wn^{-7})$. This avoids any assumption of independence
between the selected hierarchy and the validation tests. All
rank-refinement randomness is drawn after selection.
\subsection{Pilot selection for group sorting and residual refinement}
\label{r:sec:fresh-hp}

Here we apply Lemma~\ref{r:lem:pilot-conversion} twice, with
different blocks. First we fix the input to the appropriate
conditional sorting or refinement statement. In particular
the scalar tables, listed records and private lists are fixed,
and the stated promises on them hold. None of the simulations
below uses the identity of an exceptional record.

\paragraph{Shared choices and local computations.}
All hash functions in one group-sorting or static-search stage
can be specified by $O(w)$ random bits. For numerical names use
one odd multiplier modulo $Q$ at \emph{all} times, with additive
salt zero, and take the specified number of high bits. The exact
operand-owned version of Lemma~\ref{r:lem:fresh-carries} permits
these choices. For each other type of field, such as a terminal
index pair, a time, or the two endpoints of an interval, encode it
injectively in a fixed $O(w)$-bit integer and use another such
multiplier. Fields shorter than the requested width can be kept
exactly. The collision estimates only compare fixed distinct
integers and use union bounds. No independence across times was
used. Each fresh call of Lemma~\ref{r:lem:packed-lcp} uses its own
single odd multiplier. In the halving algorithm the hashes and
prefix multiplier for all its adaptive batches are shared as
specified in Lemma~\ref{r:lem:fresh-tiny}.

Include independent choices for all the stages requiring fresh
hashes in the global trial seed, including possible later
stages before knowing which groups reach them. Their number is
bounded by a constant for fixed input exponents. The cost of
generating this seed is $O(w)$. The dense source tables and
packing tables are only built for the selected seed. In a
simulation, answer a gather by reading its entries individually.
Compute the hash and prefix tests from their defining formulas.
In particular, a simulated short comparison must return the
answer produced by its hash, even if the exact comparison
would give a different result.

Within each local procedure use fixed deterministic tie rules,
including on hash collisions, and clip every malformed request
within its block. A simulated sort can use comparison sorting
with the same tie rules. For example, coalesce repeated hash keys
by keeping the first local source in a fixed order. In a prefix
test use the prescribed clipped search rule even for a predicate
that is not monotone. The exact gathering procedures, scans and
radix sorts on the combined requests return the same local
replies as separate simulations. The physical layout, including
the use of the high-multiplicity case in a gather, never decides
a logical reply. Fix the order of draws within each original
block in both simulation and execution. At each stage visit its
descendant groups in order of their disjoint output ranges and
restore replies by local request number before the next draw.
Interleaving other blocks leaves this order unchanged.

Use independent private randomness for different blocks. In
both applications below, cap a bounded-integer rejection sampler
or a subset-table sampler after $w^2$ attempts, each of acceptance
probability at least $1/2$. On exhaustion use a comparison fallback
for the original prescribed group, or discard that static search
batch's estimates. The uncapped and capped algorithms can be
coupled until such an exhaustion. There are only polynomially
many calls in $n$ and the probability of any exhaustion is at
most $n^{O(1)}2^{-w^2}$. Even charging the indicated worst-case
polynomial bounds on this event does not change any expected
linear cost estimate.

\begin{lemma}[Prescribed groups with a selected seed]\label{r:lem:fresh-hp-group}
Under either Theorem~\ref{r:thm:groups} or
Theorem~\ref{r:thm:fresh-subexp}, the corresponding group sorts
can be performed in total time $O(N)$ with probability
$1-O(n^{-4})$. Every completed order is exact.
\end{lemma}
\begin{proof}
Use an original prescribed group as a block. Its weight $m_s$
is the number of records in that group. These weights sum
to at most $N$ and are at most $2^{O(w^{1/10})}=n^{o(1)}$.
Keep all the descendant groups produced by sampling and
partitioning in the block of their original group. For the
last small-group step use Lemma~\ref{r:lem:fresh-tiny}.
The random pivot, training and local subset choices throughout
these operations are private to the block.

For precision, charge the following observable costs to each
block. Count its records, local random bits, and number of
records sent to the batched operations, counting one packed
probe vector as one request and counting repeated walks.
Count the comparisons and elementary work of local sorting,
verification and correction, including searches for failed
placements and all comparison fallbacks. A comparison sort
of $u$ objects can be charged $O(u\log(2u))$, with $O(u^2)$
also allowed for a tiny gap in the halving algorithm.
Count the local scalar preparations, including the pivot
structures, training work and dictionary entries in the
larger-group step. One can charge the explicit upper bounds
in their proofs, with the actual sizes and actual number of
failures, instead of counting individual machine instructions.
For the packed local sorts in Theorem~\ref{r:thm:fresh-subexp}
use their deterministic $O(m_s)$ charge per batch of search
steps, of which there are only a constant number.
In particular there is no charge for an unknown bad-pair
indicator in the observable costs.

The actual total time is bounded by $O(N)$ plus a constant
times the sum of these charges. To see this for the batched
parts, the only rounds with more than a constant total number
of batch invocations are the tiny-group rounds. There are
$O(w^{1/100})$ of them. Corollary~\ref{r:cor:fresh-sparse} and
the batch accounting of Lemma~\ref{r:lem:fresh-tiny} give
$O(N+Z)$ time for all the sparse work, where $Z$ is the
actual total number of requests. The remaining dense stages
each have the $O(N)$ common initialization bound. All bounds
allow the indicated direct fallbacks and local caps.

The proofs of the two conditional sorting theorems give
expected total charges $O(N)$ before selecting a global seed.
Indeed their estimates bound the actual numbers of corrections,
walks and gap-sorting costs as well as the scalar preparations.
The required fresh randomness holds at this point since an
unused stage of a uniformly drawn trial seed is independent of
the earlier stages and the private choices.
Even on arbitrary hash answers, the charges on one block
are at most $m_s\operatorname{poly}(w)$. The larger-group step
has at most $m_s$ pivots and polynomial work in $w$ per pivot
and per request. Subsequent groups have polynomial size in $w$,
are disjoint within a step, and their capped work per record
is polynomial in $w$, including rejected draws.

Store a direct array of input groups with their record ranges.
A sampled block can be simulated in
$\operatorname{poly}(m_s,w)=n^{o(1)}$ operations. Generate
its private choices, form its local trees, and unpack its
searches. For example, obtain dictionary results by scans,
including the prescribed rule for collisions. Compute table
functions by direct simulation on the local state. The charged
costs are those of the packed algorithm. Uniform sampling of
a record among the input groups, using their cumulative sizes,
samples blocks with probabilities proportional to their weights.
There is no need to prepare the full packed algorithm in order
to compute a sample charge. Lemma~\ref{r:lem:pilot-conversion}
now applies, proving the assertion. The final verification
of every original group and its fallback are retained.
\end{proof}

\begin{lemma}[Residual refinement with a selected seed]
\label{r:lem:fresh-hp-finish}
Use the hypotheses of Lemma~\ref{r:lem:fresh-finish}, counting
in $U$ the scalar-valid records without an \emph{adequate}
candidate in the sense of \eqref{r:eq:adequate}. If $U=O(N/w)$,
the refinement and sorting can be implemented in time $O(N)$
with probability $1-O(n^{-4})$, including the final group
sorts. The same statement holds with a bounded number of
hierarchies and candidate lists fixed as in that lemma.
\end{lemma}
\begin{proof}
Keep the same ranks $g(z)$, large-class threshold $M_*^3$
and certified tolerance $W_*=M_*^3$. Use the same division
into block pairs of anchor ranks, but \emph{first} divide the
requests for each pair in fixed order into batches of
$M_*^2$ requests, allowing one short final batch per pair.
A nonempty batch is now one block of
Lemma~\ref{r:lem:pilot-conversion}, of weight $m_s$ equal to
its number of requests. After fixing the batches, use a
separate independent uniform offset for each batch, and
independent training in that batch. All these choices are
private. The expected-error argument below will charge one
request at a time. No common offset across batches is required.

The number of batches is
$O(|S|/M_*^3+N/M_*^2)$, and the sum of their pivot counts
is $O(|S|/M_*^2+N/M_*)$, even with arbitrary offsets.
The time of pivot preparation and training, including the
rejection caps, is bounded by a polynomial in $w$ times
this last quantity plus $O(N)$. Thus these costs can be
covered deterministically outside the block charges. The
packed searches use a bounded number of batches of probes
across all blocks together. Their local sorting time on a
block of $m_s$ requests and $p_s$ pivots is
$O(m_s+p_s\operatorname{poly}(w))$ as in
Lemma~\ref{r:lem:fresh-finish}. Interval retrieval, child
ranking and certification together also have $O(N)$
deterministic cost. The cost still to be controlled is
the $O(w)$ time per record for which \emph{all} proposed
rank certificates fail.

\paragraph{Assigning charges before any private choices.}
For simulation only, order each nonanchor's candidates
deterministically and choose its first adequate candidate
according to \eqref{r:eq:adequate}. This takes $\operatorname{poly}(w)$
operations by the searches in Section~\ref{r:sec:highprob-forecast},
with bounded deterministic behavior on invalid records.
The choice uses no outcome of a static search. A small
adequate candidate on a valid record always gives a certificate.
For an adequate large one the proof of the rank estimate uses
$r'$ in place of $\tau$ as shown in that section.

If the selected candidate is large, assign its request
to its own batch for charging. Charge that batch $w$
if the estimate for this selected request fails certification
or is absent. Do not charge any other request for this
record. The score of a batch is at most $wm_s$ and depends
only on its private choices and the shared seed. Even though
other attempts can also yield valid certificates, the
number of full binary searches is at most
\[
               U+E+\frac1w\sum_s \text{score}_s.
\]
Indeed a valid record with an adequate candidate has a
selected candidate, and failure of all its certificates
forces failure of the selected one. The real execution can
simply test all the estimates. Only the pilot simulations
need to compute this selection.

\paragraph{Expectation of the charge.}
The same training and hash estimates as in
Lemma~\ref{r:lem:fresh-finish} apply before selecting the
shared seed, with at most $O(N/w^{10}+B+E)$ expected
affected requests apart from charges to nonregular pivots.
For the latter, fix one scale $D$ and denote its spacing
by $s_0=D/M_*$. For a given selected request and a given
nonregular anchor in its block pair, that anchor is chosen
in this request's batch with probability $1/s_0$.
The choice of which request is charged has already been
made independently of the offset. A maximizing nonregular
neighbor of a valid matching query still has anchor number
$a$ with $|g(z)-a|\le s_0+1$. Thus summing first over
requests and then over possible nonregular anchor numbers
bounds their expected number of affected records by
\[
 \frac1{s_0}\sum_{a\ {\rm nonregular}}
       |\{z:|g(z)-a|\le s_0+1\}|
       =O\big((B_S+D_0)/\rho\big)
\]
at this scale, by \eqref{r:eq:fresh-span} and the same
bounded-overlap calculation. There is no union over the
number of copies of a block pair. Over the $O(w)$ scales,
these charges and the earlier ones give
$\mathbf E\sum_s\text{score}_s=O(N)$, including the factor
$w$ in every nonzero charge.

\paragraph{Simulating the charge.}
All batches are fixed by interval retrieval and grouping the
requests before selecting a seed. Store direct references to
each record's bounded list of candidates and to the requests
in each batch. In a simulated batch, identify the selected
requests by the tests above. Simulate the static searches
with unpacked hashes as in the first application. In both
execution and simulation discard replies outside the batch's
pivot set or the depth range $0\le h\le L$. For any remaining
reply $(v',h)$ the simulator finds the interval of $v'$ at $h$
by binary searches in the anchor order. Test the two end
anchors for branching at $h+1$, using the terminal index split
when $h=L$. With a single child use the same exact comparison
with $v'$ as in Lemma~\ref{r:lem:fresh-finish}. A false reply
need not imply a different child for the query. At a branch,
both procedures use the first anchor of the interval as the
common reference. The strictly preceding children occupy a
prefix found by binary search on the ordered anchor keys,
even for an arbitrary query key. Apply the actual
two-comparison certification. This computes the score in
$\operatorname{poly}(M_*,w)=n^{o(1)}$ time without simulating
the other batches incident to a record.

The weights sum to $O(N)$ and are at most $M_*^2=n^{o(1)}$.
Lemma~\ref{r:lem:pilot-conversion} gives the desired time bound
through certification and binary searches. Sort the resulting
buckets as in Lemma~\ref{r:lem:fresh-finish}, applying
Lemma~\ref{r:lem:fresh-hp-group} with a new pilot after fixing
the buckets. A union bound proves the claimed probability.
\end{proof}

\subsection{Overall bound}
\begin{proof}[Proof of Theorem~\ref{r:thm:tail}]
As in Section~\ref{r:sec:assembly}, build the ordered anchor sample,
the numerical projections, and the private lists. Use one set
of multipliers and no shifts until the trials of
Section~\ref{r:sec:highprob-forecast}. This common work takes $O(N)$
time except on an event of probability $O(n^{-7})$.
Indeed the order sample has size $O(\rho N)$ and its integer
sampling can be capped at $w^2$ attempts per draw. All the
forward-edge choices for cells of power-of-two length use a
fixed number of bits. Every fixed polynomial in $w$ multiplying
$\rho N$ is absorbed by $N$, and the private-scale procedure
has its explicit time cap. The projection computations are
deterministic given the sample and graph. Include the shared
transfer, interval and private-list guarantees and nonlocal
exclusion in the shared success event. For an empty scale
sequence use the majority procedure of
Section~\ref{r:sec:resolution}, limiting the number of exceptions
sorted directly to $\lceil n^{1.995}\rceil$ and using the
full fallback if this limit is exceeded.

Conditional on this success, Section~\ref{r:sec:highprob-forecast}
gives a selected collection with only $O(N/w)$ valid records
lacking an adequate candidate, and with successful scalar
data on all its attempts, except with probability $O(n^{-4})$.
It takes $O(N)$ time including its single full-grid execution.
A preparation cut off and assigned failure on all records
cannot be selected on this event since $w\to\infty$.
Given the resulting candidate lists use
Lemma~\ref{r:lem:fresh-hp-finish}, including its conditional
application of Lemma~\ref{r:lem:fresh-hp-group}. Use independent
validation samples and fresh private random choices in each
application. In each phase use its failure estimate conditional
on the previously fixed good data, then average over those data.
The probabilities of first failure sum to
$O(n^{-7})+O(wn^{-7})+O(n^{-4})=O(n^{-4})$, including the
scalar failures in all trials and the bounded number of selections.
On the remaining outcomes the total time is $O(N)$.

As before, cap the computation at $Nw$, verify the whole
permutation and every adjacent comparison, and sort directly
on failure. Each copy thus always returns the exact order
in $O(Nw)$ time. A sufficiently large constant $c$ exists
such that the probability of exceeding $cN$ time in one copy
is at most $n^{-3}$ for large $n$. Run $\lceil a\rceil+1$
independent copies, alternating one step from each and returning
the first verified output. If any copy finishes within $cN$
steps this schedule costs $O_a(N)$. The probability that all
exceed the bound is at most $n^{-3(\lceil a\rceil+1)}$, which
also gives the expectation claim using the worst-case cap.
The implementation does not require $c$ as an input.
\end{proof}

\section{Reducing the number of fresh random bits}
\label{r:sec:bits}
The preceding proof charges for every random bit, which already
bounds their expected number by $O(N)$. We can reduce the
number of bits that must be generated independently. All accesses
to previously generated bits continue to be charged.

\begin{theorem}[Fresh randomness]\label{r:thm:bits}
For each fixed $a>0$, Theorem~\ref{r:thm:tail} holds with at
most $n\operatorname{poly}(\log n)$ independent random bits
on every run. The constants can depend on $a$.
\end{theorem}

We use a deterministic comparison graph, draw the sparse samples
with limited independence, and reuse random bits for small
groups. In the sample-to-grid transfer we replace the union
over subsets of a vertex cover by an argument using the true order.

\subsection{Generating many evaluations of one polynomial}
\label{r:sec:bits-generator}
\begin{lemma}\label{r:lem:bits-generator}
For $1\le k\le m\le 2^{2w}$ we can generate $m$
$k$-wise independent uniform strings of $2w$ bits each using
$2wk$ independent random bits, in $O(mw^3)$ operations after
one common deterministic initialization of
$2^w\operatorname{poly}(w)$ operations.
\end{lemma}
\begin{proof}
Use $F=\mathbb F_{2^w}$ represented by binary polynomials
modulo a common monic irreducible polynomial of degree $w$.
To find one, try all $2^w$ monic polynomials $f$ of that
degree, testing
\[
 \gcd(f,X^{2^j}-X)=1\qquad(1\le j\le\lfloor w/2\rfloor).
\]
This criterion follows from the standard finite field theorem
that $X^{2^j}-X$ is the product of the monic irreducibles of
degrees dividing $j$, and that irreducibles exist in each
positive degree. Repeated squaring modulo $f$ and Euclidean
division suffice. In $F$ choose $c$ of absolute trace one.
Indeed the polynomial $x+x^2+\cdots+x^{2^{w-1}}$ has degree
below $|F|$, is nonzero and has values fixed by squaring.
An exhaustive search for $c$ also fits the initialization time.
Since $x^2+x$ has trace zero, $Z^2+Z+c$ has no root in $F$.
Adjoin a root to obtain the field $E$ of $2^{2w}$ elements.
Multiplication in $F$ takes $O(w)$ operations by shifting
and reducing once per bit. Arithmetic for addition and
multiplication in $E$ therefore takes $O(w)$ operations too.

Take a polynomial $f_*$ of degree below $k$ with $k$ independent
uniform coefficients in $E$. At any $s\le k$ distinct points
its values are independent and uniform by interpolation.
Use $t=\lceil\log m\rceil$ and a binary basis $e_1,\ldots,e_{2w}$
of $E$. Evaluate at the $2^t$ points in the span $U_t$ of the
first $t$ basis elements and retain the first $m$ in a fixed order.

For the span $U_h$ of the first $h$ elements, write
$L_h(X)=\prod_{u\in U_h}(X-u)$. By induction these are
additive polynomials supported on powers of two:
\[
 L_0(X)=X,\qquad
 L_{h+1}(X)=L_h(X)^2+L_h(e_{h+1})L_h(X).
\]
Indeed $U_{h+1}$ is the union of $U_h$ and its translate by
$e_{h+1}$. The recurrence follows by additivity and preserves
it in characteristic two. For $v+U_h$ the vanishing polynomial
is $L_h(X)-L_h(v)$, monic of degree $2^h$ with at most $h+2$ terms.

Start with $f_*$ at the root $U_t$. At each node $v+U_h$
keep the remainder of $f_*$ modulo its vanishing polynomial.
Compute the two child remainders by ordinary monic long division
of this remainder. Both divisors have only $O(h+1)$ terms,
so the cost is $O(2^h(h+1))$ field operations per node.
This includes evaluating their constants by repeated squaring.
A leaf remainder is the required value. Precomputing the $L_h$
and visiting the tree therefore takes $O(m(1+t)^2)$ field
operations in all, proving the time and bit bounds.
\end{proof}

\subsection{Keeping the anchors by using the true order}
\label{r:sec:bridge}
For this section only, tighten the upper bound in
\eqref{r:eq:fresh-cover} for sampled pairs to $2^{-18w-1}T_h$.
The proof gives it since the largest intervening gap $e$ now
satisfies $g\le |S_0| e$ and the original sample $S_0$ has
size at most $N/2$. Define a violating pair for a description
by failure of \eqref{r:eq:fresh-local} at any scale or failure
of this tighter cover for a positive gap. The number of
descriptions stays the same.

\begin{lemma}[Bridging through shared anchors]\label{r:lem:anchor-bridge}
Suppose $S=S_0\setminus D^+$ with $D_0=|D^+|\le n^{1.98+o(1)}$,
the interval bound \eqref{r:eq:fresh-span} holds, and no pair in
$S$ violates the tightened conditions. Suppose the violation
graph on the grid has a cover $B$ of size at most
$2\lceil n^{1.99}\rceil$.
There is a set $V$ containing all of $S$, missing at most
$n^{1.995}$ grid records, for which every pair
satisfies \eqref{r:eq:fresh-local} at all scales and the original
\eqref{r:eq:fresh-cover} on positive gaps.
\end{lemma}
\begin{proof}
Use the full true order with index ties. Write $A=S\setminus B$.
Consider the open gaps between consecutive members of $A$,
including the two outer gaps. If $A$ is empty use the whole
order as one gap. Mark a gap if it contains a member of $S\cap B$.
There are at most $|B|$ marked gaps, and together they contain
at most $|B|$ members of $S$. Their total length by
\eqref{r:eq:fresh-span} is
\[
                   O\big((w|B|+D_0)/\rho\big).
\]
Take all of $S$, together with every record outside $B$ and
outside the marked gaps, as $V$. Its number of omissions is
at most $|B|$ plus this length, hence at most
$n^{1.995}$ for large $n$.

Pairs in $S$ and pairs outside $B$ individually satisfy the
tighter conditions. The remaining case is a pair $u\in S\cap B$,
$v\in V\setminus S$. There is a member $a$ of $A$ between
$u$ and $v$, since $u$ lies in a marked gap and $v$ does not.
The pairs $u,a$ and $a,v$ satisfy the tighter conditions. Their
gaps $g_1,g_2$ obey $g=g_1+g_2$ even in the presence of ties.
Thus at every $T_h\ge Kg$ both projected signed differences
are correct, and their sum is the desired difference. For
$g>0$ a covering scale for $\max(g_1,g_2)$ gives
\[
  2^{-50w}T_h\le\max(g_1,g_2)\le g
       \le 2\max(g_1,g_2)\le 2^{-18w}T_h .
\]
All sets in this argument are for analysis only and are fixed
before selecting the scalar multipliers.
\end{proof}
\subsection{Deterministic ordered comparison graph}
\label{r:sec:bits-graph}

\begin{lemma}\label{r:lem:bits-graph}
The graph in Lemma~\ref{r:lem:fresh-reliable} can be replaced
by a deterministic graph with $O(kw)$ edges, constructible
in $O(kw)$ word operations. Its guarantee holds for every
deletion set simultaneously, with the same $D^+$ and the same
linear-time algorithm for listing it.
\end{lemma}

\begin{proof}
Retain the short edges, cell partitions and pairs of cells of
Lemma~\ref{r:lem:fresh-reliable}. For a pair of cells of length
$s$, let $q$ be the least power of four at least $s$. Thus
$q=s$ or $q=2s$. Put $u=\sqrt q$ and label the points of
$(\mathbb Z/u\mathbb Z)^2$ in lexicographic order. Map consecutive
blocks of $q/s$ points to successive positions in each cell.
If $q=1$ add the unique edge directly.

For $q>1$ use the eight permutations consisting of the four maps
\[
 (x,y)\longmapsto (x+2y+e,y),\qquad
 (x,y)\longmapsto (x,y+2x+e),\qquad e\in\{0,1\},
\]
and their inverses, with all coordinates taken modulo $u$.
Their average transition matrix $P$ is symmetric. On the
orthogonal complement of the constants its largest eigenvalue is
at most $5\sqrt{2}/8$. This is the Margulis--Gabber--Galil
construction in Hoory, Linial and Wigderson~\cite{hlw},
Construction~8.1 and Theorem~8.2, p.~503, after dividing the
adjacency matrix by eight.

To use only this one-sided bound, put $P_*=(I+P)/2$.
All eigenvalues of $P$ are in $[-1,1]$, so $P_*$ is positive
semidefinite and its norm on the orthogonal complement of the
constants is at most $(1+5\sqrt{2}/8)/2<19/20$.
From each point enumerate all walks of length $64$ using the
eight permutations and eight copies of the identity. Join the
position of the starting point in the earlier cell to that of
the ending point in the later cell. For subsets of the cells
of relative sizes $\alpha,\beta\ge 1/8$, let $A,B$ be their
respective preimages among the $q$ points. These have the same
relative sizes. Subtracting the constant parts of their indicators
and using Cauchy--Schwarz gives
\[
 \frac{1}{q}\mathbf 1_A^\top P_*^{64}\mathbf 1_B
 \ \ge\ \alpha\beta
    -(19/20)^{64}\sqrt{\alpha(1-\alpha)\beta(1-\beta)}
 \ >\ 0,
\]
since $(19/20)^{64}<1/16<\sqrt{\alpha\beta}$.
Thus the cell hitting property holds deterministically.
All remaining arguments of Lemma~\ref{r:lem:fresh-reliable}
apply unchanged.

Walk enumeration uses $O(q)=O(s)$ time and edges per cell pair,
with constant depth and branching factor. The arithmetic uses
shifts, additions and masks on $O(w)$-bit integers. The $O(k/s)$
cell pairs at one length cost $O(k)$ altogether. There are
$O(w)$ lengths, proving both bounds.
\end{proof}
\subsection{Sparse samples with limited independence}
\label{r:sec:bits-sample}

We replace three draws of subsets of the full grid. These are
the initial order sample, the private-scale sample of
Section~\ref{r:sec:private-scales}, and the registration pilot in
Section~\ref{r:sec:highprob-forecast}. The grid for sampling is the
fixed array of $N$ index pairs. Knowledge of their sum order is
unnecessary. Use fresh independent random seeds for each draw,
conditional on the data preceding that draw.

Use rates $\pi=2^{-a}$
with the following local exponents.
\[
 \begin{array}{c|c}
       \text{sample}&a\\ \hline
       \text{initial order sample}&\lceil w^{0.03}\rceil\\
       \text{private scales}&\lceil 4\log_2 w\rceil\\
       \text{registration pilot}&\lceil w^{0.02}\rceil .
 \end{array}
\]
In estimates and thresholds use these nominal rates, in particular
$\rho=2^{-\lceil w^{0.03}\rceil}$ for the original order sample.
All counts and ranks on the observed sample use its actual entries.

\paragraph{The distribution.}
Fix a large integer $C$ once for this construction, and set
\[
         k=4nw^C,\qquad k_0=100w .
\]
Choose $C$ large enough that the logarithms of the description
counts for the original projections, expanded private lists,
and final private covers below are all $o(k)$. The list length
bounds and all their exponents are fixed independently of $C$.
Also $k_0\le k<\lceil N/d\rceil$ for sufficiently large $n$,
where $d=2^{a+1}$.

Partition the fixed grid array into $\lceil N/d\rceil$ bins
of $d$ positions, padding the incomplete last bin with dummies.
Use a single array of $k$-wise independent uniform words, one
per bin. Each word supplies two disjoint $(a+1)$-bit fields.
The two fields give
indices $x,y$ in $\{0,\ldots,d-1\}$. When $x=y$, change $y$
to $x\mathbin{\mathrm{xor}}1$. Retain the two selected positions,
ignoring dummies.

The two positions are distinct. Simultaneously applying a fixed
bitwise exclusive-or to both fields permutes the inputs and
translates the outputs. Thus each actual position has inclusion
probability $2/d=\pi$. Two distinct positions in the same bin
have joint inclusion probability at least $2/d^2=\pi^2/2$,
by counting the two ordered choices without any correction.
In different bins their joint probability is $\pi^2$.
Every sample has size $\pi N+O(1)=(1+o(1))\pi N$,
since $d=n^{o(1)}$. In particular the size caps of twice the
nominal means are automatic for large $n$.

\begin{lemma}[Sample bounds]\label{r:lem:bits-sample}
With probability at least $1-O(n^{-12})$ over the original
order sample, the interval and uniform private-cover bounds hold,
and the following implication holds simultaneously for all
admissible descriptions. If the ordered-sample deletion guarantee
holds, there is a cover $B$ of the projection and scale violations
with $|B|\le2\lceil n^{1.99}\rceil$. This probability is taken
before conditioning on any sample-dependent deletion decisions.
This cover by itself guarantees validity outside $B$.
Lemma~\ref{r:lem:anchor-bridge} handles the surviving anchors.
The private-scale sample and registration pilot preserve their
respective guarantees. Using the multipoint generator,
each draw uses $O(n\operatorname{poly}(w))$ fresh random bits.
Generation takes $O(N)$ time for the private-scale sample and
$o(N/w^D)$ for every fixed $D$ for either other sample.
\end{lemma}
\begin{proof}
We prove concentration at three different scales. All test
sets, matchings and nonnegative weights used in an individual
tail estimate are fixed before drawing the corresponding sample.
The union bounds below make the estimates simultaneous when an
application can choose one of many tests from the resulting data.

\medskip\noindent
\textbf{Intervals and weighted reports.}
Let $u_z\in[0,q_0]$ be a fixed weight for each grid record,
with $q_0>0$, and write $X$ for the summed weight selected,
$\mu=\pi\sum_z u_z$. For every even $2\le r\le k$ its
degree-$r$ central moment equals that under fully independent
bin words with the same two-field rule within each bin. Indeed,
each monomial in the expansion uses at most $r$ distinct bins.
In the independent comparison experiment the bin contributions
belong to $[0,2q_0]$ and their variances sum to at most
$2q_0\mu$. For $\mu>0$ Bernstein's bound at deviation $s$ is
at most
\[
          2e^{-s^2/(8q_0\mu)}+2e^{-3s/(8q_0)} .
\]
Integrating against $rs^{r-1}$ bounds the actual central
moment by
\begin{equation}\label{r:eq:bits-weight}
 \mathbf E |X-\mu|^r
 \le 2(8q_0\mu)^{r/2}(r/2)!
                  +2(8q_0/3)^r r! .
\end{equation}
The inequality is trivial if $\mu=0$. Consequently, for
an absolute $C_1$,
\[
 \Pr[|X-\mu|\ge\mu/100]\le 2^{-k_0}
                      \qquad(\mu\ge C_1 k_0 q_0).
\]
This follows by using $r=k_0$, dividing by
$(\mu/100)^{k_0}$ and using $j!\le j^j$.

For the order sample use unit weights on each interval of the
fixed exact order, zero elsewhere. Enlarging the absolute
constant $K_0$ in Lemma~\ref{r:lem:tries-pilot}, this gives the
required relative accuracy on all intervals of length at least
$K_0w/\rho$, with failure probability at most $N^2 2^{-k_0}$.
It also supplies the interval bounds for registration and residual
refinement since $\rho H$ exceeds any fixed power of $w$.
No contiguity of an order interval in the sampling array is used.

For a registration pilot, condition on the report assignment of
Lemma~\ref{r:lem:scale-learn}. In one of its chain tests use as
$u_z$ the number of reports of $z$ in the specified interval and
its relevant ancestors. The weight bound $q_0$ is polynomial in
$w$.
Write $\epsilon_{\rm reg}$ for that lemma's inverse polynomial
threshold factor. For a required test in count bucket $\ell$
the mean is at least
\[
       2\pi\epsilon_{\rm reg}2^\ell/\rho
                    =\Omega(\pi\epsilon_{\rm reg}H).
\]
This exceeds $C_1 k_0q_0$ for large $w$. The learning threshold
is at most half the mean. A union bound over all possible reports
and their chain tests suffices, since there are at most $Nq_0$
reports over the entire fixed grid assignment, counting
multiplicities before drawing any pilot. The proof of that lemma then uses only the
size bound and the threshold events, so its conclusion holds.

\medskip\noindent
\textbf{Matchings.}
For a fixed matching of $m\ge1$ edges on grid records let $Y$ count
edges with both endpoints sampled. Its expectation $\nu$
is at least $m\pi^2/2$ in both the actual and the independent
bin experiment. Each edge indicator is a function of at most
two bin words. Thus for $r=k/2$, which is even, every term in
the expansion of $(Y-\nu)^r$ involves at most $2r=k$ bin words.
The central moments of order $r$ agree.

In the independent experiment let $c_i$ count endpoints of the
matching in bin $i$. Changing one word alters $Y$ by at most $c_i$.
We have
\[
         \sum_i c_i^2\le d\sum_i c_i=2m d .
\]
The bounded differences inequality gives
$\Pr[|Y-\nu|\ge s]\le2\exp(-s^2/(md))$ in that experiment.
Integrate against $rs^{r-1}$ and transfer the moment to the
actual sample to obtain
\[
           \mathbf E|Y-\nu|^r\le2(md)^{r/2}(r/2)! .
\]
Dividing by $(m\pi^2/4)^r$ gives
\begin{equation}\label{r:eq:bits-matching}
       \Pr[Y\le m\pi^2/4]\le
               2\left(\frac{4k d}{m\pi^4}\right)^{k/4}.
\end{equation}
In both applications $m=n^{2-o(1)}$ or
$m=\lceil n^{1.99}\rceil$, whereas $kd/\pi^4=n^{1+o(1)}$.
The bound is therefore $\exp(-\Omega(kw))$.

Apply \eqref{r:eq:bits-matching} to the original order sample and
the descriptions in Lemma~\ref{r:lem:fresh-extension},
using the tighter covering condition of
Lemma~\ref{r:lem:anchor-bridge}.
For every description with a matching of at least
$m=\lceil n^{1.99}\rceil$ violating edges, fix one of size $m$.
The cap $n^{1.98+o(1)}$ on the sampled deletion shadow
is less than $m\rho^2/4$ for all sufficiently large inputs.
Union over the $\exp(O(nw^2))$ descriptions. Except with
probability $o(n^{-20})$, none of these fixed matchings has all sampled
edges covered by the allowed deletion count. For the realized
description the ordered sample construction covers all sampled
violations by its deletion shadow. The endpoints of a maximal
matching in its violation graph therefore supply the stated
cover $B$. We do not require this cover to avoid sample members.

In Section~\ref{r:sec:private-scales}, condition on the given scales
and use the separate private-scale draw. For every expanded list
choice with a bad matching larger than $N/w^{A+2}$, fix a matching
of $m=\lfloor N/w^{A+2}\rfloor+1$ edges. We have
\[
       m\pi^2/4\ge N/(16w^{A+10})>N/w^{A+12}
\]
for large $w$. The final quantity is the sample deletion budget
in that theorem. The logarithm of the number of list choices is
$n\operatorname{poly}(w)=o(k)$ by the choice of $C$.
The resulting union bound costs less than $n^{-F-2}$ for
every fixed $F$. No other statistical property of the sampled tokens is used
in that theorem. Its later trials to estimate reduced weights use
fresh randomness, conditional on this sample. The number of
those trials and their capped random-bit cost are both at most
$n\operatorname{poly}(w)$.

\medskip\noindent
\textbf{The private cover in the anchor sample.}
For the original order sample consider a fixed set of at most
$N/w^{12}$ records. For the number sampled in that set
use \eqref{r:eq:bits-weight} with $q_0=1$, $r=k$, and
$\mu\le\mu_0=\rho N/w^{12}$. More than $2\mu_0$ hits
requires a deviation at least $\mu_0$. Its probability
is at most
\[
   2(4k/\mu_0)^{k/2}+2(8k/(3\mu_0))^k
                   =\exp(-\Omega(kw)),
\]
since $\mu_0=n^{2-o(1)}$.
Use one fixed private cover per possible uncovered-band graph as
in Section~\ref{r:sec:fresh-finish}. There are at most
$\exp(n\operatorname{poly}(w))$ such graphs. Indeed, even varying a
single real scale arbitrarily gives only $O(N^2)$ masks of band
membership, by the $O(N^2)$ endpoints fixed by the input, counting
equality cases separately. There are $O(n)$ scales and the lists
use $n\operatorname{poly}(w)$ bits. Consequently the uniform bound
\eqref{r:eq:fresh-small-sample} continues to hold, including for
surviving anchors, with additional failure probability $o(n^{-12})$.

\medskip\noindent
\textbf{Resources.}
The generator uses $2wk=O(n\operatorname{poly}(w))$
independent random bits and $O(\lceil N/d\rceil w^3)$ operations
per draw, including reading its seed for sufficiently large $n$.
Generating the sparse sample indices directly from these words
costs $O(\lceil N/d\rceil)$ further operations. For private
scales $d\ge2w^4$, so the total is $O(N)$. The other two values
of $d$ dominate every fixed power of $w$, giving the asserted
smaller costs.
\end{proof}
\subsection{Reusing local random bits in the pilot conversion}
\label{r:sec:fresh-bits}

We count a bit as fresh only when it is independently generated.
Every later read of that bit still costs a machine operation.
In particular, the local work estimates continue to charge one
operation for each bit used in a random choice.

\begin{lemma}[A single shared local tape]\label{r:lem:fresh-bits}
In Lemma~\ref{r:lem:pilot-conversion}, suppose that after the
specified caps, each block is computed from $G$ and at most
$D=n^{o(1)}$ fair bits independent of $G$. Suppose one global
trial uses at most $R_G$ fresh bits for its shared data.
The same selection and cost guarantee can be achieved with
\[
           O(w R_G)+n^{o(1)}
\]
fresh bits in all, including the actual local choices of the
selected trial. The common preprocessing before the trials
is counted separately.
\end{lemma}
\begin{proof}
In each global trial independently draw one uniform $D$-bit
string $T$, independently of $G$, and use $G'=(G,T)$ in
Lemma~\ref{r:lem:pilot-conversion}. For each original block
start reading $T$ at its beginning. Give the block its own
cursor, saved across all pauses for batched operations.
Within this block use successive bits, including in all its
descendant computations. This gives precisely the original
law within each block, even if the decision to read another
bit depends on earlier bits. By the local dependence of the
charges and linearity of expectation,
\[
 {\bf E}_{G,T}\sum_i X_i(G,T)
       =\sum_i {\bf E}_{G,\xi_i} X_i(G,\xi_i)=O(N).
\]
No independence between the charges for different blocks is
needed in this identity.

Given $G'$, all local scores are deterministic, so we use the
version of the pilot lemma with no local randomness. The
sampled block indices remain independent conditional on $G'$.
In particular repeated samples of a block give the same score.
The pilot estimate now concerns the selected trial's actual
total charge, up to rounding and dummy padding. With the
notation of that lemma it satisfies
\[
             \sum_i X_i(G,T)\le M'f(G').
\]
Both simulation and execution must use the selected string
from its beginning for each block, without redrawing bits
after selection. Generating the tape adds $D$ operations
per trial and the cursor bookkeeping adds $O(N)$ operations
in all, apart from the already charged bit reads. There are
$O(w)$ trials and $\operatorname{poly}(w)$ sampled block
indices using $O(w)$ bits each. The total number of fresh
bits is therefore $O(w(R_G+D))+\operatorname{poly}(w)$.
\end{proof}

\begin{corollary}\label{r:cor:fresh-bits}
Lemmas~\ref{r:lem:fresh-hp-group} and~\ref{r:lem:fresh-hp-finish}
can retain their time and success bounds while using
$n^{o(1)}$ fresh bits together, conditional on the
inputs specified there.
\end{corollary}
\begin{proof}
In both applications use $D=2^{\lceil w^{1/4}\rceil}$.
The shared hash descriptions in
Section~\ref{r:sec:fresh-hp} have $R_G=O(w)$ bits per
global trial. In particular no independent multiplier
per entry of a dense source table is needed.

For prescribed groups an original block consists of the
entire supplied group, of size at most $2^{O(w^{1/10})}$,
including all its descendants in the smaller-group reductions.
Its capped local draws for pivots, training, stopping indices
and recursive subsets cost at most its size times a polynomial
in $w$ bits. This is less than $D$ for sufficiently large $n$.
The same tape cursor is used all the way through these steps.
The score includes the local bit reads even when another block
has used the same bits. The local simulations and the actual
computation use the same choices for breaking ties.

For residual refinement use one previously fixed batch of
static requests as an original block. Its size is at most
$M_*^2=2^{O(w^{0.095})}$, and its pivot set has at most
$2M_*$ members. The offset and all local training choices
together take at most
$(1+M_*^2)\operatorname{poly}(w)<D$ bits with the caps
in force. The selection of which request to charge uses
only the fixed candidate data. Thus the batch's charge
depends only on its own cursor and the shared seed.
In particular, before trial selection each request at spacing
$s_0$ still has marginal probability $1/s_0$ of selecting a
specified anchor in its block pair. After selection we use
the bound on the actual total charge from validation.

Apply Lemma~\ref{r:lem:fresh-bits} anew for the final group
sort after the buckets are fixed, using fresh selection
bits and a fresh tape per trial, and take a union bound. A fixed
number of these applications still uses
$n^{o(1)}$
fresh bits. The deterministic length bounds can be enforced
also on malformed inputs to the procedures, using the
full comparison fallback if a size cap is violated.
\end{proof}

\subsection{Bit count for the complete algorithm}
\begin{proof}[Proof of Theorem~\ref{r:thm:bits}]
Use the field initialization of Lemma~\ref{r:lem:bits-generator}
once. Apply Lemmas~\ref{r:lem:bits-graph} and~\ref{r:lem:bits-sample}
for the comparison graph and the three sample laws.
The signed components, constraints and residue tables use no
random bits. All surviving sample pairs meet the tightened
cover and exact projection requirements. The violation cover
and interval estimate of Lemma~\ref{r:lem:bits-sample} therefore
give the valid set of Lemma~\ref{r:lem:anchor-bridge}.
This replaces Lemma~\ref{r:lem:fresh-strong-transfer}. All later
uses of the order sample, including the private-cover estimate,
are through the properties just established. We keep the same
$E\le n^{1.995}$ and the same explicit deletion bound.

The initial sample and the complete private-scale procedure
use $n\operatorname{poly}(w)$ fresh bits. The scalar
multipliers require $O(nw)$ further bits. In each forecast
trial the shifts and resolutions use $O(nw)$ bits up to
the rejection cap. For each of a bounded number of tables
there are at most $O(n)$ proposals. Each draws a uniform grid
position and occurrence index, then $\operatorname{poly}(w)$
independent representations. There is one weighted selection
per row or column. The auxiliary indices of the selection law
and extra aggregate-code shifts are used only for analysis.
The registration pilot is covered by Lemma~\ref{r:lem:bits-sample}.
The marker hashes, fingerprint salts and validation indices
take only $\operatorname{poly}(w)$ bits per trial.
Thus all forecast trials together use $n\operatorname{poly}(w)$
fresh bits and the same time bounds as in
Section~\ref{r:sec:highprob-forecast}. In particular the sparse
sample generation costs in a single trial are $o(N/w^4)$.

Apply Corollary~\ref{r:cor:fresh-bits} to the residual refinement
and the final sorting. The validation stages use independent
trial data, conditional on the results of preceding stages.
The verification, fallback and round-robin schedule in
Theorem~\ref{r:thm:tail} use no further randomness beyond the
stated budgets of the copies. Enforce all bit budgets, including
on malformed states, by the same comparison fallback. They
are obeyed on the good events by the counts just given.
This proves the claimed bound.
\end{proof}

\paragraph{A nonuniform consequence.}
If a polynomial-size read-only advice array depending only on $n$
and $a$ is allowed, $O_a(\log n)$ random bits suffice for the time
and exactness guarantees of Theorem~\ref{r:thm:tail}. This observation
does not give a uniform way to construct the advice.

Apply Theorem~\ref{r:thm:bits} with exponent $a+2$ and pad all tapes
to the same prescribed length. A run has $O_a(Nw)$ steps. Fixing a
tape and the outcomes of the preceding real comparisons determines
the next real comparison, which tests an affine form in the $2n$
inputs. All other program choices are determined too. Hence the
set of comparison hyperplanes over all tapes and branches has size
at most $H=\exp(O_a(Nw))$. The number of feasible sign patterns,
including zeros, is $\exp(O_a(nNw))$. Indeed the number for $H$
hyperplanes in dimension $d$ is at most
$\sum_{j=0}^d 2^j\binom Hj$. Adding one hyperplane increases the count
by at most twice the count on the new hyperplane in dimension
$d-1$, which proves the formula by induction. For each tape,
the running time is identical for all inputs of any one sign pattern.

Choose $T=2^{(\lceil a\rceil+4)w}$ independent tapes. For a fixed
sign pattern the number taking longer than the stated quadratic bound
has expectation at most $T n^{-a-2}$. A Chernoff bound shows that
the probability of more than $Tn^{-a}$ such tapes is at most
$\exp(-\Omega(Tn^{-a}))$. This permits a union bound over all
patterns. Store a successful list of tapes as advice, keeping
repetitions. Select an index uniformly and read just that tape.
The index uses $(\lceil a\rceil+4)w$ bits and all advice accesses
are charged to the simulation. The worst-case time limit
of $O_a(Nw)$ still holds. Since $n^{-a}w=O_a(1)$, the expected time is $O_a(N)$.

\bigskip\bigskip

\noindent{\color{accent}\sffamily\bfseries PART I \quad NUMERICAL AND COMBINATORIAL PROOFS}\par
\smallskip
The next five sections supply the constructions deferred in
Sections~\ref{r:sec:fresh-unconditional} and~\ref{r:sec:assembly}.
The parameters in each numerical construction are local.
In particular $H$ in the signed graph is a component-size cap,
unrelated to the heavy-class threshold in the forecasting argument.
\section{Private lists covering all scales of all remaining gaps}
\label{r:sec:private-scales}

Put $N=n^2$ and $w=\lceil\log_2 n\rceil$. An indexed sum, or
token, is $u=(i,j)$ of value $s(u)=x_i+y_j$ from two arbitrary
real lists $X,Y$ of length $n$. The operand labels are the $n$
row indices and $n$ column indices, with the sides distinguished.
A token contains one label from each side. Repetitions in either
input are permitted throughout. All logarithms are to base two.

\begin{theorem}[Private scales]\label{r:thm:private-scales}
Fix any positive integers $A$ and $F$. Suppose $L=O(n)$ positive
real scales $T_1,\ldots,T_L$ are given, with
$T_{h+1}\le 2^{-30w}T_h$. There is a randomized procedure taking
$O(N)$ time and returning a list of $\operatorname{poly}(w)$
indices from $[L]$ at every operand label. With probability at
least $1-n^{-F}$ there is a set of at most $N/w^A$ exceptional
tokens such that, for every two other tokens $u,v$ and every $h$
with
\begin{equation}\label{r:eq:private-band}
    2^{-91w}T_h\le |s(u)-s(v)|\le 2^{-18w}T_h ,
\end{equation}
at least one of the four operand occurrences in $u,v$ has $h$
in its list. The exceptional set need not be returned. The model
allows exact comparison, addition and subtraction on reals and
an ordinary $\Theta(w)$-bit word machine with polynomial addressing,
word arithmetic, bit operations and independent random bits.
\end{theorem}

In particular, suppose that on some subset of the tokens we have
a tree of nested classes such that a pair first split at level
$h$ satisfies \eqref{r:eq:private-band}. Remove the exceptional
tokens of the theorem. At every split at level $h$, at most
one child still contains any token with $h$ in neither of its
two lists. This follows by considering two such tokens in distinct
children. The subset and tree may be chosen after the construction.
If the input scales were themselves obtained randomly, one may
condition on them and use fresh randomness.

\subsection{A bound on dispersed weights}

Write $\tau_b=2^{-101w}T_b$. We use only the interior levels
$2\le b\le L$. Let $\omega_b(u,v)\ge0$ be weights on ordered pairs
of tokens such that a positive weight implies
\begin{equation}\label{r:eq:private-wide-band}
      \tau_b< |s(u)-s(v)|\le N\tau_{b-1}.
\end{equation}
Put $m_b=\sum_{u,v}\omega_b(u,v)$.

\begin{lemma}[Dispersed weights]\label{r:lem:private-dispersed}
Suppose in each of the two endpoint positions at level $b$
every token has total incident weight at most one, and every
operand label has total incident weight at most $d$. Suppose
also that $m_b\le G\le N$ for every $b$, where $1\le G$.
Then
\[
     \sum_{b=2}^L m_b
       =O\bigl(n+w(G+n\sqrt G)+w^2 n d\bigr).
\]
\end{lemma}

\begin{proof}
Group the levels with $m_b\ge1$ according to $m\le m_b<2m$
for powers of two $m$. Fix one group and let
\[
       s=\left\lceil 10^6\left(\frac n{\sqrt m}
                                  +\frac{nd}{m}\right)\right\rceil .
\]
Consider the same random variable $Z$ for all levels in this
group. It is the sum of $s$ independent uniform draws from $X$
and $s$ independent uniform draws from $Y$, all sampled by index
with replacement. Its entropy in bits satisfies $H(Z)\le2sw$.

For a particular level $b$ draw a pair $(u,v)$ with probabilities
$\omega_b(u,v)/m_b$. Insert the two labels of $u$ into independent
uniform slots of the two lists of draws, replacing their original
contents. In a second copy make the same replacements by $v$ in
the same slots, with identical remaining draws. Each modified
array of $2s$ indices is within total variation $1/100$ of its
original product law. In fact, let $\mu_{ij}$ be the law of the
inserted token in one copy, with marginals $\mu_i^X,\mu_j^Y$.
Then
\[
  \max_{ij}\mu_{ij}\le 1/m,\qquad
  \max_i\mu_i^X,\ \max_j\mu_j^Y\le d/m .
\]
Conditional on slots $(a,c)$ the likelihood ratio on product
draws $(I,J)$ is $N\mu_{I_aJ_c}$. In the second moment of its
average over slots, two disjoint slot choices give expectation
one. If only the first slot is shared the expectation is
$n\sum_i(\mu_i^X)^2\le nd/m$, and the second-slot-only case
is analogous. If both slots are shared it is
$N\sum_{ij}\mu_{ij}^2\le N/m$. Thus the chi-squared divergence
is at most
\[
                 \frac{2nd}{ms}+\frac{N}{ms^2}<10^{-4}.
\]
Cauchy--Schwarz proves the variation bound. Couple each modified
array to a product draw by maximal coupling, conditional on that
array. We obtain two copies $Z_1,Z_2$ with the same law as $Z$
and with probability at least $.98$ their absolute difference
belongs to the interval in \eqref{r:eq:private-wide-band}.

For analysis let $D_b$ be the largest integral power of two at
most $\tau_b$ (negative exponents are allowed), and let $W_b$
be the least such power at least $100N\tau_{b-1}$.
We have $W_{b+2}\le D_b$ for sufficiently large $n$.
Use a common independent uniform offset $\rho$ in
$[0,\max_b W_b)$, taking the maximum over the current group.
For fixed offset define $Z[a]=\lfloor (Z+\rho)/a\rfloor$.
Each coarse bin of width $W_b$ is a union of fine bins of
width $D_b$. The coupled copies belong to different fine
bins and the same coarse bin with probability at least $.96$
over the coupling and offset, since displacements at most
$N\tau_{b-1}$ cross a coarse boundary with probability at most
$.01$.

For any fixed offset, the last event requires one of the copies
to miss a modal fine bin of its own coarse bin, with fixed tie
breaking. The probability of missing this bin for one copy is
at most $H(Z[D_b]\mid Z[W_b])$, since
$1-p_{\max}\le-\log p_{\max}\le H$ on each conditional law.
Consequently the expected conditional entropy over offsets is
at least $.48$. For each fixed offset these entropies telescope
as differences of nested-bin entropies, separately on each
parity of the indices, with total at most $2H(Z)$. There are
therefore $O(sw)$ levels in the group. Their combined mass is
$O(w(m+n\sqrt m+nd))$. Sum over the $O(w)$ dyadic groups
up to $G$, and add at most $L=O(n)$ for smaller masses.
No numerical operation on the auxiliary powers or offsets is
part of the algorithm.
\end{proof}

\subsection{The sampled tree and its potential}

Use the parameters
\[
  a=A+12,\qquad B=2a+20,\qquad
  \gamma=N/w^a,\qquad d=n/w^B,\qquad G=N/w^B .
\]
All asymptotic assertions are for sufficiently large $n$,
so $d\ge1$. Bounded smaller cases may put every scale in
every list. An empty scale sequence is immediate.

Include each of the $N$ tokens independently with probability
$p=2^{-\lceil4\log w\rceil}$. If the resulting size $M$ exceeds
$2Np$, signal failure. This has exponentially small probability
in $Np$ by Chernoff. Sort the sample by real value, breaking
ties by index. At level $b$ partition it into the consecutive
runs obtained by cutting at each gap strictly greater than
$\tau_b$. At level zero use just the root. Suppress unary paths,
retaining the level at which each parent splits. Within a
parent splitting at $b\ge2$, two members in different children
satisfy \eqref{r:eq:private-wide-band}: the entire parent has
diameter at most $(M-1)\tau_{b-1}$. Ties do not split.

This tree takes $O((M+L)w)$ time to build. For example, find
the first splitting level of every consecutive sample gap
by binary search, using a sentinel for no split. Start with
the contiguous final classes and join across the gaps of each
successive level in decreasing order, processing equal levels
together. A union by size implementation suffices. Store the
contiguous intervals of each node and its children. In particular,
given a position in a parent, its child is found in $O(w)$ time.
Threshold comparisons with powers of two clear the denominators
by precomputed doublings. In particular double each consecutive
sample gap $101w$ times once for all its threshold tests.

Start with level one in every operand list. Consider an interior
split parent $C$ at level $b$. Call a member unaware at $C$ if
neither operand list contains $b$. Denote the unaware subset
by $U_C$ and its size by $u$. Let $u_c$ count its members in
child $c$. When $u>0$ put weight $1/u$ on each ordered pair of
unaware members in different children. When $u=0$ put no weight.
At a fixed level the parents are disjoint, so the weight incident
to any token as first endpoint is at most one. The weights are
symmetric. Write $\mathcal M$ for the total weight over all
parents, and use the potential
\[
 \Phi=\sum_C E_C,\qquad
 E_C=u\log u-\sum_c u_c\log u_c ,
\]
with $0\log0=0$. Then
\begin{equation}\label{r:eq:private-potential}
 \mathcal M=\sum_{C:u>0}
          \left(u-\frac{\sum_c u_c^2}{u}\right)
       \le \Phi\le M\log M \le 2Nw
\end{equation}
when $M>0$. The first inequality follows from
$1-z\le-\log z$. Each $E_C$ is nondecreasing in every $u_c$,
with partial derivative $\log(u/u_c)$ for positive coordinates.
For the full sets without deletions the sum of potentials
telescopes down the tree, giving the second inequality.
The total weight is likewise nonincreasing under deletions,
since the partial derivative of the weight at $C$ is
$1-2u_c/u+\sum_i u_i^2/u^2\ge(1-u_c/u)^2$.

Suppose a batch of new list entries removes $r_c$ unaware
members from child $c$ at a parent. The drop in $E_C$ is
at least
\[
 \int_0^1
    \sum_c r_c\frac{\sum_{j\ne c}(u_j-zr_j)}u\,dz
    \ \ge\ \frac12\sum_c r_c(1-u_c/u).
\]
Indeed, along the linear deletion path use the derivative
above and bound the current total by $u$. The endpoint cases
follow by continuity. The right side is half the former weight
whose first endpoint is removed. By symmetry the potential
drop is at least one quarter of the former weight of all pairs
touched by the batch.

\subsection{Learning the large incidences without scanning the tree again}

Write $m_C=|C|$ for the original size of a parent, and put
$J=w^{B+a+10}$. We estimate a slightly reduced version of
the current weights, multiplying all weights at $C$ by
\[
                1-(1-u/m_C)^J
\]
and leaving zero weights zero. For each level let
$\widetilde m_b$ denote its total reduced weight. For each
operand label $v$ let $\widetilde I_{vb}$ be the reduced
weight at $b$ whose first endpoint contains $v$.

Choose a child of maximum original size in each parent and
call the other children light. Make an array of triples
$(C,z,o)$ for every token $z$ in a light child and for both
orientations $o$. Use only parents splitting at $b\ge2$.
Its length $K$ is at most $2M\log M$ for $M>0$ because moving
down to a light child at least halves the original size. Construct
it once, by scanning the corresponding child intervals, in
$O(Mw)$ time. If it is empty no further learning is needed.

In one trial take a uniform triple and draw a uniform token
$z'$ of $C$. Require both tokens to be unaware and in different
children, otherwise return zero. Orient the pair according
to $o$, using $z$ as the first endpoint for the first orientation
and as the second endpoint for the other. When $z'$ is also
light, keep only the first orientation. Each ordered unaware
cross-child pair at this parent now has proposal probability
$1/(K m_C)$. Draw further independent uniform members of $C$
until an unaware member appears or $J$ draws have been made.
The number of these draws has mean
\[
             \frac{m_C}u\bigl(1-(1-u/m_C)^J\bigr)
\]
on any accepted proposal. Add this number of draws to the
counter for level $b$ and to both incidence counters for its
first endpoint, at that same level. Multiply all counters
by $K$ and divide by the number of trials to obtain unbiased
estimates of the indicated reduced weights.

A round consists of
\[
       R=\left\lceil 10^5(F+10) J K w/d\right\rceil
\]
fresh independent trials. A counter contribution before
multiplication by $K$ is nonnegative and at most $J$.
Conditional on the lists at the start of the round, with
probability at least $1-n^{-F-5}$ all the estimates
$\widehat x$ of means $x$ after scaling satisfy
\[
            |\widehat x-x|\le \tfrac14\max\{d,x\}.
\]
For example, applying Bernstein's inequality to the variable
$K$ times one contribution uses variance at most $KJx$ and
range bounded by $KJ$. The tail is at most
$2\exp(-Rd/(40KJ))$ for the stated error. Take a union bound
over $O(nL)$ means. Unseen counters are zero.

Append level $b$ to label $v$ if its estimated incidence is
at least $3d/4$. Append it to all labels if the estimated
total at that level is at least $3G/4$. Treat the latter as
a single global entry and omit redundant updates. On the
concentration event, a selected individual incidence has
true reduced value at least $d/2$, and an unselected one
at most $d$. The same statements hold with $G$ for level
totals since $G\ge d$.

\subsection{Number of rounds and the sample guarantee}

Measure the cost of an update as one for each individual entry
and $n$ for each global entry, ignoring the initial level.
If a round adds $k$ individual and $g$ global entries, the
former weight of touched pairs is at least $(kd+gG)/6$.
Indeed the sum of the selected reduced weights is at least
$(kd+gG)/2$, and one ordered pair is counted at most three
times, twice on its first endpoint and once by its level.
By the potential drop and \eqref{r:eq:private-potential}, at
all times on the concentration events the total update cost
is at most
\[
                     48Nw/d=48n w^{B+1}.
\]
This can be enforced as a cap, signaling failure if exceeded.

The sum of $m_C-u$ over the interior parents is at most
$96Nw^{B+1}$. Indeed each individual entry can make at most
$n$ tokens aware at its level, and a global entry at most
$N$. This bounds the total mass lost to reduction by
\[
  2^{-J}\mathcal M+\frac{2}{J}\sum_C(m_C-u)=o(\gamma).
\]
For $u\ge m_C/2$ use the first term. Otherwise an upper
bound is $u\exp(-Ju/m_C)\le m_C/J\le2(m_C-u)/J$.

Now consider only reduced weights of pairs untouched by the
current update. They are still symmetric, and every operand
incidence at each level is at most $d$, since otherwise
the corresponding label was selected. Similarly each level
has remaining reduced weight at most $G$. By
Lemma~\ref{r:lem:private-dispersed} the untouched reduced mass
is
\[
 O\bigl(n+w(G+n\sqrt G)+w^2nd\bigr)=o(\gamma).
\]
Consequently whenever $\mathcal M>\gamma$ the update touches
at least $\gamma/2$ of the former unreduced mass, decreasing
the potential by at least $\gamma/8$.
After $\lceil 32w^{a+1}\rceil$ rounds we must have
$\mathcal M\le\gamma$, since the mass is nonincreasing and
the initial potential is at most $2Nw$.
At each parent discard, for analysis, all unaware members
except those in a largest unaware child. At most $\gamma$
sampled tokens are discarded, counting even repeated charges,
because
\[
                 u-\max_c u_c\le u-\sum_c u_c^2/u
\]
for $u>0$. Every pair of remaining sample tokens first split
at level $b$ therefore has that level at some operand.

The number of rounds is polynomial in $w$. Each round costs
$n\operatorname{poly}(w)$, since $R=n\operatorname{poly}(w)$
as an upper bound, $J=\operatorname{poly}(w)$ and balanced
trees can implement the sparse counters and operand list
membership. A global entry is stored only once. No round
scans all the parents or all the samples. Products and
rational thresholds used for the counters and parameters
have $O(w)$ bits and comparisons can clear denominators.
A uniform choice from a word range takes expected $O(w)$
random bits by rejection sampling. To make the time bound
worst case, allow $(F+20)w$ attempts per such choice and
signal failure on overflow. The probability of this failure
is below $n^{-F-4}$ by a union bound since each attempt
succeeds with probability at least $1/2$. For initial
token sampling, the Bernoulli test reads bits until the
first one or $\lceil4\log w\rceil$ zeros. Its expected
cost is less than two bits. A cap of $8N$ total bits has
exponentially small failure probability, since completing
$N$ tests requires at most the time for $N$ ones.
All the indicated failures, and failure of the concentration
event in any round by conditional union bounds, have combined
probability below $n^{-F-2}$ for large $n$. On a signaled
failure output empty lists. The total time is $O(N)$.

\subsection{From the sample to every pair}

\begin{proof}[Conclusion of Theorem~\ref{r:thm:private-scales}]
Expand each listed level $b$ by adding $b+1,b+2$ when in
range. For two sample tokens with gap in
\eqref{r:eq:private-band}, their first sample split is at
some $b$ with $h-2\le b\le h$. Indeed their gap exceeds
$N\tau_h$, so they cannot remain together at $h$. When
$h>3$ their gap is at most
$2^{-18w}T_h\le \tau_{h-3}$, so no intervening consecutive
gap can split them at or before $h-3$. This proves that
all relevant bands are covered on the sample after the
indicated sample deletions.

Before limiting individual lengths, the expanded lists have
total length $O(nw^{B+1})$, counting a global level once
for every operand. For fixed scales there are at most
$\exp(O(nw^{B+2}))$ such choices. Given one choice, consider
the graph on the $N$ tokens with an edge whenever some
index satisfying \eqref{r:eq:private-band} is absent from
all four lists. If the graph has a matching larger than
$N/w^{A+2}$, fix one such matching. Its number of fully
sampled edges has mean at least
\[
           Np^2/w^{A+2}\ge N/(4w^{A+10}).
\]
By independence on matching edges and Chernoff's inequality,
the probability of at most $\gamma$ fully sampled edges
is $\exp(-\Omega(N/w^{A+10}))$. Union over the list choices
still gives probability below $n^{-F-2}$ for large $n$.
This argument allows the lists to depend arbitrarily on
the sample. For the actual successful lists, at most
$\gamma$ disjoint bad edges can lie inside the sample
since they are covered by the sample deletions. Thus
endpoints of a maximal matching cover the bad graph on
all tokens with at most $2N/w^{A+2}$ vertices.

Finally empty the lists at operands with more than
$w^{B+A+6}$ indices. There are $O(n/w^{A+5})$ such labels
by the total length bound, so excluding all their incident
tokens adds only $O(N/w^{A+5})$ exceptions. The two counts
sum to at most $N/w^A$ for sufficiently large $n$.
The probability and time bounds follow as claimed.
\end{proof}

\section{Signed forests with stored offsets and a short list of constraints}
\label{r:sec:forest}
Use the signed components of Proposition~\ref{r:prop:fresh-explicit}
with its parameters $R,H,K$. The ordinary edges come from
the sorted clouds and the additional edges are precisely
the ones given direct certificates in that proposition.
Write $z\in\mathbb R^r$ for all distinct seed variables with their
original values. We retain a forest for each of the $R+1$ graphs.
Denote the final graph's formal map at threshold $t$ by $\tau_t$.

\subsection{Chronological forest order}
Retain the sparse cloud edges from \emph{every} earlier round as
well as the current cloud and all earlier and current additional
edges. Process seed identifications first, then edges in increasing
order of (weight, round of introduction), breaking further ties
consistently. In particular, before an additional edge of weight
$t_e$ is processed, all identifications from its old graph through
$t_e$ have already occurred. Thus any of its two target components
still free at that instant has size at least the edge's parameter $m$.
This ordering also applies when $t_e=0$.

Each free component and its opposite use one root symbol with
signs. Start seed variables as anchored singletons. When distinct
free groups meet, retain the edge as a tree edge, merging the
smaller group into the larger and choosing signs to make the formal
equation vanish. A conflicting sign within a free group anchors
it by an equation with root coefficient $\pm2$. An edge from a
free group to an anchored variable or zero anchors it with root
coefficient $\pm1$. Keep the first anchoring equation per group
and skip equations already formally satisfied. Each change
eliminates one free symbol, giving at most $2n$ retained edges per
forest. Every change replaces an old root by a signed root or zero.
These rules implement exactly the specified identifications.

\subsection{Expanding stored offsets}
A retained ordinary edge has equation $u-u'+s-s'=d_e$ from its
witnessed shifts. An additional edge has $u-u'+z_1-z_2=d_e$.
Keep each signed residual $d_e$ with activation weight $t_e$,
where $|d_e|\le t_e$. Use separate residual identifiers for the
retained edges of each forest. Throughout, use the certificate from
the graph in which the source difference $z_1-z_2$ was witnessed.
In that earlier forest the two literals are in one signed free
component of size less than $m$. The tree path between the two
variables expresses the difference by adding signed edge equations
with the root canceled. This path persists in the stored tree even
if its group was subsequently anchored. Each of its edges had
weight at most $t_e$. Recursing through strictly earlier forests
therefore expresses the offset using integer terms in seeds and
residuals of weight at most $t_e$. This expression is frozen even
if subsequent graphs use different spanning forests.

For a retained edge its cost is one for its own residual plus the
number of elementary terms in its fully expanded offset, counting
multiplicity. The total tree cost in a free group of size $s$ is
at most $3s^2$. To see this, induct over successive forests and
within each forest over the merge order. An ordinary edge costs
at most three. An additional edge costs at most $1+3(m-1)^2$
by the earlier forest bound. When merging free groups of sizes
$a\le b$, the latter edge has $m\le a$, so in either case
\[
       3a^2+3b^2+\text{edge cost}\le 6a^2+3b^2\le 3(a+b)^2.
\]
An anchoring edge for a group of size $s$ similarly costs at most
$3s^2$. Every single edge costs $O(H^2)$ because $m\le H$ for each
source certificate. This bound does not depend on the sizes
of transient free groups midway through ties of equal weight.
Store explicit term lists only for retained edges. For each source
path, walking up the rooted earlier tree to the common ancestor
and concatenating signed lists costs linear time in the number of
terms plus one. Across all forests this takes $\widetilde O(nH^2)$.
The unexpanded candidates store only constant-size source pointers.

\subsection{An addition circuit and its sparse form}
In a forest take the disjoint groups of variables at their first
anchoring times, followed by the remaining free groups. In a group
of size $s$, root its tree at any variable of value $U$. Along a
tree path write
\[
 v_i=\sigma_i U+L_i(z,d),\qquad
 \sigma_i\in\{-1,1\},\qquad \|L_i\|_1\le 3s^2 ,
\]
where $v_i$ denotes an input variable and $d$ includes historical
residuals. After expansion of the offset, consider the two targets
of the anchoring equation. For a root coefficient $\pm2$ the anchoring equation
has no earlier anchored variable. For coefficient $\pm1$ there is
at most one such variable, inherited with coefficient $\pm1$.
Substitution into the anchoring equation and back into the path
formula uses at most three tree paths and one anchoring edge.
Following the earlier variable visits disjoint groups, and division
by two terminates this chain. Thus in any forest, also at any
prefix, with independent free roots $U$, we have
\[
 v_i=\tau(v_i)(U)+a_i^{\mathsf T}z+c_i^{\mathsf T}d,\qquad
 2a_i,2c_i\ \text{integral},\qquad
 \|a_i\|_1+\|c_i\|_1\le 1+12(2n)^2 .
\]
Here $\tau$ denotes the corresponding formal map.

A circuit of $O(n)$ additions and subtractions per forest evaluates
the doubled coordinates with free roots zero, given all undoubled
edge offsets. To obtain the latter, in each earlier forest compute
the undoubled tree offsets $L_i$ with root term omitted. The signed
difference for a stored source path is exactly the signed difference
of the two $L_i$ values because its root coefficients agree. This
yields every undoubled offset of the next forest in constant time
per edge. In the final forest a root coefficient $\pm2$ directly
gives $2U$ after moving offsets to the other side. For a coefficient
$\pm1$ double the local terms and use the earlier $2v_j$ if present.
Add twice the tree offset to $\sigma_i(2U)$ to obtain $2v_i$.
No division is used. The total size through the final forest is $O(n(R+1))$. Alternatively,
when the final forest's edge offsets have already been computed
from explicit lists, only $O(n)$ operations are required.

For a four-term form $h$ with $\tau_t(h)=0$, all its current free
root coefficients cancel. Future tree operations substitute new
expressions for those roots. They therefore leave the coefficients
of $h$ on seeds and residuals unchanged. In the final forest
\[
 h(v)=a_h^{\mathsf T}z+c_h^{\mathsf T}d,\qquad
 \|a_h\|_1+\|c_h\|_1\le n^5 ,
\]
for large $n$, and $c_h$ vanishes on all residuals of weight above $t$.

\section{A shared algorithm for chronological row bases}\label{r:sec:basis}
We give the linear algebra once for both parts. The input is an
ordered list of \(M\) implicit rows on \(r=\widetilde O(n^{.51})\)
seed variables. A historical forest circuit evaluated on a seed
vector, with residuals and free roots zero, gives scaled coordinate
values. Each row can be tested by summing at most four of these
values with their signs. All coordinates use a common integer
scale that clears their denominators. We assume $M=n^{O(1)}$
and polynomially bounded entries in the scaled coordinate matrix,
as supplied by the two forest constructions. The evaluation costs
\(O(nw)\) in Part~I and \(O(n)\) in the application in Part~II.
The required output is a greedy basis that preserves every prefix
span, together with the minimum-norm solution at each insertion.
In this section $z\in\mathbb R^r$ is the vector of actual seed
values. For prefix matrix $A$ the equations are $Ay=Az$.
Their solution of minimum Euclidean norm is the orthogonal
projection of $z$ onto the row space of $A$. Indeed one may
add exactly the elements of $\ker A$ to $z$, and the squared
norm is minimized by cancelling its kernel component.
The algorithm stores a common positive integer denominator and
real numerators. The output never requires generic real division.

In Section~\ref{r:sec:fresh-project}, take \(M\le M_0\), sort the
comparisons by activation weight with consistent ties, double the
coefficients, and use \(c=6\) below. In
Section~\ref{d:sec:dq-basis-header} the scale is \(L_0\) and \(c\)
is another fixed constant. The arithmetic also works in a specified
order different from the true weight order. Only after the weights
are sorted do we interpret a prefix as an activation threshold.
We need a basis for every prefix at once. Each integer column $q$
representing a row $q^{\mathsf T}$ satisfies $\|q\|_2\le n^c$, and
$|q^{\mathsf T}z|\le n^c u$ for its activation weight $u$, for all
sufficiently large $n$. Set $b=C_3(r+1)w$ for a sufficiently large absolute constant $C_3$.

\subsection{Exact arithmetic with integer coefficients}

An integer of at most $b$ bits can be kept as an exact real. Its
bits can be recovered in $O(b)$ operations by comparing its absolute
value against successive descending powers of two and subtracting
each accepted power. Conversely, bits give the real by doubling and
addition. Multiplying an arbitrary real by such an integer therefore
costs $O(b)$ additions, subtractions and comparisons. Exact division
of integers with an integral quotient of at most $b$ bits also costs
$O(b)$ operations by comparing against doubled multiples of the
absolute divisor in descending order. Stop doubling upon first
exceeding the absolute numerator. Signs are handled separately.
None of these procedures assumes unit-cost conversion from real
registers to words.

Let $A_j$ contain the first $j$ selected independent rows. Define
\[
 D_j=\det(A_j A_j^{\mathsf T}),\quad
 R_j=D_j I-A_j^{\mathsf T}\operatorname{adj}(A_j A_j^{\mathsf T})A_j,
 \qquad D_0=1,\quad R_0=I .
\]
The matrix $R_j$ is integral and $\Pi_j=R_j/D_j$ is the orthogonal
projector onto $\ker A_j$. Hadamard's inequality gives
$1\le D_j\le n^{2cr}$ and $\|R_j\|_2\le D_j$.
When appending an independent row $q^{\mathsf T}$, set $h=R_{j-1}q$.
The Schur complement and the rank-one projection update give
\[
 D_j=q^{\mathsf T}h,\qquad
 R_j=\frac{D_jR_{j-1}-hh^{\mathsf T}}{D_{j-1}} .
\]
Indeed the new determinant is $D_{j-1}q^{\mathsf T}\Pi_{j-1}q$ and
the new projector removes the direction $\Pi_{j-1}q$. The displayed
division is entrywise exact by integrality. All integer intermediates
in this update fit in $b$ bits since $\|h\|_2\le n^{2cr+c}$.
We shall implement the projection in blocks to reduce the exponent in $r$.

\subsection{Blocked projection}
Use local letters $R,D,H$ for matrices and a determinant in this
subsection, independently of the earlier parameters. For $r=0$
the basis and seed vector are empty. Otherwise choose
$a=\lceil\sqrt r\rceil$ as block size and put
$\xi=(1,2^b,\ldots,2^{(r-1)b})^{\mathsf T}$.
When a block begins, let $A$ be all selected rows so far, $D=\det(AA^\top)$ and $R=D\Pi_A$ with $\Pi_A$ the kernel projector. As usual $D=1,R=I$ initially. Freeze $D,R$ for this block and precompute $Rz$ in $O(r^2 b)$ by integer scaling of arbitrary reals.

Let $U$ contain the $k\le a$ independent rows appended in the current block, $\widehat A=[A;U]$, $d=\det(\widehat A\widehat A^\top)$, $H=RU^\top$, and $S=UH$. For $k>0$ define
\[
 B=Dd S^{-1}.
\]
For $k=0$ the matrices are empty and $d=D$. The Gram Schur complement of $AA^\top$ is $S/D$. Consequently $B$ is the bottom-right block of $\operatorname{adj}(\widehat A\widehat A^\top)$ and \emph{integral}. The orthogonal projection formula for projected added rows gives
\[
 \widehat R=d\Pi_{\widehat A},\qquad
 D^2\widehat R=DdR-HBH^\top .
\]
Here all matrices have at most $r$ rows/columns, the entries of all untransformed rows have magnitude at most $n^c$, and the determinants/adjugates are bounded by $n^{O(r)}$ by Hadamard. For the identity, the new kernel inside $\ker A$ is
the orthogonal complement of the columns of $H$ in that space.
Since $R^2=DR$, we have $H^\top H=DS$.
Subtracting $H(DS)^{-1}H^\top$ from $R/D$ and multiplying
by $D^2d$ gives the formula for $k>0$. The case $k=0$
uses a zero correction. Integrality of $\widehat R$
follows from the Gram formula above.

On appending an independent integer row $q_0^\top$ with small coefficients, compute
\[
 h=R q_0,\qquad s=U h,\qquad u=q_0^\top h,
 \qquad v=B s /D,
 \qquad d_+=(D d u-s^\top B s)/D^2 .
\]
Extend $H$ by $h$, and replace $B$ by
\[
 B_+=\begin{pmatrix}(d_+ B+vv^\top)/d&-v\\-v^\top&d\end{pmatrix},\qquad d\leftarrow d_+.
\]
Indeed, the new $S$ is $\left(\begin{smallmatrix}S&s\\s^\top&u\end{smallmatrix}\right)$ and its Schur complement is $u-s^\top S^{-1}s=D d_+/d$. The determinant and block inverse formulas yield exactly these expressions. Every indicated quotient is integral, since $B_+$ is an adjugate block and $d_+$ is a Gram determinant. This includes $v$ by the off-diagonal identity. In particular the upper-right block in the new inverse
multiplied by $Dd_+$ equals
$-Dd_+S^{-1}s/(Dd_+/d)=-Bs/D$, proving that this quotient
can be evaluated before the upper-left block. For an empty
block take $s,v$ empty, $d_+=u$ and $B_+=(D)$.
The prefix test precedes every update, so dependent rows,
including zero rows, never cause a zero denominator. Multiplication of entries of $R$ or $h$ by $O(w)$-bit coefficients costs only $O(w)$ per scalar product term. Time per insertion is $O(r^2w+a^2b)$.

Store the numerator vector and positive denominator
\[
 W_k=D^2 d z-D d (Rz)+H B(H^\top z),\qquad J_k=D^2d.
\]
These equal $D^2(dI-\widehat R)z$ and $D^2d$ respectively, so $W_k/J_k$ is the required minimum-norm solution. The operations on the input reals are all products by known integers and additions. Time $O(ra b)$ per insertion, using the precomputed $Rz$ and matrix-vector order indicated. No division of an arbitrary real is used.
Keep this pair for every insertion, indexed henceforth by the
global prefix length $j$, as $W_j,J_j$. The empty prefix has
numerator zero and denominator one.

\paragraph{Deterministic interval tests.}
At block start also compute $R\xi$ by Horner's rule using $b$
doublings per shift in $O(r^2 b)$ time. At any prefix compute
\[
 (DdR-HBH^\top)\xi=D^2\widehat R\xi
\]
in $O(ra b)$ time by evaluating $H^\top \xi$ by the same rule
and multiplying its entries only by known $O(b)$-bit integers.
No bit extraction is applied to the possibly huge resulting reals.
For any candidate row $q^{\mathsf T}$ the entries of
$q^{\mathsf T}\widehat R$ are integers of magnitude below $2^{b-1}$.
Its highest nonzero term at base $2^b$ dominates all lower terms.
Thus $q^{\mathsf T}D^2\widehat R\xi=0$ exactly when the row is
already spanned. Feed the test vector into the historical forest
circuit with all residuals and free roots zero. Each record test
then takes only the indicated four scaled coordinate values.
Visit a balanced binary interval tree on the ordered records or on each expanded block in
left-first depth-first order. Skip an interval if all its tests are
zero for the current basis. Otherwise descend, inserting the row
when reaching a nonzero leaf. Each prefix of the selected sequence
through any record position spans the original prefix there, since
a skipped row was already in the current span. All right sides are
inner products with the same $z$, so the same linear implications
hold for the equations. Precomputing circuit outputs on all $r$
unit vectors costs $O(nrw)$ in Part~I and $O(nr)$ in the
linear-size forest of Part~II. For this precomputation use the
scaled addition circuit modulo a power of two greater than twice
the largest absolute output coefficient, using its known upper
bound. The signed output is then unique even if intermediate gates
wrap around. The modulus has $O(w)$ bits. The four signed outputs
at each seed position now give a selected row in $O(r)$ word
operations. The large projection tests themselves remain exact
register calculations. Each expanded interval contains a new basis row. There are
$O((r+1)w)$ visited nodes and intervals on the same level are disjoint.

For example, a zero root test on a nonempty list visits just
one node and inserts no row. For the bound in general, charge
every internal node with a nonzero test to its first new row.
One row receives at most one charge per height, and every visited
nonroot node is a child of such a node. When scanning several
expanded blocks, their roots are charged to distinct insertions.
The full interval scans cost $O(Mw)$, and each visited node
needs $O(nw+ra b)$ further operations.

\paragraph{Completing a block.}
When a block fills, materialize $\widehat R$ using the displayed formula and exact integer division. With $s_0=\log_2 7$, partition the outer dimension $r$ into blocks of side $a$, padding to powers of two with zeros, and use Strassen multiplication~\cite{strassen} on these smaller blocks. Both $HB$ and its product with $H^\top$ together cost $O(r^2 a^{s_0-2} b)$ time since the latter takes $O((r/a)^2)$ square multiplications. Every intermediate remains a $b$-bit integer for large enough $C_3$. Each recursion level adds at most constant factors in sums/differences, and the extra growth over $O(\log r)$ levels is polynomial in $r$. One can choose this precision without knowing the
input values. Write $M_*=n^{2cr}$, increasing $c$ to
at least one. Every Gram minor of order $j\le r$ is at
most $n^{2cj}$ in absolute value, by Cauchy--Binet and
Cauchy--Schwarz applied to the two row submatrices.
Thus the determinants, $B$ and $R$ have entries bounded by
$M_*$. The entries of $H$ and $S$ in absolute value are
at most $rM_* n^c$ and $r^2M_*n^{2c}$ respectively.
For example the numerator of $d_+$ is bounded by
$(r^2+r^6)M_*^3 n^{4c}$. The numerators for $B_+$ use the
already divided $v$, itself a subvector of an adjugate.
The other integer expressions involve at most a fixed number of
these factors and polynomially many terms. Hence $b=O((r+1)w)$
suffices, including the extra bits for the products before
division and for the coefficients in the row test.
This precision bound refers to integer multipliers. Values
containing $z$ or the packed vector $\xi$ stay in exact real
registers and are never assumed to fit into $b$ bits. Replace $R,D$ by $\widehat R,d$ and start a fresh block. Total rank and numerator time (including precomputation of all coordinate seed coefficients using unit vectors) is
\[
 O\left((r+1)w(nw+r^2 w+ra b)+Mw^2
        +(r/a+1)r^2 a^{s_0-2} b\right)
 =\widetilde O(nr+M+r^{3.5}+r^{(5+s_0)/2}).
\]
The last exponent is $(5+\log_2 7)/2\approx3.90368$, and $0.51(5+\log_2 7)/2<2$. In the displayed first bound the scan term is $O(Mw^2)$.
In Part~I, $M_0=O(kw^2)$ with $k=\lceil N/w^{C_0}\rceil$
for sufficiently large $C_0$, or with the still smaller sampling
rate of Section~\ref{r:sec:assembly}. Thus $M_0w^2=o(N)$.
In Part~II a direct scan is used only on a sparse list or on
the expanded blocks charged in Lemma~\ref{d:lem:dq-chronological}.
For a list of size $O(n^{2-\epsilon})$ for fixed $\epsilon>0$,
the scan term is again $o(N)$. The other terms are $o(N)$
in both applications. In particular the largest exponent in
the block multiplication cost is
$.51(5+\log_2 7)/2<1.991$, so the polynomial factors in $w$
in the seed bound do not consume its slack. The formula with
$a=\lceil\sqrt r\rceil$ is used only for $r\ge1$. For $r=0$
all rows are zero and the empty answer suffices, with any
requested input scan charged separately.

\section{Computing the projected residues}
\label{r:sec:residues}
For $T=T_h$, take the last basis prefix of weight at most $T$
and the corresponding minimum-norm seed solution $y^*(T)$.
Retain each residual $d_e$ in any stored forest with activation
weight at most $T$ and set all others to zero. With free roots
zero write $v^*(T)$ for the final circuit coordinates before doubling.
For every comparison of valid grid records
\begin{equation}\label{r:eq:local}
 g\le 2^{-14w}T\quad\Longrightarrow\quad
 s^*(u,T)-s^*(v,T)=F ,
\end{equation}
where $s^*$ adds the projected coordinates and $F$ is the
signed difference. In constructing the data, this identity is
required only in the analysis. It follows from
\eqref{r:eq:fresh-local} for the selected valid set and
$K\le 2^{14w}$. The calculation uses all indexed coordinates.

\subsection{Bounding the number of scales needing seed arithmetic}
Let $a_j^\top$ be the $j$-th selected row, $u_j$ its nondecreasing activation weight, $\beta_j=a_j^\top z$, and $y_j$ the minimum-norm solution to this prefix. Let $\sigma_j>0$ be the Euclidean length of $a_j$ projected onto the kernel of the preceding rows. Gram determinant integrality gives $\prod_j\sigma_j^2\ge1$ and $\sigma_j,\|a_j\|\le n^6$, so $\sum_j\log^+(1/\sigma_j)\le6rw$, where $\log^+ x=\max(0,\log_2 x)$ and $\log^+0=0$. Zero-weight rows have zero right side and their solutions are zero up to the first positive weight. For $u_j>0$ let $L_j=\log^+(\|y_j\|_2/u_j)$, and let $\Delta_j=\log_2(u_{j+1}/u_j)$ when there is another row, infinity for the last. By the standard orthogonal correction formula,
\[
 \|y_j\|_2\le\|y_{j-1}\|_2+(|\beta_j|+\|a_j\|_2\|y_{j-1}\|_2)/\sigma_j .
\]
Hence $L_j\le 8w+\log^+(1/\sigma_j)+\max(0,L_{j-1}-\Delta_{j-1})$, taking the final max-term as zero at the first positive row. Sum and telescope to obtain $\sum_{u_j>0}\min(L_j,\Delta_j)=O(rw)$. In particular each $L_j=O(rw)$ by the same argument on its prefix.

For a scale $T$ in $[u_j,u_{j+1})$, ignore all seed contributions if $\|W_j\|_\infty\le 2^{-400w}T J_j$, where $W_j,J_j$ are the stored numerator and denominator for that prefix. This costs $O(b)$ additions/comparisons by scaling $T$ by the integer $J_j$ and precomputing $2^{400w}\|W_j\|_\infty$. Otherwise $\|y_j\|_2>2^{-400w}T$, so since the scales are separated at least geometrically there are at most $1+400w+\min(L_j,\Delta_j)$ scales in this interval needing evaluation. All zero-solution prefixes are ignored. The total is $O(rw)$ scales requiring evaluation.
\subsection{A table of coordinate residues}
Put $K_0=120w$. We require the dyadic approximations $Y_h(v)$
to $v^*(T_h)/T_h$ modulo $2^{K_0}$, with circular error at most
$2^{-300w}$. Work first modulo $2^{K_0+1}$ in units of
$2^{-400w}$, and finally interpret doubled coordinate outputs
in units of $2^{-400w-1}$ modulo $2^{K_0}$. A constant number
of words suffices.

For each nonignored seed prefix and scale compute the scaled
residue of every coordinate of $W_j/J_j$ by binary long division
of $2^{400w}|W_{j,i}|$ by $TJ_j$, keeping the low
$400w+K_0+1$ quotient bits and applying the sign. The underlying
integer part has $O(b)$ bits by $L_j=O(rw)$, so doubling and
descending comparison with subtraction cost $O(b)$ per coordinate.
The total cost of testing and extracting seed residues is
$O(nb+r^2wb)$. At these $O(rw)$ scales run the full historical
addition circuit on these seed residues and zero residuals, costing
$O(nrw^2)$ in all. At other scales the omitted normalized seed
values are at most $2^{-400w}$.

For a nonzero residual $d_e$ in any stored forest use the analogous
$O(w)$ extraction only when
\[
 t_e\le T\le 2^{400w}|d_e| .
\]
Otherwise the residual is inactive or negligible. Since
$|d_e|\le t_e$ and the scales are geometrically separated, each
residual contributes on at most $14$ levels. Find the levels by
binary search and precompute the residues. Distribute each such
contribution to the final forest edges using the explicit term
lists of Section~\ref{r:sec:forest}, including each edge's own
residual. This costs $\widetilde O(nH^2)$ over all levels. The
final forest circuit from already evaluated edge offsets costs
$O(n)$ per level, with seed variables set to zero in this part.
Add the separate seed contribution. The polynomial coefficient
bounds give cumulative error below $2^{-300w}$ at each level,
since each input residue has error at most $2^{-400w}$ and
the modular circuit is exact on the stored grid. Thus the total
cost through this section is $O(N)$.
\section{Scalar names for nested classes of sums}\label{r:sec:phase}
Use any set of valid records satisfying both
\eqref{r:eq:fresh-cover} on positive gaps and \eqref{r:eq:local}
on the specified local gaps. These data are fixed before
the multipliers and shifts below are drawn.
It is important that a name can be computed for a token at a
specified level without first finding its class at coarser levels.

Independently for each $h$ take $\lambda_h$ uniform in
$[1/16,1/8)$ on the grid of mesh $2^{-120w}$. Take independent
shifts $\rho_h$ uniform in $[0,1)$ on the grid of mesh $2^{-600w}$.
Precompute for each input coordinate $v$
\[
  A_h(v)=\sum_{j\le h}\lambda_jY_j(v)\pmod 1.
\]
The multipliers take multiples of $2^{K_0}$ to integers. Thus
the choice of representatives for the modular residues is
irrelevant. All arithmetic here is on dyadic word data of
$O(w)$ bits, with no growth in the number of fractional places
under addition. The total cost is $O(nL+Lw)=O(N)$.

For $Q=2^{80w}$ and $u=(i,j)$ define
\[
 a_h(u)=(A_h(x_i)+A_h(y_j)+\rho_h)\bmod 1,\qquad
 P_h(u)=\lfloor Q a_h(u)\rfloor .
\]
Here extracting leading bits takes constant time. Let $P_0$ be
constant.

\begin{lemma}\label{r:lem:scalar}
Except with probability $O(n^{-7})$, simultaneously for all
valid pairs and all $1\le h\le L$ we have
\begin{align}
 g\le 2^{-91w}T_h &\ \Longrightarrow\ P_h(u)=P_h(v),\label{r:eq:tiny}\\
 P_h(u)=P_h(v) &\ \Longrightarrow\ g\le 17 T_h/Q.\label{r:eq:small}
\end{align}
The partitions are nested intervals of the true order restricted to
the valid set. For a pair first differing at $h$,
\[
        2^{-91w}T_h < g\le 2^{-18w}T_h .
\]
The final classes are exactly the ties. Using a common member
of a parent as reference, a key ordering its children can be
computed in constant time from each member.
\end{lemma}
\begin{proof}
Let $\delta$ denote circular distance modulo one. For
$g\le 2^{-14w}T_h$, \eqref{r:eq:local} applies through level $h$.
The residue error bound therefore gives
\[
 \delta(a_h(u)-a_h(v),\alpha_h F)\le 2^{-290w},\qquad
 \alpha_h=\sum_{j\le h}\lambda_j/T_j,\qquad
 \frac1{16T_h}\le\alpha_h\le\frac1{4T_h}.
\]
For larger gaps pick a covering level $j$ with
$2^{-50w}T_j\le g\le 2^{-18w}T_j$. Necessarily $j<h$.
Fix all other multipliers. The contribution of $\lambda_j$
to the phase difference is, modulo one, $\lambda_j F/T_j$
up to error at most $2^{-298w}$, by \eqref{r:eq:local}.
The possible ideal contributions form a uniform grid in an
arc shorter than $1/4$ of length $g/(16T_j)$. Intersecting
this grid with the arc of radius $32/Q$ about any specified
point has probability $O(T_j/(Qg)+2^{-120w})=O(2^{-30w})$.
This bounds the probability of a phase distance below $24/Q$.
Union bound over $O(n^5)$ pairs and levels. Thus, except on
this event, an equal bin requires the local case, where
$\alpha_h g$ is smaller than $1/4$. The lower bound on
$\alpha_h$ then gives \eqref{r:eq:small}.

Independently, for each token and level, the shift puts its
phase within $2^{-90w}$ of a bin boundary with probability
$O(2^{-10w})$. Take the union over $O(n^3)$ cases. Assume
henceforth that neither failure occurs. The local upper bound
on $\alpha_h$ gives \eqref{r:eq:tiny}. Since
$17T_h/Q < 2^{-91w} T_{h-1}$ for $h>1$, the names are nested.

Any two tokens in a common parent at depth $h-1$ have
$g\le 2^{-18w}T_h$. Indeed a larger gap has a covering level
$j<h$, contradicting \eqref{r:eq:small} at that level. In
particular all positive gaps split by their covering levels,
and equal values always agree. For a reference token $v$ of
the parent use as child key the centered residue
$P_h(u)-P_h(v)\bmod Q$ in $[-Q/2,Q/2)$.
Unwrap at $a_h(v)$, using displacements in $[-1/2,1/2)$.
By the local estimate every displacement has magnitude below
$1/8$. The boundary margin implies that replacing a displacement
by $\alpha_h(s(u)-s(v))$ leaves its bin unchanged. Hence the
centered key equals
\[
 \lfloor Q(a_h(v)+\alpha_h(s(u)-s(v)))\rfloor
               -\lfloor Q a_h(v)\rfloor ,
\]
which is nondecreasing in $s(u)$. Induction from the root gives
convexity, and \eqref{r:eq:tiny} gives the remaining lower bound.
\end{proof}

\addtocontents{toc}{\protect\clearpage}

\clearpage
\renewcommand{\runningpart}{Part II \enspace Derandomization}
\part{Derandomization}\label{part:deterministic}
\section{From independent samples to verified feedback}\label{sec:bridge}

The random bits in Part~I serve several purposes. Some choose
comparisons from which to construct numerical coordinates. Others
choose an ordered sample, select representatives for predicting
class sizes, or decide which candidate cuts a dictionary should
store. The final check is deterministic throughout. To remove the
random bits we must account for all the work preceding that check.

\begin{theorem}[Proposed deterministic bound]\label{d:thm:dq-main}
For arbitrary real lists \(X,Y\) of length \(n\), the construction
of Part~II returns the entire indexed order in deterministic
worst-case \(\Theta(n^2)\) total time in the model of
Section~\ref{sec:model}.
\end{theorem}

\noindent
In this part \(w=\lceil\log_2(2n)\rceil\). The proof uses the
common preliminaries and the arithmetic of
Section~\ref{r:sec:basis}. It requires none of the probabilistic
success events of Part~I. In particular, the nonuniform observation
following Theorem~\ref{r:thm:bits} supplies no advice to the algorithm.

\subsection{What has to change}\label{sec:correspondence}
The following correspondences concern the role of each construction.
The two algorithms need not select the same sample, numerical names,
or cuts on the same instance.

\begin{center}
\small
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.17}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.19\linewidth}>{\raggedright\arraybackslash}p{.35\linewidth}>{\raggedright\arraybackslash}p{.414\linewidth}@{}}
\toprule
\textbf{Task} & \textbf{Randomized construction} &
\textbf{Deterministic replacement}\\
\midrule
Numerical data &
Sorted sample and forward edges (\S\ref{r:sec:fresh-unconditional}) &
Classified differences and signed constraints
(\S\S\ref{d:sec:dq-heavy}--\ref{d:sec:dq-residues})\\
Private levels &
Random lists covering gap scales (\S\ref{r:sec:private-scales}) &
Bounded trials and disjoint witnesses (\S\ref{d:sec:dq-private-learning})\\
Anchors and bins &
Sample counts and random resolution (\S\S\ref{r:sec:resolution}--\ref{r:sec:forecast}) &
Discrepancy bounds and selected shifts (\S\ref{d:sec:dq-anchors})\\
Forecasts &
Independent alternative representations
(\S\ref{r:sec:forecast}) &
Incidence weights and a quadratic form (\S\ref{d:sec:costs})\\
Cuts and lookup &
Common cuts and pilot registrations
(\S\S\ref{r:sec:common-cuts}--\ref{r:sec:register}) &
Certified cuts, fixed predictions and delayed registration
(\S\S\ref{d:sec:cuts}--\ref{d:sec:refine})\\
Finishing &
Certified anchor ranks and bucket sorting (\S\ref{r:sec:fresh-finish}) &
Canonical cutoffs and exact recovery
(\S\S\ref{d:sec:verify}--\ref{d:sec:small})\\
\bottomrule
\end{tabular}
\end{center}

\subsection{Which guarantees survive a change of construction}

\paragraph{From sampled comparisons to within-list differences.}
The bridge between the two numerical constructions is the identity
\[
  (x_i+y_j)-(x_k+y_\ell)
       =(x_i-x_k)-(y_\ell-y_j).
\]
Part~I enforces local equalities on a sparse comparison graph
and proves that they extend to a large subset of the grid.
Its set of valid queries may be known only in the analysis.
In Part~II the right side locates a pair of entries in a merged
difference array. A contiguous chain of adjacent gaps gives the
relevant scale, and signed cancellations supply activated constraints.
The exceptional records are explicitly listed. Constructing the
merged array within the time bound is part of the new recursion.

There is a useful check on the interface between arithmetic and
search. In both \eqref{r:eq:local} and \eqref{d:eq:dq-exact-local},
a sufficiently small gap is preserved \emph{exactly} by projecting
the operands at scale \(T\). Approximations enter when encoding the
projected coordinates. The common row-basis calculation therefore
takes integer coefficients and exact right sides in both applications.
Its direct scan can afford only a sparse list. The dense list in
Part~II requires the simultaneous Gram tests of
Lemma~\ref{d:lem:dq-gram} before the final sparse scan.

\paragraph{What an average over representations can miss.}
The aggregate code of Section~\ref{r:sec:forecast} assigns at most
\(3w\) bits to disjoint intervals on a path of a triple of indices.
Both parts use this counting fact. Suppose, however, that the bad
triples were exactly
\[
           \{(i,l,j):l=f(i)\}\subseteq[n]^3
\]
for some function \(f\). They occupy fraction \(1/n\) of the product,
yet the rule choosing \(l=f(i)\) would fail for every query.
This is a counterexample to inferring a guarantee for an arbitrary
selector from the average alone. It makes no assertion that a
particular input realizes these triples.

In Part~I fresh choices are independent at the points specified in
Lemma~\ref{r:lem:boot-intervals}. In Part~II we retain a distribution
\(g_{iv}\) over prototype classes \(v\) for each active row \(i\).
Lemma~\ref{d:lem:dq-incidence} controls the mass assigned to
exceptional incidences, with a separate grid alternative.
Lemmas~\ref{d:lem:tries-padded} and~\ref{d:lem:tries-kraft}
establish the corresponding cost bounds on the new class system.
The auxiliary probability law on triples remains unconditioned
even when the record used by a query is known to be valid.

\paragraph{Why feedback can be adaptive.}
Let \(G=(g_{iv})\), and let \(D\) contain the nonzero column sums
rounded up to powers of two on its diagonal. Define
\(K=GD^{-1}G^\top\). This matrix has nonnegative entries, row sums
at most one, and
\(x^\top Kx=\|D^{-1/2}G^\top x\|_2^2\).
For a channel \(c\) specifying a column, interval and threshold
\(u_c\), let \(W_c\) be the accumulated nonnegative update vector.
The two quantities to compare are
\[
 S=\frac{1}{N}\sum_c u_c\|W_c\|_1,\qquad
 Q=\frac{1}{N}\sum_c u_c W_c^\top K W_c.
\]
Here \(S\) is a scalar, independent of the notation for an anchor
set elsewhere. The algorithm freezes the predictions at the start
of a row batch. If the rows of a subset \(A\) issue a common update
of size \(r\), the unweighted quadratic form for its channel grows by
\[
       2r\sum_{i\in A}(KW_c)_i
          +r^2\sum_{i,k\in A}K_{ik}.
\]
The first term is controlled by requesting updates only after a
negative test, with inaccurate tests charged separately. The second
requires a bound for \emph{every} subset of the batch, because the
identity of the requesting rows is learned only later.
Lemma~\ref{d:lem:dq-dense-cost} bounds \(Q\) in terms of \(S\).
Conversely, distributing each request over the prototypes and using
their path budgets bounds \(S\) by an error term plus
\(O(\sqrt{wQ})\). Together these estimates give \(S=O(w)\)
under the stated error bounds.

This argument pays for \(O(Nw)\) bits. Producing the bits in
\(O(N)\) word operations is a second obligation.
Lemmas~\ref{d:lem:dq-halving} and~\ref{d:lem:dq-predict} meet it
by selecting whole rows and representing a prediction by short
lists. Lemma~\ref{d:lem:dq-interleave} accounts separately for the
work of searching with those bits.

\paragraph{From local failures to an unconditional algorithm.}
Part~I can afford a binary search on each of \(U\) missed records
when \(\mathbf E U=O(N/w)\), subject to its global success events.
The deterministic argument uses two kinds of recovery. For one
record, Lemma~\ref{d:lem:dq-gate} recovers the exact cutoff and the
depth needed for feedback. For a failed trial on a batch, the
algorithm in Theorem~\ref{d:thm:dq-trials} recovers an entire order
and extracts witnesses to missing marks, except for batches already
charged to inactive operands. Each recovery has its own count.
The first is bounded in Section~\ref{d:sec:dq-schedule} and the
second is applied three times in Section~\ref{d:sec:dq-panel-assembly}.

\subsection{Dependency order of the deterministic algorithm}

The recursive input to a product solver is the merged order of
the two within-list difference arrays, including magnitude
information on adjacent gaps. Sections~\ref{d:sec:dq-quartic}
through~\ref{d:sec:dq-heavy} give the merge and its recursion.
The self-difference recursion ultimately has just four children
of a quarter of the side length. It uses the product solver
only on subproblems with the required merged differences
already in hand.
Sections~\ref{d:sec:denseformal} through~\ref{d:sec:dq-residues}
explain how to extract numerical data for that solver in
$O(N)$ time. In particular the long exact registers are used
to batch certain integer linear computations. The resulting
validity, common-length and sparse-name guarantees are collected
in Proposition~\ref{d:prop:dq-interface}.

The remaining problem is to locate unsorted records in a
hierarchy that can be tested efficiently at a specified depth.
Testing even a logarithmic number of depths per record need
not fit the time budget. Section~\ref{d:sec:dq-private-learning}
allows us to assume short lists of candidate depths on each
operand, subject to a later trial and recovery argument.
Section~\ref{d:sec:dq-anchors} builds representative records
called anchors. A comparison sort of the anchors costs $o(N)$.
The difficult operation is to identify, for every valid
record, a class containing few enough anchors for final sorting.

Here is the structure of the first search. A decrease by a
factor $2^u$ in a class count calls for roughly $u$ bits.
The sum of the true decreases in logarithmic units is at most
$2w$ on a path. To use that bound, the algorithm must budget
bits before seeing the true path. It learns private cuts on rows
and columns for large losses restricted to particular operands.
For common intervals it spreads past observations over the rows
using a positive semidefinite kernel. A quadratic-form argument
pays simultaneously for the updates and all the bit budgets.
The average budget, including wrong predictions, is $O(w)$.
Lemma~\ref{d:lem:dq-interleave} turns this average into a linear
total search cost.

After this step a much narrower problem remains. A later endpoint
can witness the applicability of an earlier cut, so separate
private lists suffice for the second search. Every answer is
tested by a pivot procedure. An explicit failure causes exact
recovery and supplies training data. The analysis bounds failures
only on the queries receiving such feedback. The chronological
composition is in Section~\ref{d:sec:dq-schedule}. Finally
Section~\ref{d:sec:dq-panel-assembly} removes the private-list
assumptions and closes the recursion.

\subsection{The algorithm at a glance}\label{d:sec:dq-program}

The two routines below specify the recursive calls. A
\emph{classified} list carries, beside its sorted entries,
a scale tag on each adjacent gap, as in
\eqref{d:eq:dq-classified}. The subroutine $\mathrm{Merge}$ of
Theorem~\ref{d:thm:dq-merge} combines a constant number of
classified pieces of a complete within-list difference array
or union of such arrays. The subroutine $\mathrm{Product}$,
described below, has no recursive calls.

\paragraph{$\mathrm{Self}(X)$.}
For bounded size return the directly sorted and classified
list of all $x_i-x_j$. Otherwise split $X$ into four equal
blocks $X_1,\ldots,X_4$ and do the following.
\begin{enumerate}
\item Call $D_a=\mathrm{Self}(X_a)$ once per block.
\item For every ordered pair $(a,b)$, relabel $D_b$ as the
self-differences of $-X_b$ by exchanging the two indices of
each difference. Keep a separate copy of the labels of the
second block even when $a=b$. Set $D_{ab}$ to the classified
merge of $D_a$ and this relabeled list.
\item Call $\mathrm{Product}(X_a,-X_b,D_{ab})$ for each pair.
In its output get a tag for every adjacent gap from a range
minimum in $D_{ab}$, then normalize. Return the classified
merge of these sixteen pieces.
\end{enumerate}
If both lists are empty return the empty permutation. Otherwise
append copies at new, larger indices up to the least power of four
at least $n$. Its value is less than $4n$. For the desired order
call $\mathrm{Self}$ separately on $X,Y$, merge the two lists,
call $\mathrm{Product}$ on the original padded operands with
that merge, and erase all terms involving padding.

\paragraph{$\mathrm{Product}(X,Y,D)$.}
Here $D$ is already sorted and classified. Each of the following
operations costs $O(n^2)$ in total at this call.
\begin{enumerate}
\item Use Proposition~\ref{d:prop:dq-interface} to set apart a
small explicit exceptional set. On the remaining records obtain
nested partitions into consecutive classes, and a constant-time
operation for the last common depth of two records. Fix these
partitions for the two merges below.
\item Divide both sides into $f_0$ parts. Sort each resulting
rectangle using the bounded trials of
Theorem~\ref{d:thm:dq-trials} with the conditional solver of
Proposition~\ref{d:prop:dq-product}. Each trial may have its own
local partitions. In a failed trial recover the actual sorted
order, update the marks unless the inactivity rule applies, and proceed to
the next rectangle. Merge by Lemma~\ref{d:lem:dq-panel-merge},
leaving a sequence of classes of size at most $2^{w^{.095}}$
in known order.
\item Divide both sides anew into $f_1$ parts. In each new
rectangle use the existing class order. Resolve its classes by
the denser sample of Lemma~\ref{d:lem:dq-second} and the
small-group procedure of Theorem~\ref{d:thm:dq-fresh-poly},
again with bounded trials. Merge these rectangle orders in
the same way. The resulting classes have size $w^{O(1)}$.
\item Schedule whole classes in batches by
Lemma~\ref{d:lem:dq-whole-batches}. Apply the small-group procedure
with bounded trials one last time, concatenate the orders,
and merge in the exceptional records sorted by comparisons.
\end{enumerate}
Section~\ref{d:sec:dq-panel-assembly} specifies the choices of
$f_0,f_1$ and explains why the losses of the two merges fit the
next steps. The proof of Proposition~\ref{d:prop:dq-product}
gives the order of operations within the first trial routine.

\paragraph{Two checks on the time claim.}
A comparison of two records can access the distance scale in
constant time even when the number of levels is linear in $n$.
This alone would still leave the cost of searching through the
levels. To keep track of this second cost, first read
Lemma~\ref{d:lem:dq-dense-cost} for the total number of bits
spent on the common intervals. Its two inequalities, controlling
a weighted sum of requests by a quadratic form and conversely,
are the reason for using the same matrix for predictions and
updates. Then read Lemmas~\ref{d:lem:dq-predict}
and~\ref{d:lem:dq-interleave} for how the algorithm can actually
form and use the resulting budgets. A second check is to follow
a record whose supplied list misses a split. It can fail a
search, a verification, or even the clock of a trial. The exact
local recovery of Lemma~\ref{d:lem:dq-gate} and the complete
trial recovery of Theorem~\ref{d:thm:dq-trials} have different
cost bounds. Only a verified permutation ever leaves a trial.

\section{Four-factor sums on a sparse list}
\label{d:sec:dq-quartic}

\begin{lemma}[Four-factor sums]\label{d:lem:dq-quartic}
Let each of four index sets have size at most $n\poly(w)$,
where $w=\lceil\log_2(2n)\rceil$. On each index set give
$d=\poly(w)$ arrays of integers of $b=\poly(w)$ bits.
Write their entries $A_{i,t}, B_{j,t}, C_{k,t}, D_{l,t}$
for $0\le t<d$.
Let $\mathcal E$ be an explicit list of $m=O(n^2)$
quadruples $(i,j,k,l)$, possibly repeated.
Then all $d$ integers
\[
       Z_t=\sum_{(i,j,k,l)\in\mathcal E}
              A_{i,t} B_{j,t} C_{k,t} D_{l,t}
\]
can be computed deterministically in $O(m+n^{1.9})$ time
using only the stated word operations and exact real additions,
subtractions and comparisons.
\end{lemma}

\begin{proof}
We can assume $d\ge1$. Use zero-based indices and set
\[
       L=2^{\lfloor 3w/8\rfloor},\qquad
       K=2^{\lfloor w/8\rfloor},\qquad
       Q=2^{10(w+b+1)} .
\]
Group occurrences by $(i,k)$ using a constant number of
radix passes of $\lfloor w/2\rfloor$ bits.
Call a pair heavy if its number of occurrences exceeds $K^2$.
Compute the answers on the two parts separately and add them.

\paragraph{Pairs of multiplicity at most $K^2$.}
Denote the list of these occurrences by $\mathcal E_0$.
For a record $e=(i,j,k,l)\in\mathcal E_0$ put
\[
        r(e)= k\bmod L,\qquad
        s(e)= l\bmod K,\qquad
        h(e)=\lfloor l/K\rfloor.
\]
Partition the incident records at each $i$ into bundles so
that in a bundle each $r$ occurs at most once. In the list
with a fixed $(i,r)$ give its records successive numbers
starting at zero, and group records with the same $(i,\text{number})$.
There are $O(n^{5/8}\poly(w))$ possible $k$ at a fixed $r$,
each used with $i$ at most $K^2=O(n^{1/4})$ times. Thus the total
number of bundles is $O(n^{15/8}\poly(w))$. Counters for
$(i,r)$ and arrays for the bundles, even with the full upper
bounds allocated, suffice for this construction in the
claimed time.

Use exact real registers for integers in radix
$Q$. Choose distinct digit positions by the map
\[
        p(r,s,u,v)=((rK+s)d+v)d+u,\qquad 0\le u,v<d .
\]
In $n\poly(w)$ time prepare the bits of the ordinary integers
$U_i=\sum_{u=0}^{d-1} A_{i,u}Q^u$. Each has $\poly(w)$ bits.
For all $(j,r,s)$ prepare the exact real integers
\[
         V_{j,r,s}=\sum_{v=0}^{d-1}
                    B_{j,v}Q^{p(r,s,0,v)} .
\]
This uses $O(n^{3/2}\poly(w))$ operations. Indeed there are
that many entries, up to polynomial factors in $w$, and
all needed powers of $Q$ can be prepared once by doubling
through exponent $LK d^2$. Scaling each required power by
one known $b$-bit integer takes $O(b+1)$ real operations.

For a bundle $P$ belonging to $i$ form
\[
           W_P=U_i\!
             \sum_{e=(i,j,k,l)\in P} V_{j,r(e),s(e)} .
\]
The additions take $O(m)$ time. The sole multiplication per
bundle uses the known bits of $U_i$, with $\poly(w)$
doublings and signed additions. The coefficient at
$p(r,s,u,v)$ is $A_{i,u}B_{j,v}$ if the unique record with
residue $r$ exists in the bundle and has residue $s$ for its
fourth index. It is zero otherwise.

Initialize an array $H$ to zero. For each occurrence
$e=(i,j,k,l)$ in bundle $P$, do the single addition
\[
                   H_{k,h(e)}\gets H_{k,h(e)}+W_P .
\]
In particular the whole bundle is added each time.
The array has $O(n^{15/8}\poly(w))$ cells.
For each $r,h,t$ compute
\[
              J_{r,h,t}=\sum_{k\equiv r\pmod L}
                          C_{k,t}H_{k,h}.
\]
Over all $t$ this requires only $\poly(w)$ operations per
cell of $H$, by binary integer scaling. For fixed $r,h,t$,
the coefficient in $J_{r,h,t}$ at $p(r,s,t,t)$ is exactly
\[
     \sum_{\substack{e=(i,j,k,l)\in\mathcal E_0\\
                      r(e)=r,\ l=hK+s}}
                      A_{i,t} B_{j,t} C_{k,t}.
\]
Indeed an occurrence contributing to $J_{r,h,t}$ has $r(e)=r$,
so every other record of its bundle lies in positions with
a different first argument of $p$. This is the reason for
retaining separate sums for the $L$ possible residues of $k$.
Multiply each indicated coefficient by $D_{hK+s,t}$ and sum
over $r,h,s$, using zero for an absent fourth index.
This gives the contribution to $Z_t$ from $\mathcal E_0$.

For exact extraction, every coefficient of a $J$ has absolute
value at most $m2^{3b}<Q/4$ for large $n$, since each record
can contribute at most once to a given position. Add
$(Q/2)\sum_{a=0}^{LKd^2-1}Q^a$ to each $J$.
All the resulting digits are nonnegative and smaller than $Q$.
Read the bits with comparisons and subtractions in descending
order of binary powers and undo the bias per digit.
There are $O((nL/K)\poly(w))=O(n^{5/4}\poly(w))$ entries of
$J$, each with at most $O(n^{1/2}\poly(w))$ bits after bias.
The final ordinary integer arithmetic on the recovered digits
also fits $O(n^{7/4}\poly(w))$ time.

\paragraph{Heavy pairs.}
There are $O(n^{7/4})$ of these. For each heavy pair $a=(i,k)$
and every $s\in\{0,\ldots,K-1\}$ precompute
\[
         R_{a,s}=\sum_{t=0}^{d-1} A_{i,t} C_{k,t} Q^{sd+t}
\]
by ordinary integer arithmetic on the small coefficients and
scaling precomputed powers. This costs $O(n^{15/8}\poly(w))$.
For each occurrence with this pair add $R_{a,l\bmod K}$ to a
fresh array cell $G_{j,\lfloor l/K\rfloor}$, initially zero.
There are $O(n^{15/8}\poly(w))$ cells. Form
\[
          T_{h,t}=\sum_j B_{j,t} G_{j,h}.
\]
This again takes $\poly(w)$ operations per cell.
The coefficient at $sd+t$ of $T_{h,t}$ is the sum of
$A_{i,t}B_{j,t}C_{k,t}$ over the heavy-pair occurrences with
$l=hK+s$. Extract as above, multiply by $D_{hK+s,t}$ and sum
over $h,s$. The digit bound is the same, and all these
extractions and final steps cost $O(n\poly(w))$.

The total cost over both parts is
$O(m+n^{15/8}\poly(w))=O(m+n^{1.9})$, with no conversion of
a real register to a word other than the charged bit extraction.
\end{proof}

\section{Deterministic prefix and magnitude probes}
\label{d:sec:dq-probe}

We separate the combinatorial operation used to choose the short
fingerprints. All polynomial bounds in $w=\lceil\log_2(2n)\rceil$
below have fixed exponents. Lists and coordinates can be padded
with zeros.

\paragraph{The contraction used below.}
There are four families of at most $n\poly(w)$ items each.
In family $a$ item $i$ is given by a binary vector
$V^{(a)}_i$ of length $d=\poly(w)$. For an explicit list
$\mathcal E$ of $m=O(n^2)$ quadruples, with multiplicities,
the desired outputs are the $d$ integers
\begin{equation}\label{d:eq:dq-contraction}
 Z_t=\sum_{(i_1,i_2,i_3,i_4)\in\mathcal E}
                  \prod_{a=1}^4 V^{(a)}_{i_a,t},
                  \qquad 0\le t<d .
\end{equation}
Lemma~\ref{d:lem:dq-quartic} computes these counts
deterministically in $O(m+n^{1.9})$ operations in the stated
model. Only one such contraction is used per batch.

\begin{lemma}\label{d:lem:dq-probe}
Fix any $A>0$.
There are $n\poly(w)$ indexed items, and a batch of $m=O(n^2)$
queries, each specifying a signed sum of at most four items.
Each of the following tasks costs $O_A(m+n^{1.9})$
deterministic time, with at most $m/w^A$ arbitrary answers.
\begin{enumerate}
\item Each item has $p=\poly(w)$ integer coordinates of at most
$b=\poly(w)$ bits each. Find the first nonzero coordinate of
the signed sum, with a separate answer for the zero vector.
\item Each item has a real value $Y_i$ and uses a positive unit
$T$. The four items of a query use the same unit. Different
queries may use different units. Write $G$ for the signed sum
and suppose $|Y_i|\le2^b T$ for all items. On queries satisfying
\[
                   T\le |G|\le 2^b T ,
\]
return an index $j\in\{0,\ldots,\lceil b/w\rceil\}$ certifying
\begin{equation}\label{d:eq:dq-probe-bracket}
  2^{w\max(0,j-1)}T\ \le\ |G|\ \le\ 16\cdot 2^{wj}T .
\end{equation}
The input for this task may instead consist of the integers
$\lfloor Y_i/(2^{jw}T)\rfloor$ at these indices.
\end{enumerate}
The exception count applies to the requested answers, with
unpromised queries in the second task counted in $m$ but
requiring no guarantee. If each unit and value is represented
as a real numerator divided by a known positive integer of
$\poly(w)$ bits, all requisite floors can be constructed
within the bound using only addition, subtraction and comparisons
of reals. The list for a later batch may depend on all earlier
answers.
\end{lemma}
\begin{proof}
Use a zero item when necessary and absorb the sign of each
occurrence into a signed copy of the item on its side. For a
negative occurrence in the second task the sign is applied to
the already rounded integer. Such signed copies only double
the item counts.

\paragraph{Tests and parameters.}
We describe a polynomial number of tests per query, which will
be used for analysis and precomputation. In the first task the
test at $t$, $1\le t\le p$, asks whether the first $t$ coordinates
of the sum vanish. In the second task, writing
\[
  G=\sum_{a=1}^4 \epsilon_a Y_{i_a},\qquad
  D_j=\sum_{a=1}^4 \epsilon_a
                \left\lfloor\frac{Y_{i_a}}{2^{jw}T}\right\rfloor ,
\]
the test asks whether $D_j\in\{-5,\ldots,5\}$.
Here $\epsilon_a\in\{-1,1\}$, and
$|D_j-G/(2^{jw}T)|\le 4$.
In particular the answer is yes if $|G|\le 2^{jw}T$ and
no if $|G|\ge 16\cdot 2^{jw}T$. For promised queries the last
answer is yes. If $j$ is the first yes, these implications and
$|G|\ge T$ prove \eqref{d:eq:dq-probe-bracket}. The exact answers
are monotone, since at most one index is in the intermediate
range and $2^w>16$.

Choose $R=w^{C}$ for a fixed positive integer $C$ sufficiently
large in terms of the polynomial bounds and $A$.
Take $R$ distinct primes in $(R,R^2]$ by enumeration.
For completeness, $\binom{2u}{u}\ge2^{2u}/(2u+1)$ and
the contribution of each prime to this binomial coefficient
is at most $2u$, by the factorial valuations. Taking
$u=\lfloor R^2/2\rfloor$ gives more than $2R$ primes at most
$R^2$ for sufficiently large $R$. A sieve or even trial division
here costs $\poly(w)$.

\paragraph{Short additive tests.}
In the first task a parameter consists of a prime $P$ in this
list and $\alpha\in\{0,\ldots,P-1\}$. For item $i$ with
coordinates $u_{i,r}$ use at index $t$ the residue
\[
     h_t(i)=\sum_{r=1}^t u_{i,r}\alpha^{r-1}\pmod P .
\]
The short test asks if the signed sum of the four residues is
zero modulo $P$. In the second task a parameter is just $P$.
Use the residues of the individual floors and test membership
of the signed sum modulo $P$ in the eleven indicated residues.
In either case a true yes always gives a short yes.

Consider a uniform prime from the list and, when applicable,
a uniform $\alpha$ in that prime field. For a true no in the
first task, fix one nonzero coordinate of the prefix sum.
Its absolute value is below $2^{b+3}$, so at most $b+3$ of
the primes divide it. At every other prime the polynomial
being evaluated is nonzero and has at most $p-1$ roots.
The probability of a false yes is at most $(b+3+p)/R$.
In the second task each true no has all eleven
$D_j-h$, $-5\le h\le5$, nonzero and smaller than $2^{b+5}$
in absolute value for $b\ge1$. The false yes probability is
at most $11(b+5)/R$. Choose $C$ large enough that in either
task the sum of these error bounds over the indices of a
single query is at most $w^{-A}$. This probability calculation
is used solely to prove the existence of a parameter.

\paragraph{Choosing a parameter by one contraction.}
For every parameter and index, count the short yes answers on
the entire batch. Such a count is a sum of quantities of
the form \eqref{d:eq:dq-contraction}. Indeed enumerate the
quadruples $(c_1,c_2,c_3,c_4)$ of residues modulo $P$ whose
sum passes the short test. In the corresponding column put
the bit testing equality of an item's signed residue to
$c_a$ in role $a$. For the fixed parameter and index a query
contributes to exactly one column if it passes, and to none
otherwise. Concatenate all these columns, even across primes.
Their number is $\poly(w)$, so the explicit item tables take
$n\poly(w)$ preparation time and one contraction supplies
all counts. The incidence list has just one quadruple per
query, shared by all columns.

Select a parameter minimizing the total short yes count over
all indices. The number of true yes answers is independent
of the parameter, and every one was counted. The chosen
parameter therefore minimizes the number of false yes answers
as well, without needing any exact outcomes. By the preceding
averaging bound at most $m/w^A$ queries have even one erroneous
test. The reasoning includes all tests, irrespective of the
search paths that will actually be followed.

\paragraph{Answering the batch.}
For the selected parameter, use a balanced search tree of
degree at most $\lfloor w^{1/8}\rfloor$ on the ordered indices,
taking equally spaced subdivision boundaries. There are
$O(1)$ levels since the index count is $\poly(w)$.
At each node store for each signed item the packed residues
at its boundary indices. A shared table on four such words
returns the first boundary with a no in the first task or
with a yes in the second, including an end sentinel when
none qualifies. This determines the next range, with the
usual terminal check for the absence of any nonzero coordinate.
One can pad leaves and explicitly store each boundary's
successor state. The four packed fields and the current node
index use $O(w^{1/8}\log w)=o(w)$ bits. Exhaustive table
construction costs $2^{o(w)}\poly(w)$, and the item tables
take $n\poly(w)$ work. A query uses constant time even if
some tests are incorrect. On queries with no erroneous tests,
monotonicity proves the desired result.

For the promised representation of the numerical input in the
second task, clear the integer denominators by multiplying each
real numerator by a known integer, using binary doubling and
addition. Obtain the floors by integer long division of the
resulting reals: compare against doubled multiples of the
denominator in descending order and subtract accepted multiples.
Only $O(b+1)$ bits of quotient are needed. For a negative
numerator, round the absolute quotient up when the remainder
is nonzero and negate it. Thus all item and index preparations
cost $n\poly(w)$ with no operation extracting the integer part
of an arbitrary real as a unit step. Since the choice of
parameter uses the actual batch, the same proof works for
adaptively supplied later batches.
\end{proof}

\section{Two lattice computations for short lists}
\label{d:sec:lllsmall}

We give the details to specify exactly what operations are
required on the input reals. We use the classical LLL theorem
\cite{lll}: for an integer basis of rank $q$, reduction with
parameter $3/4$ runs in polynomial bit time and gives a first
vector of length at most $2^{(q-1)/4}$ times the $q$-th root of
the lattice determinant. Its Gram--Schmidt vectors satisfy
$\|b_i^*\|_2\le\sqrt 2\|b_{i+1}^*\|_2$.

\paragraph{Row extraction.}
Given $z\in\mathbb R^r$, an integer $B\ge1$ and a real $T\ge0$, put
\[
       C_0=2^{10}(r+1)^2B,\qquad
       Q=(2^{r+10}C_0)^{r+1}.
\]
For $r=0$ the row list is empty. Otherwise maintain a matrix $A$
of independent integer rows, initially empty. Before each step let
\[
 z'=z-A^\top(AA^\top)^{-1}Az,\qquad M=\|z'\|_\infty,
\]
using $z'=z$ for the empty matrix. Stop if $M\le4QT$.
Otherwise find an integer $1\le q\le Q$ and integer vector $a$
satisfying
\[
                 \|a-qz'/M\|_\infty\le 1/C_0 .
\]
Indeed approximate $z'/M$ by $v/Q$, with integer $v$ and
coordinate errors at most $1/Q$. The rank-$(r+1)$ lattice with
generators $(1,v)$ and $(0,Qe_i)$ has determinant $Q^r$.
Its first LLL vector $(q,f)$ has length at most
$2^{r/4}Q^{r/(r+1)}\le Q/(1024C_0)$. Its first coordinate
cannot be zero since then a nonzero vector would have length
at least $Q$. Negating if necessary gives $q>0$. Use
$a=(qv-f)/Q$ to obtain the required approximation.

Append $a^\top$ to $A$. This increases rank since $qz'/M$
is orthogonal to all earlier rows and has norm at least one,
while the approximation error in Euclidean norm is less than one.
The next orthogonal residual has norm at most
$M\sqrt r/(qC_0)$, since $(M/q)a$ approximates $z'$ to that
accuracy. In particular $M$ strictly decreases, and at most $r$
rows are extracted.

For each $u\in\mathbb Z^r$ with $\|u\|_\infty\le B$ which is annihilated
by all previous rows, one has $z^\top u=(z')^\top u$. If
$|z^\top u|\le T$, the current integer $a^\top u$ must vanish,
since its magnitude is bounded by $qT/M+rB/C_0<1/2$. If it does
not vanish, then
\[
                    |z^\top u|\ge M/(2Q).
\]
All row entries have magnitude at most $Q+1$. Rational matrices
for the projections have numerators and common denominators of
bit length polynomial in $r,\log(2B)$ by the determinant bound,
and can be found by exact rational elimination. Each projection
is formed from the original $z$ using these coefficients and
a common positive denominator. Integer multiples of input reals
are formed by binary doubling and addition. The approximation of
$z'/M$ uses binary long division by comparisons and subtraction
on numerators with common denominator, and needs only
$O(\log Q)$ steps per coordinate since each ratio lies in
$[-1,1]$. All comparisons with $T$ clear denominators. Thus
the computation uses $\operatorname{poly}(r+1,\log(2B))$ operations and never
extracts an unbounded quotient in one step.

\begin{lemma}\label{d:lem:relaxed}
For $z\in\mathbb R^k$, $x\in\mathbb R$ and $T\ge0$ there is a deterministic
test in $\operatorname{poly}(k+1)$ time which never rejects when there exists
$u\in\mathbb Z^k$ satisfying $\|u\|_\infty\le1$ and
$|x-z^\top u|\le T$. Whenever it accepts it returns an integer
vector $\widehat u$ with
\[
     \|\widehat u\|_\infty\le 2^{O(k+1)},\qquad
     |x-z^\top\widehat u|\le 2^{O((k+1)^2)}T .
\]
\end{lemma}
\begin{proof}
Use the direct test for $k=0$. Otherwise apply row extraction to
$(z,-x)$ with $r=k+1$, $B=1$ and tolerance $T$. Write its final
matrix as $(A_0,a_0)$ with last column $a_0$. If a feasible $u$
exists, the preceding induction yields $A_0u=-a_0$. Set
$L=2^{2r}r$ and consider the integer lattice
\[
          \{(t,LA_0t):t\in\mathbb Z^k\}
\]
and target $(0,-La_0)$. Feasibility implies distance at most
$\sqrt k$. Apply nearest-plane rounding \cite{babai} to an
LLL-reduced basis of this lattice. Accept if the returned lattice
point has distance strictly smaller than $L$.

For completeness, whenever the optimum distance is $\rho$, this
rounding has distance at most $2^{k/2}\rho$. Round the target's
coefficient along the last Gram--Schmidt direction to the nearest
integer, subtract that basis multiple, and repeat backwards.
If this differs from an optimum vector, let $j$ be the largest
index at which they choose different basis coefficients.
Then $\rho\ge\|b_j^*\|_2/2$, by the rounding rule. Along directions
above $j$ and perpendicular to the span the two errors agree,
while the squared error along directions $1$ through $j$ is at
most $\sum_{i\le j}\|b_i^*\|_2^2/4\le(2^j-1)\rho^2$ by the LLL
inequality. This proves the bound. All operations use rational
numbers of polynomial bit length. In particular at each of the
$k$ rounding steps the size of the current integer target can grow
by at most a factor polynomial in the magnitudes of the reduced
basis and its rational Gram--Schmidt coefficients, whose bit
lengths are polynomially bounded.

Since $2^{k/2}\sqrt k<L$, the test never rejects a feasible input.
On acceptance the last coordinates of the lattice point must
equal the target's last coordinates exactly. Its first coordinates
$\widehat u$ have norm less than $L$. Hence $(\widehat u,1)$ is
annihilated by all extracted rows. The final projection residual
has maximum norm at most $4QT$, so
$|x-z^\top\widehat u|\le 4rLQT$. This has the claimed size.
\end{proof}

\section{Short coordinates for the gaps of bounded pair multiplicity}
\label{d:sec:dq-light}

Write $w=\lceil\log_2(2n)\rceil$ and $N=n^2$.
A list of $M=O(N)$ edges uses four roles with separate copies of
the indices, at most $n$ indices per role. Give each vertex $v$ its
signed real value $a_v$. Write
\[
                  g_e=\left|\sum_{v\in e}a_v\right|.
\]
Every pair of roles and pair of indices occurs together on
at most $D'=\poly(w)$ edges. We seek magnitude information about
the positive $g_e$. The construction up to the short probes uses
only addition, subtraction and comparison on real registers.

\begin{lemma}[Reduction to short probes]\label{d:lem:dq-light}
Under Lemma~\ref{d:lem:dq-probe}, in deterministic $O(N)$ time
one can give every positive gap a tag, with
$O(n\poly(w))$ different tags, except for an explicit
list of $O(N/w^4)$ edges. Any two gaps of the same tag have
ratio at most $2^{10w}$.
\end{lemma}

We give the reduction. Remove zero gaps explicitly. Pass over
the remaining edges in stages. In a stage starting with $m_0>N/w^4$
edges, at least half will be treated. Set edges failing
the final verification of their probes aside permanently. Use
the remaining untreated edges as the next stage.
There are $O(\log w)$ stages, their starting sizes have sum
$O(N)$, and the costs apart from these sizes are
$n^{1.9}\poly(w)$ in total. Leave the final at most
$N/w^4$ untreated edges on the exception list.
The estimates also work with any fixed exponent in
place of four, upon increasing the accuracy of the probes.

\paragraph{Peeling with thresholds depending on the initial degrees.}
Let $r=4n$ be the number of vertices including unused ones and
write $d_v=\lceil(\deg(v)+m_0/r)/64\rceil$, using degrees at
the start of the stage. At each live vertex maintain a threshold.
Initially and at a rebuild take the $2d_v$-th smallest gap of a
live incident edge, breaking ties by index. If fewer remain
take the threshold to be infinite. In the finite case keep
the first $2d_v$ edges as witnesses. Rebuild when $d_v$ of them
have disappeared. Always remove a vertex of largest current
threshold and assign to it all still live incident edges,
retiring these edges. Tie breaking between vertices is fixed.
Store the running minimum $\lambda$ of the removed thresholds
including the current one as the radius $\lambda_v$ of the
removed vertex. Drop from this stage every edge
of the current assignment with gap smaller than $\lambda$.
If the threshold is finite, all remaining live edges below it
were among the witnesses the last time it was built. Otherwise
fewer than $2d_v$ edges remain. Thus fewer than
$2\sum_v d_v\le 10m_0/64+2r\le m_0/2$ edges are dropped.

A vertex needs at most $1+\deg(v)/d_v\le65$ constructions of
its threshold. Linear-time selection, explicit incidence lists
and a maximum priority queue give $O(m_0+nw)$ time.
For each vertex $v$ removed with finite running minimum
$\lambda_v$, consider the live set just before the first
attainment of this minimum. Every vertex $u$ in the set had at
least $d_u$ witnesses of gap at most $\lambda_v$.
Every such vertex is assigned a finite radius at most $\lambda_v$.
Put $d_0=\min_v d_v=\Omega(n/\poly(w))$.
Every edge retained in this stage has all its vertices
of finite radius, with $\max_{v\in e}\lambda_v\le g_e$.

\paragraph{A coupling for coordinates with finite radii.}
Use an alphabet of $m=8n$ literals consisting of both signs of
every role label. Unused labels can have value zero. We identify a literal with its real value in
arithmetic expressions and separately with its label in counting.
Each finite-radius literal $v$ has at least $d_0$ signed transitions
\[
          v=a+b+c+\epsilon,\qquad |\epsilon|\le\lambda_v,
          \qquad \lambda_c\le\lambda_v .
\]
To see this take the live edges just before the first attainment
of this running minimum. At that point all remaining labels have
at least $d_0$ incident gaps at most this minimum. Every coordinate
in those edges is assigned radius at most the minimum at its
subsequent removal. Signs come from solving the gap identity for
the chosen literal. Use a fixed ordering of the other roles and
fix $d_0$ such transitions per literal. For fixed $v$ each of
$a,b,c$ has multiplicity at most $D'$. For fixed $(a,c)$ or
$(b,c)$ there are at most $F=8D'$ transitions in total, allowing
the choices of starting label and sign.

From each finite-radius literal walk $\ell=w$ steps, choosing
uniformly among its transitions, emitting $a,b$ and continuing
from $c$. Put $\beta=mF/d_0$. Each terminal distribution $\mu_v$
has maximum atom at most $\beta/m$. In nondecreasing order of
radius choose anchors greedily, adding $v$ only if its inner
product with every existing anchor distribution is less than
$1/(2m)$. There are at most $2\beta$ anchors since for $r$
selected distributions
\[
 r^2/m\le\|\textstyle\sum\mu\|_2^2
       \le r\beta/m+r(r-1)/(2m).
\]
Each start has an anchor $h$ of no larger radius whose independent
walk meets it at the terminal with probability at least $1/(2m)$.
A newly selected anchor uses itself.

Condition these two walks on such a meeting. Write $A_1$ for the
first walk's $a$ outputs followed by the negatives of the second
walk's $a$ outputs, and $A_2$ for the negatives of the first walk's
$b$ outputs followed by the second walk's $b$ outputs. With
$s=2\ell$ their sums satisfy
\[
      |\textstyle\sum A_1-\sum A_2-(v-h)|\le s\lambda_v.
\]
For $k<s$ prescribed positions of $A_1$, any particular prescription
has probability at most $2\beta(F\beta/m)^k$. Indeed on a walk
having a free position, up to its last such position the prescribed
steps each cost $\beta/m$ in total mass. The free step costs a
further $\beta/m$ in maximum atom. Every subsequent prescribed
step multiplies this maximum by at most $F/d_0\le F\beta/m$, by
the bound for $(a,c)$. Multiply by the total prescribed mass on
the other walk and sum over matching terminals. Conditioning costs
at most $2m$. For $k=s$ the forward bound alone gives
$2m(\beta/m)^s$. The same argument applies to $A_2$.

Pad each tuple by the same independent uniform literals to length
$P=\lceil 10^6(1+F)^2(1+\beta)^2s^2\rceil$ and independently
permute the two padded tuples. Each marginal is within total
variation $1/100$ of the uniform law. To verify this, view a
permutation as injecting the $s$ special positions uniformly in
$P$ slots. For two independent injections overlapping in $k$ slots,
the inner product of the two corresponding likelihood ratios
against the uniform law is $m^k$ times the agreement probability
of independent special tuples on the overlapping slots, by
summing over all other coordinates. In particular it is one
when $k=0$. The probability of overlap at least $k$ is at most
$(s^2/(P-s))^k$ by a union bound. Thus the chi-square divergence
of each marginal from the uniform law is bounded by
\[
 2\beta\sum_{k=1}^{s-1}(F\beta s^2/(P-s))^k
   +2m(\beta s^2/(P-s))^s<10^{-4}.
\]
Here $s=2w$ absorbs the factor $m=8n$ in the last term.
Cauchy--Schwarz gives the claimed variation bound.

Let $Z$ be the sum of the literals of a uniform word of length
$P$ plus a sum of all anchors with independent uniform integer
coefficients from $1$ to $1000$. Couple each padded marginal to
uniform with disagreement probability at most $.01$. This can be
done conditionally on the two padded words, using each marginal's
maximal coupling. Use independent anchor counters, identical
in the two copies except that the coefficient of the designated
anchor $h$ in the first copy is one greater cyclically. The
resulting copies of this \emph{same} law satisfy
\[
             |Z_1-Z_2-v|\le s\lambda_v
\]
with probability at least $.97$. Also the entropy in bits obeys
$\mathcal H(Z)\le P\log_2 m+2\beta\log_2(1000)=\poly(w)$.
None of these distributions or transitions need be computed.

\paragraph{Greedy common directions.}
Process the finite-radius coordinates in nondecreasing radius.
For each $v$ test whether it can be approximated by the already
selected directions with integer coefficients bounded by one
and tolerance $200s\lambda_v$. Use the relaxed test in
Lemma~\ref{d:lem:relaxed} which never rejects a feasible instance.
Append $v$ exactly on rejection, and on acceptance save the
returned representation. Each selected coordinate represents
itself by a unit vector.

To bound the number of selected values $v_i$, let $W_i$ be
$100s\lambda_{v_i}$ rounded upwards to a power of two, or zero
at zero radius. This rounding is only for analysis. For independent
fair bits $\xi_i$ put $D_i=\sum_{j\le i}\xi_jv_j$ and let $U_i$
be independent uniform noise on $[0,W_i]$, zero at zero width.
Use fresh bits and noise independent of $Z$.
The bit $\xi_i$ is determined by $D_i+U_i$, since differences
of earlier subset sums have coefficients in $\{-1,0,1\}$ and
rejection excludes error at most $W_i$.
Consider the mutual information $I(Z;Z+D_i+U_i)$, initially at
most $\mathcal H(Z)$. Increasing the noise scale before appending
each new bit cannot increase this mutual information, because
the new noise law is a convolution of the old one with independent
noise, using the integral ratio of positive widths. From width
zero this follows by simply adding the new uniform noise.
For $Y=Z+D_i+U_i$ the subsequent decrease is
\[
 I(Z;Y\mid \xi_i)-I(Z;Y)=I(\xi_i;Z\mid Y)=
       \mathcal H(\xi_i\mid Y)\ge .95.
\]
Here conditioning on $\xi_i$ restores the experiment before
adding the bit up to a known translation. The chain rule uses
independence and the recovery of $\xi_i$ from $Y,Z$.
The laws conditional on the bit overlap in mass at least $.95$
by the coupling for $v_i$ and the overlap of the translated
uniform intervals. In detail, use the same earlier bits on both
sides and couple the two translates of uniform noise maximally.
On the coupling success event their interval overlap is at least
$.99$ of the width, or is exact at width zero. On the common
mixture component of the two conditional laws the bit is fair.
Thus the number of selected directions is polynomial in $w$.

The auxiliary algorithms in Section~\ref{d:sec:lllsmall} now give
a representation $a=z^\top u_a+r_a$ for every finite-radius
operand with $\|u_a\|_\infty\le B$ and $|r_a|\le C\lambda_a$,
where $\log(2B)$ and $\log(2C)$ are polynomial in $w$.
For example, in dimension $k$, take the least power of two at least
$2^{2(k+1)}(k+1)$ for $B$. For $C$ take the least power of two at
least $200s\cdot 4(k+1)2^{2(k+1)}(k+1)Q_{k+1}$, where
$Q_{k+1}$ is the row-extraction bound at dimension $k+1$
and coefficient bound one. Take the maximum with one and
pad coefficient vectors by zeros. This takes $n\poly(w)$ operations after peeling.

\paragraph{Dividing the probes into two ranges.}
Write $k$ for the length of $z$, appending one zero component
if necessary to have $k\ge1$.
For a retained edge write $F=\sum a_v$, $g=|F|>0$,
$u=\sum u_v$, $H=\max\lambda_v$. The sums and maxima are
over the four vertices. Then
\[
            H\le g,\qquad |F-z^\top u|\le4CH .
\]
Group positive radii by taking the largest remaining radius
$p$ and removing all radii in $(p/R,p]$, with $R$ a power of
two between $1024C$ and $2048C$. The number of bins is $O(n)$.
The bin for $H>0$ follows from a vertex of maximum radius.

Apply the row extraction in Section~\ref{d:sec:lllsmall}
to $z$ with coefficient bound $4B$ and zero tolerance.
Let $Q$ denote its denominator bound. Write $b_j$ for the
extracted integer rows, and $z'_j,M_j$ for the residual
and maximum norm just before row $j$, with a final zero
residual and maximum. As long as $b_i u=0$ for $i<j$ we have
$z^\top u=(z'_j)^\top u$. Also
\[
 b_j u\ne0 \ \Longrightarrow\
 M_j/(2Q)\le |z^\top u|\le4kB M_j
 \quad\text{if every earlier row vanishes on }u.
\]
All these vectors, including the integer arrays $(b_j u_v)_j$,
can be prepared for every vertex in $n\poly(w)$ time.
The residual vectors use a common positive integer denominator
for each $j$, with $\poly(w)$ bits.

If $H=0$ or $g>16Cp$ in the bin for $H$, use
Lemma~\ref{d:lem:dq-probe} to find the first nonzero $b_j u$
by summing the four arrays. In this range
$|F-z^\top u|<g/4$, so a correct answer must have a nonzero
row. Put $T=M_j/(2Q)$. Apply the magnitude probe to the
four values $(z'_j)^\top u_v$ with common unit $T$.
Their absolute values are at most $kBM_j$ and their sum
has absolute value at least $T$. Only $\poly(w)$ choices
of $j$ occur in this preparation. A missing row is handled
as a failed probe.

For $0<H$ and $g\le16Cp$, let $j$ be the first index
with $M_j\le 64QCp$, allowing the terminal zero residual.
Every earlier row vanishes on $u$, since
$|z^\top u|\le20Cp$. Use unit $T=p/(2R)$.
For each vertex take the sum of these two contributions:
\begin{itemize}
\item Use $(z'_j)^\top u_v$ if
$M_j\ge p/(100 kB R)$, otherwise zero.
\item Use $r_v$ if $\lambda_v>p/R^2$, otherwise zero.
\end{itemize}
Omission changes the combined value by at most
\[
           4p/(100R)+4Cp/R^2<p/(8R)<g/8 .
\]
Thus the computed sum has absolute value at least $T$.
Each operand divided by $T$ has magnitude at most
$2R(64kBQC+C)$. For both ranges take the least integer
$b$ with $2^b\ge\max\{8kBQ,8R(64kBQC+C)\}$. This gives
$b=\poly(w)$ and bounds
the four-term sum in units of $T$ as well. In the first
range the upper bounds apply even to a wrongly returned
nonzero row, since its own $M_j$ defines its unit.
For each fixed nonzero $M_j$, only $\poly(w)$ bins meet both
inequalities on it, since their upper endpoints fall by
factors of at least $R$. On these bins prepare data for
every vertex with $\lambda_v\le p$. In every other bin the
only values needed are zero and $r_v$ for vertices in that
bin or the next bin. Supply a zero item for each bin.
The comparison to $p/R^2$ can be made by bin numbers together
with precomputed tests for the current and preceding bins.
It follows that $O(n\poly(w))$ items suffice. For each bin tabulate its first admissible
index $j$ and the corresponding unit. Similarly tabulate
the unit associated to each possible first nonzero row in
the other range. Doing this once per stage costs only
$n\poly(w)$. Use just one magnitude batch on this range as well.

\paragraph{Verification without division.}
For each answer to a magnitude probe, take the proposed
interval in \eqref{d:eq:dq-probe-bracket}, halve its lower
endpoint and double its upper endpoint. Use the stage, range,
unit identifier and index as the tag. Check the original
$g$ against both endpoints. The expanded interval contains
$g$ whenever the required answers were correct. It has ratio
at most $64\cdot 2^w$. The set of possible units has size
$O(n\poly(w))$. All of their denominators divide a single
positive integer of $\poly(w)$ bits, by taking the product
over the $\poly(w)$ row indices and the common power-of-two
and $Q$ factors. Each $p$ is an actual gap. Include a factor
two for the expansion. Precompute all endpoints and all input
values scaled by this integer in $n\poly(w)$ time, so that
each check costs constant time. The same technique applies to
$16Cp$ and all nonintegral bounds used to select ranges.
Within the preparation, rational multiples with $\poly(w)$-bit
integer factors are implemented by clearing denominators
and using repeated doubling and addition.

Use probe accuracy $A=7$ in each batch. The number of failed
checks over the stage is $O(m_0/w^7)$, including records
whose wrong first index gave an unpromised magnitude query.
This proves Lemma~\ref{d:lem:dq-light}.

\section{Merging classified lists of differences}
\label{d:sec:dq-heavy}

A \emph{classification} of the adjacent gaps of an ordered list
gives every zero gap a special tag. Each positive gap $g$ gets
an index in a common descending list of positive numbers $m_t$
satisfying
\begin{equation}\label{d:eq:dq-classified}
               2^{-30w} m_t\le g\le m_t,\qquad
               m_{t+1}<2^{-30w}m_t .
\end{equation}
We allow a list to be empty. Here $w=\lceil\log_2(2n)\rceil$,
$N=n^2$. An occurrence retains its original indices.
Ignore unused markers, compacting the used indices in order
by radix sorting their occurrences. For a piece of differences
on $O(n)$ inputs, select one actual gap per used marker.
Let $w'$ be that piece's classification parameter. Within each
parity of the compacted indices successive selected gaps decrease
by a factor greater than $2^{30w'}$. The subset-sum count below
thus gives $O(n)$ used markers even when the supplied markers
are not themselves gaps.

\begin{lemma}[Normalization]\label{d:lem:dq-normalize}
Consider $O(N)$ positive gaps, each an absolute four-term
sum of signed operands among $O(n)$ inputs. Suppose that all
but $O(N/w^4)$ of them have been assigned one of
$n\poly(w)$ tags such that the ratio between gaps of the
same tag is at most $2^{Cw}$, for a fixed positive integer
$C$. The exceptions must be identified. A classification
with $O(n)$ levels, satisfying \eqref{d:eq:dq-classified},
can be computed in deterministic $O(N)$ time.
\end{lemma}
\begin{proof}
For each nonempty tag find its largest gap $p$, in a single
pass. Subdivide the tag by tests against $p2^{-jw}$,
$0\le j\le C$, implemented by multiplying all original inputs
by the corresponding powers of two in advance and scaling
the queried gap up. This takes constant time per item.
Subtags have ratio at most $2^w$. Take the maximum within
each subtag and add all exceptions as individual maxima.
Sort the resulting $O(n\poly(w)+N/w^4)$ maxima. Greedily take the largest remaining maximum as $m_t$,
assigning to it all remaining maxima at least $2^{-30w}m_t$.
An item whose subtag is assigned to $m_t$ lies in
$[2^{-31w}m_t,m_t]$. This first list is temporary.

Process the temporary buckets in their order, first collecting
all their actual gaps into ordered slabs
$(m_{t+1},m_t]$, with $m_{L+1}=0$. A gap in bucket $t$ can
only be in slab $t$ or $t+1$. Each slab $t$ has all its items
between $2^{-31w}m_t$ and $m_t$. Indeed items put there from
bucket $t-1$ are at least $2^{-31w}m_{t-1}$.
Now run the exact greedy rule in descending order of slabs,
keeping the last chosen marker from the preceding slabs.
First scan to assign every gap at least $2^{-30w}$ times
that marker, if it exists. If gaps remain, find the maximum
among them, take it as the next marker, and scan to assign
all gaps at least $2^{-30w}$ times it. Repeat the maximum
and assignment scans on the unassigned part until this slab
is exhausted, passing the last marker to the next slab. At most two new
markers occur per slab, since their mutual ratios exceed
$2^{30w}$ and the slab has ratio at most $2^{31w}$. Thus
this costs linear time in the total number of gaps.
All needed scaled comparisons again use precomputed
multiples of the original inputs.

For either list of markers the subset sums of its $L$ members
are distinct, since every member exceeds the sum of all
smaller ones. If $r=O(n)$ is the number of original inputs,
count the integer coefficient vectors of $\ell_1$ norm at most
$4L$ to get
\[
                 2^L\le 2^r\binom{r+4L}{r}.
\]
Taking logarithms and using $\binom ab\le(ea/b)^b$ yields
$L=O(r)$, as claimed.
\end{proof}

\paragraph{Distances within a piece.}
For any classified piece of length $O(N)$, preprocess range
minima of the positive level indices, giving zero gaps index
infinity. A minimum determines the largest marker $m_t$
in that range. For two entries in order, their distance $d$
is zero if all intervening gaps are zero and otherwise
\begin{equation}\label{d:eq:dq-samepiece}
         2^{-30w}m_t\le d\le 2^{3w}m_t .
\end{equation}
The same bound holds for pieces classified using smaller
parameters $w'\le w$. For linear-time preprocessing, construct
the Cartesian tree by the monotone stack algorithm, with fixed
tie breaking. The lowest common ancestor of the endpoints
gives a range minimum. On an Euler depth sequence split into
blocks of length $\lfloor w/4\rfloor$, tabulate all internal
queries by the $\pm1$ patterns in $2^{w/4}\poly(w)$ time.
Precompute minima over all power-of-two lengths of whole
blocks in $O(N)$ time and use two overlapping such intervals
and at most two partial blocks per query. The tables are
shared across the constant number of pieces.

\begin{theorem}[Merging differences]\label{d:thm:dq-merge}
Let $D$ consist of all ordered differences within each of a
constant number of input arrays of total length $O(n)$.
Suppose $D$ is partitioned into a constant number of sorted
pieces with classifications as above. The full sorted
$D$ with a classification can be built in deterministic
$O(N)$ time under Lemma~\ref{d:lem:dq-probe}.
The treatment of all edges with a pair of roles of multiplicity
at least $w^{20}$ uses only additive operations on exact
registers.
\end{theorem}
\begin{proof}
Merge the pieces, recording an inverse index for each tagged
difference. For adjacent entries, the gap is the absolute
value of a sum with four signed positions. Separate the
constant number of choices of the arrays on the two sides.
If any array has more than $n$ entries, split each role
into a constant number of index ranges of size at most $n$
and make the separation for the light lemma on the
corresponding sublists.
Within one such choice, the first two indices, forming one
difference, and the last two indices, forming the other,
each occur together on at most one adjacency in their
respective positions.

Call a pair of roles heavy at an adjacency if the same indices
in those roles occur together on at least $w^{20}$ adjacencies.
Identify the pairs by radix sorting. The adjacencies without
a heavy pair satisfy Lemma~\ref{d:lem:dq-light}. This is the
only part needing the short probes. Any heavy pair uses one
role from each of the two differences. Work separately for
each of its four possible choices, retaining any answer at
an adjacency with several heavy pairs.

Group by the two fixed indices of the heavy pair. There are
$O(N/w^{20})$ groups. For each group use linear-time selection
to take its $\lceil w^{10}\rceil$ smallest absolute gaps with
ties broken by occurrence. Put all these prefix records on
a sparse list. In either remaining role the indices in a
group are distinct because its mate in the original difference
is fixed. Choose one remaining role, say the one in the first
difference. Hit each prefix in this role by a common set $S$
of $O(n/w^9)$ operand indices. Indeed a greedy choice touching
the most unhit prefixes covers an $\Omega(w^{10}/n)$ fraction
at each step. The prefix incidences number $O(N/w^{10})$,
so a heap and deletion of covered incidences fit in $O(N)$.
For each group retain a hit record $f$ as representative.

For every item $x$ of $D$ involving a member of $S$, and for
each piece, record the nearest piece member on either side
of $x$ in the merged order, when present. An item inside
a piece may use itself when appropriate. A constant number
of sweeps suffices. There are $O(N/w^9)$ such nearest
distances. Positive values of these distances and the
positive prefix gaps can all be classified directly, by
comparison sorting and greedy choice of markers. They are
absolute four-term forms, so there are $O(n)$ markers by
the counting argument in Lemma~\ref{d:lem:dq-normalize}.
Given \emph{any} $y\in D$, one can now estimate $|x-y|$
in constant time. Use the nearest member of the piece of
$y$ between $x$ and $y$, and add the distance from this
member to $y$ within that piece. For each nonzero part
there is a marker as in \eqref{d:eq:dq-samepiece}.
Use the larger of the available markers, comparing their
real values. If both parts vanish the distance is zero.
Otherwise the distance lies between $2^{-30w}$ and
$2^{4w}$ times that marker.

For a nonprefix edge $e$ of the group, write $F_e$ for the
signed difference before taking the absolute value and
$g_e=|F_e|$. We have $g_f\le g_e$. Handle zero separately.
If $0<g_e\le 2g_f$, use the marker for $g_f$.
Otherwise
\[
           g_e/2<|F_e-F_f|< 3g_e/2 .
\]
The two fixed roles cancel in $F_e-F_f$. Each of the two
remaining roles contributes a difference within its own
array, and we can reverse an ordered pair to choose either
sign. Thus $|F_e-F_f|=|x-y|$ for two entries of $D$,
where $x$ uses the selected index of $f$ in $S$. This
is exactly the distance query just described. It gives
a tag for $g_e$ as well, losing only a constant factor.
Use different tag names for different sources of markers.
The ratios within all positive tags are at most $2^{40w}$.
Apply Lemma~\ref{d:lem:dq-normalize} to the whole collection,
including the light exceptions, to finish the merge.
\end{proof}

\paragraph{Why the recursive costs decrease.}
Suppose a product of two length-$b$ arrays $A,B$ can be sorted
in $O(b^2)$ deterministic additional time given the classified
merge of $A-A$ and $B-B$. Its adjacent sum gaps may be
classified as well, since for every comparison
\[
           |a_i+b_j-a_k-b_\ell|
                 = |(a_i-a_k)-(b_\ell-b_j)|.
\]
Use \eqref{d:eq:dq-samepiece} in the full classified merge and
normalize. To obtain the classified self-differences of a
length-$n$ array $X$, split it into four blocks. Recurse only
on the four self-difference lists. For each ordered pair $A,B$
of blocks form the product $A+(-B)$, using the self-difference
list of $B$ for $-B$ by exchanging the
two indices of each entry since $b_i-b_j=(-b_j)-(-b_i)$.
This keeps the list of values and all adjacent tags unchanged.
Any required reordering within equal values is possible
by radix sorting on run numbers and the new indices. The two input lists
can be regarded as separately labeled even when $A=B$.
Use Theorem~\ref{d:thm:dq-merge} on these lists. This gives the
sixteen sorted and classified pieces of $X-X$. A second
application of Theorem~\ref{d:thm:dq-merge} combines them, now
using all pairs inside the single array $X$. Consequently
\[
                      T(n)\le4T(n/4)+O(n^2).
\]
Pad at the start to a power of four with copies of existing
values and delete dummy records at the end. A direct sort
handles a bounded range of sizes. At the top obtain the two
classified self-difference lists and combine them once more
for the requested product. No cross-block self-difference
call is needed. All comparisons of equal values keep the
required index order by a final tie rule, independent of the
tie choices used for difference lists.

\section{The formal reduction from sorted differences}\label{d:sec:denseformal}

Let $D$ be the sorted list of all $x_i-x_k,y_\ell-y_j$,
each tagged by its two indices and side. This section uses
no order of the magnitudes of its consecutive gaps.
The primal tokens are the pairs $(i,j)$.
A literal is either sign of an indexed variable from $X$
or $Y$, or zero. At each threshold $T$ we maintain an
equivalence relation on the literals, respecting negation,
and coarsening as $T$ increases. Self-opposite classes are
joined to zero, whose members are called anchored.
Give each remaining pair of opposite classes its own
formal variable and assign its two signs to the two classes.
Give the anchored class label zero. Write $\phi_T$ for
the resulting linear map. Formal equalities persist under
all further identifications. Take $w=\lceil\log_2(2n)\rceil$,
$N=n^2$ and write $\widetilde O$ to suppress powers of $w$.

\begin{theorem}[Formal reduction]\label{d:thm:dq-formal}
Given $D$, the following objects can be constructed in
deterministic $O(N)$ time, for absolute constants
$\delta>0$ and $C\ge1$.
\begin{enumerate}
\item A signed partition history, a set of
$r=\widetilde O(n^{0.51})$ seed variables, and $O(n)$
residuals $e$, each a sum of at most four literals,
with the absolute value of that sum bounded by $t_e$ for a recorded weight
$t_e$. A linear circuit of size $O(n)$, using additions,
subtractions and bounded depth of halvings, reconstructs
the input from seeds, residuals and final free roots.
If $\phi_T(F)=0$, the combination $F$ of the outputs
is independent of all free roots and all residuals of
weight greater than $T$. Multiplying through by one fixed
power of two gives integral coefficients bounded by $n^{O(1)}$.
\item A list $J$ of $O(N)$ four-term comparisons with
activation thresholds $u_F$ at which $\phi_{u_F}(F)=0$.
Apart from $O(n^{2-\delta})$ entries, they are consecutive
differences in $D$ with $u_F=C|F|$.
\item An explicit set $E$ of $O(n^{2-\delta})$ tokens.
For any $z,z'\notin E$, put $g=|s(z)-s(z')|$. The formal
input expression $s(z)-s(z')$ is a signed sum of members
of $J$ of activation threshold at most $Cg$.
\end{enumerate}
\end{theorem}

\subsection{Operations on signed classes}
Use
\[
 H=2^{\lfloor .4902w\rfloor},\quad D_*=2^{\lceil .505w\rceil},
 \quad A=2^{\lceil .0001w\rceil}.
\]
Free size classes are $[m,Am)$ for successive powers $m$ of
$A$ from one. The anchored class is highest. After every
round enforce a cap of $H$ on the size of each free class.
In the merge history select one variable from each
inclusion-minimal oversized free class. Such classes are
disjoint. Adding the selected $O(n/H)$ variables as seeds,
anchored at zero time, suffices since this leaves all free
classes not meeting them unchanged.

Initially distinct variables are independent. Include
edges between consecutive entries of the ordered list of
all literals at their gap weights. Consequently literals
of distance at most $T$ always agree at $T$. Apply the
cap also to this initial history before the first round. A round can
first add new seeds. Its auxiliary history is the old one
with these new zero-time anchorings. We add edges
\begin{equation}\label{d:eq:dq-signed-edge}
             u-u'+a-b=e,\qquad |e|\le t_e ,
\end{equation}
where all letters on the left are signed literals or zero.
The equation identifies $u,u'$ from time $t_e$ onward, requiring $a,b$
already equivalent in the auxiliary history at $t_e$.
Two anchored sources are allowed. Initial edges use zero
sources. Keep all old identifications.

Given $O(N)$ edges, reduce them first to a minimum spanning
forest of the ordinary undirected graph on signed literals
with both mirror versions. Keep both signs of all selected
equations. Connectivity at every threshold is preserved,
hence also connectivity after joining self-opposite classes
to zero. Use dense Prim with lightest parallel edges retained,
in $O(N)$ time. We can reduce only the new edges before
adding them to the old history. For $O(n^{2-\delta})$ edges
use a sorted sweep instead. Signed smaller-side relabeling
costs $O(nw)$ after sorting. On a free merge, retain the
larger class's identifier and orient the smaller class to
match, updating its mirror at the same time. A moved free
literal at least doubles its class size. On first anchoring,
relabel both orientations by zero even if the anchored class
is smaller. Each literal pays for this last change only once.
Expose only completed batches
of tied weights. The merge tree including zero has $O(n)$
nodes after suppressing unary joins. Earliest equality of
two literals is the weight at their lowest common ancestor.
Give leaves weight zero, so a literal already agrees with itself
at time zero, and give the fictitious root weight infinity. For constant query time
use Euler tour depths and range minima. Blocks of
$\lfloor w/4\rfloor$ consecutive depths have tabulated
internal answers from their $\pm1$ patterns. Store all
power-of-two ranges on whole blocks, so two overlapping
ranges give any whole-block minimum. This costs $O(n)$.

For class $m$ let $\beta_m(v)$ be the first threshold
where $v$ has size at least $m$ or becomes anchored,
infinity if none. If the first such class is free, let
$P_m(v)$ be a fixed inclusion-minimal free subtree of
size at least $m$ contained in that class. This is a tag.
Use a special zero tag for an anchoring. Take $S_P$ to be
any $m$ signed literals of a nonzero tag. For each $m$
these sets are disjoint. After $\beta_m(v)$ their members
agree with $v$. If $v$ has size in $[m,Am)$ at some
threshold, that class is contained in the largest free
ancestor $W_P$ of its tag of size below $Am$.
Tags already larger at birth are not used as centers.
Use leaf order in the merge tree for the sets. Each subtree
is an interval, and its first $m$ leaves can be used for $S_P$.
This gives constant-time indexed access even when many covering
sets overlap. All tags, intervals and sets can be prepared in
$n\operatorname{poly}(w)$ time by tree traversal.

Compare the old history of a round at $t$ to the new
history at $16t$. For fixed four roles, the four size
classes increase a bounded number of times, and each
equality between any two signed roles, allowing either
sign of each, appears at most once. In particular the
number of free size ranges is at most $10002$ for
sufficiently large $n$, since $A\ge 2^{.0001w}$.
An anchored role remains anchored. Fix an absolute constant $R$ exceeding the sum of
these bounds, for example $50000$. Starting from any $t_0\ge0$ and running
$R$ rounds, at some round $a+1$, $0\le a<R$, with
$t=16^a t_0$ all these data remain unchanged. Call
it stable. The round is needed only for the proof and
can vary with both the tuple and its starting threshold.
Put $C_1=16^R$.

\paragraph{Simultaneous seed hits.}
A family of polynomially many bipartite graphs on literal
indices with degree at most $D'\ge H$ and at least
$c H D'$ edges each, $c>0$ fixed, admits simultaneous
hits by $O((n/H)w)$ indices. Work separately for fixed
role patterns and degree bounds. Greedily choose left
indices exposing the most new right neighbors over
graphs with fewer than $cH/2$ exposed neighbors so far.
For $q$ active graphs at least $cqHD'/2$ edges still
lead to unexposed neighbors. The gain is
$\Omega(qHD'/n)$, while each graph accumulates at most
$cH/2+D'$ before retiring. Thus $O(n/H)$ choices halve
the active count. Hit the exposed right sets by ordinary
greedy set cover, using $O((n/H)w)$ more choices.
Heap updates and deletion of incidences at their first
exposure or retirement take time linear up to logarithms
in the incidence count plus $n$. The chosen variables
become seeds.

\subsection{First stage: all but a sparse list of adjacencies}
\label{d:sec:dq-signed-dense}

An adjacency of $D$ has signed sum $F=v+b+c+d$, gap
$g=|F|$, with $(v,b)$ the two signed terms of one
difference and $(c,d)$ the two terms of the negated other
difference. Consider both orientations and choices of $v$.
In any fixed role pattern each $(v,b)$ and each $(c,d)$
occurs only a bounded number of times. We may use separate
lists by directed position so each occurs at most once.

\begin{lemma}\label{d:lem:dq-dense-sweep}
After $R$ rounds, every adjacency except an explicitly
marked $O(n^{1.999})$ of them satisfies $\phi_{C_1g}(F)=0$.
The time is $O(N)$.
\end{lemma}
\begin{proof}
In round $a+1$ set $t=16^a g$ for each adjacency.
If two terms have opposite old labels at $t$, issue
\eqref{d:eq:dq-signed-edge} for the remaining two terms
using that opposite pair as sources, at $t_e=t$. For
instance if $b,-c$ agree, identify $v,-d$ with sources
$b,-c$. The LCA tests and the dense spanning forest
implementation take $O(N)$ work. This handles also two
anchored terms. Such an adjacency certainly cancels in
the new history at $16t$.

For each adjacency without such a pair choose a role
$v$ of minimum free size class $m$. There is at most
one anchored role. Group by $v$, the role pattern, and the
size classes of all four terms at $t$, including the
class $m$ of $v$. Thus $m$ is fixed throughout the list
even when the thresholds vary. All class tests
cost constant time by the precomputed $\beta$ values,
as there are a bounded number of classes. In a fixed
list the $b$ indices and the $(c,d)$ pairs are distinct.
For each entry choose a projection $(b,c)$ or $(b,d)$,
using a right endpoint with degree still below $D_*$.
Mark the adjacency if neither is possible. Since at most
$O(n/D_*)$ endpoints can be saturated in either role,
only $O((n/D_*)^2)$ are marked in a list.

Work separately for each chosen projection, say $(b,c)$,
whose remaining target is $d$. Its endpoints are distinct
as edges and its maximum degree is at most $D_*$.
An edge hit by two seeds identifies $v,-d$ at time $t$ of
the generating adjacency, using these seeds as anchored
sources and the original four-term equation. Define a
group identifier for $d$ by its tag $P_m(d)$ when its
class is $m$. For a higher class use one common special
identifier. Set
\[
             P=2^{\lceil .996w\rceil},
             \qquad P'=2^{\lceil .997w\rceil}.
\]
For each group of size at least $P'$, take its $P$
earliest entries by $t$ as a hit request and mark these
entries. Here $P\ge HD_*$ for large $n$. If a later
adjacency with this identifier were stable and failed
to cancel, a hit on an earlier entry would be impossible.
For a higher class, it would join $v$ to a class already
of size at least $Am$ or anchored. For a common tag it
would give $v$ the opposite label to its own $d$ in
the new history at $16t$, a change forbidden by stability.

Among all smaller groups take the first $2AP'$ entries
by $t$ and mark them, or mark all if fewer exist. In the
former case partition this prefix by whole identifiers
into at least $A$ disjoint collections of size at least
$P$. This is possible by greedily accumulating identifiers
until reaching $P$, using at most $P+P'$ entries per
collection. The identifier sizes here are the sizes in
the prefix. Only edges of the prefix are used. Use $P$ edges of each of $A$ collections as
a hit request. For a later adjacency any hit of the
higher-class type forces a class increase. Otherwise
$v$ joins the negatives of at least $A$ disjoint
sets of size $m$, again precluding stability. This does
not require the hit to be in the same group as the
later adjacency.

For each list the total marks and requested edges are
\[
 O\big((n/D_*)^2+nP/P'+AP'\big)=O(n^{.999}).
\]
All groupings can use radix sorting of indices and
constant-many size classes. The earliest specified
prefixes use deterministic linear-time order-statistic
selection on real gaps, with ties resolved by index.
The simultaneous hit procedure and sorting its sparse output
cost $o(N)$ in total over a round. All new edges are
added to the auxiliary history after the seeds of that
round. The number of rounds is constant. An unmarked
uncanceled adjacency would fail at every earlier round
including a stable one, contrary to the preceding construction.
\end{proof}

\paragraph{The boundary list.}
Let $B$ be the subsequence of $D$ consisting of positions
incident to a marked adjacency. Include each such position once,
retaining distinct occurrences even when their values coincide. For two entries $p\le q$ of $D$
of real distance $g$, either their interval has no marked
adjacency, or there are entries $p',q'\in B$ in order
inside the interval with $p$ joined to $p'$ and $q$ to
$q'$ by unmarked adjacencies. In the latter case use the
first and last marked adjacencies. At $C_1g$ the formal
labels of these corresponding differences agree. The
equalities also hold in every subsequent history.
Both $p',q'$ may come from the same side.

\subsection{Second stage: transferring through boundary entries}
\label{d:sec:dq-signed-sparse}

Consider $F=p'-q'=v+c+b+d$ with $(v,c)$ the two
terms of one boundary entry and $(b,d)$ the terms of
the negated other. These letters have new roles. We
will use all orderings within the two entries and both
choices of which entry is first, with the signs for
that difference or its negative. We want to cover
\emph{primal} tokens associated to $(v,b)$ or $(c,d)$
even when the actual terms at the two endpoints have
been replaced by formally equivalent ones. For a pair
of signed indices a charge means listing all genuine
$X,Y$ tokens formed by their underlying indices in
either orientation, ignoring signs. Non-input pairs
contribute nothing.

\begin{lemma}\label{d:lem:dq-boundary}
Starting with the first-stage history, a further $R$
rounds and an explicit list $E$ of $O(n^{2-\delta})$
primal tokens suffice to ensure
\[
 \phi_{C_1^2g}\big(s(z)-s(z')\big)=0
       \qquad(g=|s(z)-s(z')|,\ z,z'\notin E).
\]
The additional time is $O(N)$.
\end{lemma}

\begin{proof}
Write the original comparison as $p-q=(x_i-x_k)-(y_\ell-y_j)$.
Follow the interval from $p$ to $q$ in either direction,
using positions in $D$ even at ties. Take $p'$ at the first
marked edge on the $p$ side and $q'$ at the last on the
$q$ side when marks occur. Interchanging the entries in
the role assignment negates the entire comparison, so the
absolute gap always remains $|p'-q'|$.
The case of an interval without a marked adjacency is
immediate. Otherwise take the two boundary entries above.
From time $C_1g$ onward $p',q'$ have the same respective
formal labels as $p,q$. Apply the stability argument to the
four terms of $p',-q'$ starting at $t_0=C_1g$. In a stable
round at $t$, $|p'-q'|\le g\le t$.

\paragraph{Pairs with opposite labels.}
For every boundary pair at distance at most $t$ with two
opposite old labels at $t$, we can force cancellation in
the new history by $t$, simultaneously for all $t$.
When the two terms occur in different entries, store the
oriented boundary entries, each represented as $a+u$
or $a'+u'$, by the current old label of $a$ or $a'$.
Within each label keep the real values in increasing order.
Issue the comparison of each newly adjacent pair at weight
$\max(s,|a+u-a'-u'|)$ when the adjacency first occurs at
threshold $s$, using $a,a'$ as equivalent sources.
This suffices by telescoping the remaining labels on the
intervening chain. Both roles of each entry are included.
The signed merge sweep changes the current label of an
index $O(w)$ times by smaller-side relabeling. Insertions,
deletions and neighbor maintenance in balanced trees thus
cost $\widetilde O(n+|B|)$. At a tied threshold process
all changes and keep adjacencies present after the batch.
It suffices to recheck the adjacencies affected by individual
updates, together with the initial adjacencies.

When the opposite pair lies in one entry, compute its first
such time $s$ by one equality query. For each second entry
in $B$, even on the same input side, we need only the former
entry minimizing
the maximum of $s$ and their distance. Indeed that single
equation identifies the two terms of the latter with
opposite signs at the desired time. Sort by $s$ and use
a segment tree with sorted lists for nearest-value queries
on prefixes. The distance of the nearest value in a
nonempty prefix is nonincreasing while the last activation
is nondecreasing. Binary search at the crossing, checking
both neighbors or the extreme nonempty prefix when
necessary, minimizes their maximum. The minimum agrees
with the minimum over single entries, since a prefix
provides an entry attaining at most the prefix cost and
the prefix ending at a minimizing entry has at most its
cost. This also takes $\widetilde O(n+|B|)$.
The reductions use actual old source certificates.

In a stable failure there is therefore no opposite pair,
and at most one anchored term. In each of $p',-q'$ the
multiset of the nonzero labels is determined by its total
formal label. A sum of two signed basis vectors without
cancellation has $\ell_1$ norm two, and a single nonzero
term has norm one. Consequently, after choosing the
appropriate ordering, the actual original terms of $p,-q$
agree individually with the four current labels of $p',-q'$.
We arrange the roles so that $v$ is in a smallest free
class $[m,Am)$ and $(v,b),(c,d)$ correspond to the two
original primal tokens, with signs ignored when charging.

\paragraph{Index sets for the test.}
Fix the four role positions and the four size classes just
described. Only constantly many choices are needed.
For each free type $m_j$ attach the tag $P_{m_j}(u)$
and lower threshold $\beta_{m_j}(u)$ to an occurrence $u$.
Omit occurrences which can never be in that size class.
For an anchored type use one tag, with threshold the first
anchoring. Each free tag $P$ has a pool $S_P$ of $m_j$
distinct literals and a covering set $W_P$ of size at most
$A m_j$. For the anchored type use $4n$ dummy pool positions
all automatically selected and the covering set of all
signed input indices. Work with separate copies for roles. Reuse the same
$4n$ dummy names for a given role in all graphs.
For forbidden-tag tests use the same identifier for
the same signed tag in every role, even though the graph
vertices are role-specific. Pools of one type are mutually disjoint. Every actual
replacement of a literal at a threshold in its stated
class belongs to the covering set of its tag.

Group the first entries by the tag $P$ of $v$, calling
them the center list for $P$. There are $O(n/m)$ centers.
In a test of one center, each noncenter role in class $m$
may be forbidden to use a specified set of at most $A$
tags. At $G\ge0$ call a pair eligible if no tag is forbidden,
all four lower thresholds are at most $2G$, and
\[
                       |v+c+b+d|\le2G .
\]
We will give two possible outputs. A small output supplies
a token cover of size $O(A^2 m H^2)$ for this center.
Its guarantee concerns any stable failure as above of
threshold $t\le2G$ using these entries, with their prescribed
classes at $t$, satisfying the eligibility restrictions
already at $t$ (all lower thresholds and the gap at most
$t$). A large output gives a choice of two of the three
noncenter roles and a graph with $\Omega(H^2)$ edges
and maximum degree $H$ on the two sets of signed indices,
possibly including dummy positions. A hit forces the center
tag's literals to agree with the negative of a specified
remaining target term by threshold $16G$. Its tag is
not forbidden. The target has reached its prescribed
lower threshold by $16G$. The graph may select different
targets for different edges. A dummy endpoint needs no
new seed, so simultaneous hits still cost
$O((n/H)w)$ genuine seeds per family.

\paragraph{The numerical part of one test.}
Sort the literals of each role by real value with index
ties. Use one position per distinct signed index irrespective
of its number of boundary occurrences. Starting with
singletons, repeatedly merge adjacent bins of minimum
available union diameter, recording the diameter at each
merge. These diameters are nondecreasing. At $G$, use the
bins after all merges of diameter at most $G$. Each has
diameter at most $G$ and an interval of length $8G$ meets
at most $32$ bins. For positive $G$ pair consecutive bins
wholly in the interval and use their union diameters
greater than $G$. At zero each value has its own bin.
This common structure takes $\widetilde O(n)$ preprocessing,
with a priority queue and binary lifting to find a bin
and its sorted rank range.

For each \emph{actual} $v$ in the center list, scan its
eligible first entries (testing the restrictions on that
side). For each occupied $c$ bin choose a representative
$c_0$ from the eligible entries of this $v$ in the bin. Report all pairs of $b,d$ bins containing a permitted
second entry with lower thresholds at most $2G$ and
\[
                     |v+c_0+b+d|\le3G.
\]
Keep one such witness per bin triple. This includes the
bins of every eligible pair, since the replacement of $c$
costs at most $G$. Use the full bins for measuring sizes.
If their three sizes in increasing order are $s_1,s_2,s_3$,
the mass of a reported bin triple is $s_1s_2$.

If for one actual $v$ this mass totals at least $512H^2$,
generate only the first $512H^2$ triples of actual indices,
truncating even the last bin triple at that bound. Within a
bin triple number the positions from zero and take
$(i,j,(i+j)\bmod s_3)$ for $0\le i<s_1,\ 0\le j<s_2$
in the roles sorted by size. Each pair of positions
determines the third. Across bin triples two fixed indices
appear together at most $32$ times, since the corresponding
two witnesses each vary by at most $G$ and the remaining
one stays in an interval of length at most $8G$.
Insert distinct edges of each of the three bipartite
projections greedily subject to degree bound $H$. Some
projection has at least $H^2$ edges. Otherwise each role
has fewer than $2H$ indices saturated in either of its
projections. Call them centers for this counting argument.
Every triple has two centers or two noncenters. In each
projection there are at most $4H^2$ pairs of centers and
fewer than $H^2$ adjacent pairs of noncenters since all
such edges were inserted. This would give fewer than
$3\cdot32\cdot5H^2$ triples. Thus a large output is
available. On a hit replace those two terms of the
stored witness by the chosen seed indices within their
bins. These are actual literal positions even if a role's
prescribed type is anchored. Only the pool construction below
uses dummy positions. Select the underlying variables of both
positions as seeds. Their own lower thresholds or membership
in boundary entries are immaterial. The gap is at most $5G$ and
the remaining target is unchanged. Use the two seeds, with
signs adjusted, as equivalent anchored sources in
\eqref{d:eq:dq-signed-edge} at $16G$. The center's tag
pool agrees with $v$ by then, so this proves the guarantee.

\paragraph{Accounting for a large last bin.}
Suppose instead the mass is below $512H^2$ for every
actual $v$ of this center. For each reported triple
enumerate the two smaller bins completely, in
$s_1s_2$ pairs. With these two actual roles and $v$
fixed, find a permitted remaining actual role $u$
minimizing the maximum of the four lower thresholds and
the absolute gap, subject to its bin and the boundary
entry restrictions. Skip if no such choice has this
maximum at most $2G$. Keep just the four tags of one
minimizer together with the witnessing actual roles.

Consider any stable failure in the small-output guarantee.
At the pair of enumerated indices that it actually uses,
the objective is at most $t$. Thus the minimizing
replacement has lower threshold at most $t$ and is
at distance at most $2t$ from the replaced literal.
They agree in the old history at $2t$ by the initial
literal edges. The replaced literal stays within its
stated size class up to $16t$ by stability. Its entire
class at $t$, including the genuine original term,
therefore lies in the minimizer's covering set:
the minimizer's tag lies below the common class at $2t$.
For an anchored role the cover is automatic.
This argument is needed when the small test uses a
value of $G$ much larger than $t$. Closeness only at
$G$ would not suffice. To see why the tag argument uses the
minimum, write $x$ for the replaced literal and $y$ for its
replacement. The two four-term forms differ by $x-y$ and
each has magnitude at most $t$. Hence both literals belong
to the old class of $x$ at $2t$. This class is still free
of size below $Am_j$ when its prescribed type is free,
by stability and monotonicity. Since the old lower threshold
of $y$ is at most $t$, its tag subtree is contained in this
class. The upper bound on the class size now gives the
required inclusion in $W_{P_{m_j}(y)}$. For all other roles the stored
covering set contains the actual original term by
definition.

\paragraph{Matching the pools.}
Each of the remaining witnesses specifies a product of
the $b$ pool with the Cartesian product of its $c,d$
pools. Take a greedy matching between $b$ positions and
ordered $(c,d)$ positions, stopping at $2H^2$ matched pairs.
Distinct tags in each role have disjoint pools, so use
one capacity counter per $b$ tag and one per ordered
pair of $c,d$ tags. At each witness match the minimum
of the remaining capacities and the unused stopping
budget. New positions in each pool are assigned by
consecutive indices, using ordinary product indexing
on the right. The cost is constant per witness plus the
total matches up to sorting and dictionary costs.

If not stopped, each witness has one saturated side.
Enumerate a saturated pool only once per test, from its
capacity counter, regardless of how many witnesses use it.
On the right the key is the ordered pair of tags.
For a saturated $b$ pool charge all tokens formed by
$W_P$ and the covering set of that pool. For a saturated
$(c,d)$ pool charge the product of the two covering
sets. A covering set has size at most $A$ times its
pool size. The two total saturated capacities are
each at most $2H^2$, and $|W_P|\le Am$, proving the
small-output bound. Each possible stable failure covered
by a witness loses one of its genuine original tokens.

If stopped, give each matched $b$ its own edge to
either its $c$ or its $d$ position, on disjoint copies,
choosing an endpoint still of degree below $H$ and
skipping if neither is available. At least $H^2$
edges are inserted, since otherwise fewer than $H$
endpoints are full and fewer than $H^2$ distinct
ordered pairs could have been skipped. Choose the
more numerous of the two projection types for the
large output. On a hit both corresponding actual
witness terms are anchored by $2G$ in the auxiliary
history. This follows from their pool membership and
thresholds, or directly from an anchored tag. Use the
actual witness equation at $16G$, with these two terms
as sources. Its gap is at most $2G$. This proves the
other form of the large-output guarantee.

\paragraph{Locating the test threshold.}
In the small-output guarantee we may more generally take
\[
 t'=\max\{|p'-q'|,\ \text{the four lower thresholds}\}
                 \le 2G,\qquad t'\le t ,
\]
with no requirement that $t\le2G$. Indeed in the minimizing
step the objective is at most $t'$, so all the preceding
inclusions in covering sets still hold at $2t$.
Make a grid of zero, all finite lower thresholds, and
$2^j e$ for each positive consecutive gap $e$ of $B$ and
$0\le j\le 3w$. Some grid value $G_0$ satisfies
$G_0\le t'\le 2G_0$. This uses the maximum intervening
gap and $|B|\le 2n^2$. The grid has size
$\widetilde O(n+|B|)$.

For each center and fixed type pattern, with its current
forbidden tags, binary search the grid from a fictitious
low small test and a fictitious high large test. Retain
the small or large result by replacing the corresponding
endpoint at each midpoint. The two final tests are
consecutive. This needs no monotonicity. Charge the
cover of the low test if real. If there is a real high
test request a simultaneous hit on its graph. A stable
failure at $t$ not charged must have $G_0$ at least
the high test value $G$, so this real test exists
and $G\le t$. The hit identifies all center pool
literals with the negative of the target by $16t$.
The particular $v$ in the putative failure need not appear
at the high test. It belongs to this pool's class by
$\beta_m(v)\le t$. Thus it shares the identification
by $16t$. If that target's type is higher than $m$, the center
must exceed its size class or be anchored. Otherwise
record the target tag of size class $m$, forbidding
it for every noncenter role of type $m$ in the
subsequent searches for this center and pattern.
An uncharged stable failure must avoid this tag:
otherwise by $16t$ the center would agree with the
negative of one of the very terms of that failure.
They did not have opposite labels before the round.

Repeat these searches up to $A$ times, obtaining hits
simultaneously for all centers at each repetition.
All tests use the \emph{original old history} throughout
the round. Insert new seeds together before adding the
hit equations. A stable failure surviving the charges
would force $A$ distinct nonzero target tags at size
$m$, all of whose pools are disjoint and have size
$m$. Their negatives now agree with the center by
$16t$. This contradicts its unchanged class.
The total charge for a fixed type pattern over the
$O(n/m)$ centers and $A$ repetitions is
$O(n A^3 H^2)=O(n^{1.981})$.

\paragraph{Implementation and cost.}
Center lists are formed once by sorting the boundary
entries with their computed tags. Store second entries
in fixed-dimensional range trees by their value, ranks
of both signed literals, both lower thresholds, and
both tag indices. These trees answer interval-box
queries in time polynomial in $w$, including return of
a point minimizing a chosen rank. Indeed recursively
store trees for remaining coordinates on canonical
subsets of balanced trees, storing minima in the last
coordinate trees. Excluding at most $A$ values in each
of two tag coordinates gives $O((A+1)^2)$ boxes.
For each $v$ scan the eligible first entries and group
by $c$ bin. For each representative $c_0$ enumerate
nonempty $b$ bins by a minimum-rank query followed by
advancing past that bin. Within each reported bin use
the same rule for $d$. Every reported $b$ bin generates
a triple. Stop when the numerical mass cap is met.
For minimization at a fixed pair of smaller-bin roles,
fix their literal ranks and the center $v$. Only one
of the two entries has a free choice. Check membership
and all restrictions on the fully fixed entry first, by
its two ranks in the corresponding range tree. On the
other side use nearest value among points with a threshold cutoff,
including the same tag and rank restrictions. Two
range extrema on either side of the required value
give this distance. Search the list of lower thresholds
for the crossing with the nonincreasing minimum distance
as before, incorporating the fixed thresholds. This
takes $\widetilde O(A^2)$ time. The analogous structure
on first entries uses the same fields.

For one repetition and pattern the total numerical
scan, witness count and matching work, including
the $O(w)$ tests per center, is therefore
$\widetilde O(A^2(|B|+nH^2+n))$. Graph hits have
$\widetilde O(nH^2+n)$ work. With repetitions the
time is $\widetilde O(A^3(n^{1.999}+nH^2+n))=o(N)$.
The number of new seeds is $\widetilde O(A n/H)$.
All other costs have been bounded above. This proves
the claim on cancellation and exceptions.
\end{proof}

\subsection{Constructing the circuit and the constraints}
\label{d:sec:dq-formal-end}
\begin{proof}[Proof of Theorem~\ref{d:thm:dq-formal}]
There are constantly many histories, including the
auxiliary histories for adding seeds. The total number
of seeds is $\widetilde O(A n/H)=\widetilde O(n^{0.51})$.
Here the exponent $.4902$ in $H$ absorbs the extra
$.0001$ in the number of searches. The dense hit bound
still holds as $.4902+.505<.996$.

For each history sweep the retained identifications
in weight order, processing all seed variables of the
history as anchored from the start. Process a tied batch
in any consistent order. For each nontrivial joining of
two free groups keep one equation on the endpoints of
the joined trees. Keep also one anchoring equation for
a free group that meets zero or its own negative. A
sign conflict has root coefficient of absolute value two.
All such changes together eliminate at most $2n$ free
symbols per history. Store the residual of each retained
equation with its weight. When an earlier edge is reused
its source certificate continues to refer to its original
auxiliary history. Thus all sources of noninitial edges
are justified by strictly earlier circuit layers.

Within one history consider the groups at the instant
of their first anchoring, together with the final unanchored
groups. Choose a root $U$ in each tree and use the edge
equations along paths to write each variable as
$\pm U+L_i$, with $L_i$ a signed sum of tree residuals
and already computed offsets. If there is a sign-conflict
anchoring, solve for the root by one halving. If the
group hits an anchored variable or zero, solve by addition
and subtraction using that previous variable. A seed is
an anchored singleton with its supplied value. Propagating
the tree offsets and then anchored values takes $O(n)$
gates. In an earlier history used for an offset, set
the unanchored roots to zero. This is exact for a
difference whose two endpoint labels agree by its
certificate time.

For clarity, in a sweep prefix ending at $T$ treat the
remaining free roots as independent. A pair of literals
equated at this prefix has a difference expression with
those roots canceled. Each edge already used has residual
weight at most $T$, and its source expression has the
same property by induction over histories. Later forest
changes substitute new expressions for the remaining
roots and leave that difference unchanged. This applies
as well to every form with zero formal image at $T$.
The same induction proves that a layer using the actual
seeds and residuals gives all certified offsets exactly.
In the final layer using the true free roots reconstructs
all coordinates.

Inside a layer each tree path uses at most $2n$ terms
and a chain of earlier anchored variables visits disjoint
groups. At most one division by two is needed on such
a chain since a sign conflict has no earlier anchored
endpoint. Hence the largest coefficient norm grows by
at most a polynomial factor per layer, with at most
one more halving on any circuit path. The number of
layers is constant. Clear denominators on the circuit
by storing scaled values at the successive depths, using
doubling when necessary. The resulting integer circuit has
$O(n)$ gates, with polynomially bounded coefficients.
The support claim is an identity of linear forms in the
independent circuit inputs. In particular the cancellation of
later residuals is valid even for rounded residue inputs.
A sweep may skip an equation already redundant in the signed
partition. Subsequent source expressions then use just the
retained forest paths, including when the skipped equation
would have supplied a different formal expression for the
same real value. Exact reconstruction for actual inputs and
the support claim require only the retained expressions.

Set $C=C_1^2$. Include in $J$ every unmarked adjacency
with threshold $C|F|$. For $B$ run the final signed
history, maintaining its elements by current ordered
formal label and, within each label, real value and
identifier. Canonicalize the label by deleting zeros,
canceling an opposite pair and sorting the remaining symbols
with multiplicity. All vanishing forms have the same empty key.
For each newly adjacent pair of elements of the same
label at time $s$, add their difference $F$ to $J$
at $u_F=\max(s,|F|)$. Include initial adjacencies and
use the same completed-batch convention as above.
The dynamic sweep costs $\widetilde O(n+|B|)$ by
smaller-side moves and balanced trees. Every two
boundary entries of equal label at $T$ and distance
at most $T$ are joined by the recorded edges active
at $T$, by following their intervening chain in this
common label.

Finally consider an unexcluded pair at distance $g$.
The unmarked parts of the path in $D$ are preserved
by $Cg$. The two boundary entries if needed have
equal formal labels by then, by Lemma~\ref{d:lem:dq-boundary}
and the first-stage identities. Their distance is at
most $g$. The recorded chain closes the path. Telescoping
on this path proves the last assertion. The bound
$\delta=.0005$ suffices for all sparse lists and exceptions.
\end{proof}

\section{Selecting the constraints for the numerical projection}
\label{d:sec:dq-basis-header}

For an input of side length $n$ suppose the merged difference
array $D$ has a classification as in
\eqref{d:eq:dq-classified}. Use Theorem~\ref{d:thm:dq-formal}.
Let $d$ be a fixed upper bound on the number of history
layers and take $L_0=2^d$. If earlier outputs have coefficient
$\ell_1$ norm at most $B\ge1$, one edge offset has norm at
most $1+2B$. Follow a simple path in each successive group
to its anchoring or root. A sign conflict may use two extra
tree paths. The groups are disjoint, so even counting anchoring
equations there are at most $8n+4$ edge terms, each with
multiplier of magnitude at most one. Thus the new bound is
$1+(8n+4)(1+2B)\le64nB$. Starting at $B=1$, any signed sum
of at most four outputs after clearing denominators has norm
at most $4(128n)^d\le n^{c_0}$ for $c_0=8d+2$ and $n\ge2$.
With residuals and free roots set to zero the scaled outputs
give an integral matrix $C_0$ on the $r$ seeds. In this
section $z$ is the vector of actual seed values.

Each comparison $F\in J$ has a row $q^{\mathsf T}=f C_0$,
where $f$ sums the signed coordinate terms in $F$. Its
activation weight is denoted $u_F$. At that weight its formal
image vanishes, so that
\[
        L_0 F=q^{\mathsf T}z+
           \sum_{e:t_e\le u_F}\alpha_e e,\qquad
        \|q\|_1+\sum_e|\alpha_e|\le n^{c_0}.
\]
Here $F$ on the left is the actual signed real value.
As $|F|\le u_F$ and $|e|\le t_e$, both the row norm
and $|q^{\mathsf T}z|/u_F$ are at most $n^c$ for a larger
fixed integer $c$. The second bound means
$|q^{\mathsf T}z|\le n^c u_F$ even at zero weight.
The rows of $J$ will first be reduced in an approximate
order, then in exact order on a small sublist. In both
operations we keep precisely the first row independent
of the preceding rows whenever the rank increases.
We first specify how the shared sparse procedure applies.

\paragraph{Using the common basis procedure.}
Use Section~\ref{r:sec:basis} with the coefficients just bounded.
The history circuit here has linear size. Scaling all its coordinates
by $L_0$ makes every row test integral on integer seeds. The first
pass on the dense part will use the test vector of that section
without scanning every row at every visited node. In the final
pass, the retained dense rows together with the sparse rows form a
list of size $O(r+n^{2-\delta})$. It can be sorted by its true
activation weights and scanned directly.
\section{Chronological reduction by simultaneous Gram matrices}
\label{d:sec:dq-gram}

Use $N=n^2$, $w=\lceil\log_2(2n)\rceil$ and
$r=\widetilde O(n^{0.51})$. Let $C$ be an integer matrix with
$O(n)$ rows and $r$ columns, given by an addition and subtraction
circuit of size $\widetilde O(n)$ evaluating $Cp$.
Assume the entries of $C$ have magnitude at most $n^{C_2}$
for a fixed integer $C_2\ge0$, with $c$ as in Section~\ref{d:sec:dq-basis-header}. Suppose the $M=O(N)$
records specify rows
\[
                 q_i=f_i C,\qquad \|q_i\|_2\le n^c,
\]
where each $f_i$ is specified by at most four signed coordinate
indices. For a signed forest these are the four scaled outputs
used in its row test. All input records remain implicit.

\begin{lemma}[Simultaneous Gram matrices]\label{d:lem:dq-gram}
Given a tag $j(i)\in\{0,\ldots,b-1\}$ for each record, with
$b\le n^{0.95}$, all the exact integer matrices
\[
                   G_j=\sum_{i:j(i)=j} q_i^\top q_i
\]
can be computed deterministically in $O(N)$ time.
\end{lemma}

\begin{proof}
Put $B=2^{(2C_2+2c+20)w}$. Let $K=w^{C_1}$ with $C_1$ sufficiently
large that the circuit size is $O(nK)$. Split the operand
indices into consecutive blocks of $K$ and write $(g(v),l(v))$
for the block and the position $0\le l(v)<K$ of index $v$.
For arithmetic write
\[
             A_j=\sum_{i:j(i)=j} f_i^\top f_i .
\]
Precompute the powers of $B$ through exponent $bK$ by doubling
in $O(bKw)$ time, as exact reals. Store only the array
\[
 A^*_{u,g}=\sum_{v:g(v)=g}\ \sum_{j=0}^{b-1}
                     B^{b l(v)+j}(A_j)_{u,v}.
\]
Each record uses at most sixteen signed increments of
precomputed powers. The array has $O(N/K)$ entries.
The transpose circuit for $C^\top$ also uses $O(nK)$ operations.
Indeed put the output weights on the output gates and accumulate
them in reverse topological order, adding a gate's weight to the
inputs with the appropriate signs. Apply this circuit on each
of $O(n/K)$ columns, giving $H=C^\top A^*$ in $O(N)$ time.

There is no need to decode the intermediate array $H$.
For every row $h$ of $H$ and every $0\le s<K$, apply the
transpose circuit to the operand vector with entries
\[
                   [l(v)=s]\,H_{h,g(v)} .
\]
The total cost of these $rK$ passes is $O(rnK^2)=o(N)$.
For a resulting output of index $a$, the coefficient
of $B^{bl+j}$ is
\[
 \sum_{v:l(v)=s}
       (C^\top A_j)_{h,v_l}\, C_{v,a},
\]
where $v_l$ denotes position $l$ of the block of $v$ and
missing entries are zero. The sum of absolute values is
at most $4Mn^{c+C_2}$, by expanding each summand in the
$M$ signed records and using $q_i=f_i C$. Thus every
coefficient has magnitude below $B/4$. In particular, the
coefficients for $l=s$, summed over $s$ for fixed $h,a,j$,
give exactly $(G_j)_{h,a}$.

Add $(B/2)\sum_{e<bK}B^e$ to each output entry, making
all digits nonnegative and smaller than $B$ without carries.
Extract each such integer by descending binary powers with
comparisons and subtractions, removing the bias from each
digit. This costs $O(r^2 b K^2 w)=o(N)$ over the $r^2K$
output entries. This construction uses no multiplication of
arbitrary reals, including for the very large packed entries.
\end{proof}

\begin{lemma}[Chronological rows in a given order]
\label{d:lem:dq-chronological}
If the rows are presented in any specified order, their greedy
independent subsequence in that order can be obtained in
deterministic $O(N)$ time. It preserves the span of every
prefix. In particular it suffices to present the order by
$O(w)$-bit integer keys, using radix sorting and arbitrary
tie breaking for equal keys.
\end{lemma}

\begin{proof}
Partition the ordered sequence into
$b=\lceil n^{0.65}\rceil$ consecutive blocks of size at most
$\lceil M/b\rceil$, allowing empty blocks. Compute all their
Gram matrices by Lemma~\ref{d:lem:dq-gram}.

Use the deterministic blocked row basis procedure. At each
current independent prefix it gives one test vector $p$ such
that, on any tested row,
\[
                  q_i p=0
          \quad\Longleftrightarrow\quad
             q_i\text{ is already spanned}.
\]
Specifically, the kernel projector multiplied by a positive
integer clearing denominators has integer entries of
$n^{O(r)}$ magnitude. Apply it to
$(1,2^{b_0},\ldots,2^{(r-1)b_0})^\top$ with
$b_0=C_0(r+1)w$ sufficiently large. The highest nonzero
digit in the row product dominates all lower digits. This is
exactly the interval test vector of the blocked procedure.
The zero-dimensional case is immediate. For the general
$\widetilde O(n)$ circuit allowed here, the unit-vector and
test-vector evaluations of Section~\ref{r:sec:basis} have the
corresponding polylogarithmic overhead on their circuit terms.
Their total is $\widetilde O(n(r+1))=o(N)$, since there are only
$O((r+1)w)$ visited nodes in expanded blocks. A skipped block
reuses the current test vector.

Process the blocks in order. Test block $j$ by $G_jp=0$.
This costs $O(r^2 w)$ real operations because all Gram entries
have $O(w)$ bits, so each product uses integer scaling of one
arbitrary real. The $b$ tests together cost $o(N)$.
No multiplication of entries of $p$ is needed. Correctness
follows from the mathematical identity
\[
                   p^\top G_j p=\sum_{i:j(i)=j}(q_i p)^2.
\]
Hence the test passes exactly when all rows in this block are
already spanned. In that case skip the entire block, leaving
$p$ unchanged. Otherwise process the block in its original order
by the blocked basis algorithm's binary interval tests.
Each block so processed adds at least one row, so there are
at most $r$ such blocks. They contain in total at most
$r\lceil M/b\rceil=\widetilde O(n^{1.86})$ rows.

All block operations share a single growing basis, including its
frozen matrices and partial blocks. The expanded binary trees
have $O((r+1)w)$ visited nodes in total, since each descent
requiring a nonzero test contains a new row. Their full scans
cost $O(r\lceil M/b\rceil w)$. The remaining basis work,
including the construction of test vectors whenever the basis
changes, is
$\widetilde O(nr+r^{3.5}+r^{(5+\log_2 7)/2})=o(N)$
by the stated blocked bounds. Thus all costs together are
$O(N)$. The skipped blocks and intervals contain no new
independent row at the time of their tests, which proves
prefix preservation.
\end{proof}

\paragraph{Coarse and overlapping tasks.}
The same argument works when a record has a nonnegative real
weight $t_i$ and, for some $K\ge1$, every record earlier
than $i$ has weight at most $K t_i$. Every $q_i$ then lies
in the span of retained rows of weight at most $K t_i$.
We may also admit $\widetilde O(n^{2-\epsilon})$ records
with no assigned keys for a fixed $\epsilon>0$. Sort these
exceptional records by weight separately. For approximate
activation, retain them all together with the computed
subsequence on the other records. Sort that combined list
and apply the original sparse procedure. All the preceding
span implications continue to hold. The same applies to a
constant number of separately ordered sequences or to
additional constraints already sparse.

\section{Local numerical identities for the product}
\label{d:sec:dq-residues}

\paragraph{Ordering the dense list.}
For every nonexceptional comparison in $J$ its activation
weight is a common constant $C$ times an adjacent gap of
$D$. Zero gaps come first. Refine each positive marker
by comparing the gap against the thresholds $m_t2^{-jw}$,
$0\le j\le30$. Use precomputed multiples of the original
inputs. For a positive gap $g$ take the least $j$ with
$2^{jw}g\ge m_t$ and sort $(t,j)$ in decreasing lexicographic
order. These word keys order the weights up to a factor $2^w$. Apply Lemma~\ref{d:lem:dq-chronological}
and retain the at most $r$ independent rows, using their
original weights. Add all sparse comparisons of $J$ and
sort the combined list by the actual weights. Apply the
sparse procedure of Section~\ref{r:sec:basis} to this list.
The first reduction uses no assumption about the order of
the sparse comparisons. For every comparison in $J$ of
weight $u$, the final independent rows of weight at most
$2^w u$ span its row. All costs together are $O(N)$.

Use $w=\lceil\log_2(2n)\rceil$ for the product reduction
and normalize $D$ with this parameter. For its markers set
$T_t=2^{20w}m_t$. Every positive primal gap $g$ is a sum
of at most $2n^2\le 2^{2w}$ consecutive gaps of $D$.
Using the largest marker in that range gives
\begin{equation}\label{d:eq:dq-cover-gap}
                2^{-50w}T_t\le g\le2^{-18w}T_t .
\end{equation}
A covering index for any particular gap is given in constant
time by the range minimum in $D$. If there are no positive
gaps all sums are equal and only the index order is needed.

\paragraph{Exact projection.}
For $T=T_t$ take the prefix of the final independent rows of
weights at most $T$. Let $y^*(T)$ be the minimum-norm solution
to the equations $q^\top y=q^\top z$ on the prefix. It is
the orthogonal projection of the seed vector onto the row
span. Use these seed values in the reconstruction circuit
with all residuals of weight at most $T$ kept at their actual
values, all larger residuals and all free roots set to zero.
Write $s^*(v,T)$ for the resulting sum of the two coordinates
of a record $v$, before multiplication by $L_0$.

For every two records $u,v$ outside the known exceptional set
$E$ of Theorem~\ref{d:thm:dq-formal}, we have
\begin{equation}\label{d:eq:dq-exact-local}
 |s(u)-s(v)|\le 2^{-14w}T
 \quad\Longrightarrow\quad
 s^*(u,T)-s^*(v,T)=s(u)-s(v).
\end{equation}
Indeed the comparison is a sum of signed comparisons from
$J$ of weights at most $C2^{-14w}T$. For sufficiently large
$n$ their seed rows are spanned by the chosen prefix, since
$C2^{-13w}\le1$. Their circuit expressions use no later
residuals or free roots. Each such comparison is therefore
preserved exactly. The same formal decomposition implies
that the primal comparison has zero formal image at $T$.

\paragraph{Bounding the cost of the numerical seed data.}
Number the final independent rows consecutively, with
weights $u_j$. Write $y_j$ for the minimum-norm solution
at prefix $j$, and $\sigma_j$ for the length of the projection
of the new row orthogonal to earlier ones. By integrality of
Gram determinants and the norm bound,
\[
           \prod_j\sigma_j^2\ge1,\qquad
           \sum_j\log^+(1/\sigma_j)\le crw .
\]
Here $\log^+ x=\max(0,\log_2 x)$ for $x>0$, extended by
zero at zero. A zero-weight prefix has solution zero.
For positive weights put
\[
 l_j=\log^+(\|y_j\|_2/u_j),\qquad
 \Delta_j=\log_2(u_{j+1}/u_j)
\]
with $\Delta_j=\infty$ at the end. Orthogonal correction gives
\[
 \|y_j\|_2\le\|y_{j-1}\|_2+
             \frac{n^c u_j+n^c\|y_{j-1}\|_2}{\sigma_j},
\]
whence
\[
 l_j\le (c+3)w+\log^+(1/\sigma_j)
                   +\max(0,l_{j-1}-\Delta_{j-1})
\]
with the last term zero at the first positive weight.
Summing and telescoping proves
$\sum_j\min(l_j,\Delta_j)=O(rw)$.
The same calculation on any prefix gives $l_j=O(rw)$.

Choose an integer $P>c+c_0+500$ large enough to dominate
all coefficient bounds. The stored numerator and denominator
from Section~\ref{r:sec:basis} satisfy $y_j=W_j/J_j$.
For $u_j\le T<u_{j+1}$, suppress the entire seed input when
\[
                  2^{Pw}\|W_j\|_\infty\le T J_j .
\]
This includes zero solutions and the empty prefix.
Every test uses $O((r+1)w)$ operations after storing the
maxima. Since the scales are separated by factors at least
two, the number of unsuppressed levels for prefix $j$ is
at most $1+Pw+\min(l_j,\Delta_j)$.
Thus only $O((r+1)w)$ levels use any seed values.

\paragraph{Residues and arithmetic.}
At each level form the scaled coordinate outputs divided by
$T$, modulo $L_0 2^{12w}$, in units of $2^{-Pw}$.
Use the integer circuit with cleared denominators, then
divide the outputs once by $L_0$ to obtain word dyadics
$Y_t(v)$ for the individual operands. This final division
is a fixed binary shift. At unsuppressed levels find
each required input seed residue by long division of
$2^{Pw}|W_{j,i}|$ by $T J_j$, keeping the low quotient bits
modulo $L_0 2^{(12+P)w}$ and restoring the sign.
The quotient has $O((r+1)w)$ bits by the bound on $l_j$,
so the work for all these operations and all suppression
tests is
\[
                 O\bigl(n(r+1)w+(r+1)^3 w^2\bigr)=o(N).
\]
Binary long division uses only doubling, comparison and
subtraction on reals and updates a constant-word residue.

For each residual $e$ of positive activation weight $t_e$,
retain it only when $t_e\le T\le 2^{Pw}t_e$. Find these
levels by binary searches. There are $O(1)$ per residual,
and division of $2^{Pw}|e|$ by $T$ takes $O(w)$ operations
because $|e|\le t_e$. Residuals of zero weight are zero.
All residual data are therefore prepared in $O(nw)$ time.
At every level the full integer circuit takes $O(n)$ word
operations. Each input omitted despite being active, and
each rounding, has error at most $2^{-Pw}$ in normalized
units. By the coefficient bounds the resulting error on
any signed sum of four normalized coordinates is below
$2^{-300w}$ modulo $2^{12w}$. This precision suffices
even after multiplication by any number in $[0,1]$ of
denominator dividing $2^{12w}$, with the final error
measured modulo one. In particular \eqref{d:eq:dq-exact-local}
gives precisely the local identity used below.

\subsection{Sparse projected coordinates by choosing free roots}
\label{d:sec:dq-sparse-levels}

The projected coordinates may be modified by a common signed
translation on each free component pair at a level. We make
this choice before selecting any phase multipliers or shifts.

\begin{lemma}\label{d:lem:dq-sparse-levels}
Use the signed filtration and projected residue construction.
Assume the residue routine suppresses seed contributions
except at $\widetilde O(n^{.51})$ levels, uses $O(n)$ levels
separated by factors at least $2^{cw}$ for some fixed $c>0$,
and sets to zero each residual contribution whose activation
weight is less than $2^{-Cw}T_t$, for a sufficiently large
fixed $C$. The latter suppression is already permitted by the
residual error bound.
In the same $O(N)$ time one may choose residue arrays $Y_t(v)$
with the following properties.
\begin{enumerate}
\item Every integral signed linear form with zero formal image at
threshold $T_t$ has unchanged projected value modulo the
residue modulus. Thus all required local identities for such
forms still hold.
\item There is an explicit set of at most $n^{.6}$ dense levels.
At any other level at most $n^{.9}$ operand coordinates are
nonzero, and each operand has a nonzero coordinate at only
$O(w)$ of these other levels.
\item The number of records $(i,j)$ for which both operand
coordinates are nonzero at some nondense level is
$O(n^{1.9}w)$. They can all be listed within this bound.
\end{enumerate}
The sparsity refers to the underlying coordinate residues
before any common shift of a phase.
\end{lemma}
\begin{proof}
Here the spacing and suppression hypotheses hold with
$c=30$ and $C=P$ in the notation of this lemma.
Declare every level using any seed contribution dense.
Consider one of the remaining levels, and write $T=T_t$,
$T'=2^{-(C+1)w}T$. Call the signed groups of the final
filtration at $T'$ old and those at $T$ current.
For a signed literal use its signed coordinate residue.
Two literals equal in the old partition have equal residues,
and the old anchored group has zero residues. Indeed their
difference, or an individual anchored literal, has an
expression using only seeds and residuals of weight at most
$T'$, with all free roots canceled. This is a formal linear
identity of the forest circuit, including the historical
offsets. Every such seed and residual input was set to zero.
Hence the identity holds exactly for the retained dyadics.
In the presence of halving gates one applies this argument
to the circuit with denominators cleared, using the enlarged
modulus before the final halving steps.

In each current free group choose a largest old subgroup
contained in it. Subtract the common signed residue of that
subgroup throughout this current group. Choose its opposite
in the opposite group and apply the opposite translation.
Do not translate the anchored group. Extend the translated
literal values by linearity. The change in any integral signed
form is the evaluation of its formal image on the translation
parameters, so the change vanishes for all the stated forms.
All arithmetic is on the original dyadic grid modulo the
original residue period. This also preserves the identities
after any of the permitted dyadic multipliers.

If an operand still has a nonzero residue, its literal has
either changed from free to anchored between $T'$ and $T$,
or its current free group has at least twice the size of its
old group. In the latter case the old group is disjoint from
a largest old subgroup of at least its own size.
Among the intervals $[T',T]$ for all levels, each point is
in $O(1)$ intervals by geometric spacing. More explicitly,
partition the levels by residues of their indices modulo an
integer larger than $(C+1)/c+1$. In each part the intervals
are disjoint. In increasing threshold order a literal anchors
at most once and can double its free group size only $O(w)$
times. This proves the individual bound of $O(w)$, hence
the total nonzero count on seed-suppressed levels is $O(nw)$.

Also declare dense those remaining levels with more than
$n^{.9}$ nonzero coordinates. There are $O(n^{.1}w)$ of
these, so the total dense count is at most $n^{.6}$ for
large $n$. At a nondense level enumerate the product of
the nonzero row and column lists. Its size is at most
$n^{.9}$ times the row count, giving the last assertion
after summation.

For implementation, use two threshold sweeps on the same
final signed merge history to maintain partition identifiers
at $T'$ and $T$. The thresholds can be compared to stored
weights by precomputing the scaled weights with $O(w)$
doublings each. The merge history of actual changes has
$O(n)$ entries. Direct identifiers with smaller-to-larger
moves cost $O(nw)$ in the sweeps. Scanning the literal arrays
at each level identifies a largest old subgroup in every
current group and performs the signed translations in $O(n)$
time per level. Store also the nonzero lists, the dense
indicators and, when required, a separate copy of the original
untranslated residues. This is within the claimed bound.
\end{proof}

\subsection{A linear deterministic choice of a phase shift}
\label{d:sec:dq-shift}

\begin{lemma}\label{d:lem:dq-shift}
Given two lists of at most $n$ dyadic phases of $O(w)$ bits
and an integer power of two $1\le Q\le 2^{O(w)}$, a shift $\rho$ can be
constructed deterministically in $O(n)$ time such that every
pair sum, after the shift, stays at circular distance at least
$2^{-8w}/Q$ from every multiple of $1/Q$. The fractional
part of $Q\rho$ may be required to belong to any given
closed dyadic cell in $[0,1]$ of length at least $2^{-w}$.
The shift also has $O(w)$ bits.
\end{lemma}

\begin{proof}
Multiply both lists by $Q$ and take the fractional parts, calling
the results $A,B$. It suffices to find an empty gap in the
pair sums modulo one inside the negative of the prescribed cell.
We use unit length if the cell is unspecified. The negated
cell can be taken inside $[0,1]$, with its endpoints read modulo
one. Sort the two lists by word radix sorting. Use a power
of two $d$ with $\log_2 w\le d<2\log_2 w$, and cut each
sorted list into blocks of $d$ entries, except possibly a
short last block. First use just the block minima. Their two
lists have length at most $m=\lceil n/d\rceil$.

\paragraph{Clearing a subcell of the sampled sums.}
We recall the counting argument for these shorter lists.
For a cell of index $p$ at $j$ binary places after the point,
a candidate pair has its two $j$-bit prefixes summing to
$p$ or $p-1$ modulo $2^j$. These include all sums in the
half-open cell. Begin with the prescribed negative cell.
For groups with equal prefixes on each side, the pairs of
partner groups are found by merging in opposite orders and
splitting cyclic orders at zero. If $m_1,m_2$ are the sizes
in such a pair, the total number of candidates is
$Z=\sum m_1m_2$ and $\sum(m_1+m_2)\le4m$, without duplicating
a group pair. When $Z/m>2^{16}$, choose the largest power of two $k$
with $mk^2\le Z$, using the bit length of $\lfloor Z/m\rfloor$.
Thus $\sqrt{Z/m}/2<k\le\sqrt{Z/m}$. Test the next $\log_2 k$
bits as a digit. Call a digit heavy in a group if it occurs
at least $k$ times. Enumerate all heavy--heavy digit pairs
in partner groups, at most $Z/k^2\le4m$ in total, using
frequencies and the two possible carries to accumulate their
candidate counts for each of the $k$ subcells. In each
sorted prefix group a single run scan extracts its heavy
digits with multiplicities. Use one array of $k$ counters
for the entire step, initialized once. Thus empty digit
positions cost no work per group. A parent
candidate contributes to at most two subcells, and every
subcell candidate is a parent candidate. Keep a subcell with
least accumulated count. Its heavy--heavy count is at most
$2Z/k$. At a fixed second digit at most two first digits can
be candidates, so a light first digit contributes at most
$2km_2$ pairs per group pair. The symmetric estimate is
$2km_1$. The new count is at most
\[
                   2Z/k+8km\le12m\sqrt{Z/m}.
\]
Each step costs $O(m)$ time. The logarithm of $Z/m$ decreases
to at most half its old value plus four whenever the procedure
continues, so there are $O(\log w)$ steps. The total number
of new bits is at most $w+O(\log w)$ by this geometric bound.
Including the prescribed starting cell, there are at most
$3w$ retained bits. Enumerate the at most $2^{16}m$
remaining candidates, sort their exact sums modulo one and
take the largest gap within the current cell, using the
two cell boundaries as well. Its length is at least
$2^{-3w}/(2^{16}m+1)$. Thus for large $n$ one may choose a
closed interval $I=[r,r+\ell]$ of length $\ell=2^{-6w}$
centered at the dyadic midpoint of the gap and strictly
inside it. No sampled pair sum modulo one is in $I$. This part costs $O(m\log w+n)=O(n)$, using radix
digits of size $\Theta(\log m)$ when sorting sampled values.

\paragraph{Locating the remaining block pairs.}
For each of the two real lifts $[r,r+\ell]$ and
$[r+1,r+1+\ell]$ inspect the block pairs whose minimum-to-maximum
sum interval meets the lift. There are only $O(m)$ such pairs.
Indeed for lift left endpoint $r'$ the matrix of block minima
sums has no entry in $[r',r'+\ell]$. Every meeting pair has
minimum strictly below $r'$. Except in the last row or column
of blocks, the next diagonal minimum, at block $(i+1,j+1)$,
is at least its maximum, and hence is above the lift.
Writing $p_i$ for the last block column with minimum below
$r'$ in block row $i$, this charges at most
$p_i-p_{i+1}+1$ pairs to that row. Use zero for a missing
column. The $p_i$ are nonincreasing and found by a single
staircase scan. The last row and column together cost $O(m)$.
This also gives an enumeration procedure. Duplicates across
lifts can be retained.

\paragraph{A packed count inside the gap.}
For every entry $a$ of $A$ take the index of its one of
$d$ equal subcells in period $\ell$ after subtracting $r$,
namely $\lfloor d\{(a-r)/\ell\}\rfloor$.
For $b$ in $B$ use $\lfloor d\{b/\ell\}\rfloor$.
These are word operations on dyadics. Pack the indices in
each block. Every pair contributes to at most two subcells
modulo $d$, the sum of its indices with either carry.
The two packed blocks and their lengths take
$O(d\log d)=o(w)$ bits. By exhaustive simulation build a
table giving the $d$ counts of candidates for a block pair,
and for each subcell the list of the pairs contributing to it.
This costs $2^{O(d\log d)}\poly(w)=o(n)$ time.
Accumulate the counts by $O(d)$ work for each of the $O(m)$
block pairs. The summed counts over the $d$ subcells are at
most $O(md^2)$. Choose one subcell with at most $O(md)=O(n)$
candidates. Enumerate them by the table, sort their exact
sums modulo one by radix sorting, and take the largest gap
in the chosen subcell of $I$, including the two boundaries.
Every actual sum in its interior has been considered.
The midpoint is at distance at least
$\ell/(2d(O(n)+1))\ge 2^{-8w}$ from every sum on the circle.
Take the negated midpoint divided by $Q$ for the shift.
All steps together have the asserted linear cost.
\end{proof}

\subsection{Intrinsic classes and a high-precision auxiliary prefix}
\label{d:sec:dq-intrinsic}

Assume a set $V$ of valid records. Suppose $L=O(n)$,
$T_{t+1}<2^{-30w}T_t$, and every positive gap $g$ between valid
records has a covering level $h$ with
$2^{-50w}T_h\le g\le2^{-18w}T_h$. The word dyadics
$Y_t(v)$ on the operands extend by addition to records.
We require for valid $z,z'$ with $g=|s(z)-s(z')|\le2^{-14w}T_t$
that, for dyadics $\lambda\in[0,1]$ of denominator dividing
$2^{12w}$,
\begin{equation}\label{d:eq:dq-local}
 \left\|\lambda(Y_t(z)-Y_t(z'))-
            \lambda(s(z)-s(z'))/T_t\right\|_{\mathbb T}
          \le 2^{-290w},
\end{equation}
where the norm is distance to the nearest integer.
These are precisely the local projected identities with
their charged residue errors.

Choose $Q=2^q$ with $78w\le q\le80w$. Apply
Lemma~\ref{d:lem:dq-shift} at each level with inputs $Y_t(v)/16$
and prescribed cells to be specified below. Let
\[
  \chi_t(i,j)=\lfloor Q\{U_t(i)+V_t(j)\}\rfloor,
 \quad U_t(i)=\{Y_t(x_i)/16+\rho_t\},\quad
 V_t(j)=\{Y_t(y_j)/16\},
\]
where braces denote fractional part. This use of $V_t$ for the
column array is distinct from the valid set $V$. The total cost
over all levels is $O(N)$. Use a constant root $P_0$ and on $V$
define intrinsic equality at level $t$ by
\begin{equation}\label{d:eq:dq-intrinsic}
 P_t(z)=P_t(z')\quad\Longleftrightarrow\quad
 \chi_t(z)=\chi_t(z')\quad\text{and}\quad
              |s(z)-s(z')|\le 2^{-14w}T_t .
\end{equation}
Such an equality test takes constant time. Precompute the input
values scaled by $2^{14w}$ in $O(nw)$ real operations.

\begin{lemma}\label{d:lem:dq-intrinsic}
The intrinsic partitions on $V$ are nested convex classes.
They satisfy
\[
 P_t(z)=P_t(z')\Longrightarrow g\le 17T_t/Q,
 \qquad
 P_t(z)\ne P_t(z')\Longrightarrow g>2^{-91w}T_t .
\]
Within any common parent $g\le2^{-18w}T_t$. The classes at
the last level are the true equalities, and centered cyclic
differences of $\chi_t$ from one common parent member put children
in true order. For the padded count $m_t^+$ use circular distance
at most $12$ in $\chi_t$ within this parent.
\end{lemma}
\begin{proof}
In the local range of \eqref{d:eq:dq-intrinsic}, the displacement
of phases agrees with the signed gap divided by $16T_t$ up to
circular error $2^{-290w}$. Equality gives the first bound, and
twice its right-hand side still lies in the local range, proving
transitivity. A gap at most $2^{-91w}T_t$ cannot change a bin
by the shift margin $2^{-8w}/Q$. These estimates imply nesting
by scale spacing. Every positive gap splits by its covering
level, and if a gap exceeded $2^{-18w}T_t$ in a common parent,
its covering level would be earlier, a contradiction. Relative
to one parent member, unwrap the phases in a short arc.
The approximation error is less than the boundary margin, so
the computed centered integer differences equal those obtained
using the exact signed displacements in that arc. They are
nondecreasing in true order and give convexity inductively.
\end{proof}

\paragraph{A constant-time common length.}
Zero gaps are recognized by exact comparison. For a positive
gap let $h$ be the covering index from
\eqref{d:eq:dq-cover-gap}. Equality at $h$ is impossible by
Lemma~\ref{d:lem:dq-intrinsic}. At all earlier indices
$t\le h-3$ the gap is at most $2^{-108w}T_t$, so equality
there is certain. Test the at most three intervening indices
in order using \eqref{d:eq:dq-intrinsic}. The last equal
depth is the requested common length. Equal values are
separated, if necessary, at a terminal index split.
The scalar hierarchy and this test may use the same tables
on every subset of valid records. Any fixed choice of allowed
shifts and resolution suffices here.

\subsection{Two scalar symbols for a sparse family of targets}
\label{d:sec:dq-sparse-names}

Suppose the levels of Lemma~\ref{d:lem:dq-intrinsic} are available.
A target is a valid record together with a level $1\le b\le L$.
Root requests, if any, receive the constant code $R_0=0$
with both operand pairs zero and are removed before constructing
the forests. This also handles $L=0$. Assume
an explicit family of $J$ targets, where $J\poly(w)=O(N)$
for every fixed polynomial needed below. This holds in particular
for $O(N2^{-w^{.03}}\poly(w))$ targets. A record is represented
at $b$ if its intrinsic class at $b$ contains a target for $b$.

\begin{lemma}\label{d:lem:dq-static}
In $O(N)$ deterministic time one can construct a code
$R_b(z)$ of at most $150w$ bits for each record $z$ and
level $b$, accessible in constant time, with the following properties.
\begin{enumerate}
\item On valid records, intrinsic equality implies code equality.
For two represented valid records at the same time, the converse
also holds.
\item For $d=2$, $Q_1=2^{68w}$, $Q_2=Q$, $\theta_1=1$ and
$\theta_2=2^{68w}$,
\[
 R_b(i,l)=\sum_{j=1}^d\theta_j Z_{b,j}(i,l),\qquad
 Z_{b,j}(i,l)=\lfloor Q_j\{U_{b,j}(i)+V_{b,j}(l)\}\rfloor .
\]
The operands of these two symbols are word dyadics. The
second symbol is $\chi_b$ of Lemma~\ref{d:lem:dq-intrinsic}.
All specified target codes can be evaluated during construction.
\end{enumerate}
\end{lemma}
\begin{proof}
We construct a separate merge forest for each endpoint $b$,
but select just one common sequence of multipliers.
The construction uses only the tables of Lemma~\ref{d:lem:dq-intrinsic}.

\paragraph{Merge forests.}
Coalesce duplicate requests for the same record and endpoint
by sorting, keeping their positions for replication. Thus there
are at most $N$ targets at any endpoint.
Let $S_b$ be the targets at $b$, sorted by their exact values.
For $1\le t\le b$ connect consecutive entries of $S_b$ whose
gap is at most $u_t=2^{-18w}T_t$. The components
$\mathcal C_{b,t}$ form nested partitions. Use singleton
occurrences for $\mathcal C_{b,b+1}$. A component has
diameter at most $N u_t\le2^{-16w}T_t$, so
\eqref{d:eq:dq-local} applies to all its pairs.
Conversely any two targets at $b$ of gap at most $u_t$
lie in one component. Compute each consecutive gap's
largest active $t\le b$ by binary search. Build the compressed
forests by decreasing $t$, recording simultaneous merges
at their common level. Over all endpoints this requires
$O(L+J\poly(w))$ work, using a common bucket array and
storing only actual branching vertices and their children.
Empty endpoints require no forest.

\paragraph{One backward sweep.}
Choose dyadics $\lambda_t\in[1/16,1/8]$ of denominator
dividing $2^{12w}$ in order $t=L,\ldots,1$. For every
input coordinate $v$ store the suffix phases
\[
 H_{L+1}(v)=0,\qquad
 H_t(v)=H_{t+1}(v)+\lambda_tY_t(v)\pmod1 .
\]
Extend by addition to records. For every endpoint $b\ge t$,
the phase just before the step is
$F_{t+1,b}=H_{t+1}-H_{b+1}\pmod1$.
This costs constant time per lookup, irrespective of $b$.
All products $\lambda_tY_t(v)$ share a dyadic grid given by
the finest input grid divided by $2^{12w}$. Modular additions
therefore keep $O(w)$ bits throughout the sweep.
In particular at the first step for endpoint $b=t$ its
incoming phases are all zero.

Maintain lists of retained representatives, initially singleton
lists for the leaves. At step $t$ combine the children of each
branching parent of level $t$ in every forest $b\ge t$.
For a reference $z_0$ in that parent and each retained child
entry $z$ use the line
\[
 f_z(r)=\{F_{t+1,b}(z)\}
       +r\,(s(z)-s(z_0))/T_t .
\]
The slopes have magnitude at most $2^{-16w}$.
Include the three translates of each line by $-1,0,1$.
Count only proper crossings within one parent.
Over all parents and all endpoints at this step the total
is at most $9J^2<2^{10w}$. Bisect $[1/16,1/8]$ for $10w$
steps, retaining a half with fewer crossings in its open
interior. The final open interval contains none.
Take its midpoint for $\lambda_t$, with a fixed tie rule.
If there is no merge use $3/32$.
Every crossing of distinct slopes, including on the extended
lines, is at distance at least $2^{-10w-5}$ from the midpoint.
For $w\ge5$ the stated distance is at least $2^{-11w}$,
and the midpoint denominator divides $2^{12w}$.
The relevant nearest integer is among the tested translates.
Equation~\eqref{d:eq:dq-local} therefore yields, for every pair
of incoming retained entries in the parent with true gap $g$,
\begin{equation}\label{d:eq:dq-common-margin}
 \|F_{t,b}(z)-F_{t,b}(z')\|_{\mathbb T}
      \ge 2^{-11w}g/T_t-2^{-290w}.
\end{equation}
Update all $H_t(v)$ in $O(n)$ time. The total cost of these
updates is $O(nL)$.

\paragraph{Retaining representatives.}
Keep the list of a child with largest number of original
occurrences, called the heavy child. Insert retained entries
of the other children one at a time. Test both cyclic
neighbors. If either lies at circular distance less than
$\eta=2^{-140w}$, discard the incoming entry and link it
to such a neighbor. All ties use fixed
identifiers. To see that an earlier retained list can be
reused without a full scan, observe that after this level
the total change in the difference of two phases in the
parent is at most
\begin{equation}\label{d:eq:dq-common-drift}
 2^{-30w}g/T_t+L2^{-290w}.
\end{equation}
This follows by summing \eqref{d:eq:dq-local} over earlier
levels, with the geometric spacing and $\lambda_j\le1/8$.
The bound includes a partial last motion at any real test
parameter $0\le r\le1/8$, using the ideal line slope
for that motion.

Two entries retained together for the first time at $t$
have circular separation at least $\eta$ and satisfy
\eqref{d:eq:dq-common-margin}. Hence
\eqref{d:eq:dq-common-drift} is less than $2^{-17w}$ times
that separation. The relative cyclic order of a retained
list is preserved, including during the tested motions.
Indeed relative to a common reference the ideal continuous
motions cannot bring a pair together, and the stated error
bounds allow the small final corrections by continuous short
arcs. In particular, different retained entries of the same
incoming list have no crossing between any integer translates
of their test lines over $[0,1/8]$.

When an entry is linked to another at $t$, its true gap
from that entry is at most $2^{12w}\eta T_t$ by
\eqref{d:eq:dq-common-margin}. Its subsequent phase distance
is at most $2\eta$ by \eqref{d:eq:dq-common-drift}.
Thus at any step $t$, with at most $N$ links to follow in
a forest, an original entry is within $N2^{12w}\eta T_t$
in true value and $2N\eta$ in phase of its current representative.

Take two targets at $b$ with a covering level $h\le b$
and true gap $g$. Their first common merge in decreasing
order is at some $t\ge h$. Then $g\ge2^{-50w}T_t$.
Apply \eqref{d:eq:dq-common-margin} to their representatives
just before this merge. The two original entries have
attained phase distance at least
$2^{-11w}g/T_t-2^{5w}N\eta-2^{-290w}$
by the link estimates. Applying \eqref{d:eq:dq-common-drift}
to the original pair gives
\begin{equation}\label{d:eq:dq-interval}
     \|F_{1,b}(z)-F_{1,b}(z')\|_{\mathbb T}\ge 2^{-66w}.
\end{equation}

\paragraph{Counting crossings without scanning heavy lists.}
Represent a retained list by a balanced tree in cyclic phase
order, with subtree sizes. Starting from any first entry,
circular distances in the positive direction from that entry
are sorted. Binary search for the wrap yields the numerical
phase order at the current step in two contiguous pieces.
Rank and neighbor accesses cost $\poly(w)$, even after
skipping unary levels. Within a fixed translate the heavy
lines are in this order at both test endpoints because
there is no internal crossing. For each translated light
line find the number of heavy lines of a fixed translate
below it just inside each endpoint by two binary searches.
The absolute difference counts proper crossings in the
open interval because the two sets are prefixes of the
same order. For all translated light lines together, sort
at the two endpoints and count inversions. Resolve ties
by slope into the interval and then by identifier.
These rules exclude endpoint crossings. After clearing the
common $T_t$ and dyadic denominators, each comparison costs
$O(w)$ additions and comparisons on reals using the bits
of known word integers. Balanced tree insertions and cyclic
neighbor tests implement the retention rule. Each original
entry occurs on the light side only $O(w)$ times, since its
containing original mass at least doubles each time.
Thus all crossing tests, bisections and list operations cost
$O(L+J\poly(w))$ over all endpoints together.

\paragraph{The two symbols.}
For each $b$ apply Lemma~\ref{d:lem:dq-shift} to the two
coordinate arrays of $F_{1,b}=H_1-H_{b+1}$ with
$Q_1=2^{68w}$. Use this shifted phase for the first
symbol of the lemma, with boundary margin $2^{-76w}$.
This costs $O(nL)$. If two valid records agree at $b$,
their gap is at most $17T_b/Q$, so their phase distance is
at most $5/Q$ by summing \eqref{d:eq:dq-local}.
The margin forces equality of the first symbol, and
$\chi_b$ agrees by definition. Conversely if two targets
at $b$ differ intrinsically but have equal $\chi_b$,
their gap exceeds $2^{-14w}T_b$, hence it has a covering
level strictly before $b$. Equation~\eqref{d:eq:dq-interval}
separates their first symbols. This proves both implications,
using target representatives for any two represented records.
The two digits occupy at most $68w+80w$ bits and their
concatenation gives the required ordinary integer code.
\end{proof}

\begin{lemma}[Reusing the numerical data in panels]
\label{d:lem:dq-static-panel}
Use Lemma~\ref{d:lem:dq-sparse-levels}. After $O(N)$ shared
preprocessing, a fresh invocation of
Lemma~\ref{d:lem:dq-static} on any set of $J'$ targets
costs only
\[
             O(n^{1.7}+J'\poly(w)).
\]
This includes the construction of new multipliers and shifts
for the first digit, and allows constant-time evaluation of
both digits at arbitrary endpoints, even those absent from the
targets. The intrinsic classes and second digit are unchanged.
The shifts of the first digit may be constant on the blocks
used for sparse one-sided menu access.
\end{lemma}
\begin{proof}
Give each dense level its own block. Partition every remaining
stretch into maximal successive blocks of at most
$2\lceil n^{.9}\rceil$ nonzero operand incidences. There are
$O(n^{.6}+n^{.1}w+1)\le n^{.7}$ blocks, since every sparse
block not at a stretch end has at least $n^{.9}$ incidences.
List an event $(v,t)$ for every dense level and operand, and
for each nonzero coordinate on a sparse level. For every
$(v,t)$ tabulate once the first event on operand $v$ at or
after $t$, using a null sentinel at $L+1$. This table needs
$O(nL)$ work and is independent of all multipliers.

During any backward sweep store $H_t(v)$ just at the listed
events. At every queried suffix the shared table gives its
value by one already processed event or the zero sentinel.
Indeed $H_t(v)=H_{t+1}(v)$ whenever the event is absent.
There are $O(n^{1.6}+nw)$ events, and the work for non-event
steps, excluding forest processing, is $O(L)$. Now scan each
block, listing for each operand all values taken there by
$H_1(v)-H_{b+1}(v)$ as $b$ traverses the block. Obtain
each initial value by one suffix lookup, then visit only
the block's stored events in level order. A sparse
block gives at most $n+2\lceil n^{.9}\rceil$ entries per
side, counting an initial value for each operand and one new
value per event. A singleton gives at most $n$. Apply
Lemma~\ref{d:lem:dq-shift} once per block to these enlarged
lists. Its proof, including the $2^{-8w}/Q_1$ margin, works
without change for lists of length $O(n)$, since the final
gap bound has an exponential slack factor. All actual pairs
at every endpoint in the block are covered. The same global
event table and the block shifts give constant-time digit
access. All other work is the sparse forest work already
bounded above. In particular any $n^{o(1)}$ successive
invocations, even on adaptively chosen panels, have total
cost $O(N)$ if their total target count times the required
polynomial in $w$ is $O(N)$.
\end{proof}

\begin{proposition}[Numerical interface]\label{d:prop:dq-interface}
From the classified merge of the within-side differences
one can construct in $O(N)$ time an explicitly recognized set
$V$ of valid record indices, missing at most $O(n^{2-\delta})$
records for an absolute $\delta>0$, and the scales, residues
and covering-index oracle of \eqref{d:eq:dq-cover-gap} and
\eqref{d:eq:dq-local}. We may then choose a fixed admissible
intrinsic hierarchy on these records in $O(N)$ time, with
constant-time common lengths and ordered child keys. The
sparse-level conclusions, including absence of double-nonzero
valid records at sparse levels, hold. Over this hierarchy the
two-symbol names for sparse sets of designated targets have
the costs of Lemma~\ref{d:lem:dq-static-panel}.
\end{proposition}
\begin{proof}
Use the explicitly supplied exceptional records of
Theorem~\ref{d:thm:dq-formal} and also remove the list of
Lemma~\ref{d:lem:dq-sparse-levels}. All conditions in
Lemma~\ref{d:lem:dq-intrinsic} are for pairs of remaining
records. The covering index uses the full difference list
and hence is independent of these removals. The local identity
already holds by \eqref{d:eq:dq-exact-local} and the residue
estimate, including after the change of free translations.
Indeed each required comparison has zero formal image.
For every admissible choice of shifts and resolution, the gap $g$
of two valid records first separated at ordinary level $t$
satisfies $2^{-91w}T_t<g\le 2^{-18w}T_t$ by the separation
and common-parent bounds. At every ordinary level $t$ each class
has diameter at most
$17T_t/Q\le 2^{-70w}T_t$ and distinct classes are separated
by more than $2^{-92w}T_t$. These estimates hold independently
of the supplied marks and exclude the terminal index split.
The earlier proofs give all costs, and the
last split into singleton indices supplies the fixed tie order.
\end{proof}

\paragraph{Restriction convention.}
When the algorithms below operate on one panel of side
$n=n_0^{1-o(1)}$ inside a product of side $n_0$, use the
inherited value $w=\lceil\log_2(2n_0)\rceil$ in every
construction. In local formulas $N=n^2$ and formulas
defining $w$ are understood with the inherited value.
In particular $2^w=n^{1+o(1)}$, and the word, radix, block
and table bounds with fixed exponent slack still apply.
One may use digits of $\lfloor w/2\rfloor$ bits whenever an
$O(n)$ radix overhead is desired. If panel sides differ by
one, add one placeholder on the shorter side, duplicating an
operand for numerical purposes and declaring all its records
invalid. Its sparse coordinates can be set to zero instead.
No local identity involving the placeholder is required.
Preparing the local flags uses one scan of the product.

Use the retained levels given below in
Lemma~\ref{d:lem:dq-panel-levels}. The original dense levels
number $\widetilde O(n_0^{.51}+n_0^{.1})=o(n^{.6})$ by the
proof of Lemma~\ref{d:lem:dq-sparse-levels}. Also declare
dense any remaining level with more than $n^{.9}$ nonzero
incidences on the panel. This adds $O(n^{.1}w)$ levels, by
the individual sparsity bound. Thus all the same numerical
hypotheses hold, including absence of double-nonzero records
at levels still sparse. The global invalid set remains at
most $O(n^{2-\delta/2})$ locally for large $n_0$.
Whenever sparse nonzero marks are added in a sorting
subroutine, original private marks need not be removed in
any other use of the lists.

\section{Learning private marks on deterministic trials}
\label{d:sec:dq-private-learning}

Theorem~\ref{r:thm:private-scales} gives one family of lists covering
all gaps in specified bands outside a small exceptional set. The
deterministic application can use a weaker, local property.
It suffices to cover first disagreements of records within each
batch that needs a sorted order. We can therefore learn from a
failed batch even though its records will never be sorted again.
The common scale identifiers let later batches use those marks.

Let $w=\lceil\log_2(2n)\rceil$, $N=n^2$. Each record of the
product has two operand labels, namely its row and column indices
on their respective sides. We work with an explicitly recognized
set $V$ of valid records, nested convex prefix classes of depths
$0,\ldots,L$, and a final split into individual records. All
nonterminal splits are called ordinary. Ordinary split times may
be shared across trials. Suppose there are $L=O(n)$ scales
$T_t>0$, $T_{t+1}\le 2^{-cw} T_t$ for a fixed $c>0$.
If two valid records $u,v$ first differ at ordinary time $t$,
we require
\begin{equation}\label{d:eq:dq-mark-band}
         2^{-Cw}T_t\le |s(u)-s(v)|\le 2^{Cw}T_t
\end{equation}
for a fixed $C$, where $s(i,j)=X_i+Y_j$. A constant number of
sequences of scales works by separating the sequences in the
argument below. We need constant-time longest common prefix
queries and exact order comparisons. No scale value is used
by the learning algorithm.

\subsection{A bound on a collection of witnesses}
\label{d:sec:dq-dispersion}

\begin{lemma}\label{d:lem:dq-dispersion}
Take ordered pairs at times $t$ satisfying
\eqref{d:eq:dq-mark-band}. At each time suppose each record
appears at most once as first endpoint and at most once as
second endpoint. Suppose each operand label occurs at most
$d$ times in either endpoint position at each time, and
there are at most $G$ pairs at any one time, $1\le G\le N$.
Then the total number of pairs is
\[
                  O\bigl(w(G+n\sqrt G)+w^2nd\bigr).
\]
\end{lemma}
\begin{proof}
Group nonempty times by the dyadic range $[m,2m)$ of their
pair counts. Within one group put
\[
        a=\left\lceil 10^6\left(\frac{n}{\sqrt m}
                                +\frac{nd}{m}\right)\right\rceil .
\]
Let $Z$ be the sum of $a$ independent uniform draws from each
operand side by index, all independent and with replacement.
Its entropy in bits is at most $2aw$.

For one time $t$ choose a uniform pair and two independently
uniform slots, one on each side. In two copies of a common
array of product draws, overwrite these same slots with the
operands of the respective endpoints. For either endpoint
let $\mu_{ij}$ be its distribution and $\mu^X_i,\mu^Y_j$ its
marginals. We have
\[
 \max_{ij}\mu_{ij}\le 1/m,\qquad
 \max_i\mu^X_i,\ \max_j\mu^Y_j\le d/m.
\]
The likelihood ratio of the modified array to the original
law at index arrays $(I,J)$ equals the average of
$N\mu_{I_bJ_e}$ over slot choices $(b,e)$. In its second
moment, disjoint slot choices contribute one before averaging.
Sharing just a row slot gives $n\sum_i(\mu^X_i)^2\le nd/m$,
and there is the same bound for just a column slot. Sharing
both gives $N\sum_{ij}\mu_{ij}^2\le N/m$. The chi-squared
divergence is thus bounded by
\[
                 \frac{2nd}{ma}+\frac{N}{ma^2}<10^{-4}.
\]
By Cauchy--Schwarz the total variation is at most $.01$.
For each modified marginal take a maximal coupling with the
product law. Given the two modified arrays, draw the two
replacements independently from the respective coupling kernels
conditional only on their own modified array. Their new sums have
the distribution of $Z$ on each side and, with probability
at least $.98$, an absolute difference in the prescribed band.

Take dyadic widths $l_t$ immediately below $2^{-Cw}T_t$ and
$h_t$ immediately above $100\cdot 2^{Cw}T_t$. A common
uniform offset modulo the largest $h_t$ gives nested
partitions into half-open intervals of all these widths.
Denote the bin of $Z$ at width $r$ by $Z[r]$. For the
coupled sums the chance of different fine bins but the
same coarse bin is at least $.96$ over the coupling and
offset. For each fixed offset this event forces at least
one sum to be outside a modal fine bin of its own coarse
bin, with fixed ties. Its probability is at most twice
$H(Z[l_t]\mid Z[h_t])$ since $1-p_{\max}\le-\log_2 p_{\max}$
in each conditional distribution. Hence each time contributes
at least $.48$ to the expected conditional entropy. Take a
constant integer $a_0$ large enough that $h_{t+a_0}\le l_t$
throughout. Within each residue class modulo $a_0$ these
conditional entropies sum to at most $H(Z)$ at every offset
by nesting. There are therefore $O(aw)$ times in the group.
Their combined count is $O(w(m+n\sqrt m+nd))$. Sum over the
dyadic sizes $m\le G$, using geometric sums for the first two
terms. Neither the auxiliary draws nor the bin operations
are part of the deterministic algorithm.
\end{proof}

\subsection{Conditional trials}

A list family specifies ordinary times at each operand. A
record marks a time if either of its operands lists the time.
The terminal split may also be included universally at no
cost in the bounds. At tolerance $\varepsilon$ on a batch
of nominal size $m$, the family is \emph{sufficient} if
some set of at most $\varepsilon m$ valid records of the batch
can be excluded so that for any pair of remaining records
first differing at an ordinary time, that time is marked
on at least one endpoint.

\begin{theorem}[Private marks learned by deterministic trials]
\label{d:thm:dq-trials}
Take a fixed number of tolerances $\varepsilon_r\in(0,1)$
with $\varepsilon_r^{-1}=n^{o(1)}$. For each $r$ take a
power of two $Q_r=n^{o(1)}$ satisfying
\[
                     Q_r\ge w^{12}\varepsilon_r^{-4}.
\]
Write $Q_*=\max_r Q_r$. Suppose one has $n^{o(1)}$ disjoint
batches of valid records, with nominal sizes $m$ at least
their actual sizes, summing to $O(N)$. Each batch has
\[
         m\le N/Q_*^2,\qquad
         \text{at most }n/Q_* \text{ records per operand}.
\]
Allow each batch $J$ a fixed, known additive budget $\Delta_J$
with $\sum_J\Delta_J=O(N)$, for example $n^{2-\delta}$ per
batch for a fixed $\delta>0$. Shared preprocessing of cost
$O(N)$ independent of the supplied families is allowed.
The conditional procedure may first choose the hierarchy on
its batch using the supplied list families. For every input
within the list length bounds, even with insufficient marks,
this preliminary phase must finish in
$O(m+\Delta_J)$ time and yield the stated common-length and
band guarantees with the same global scales and indices.
Suppose that for every collection of supplied families of
lengths at most $Q_rw^3$, the sorting task on the batch is
completed deterministically in $O(m+\Delta_J)$ time whenever
all families are sufficient in the resulting hierarchy at
their respective tolerances.
The output required is the sorted order
of the batch or the separate sorted orders of a given partition
of the batch. Then the task on all batches can be completed
in deterministic $O(N)$ time without any supplied families.
\end{theorem}
\begin{proof}
Only $Q_r$ is needed to implement the tolerance tests. In this
proof use $\eta_r$ for the working tolerance
$w^3 2^{-\lceil(\log_2 Q_r)/4\rceil}$, which lies between
$w^3/(2Q_r^{1/4})$ and $w^3/Q_r^{1/4}$. The latter is at most
the promised tolerance $\varepsilon_r$, so sufficiency at
$\eta_r$ implies sufficiency at $\varepsilon_r$. Only the
failure tests use $\eta_r$. The conditional sorter retains
its original parameters. All comparisons with $\eta_r$ use
word integers after clearing denominators.

For each tolerance set $Q=Q_r$, $d=\lceil n/Q\rceil$,
$G=\lceil N/Q^2\rceil$, and $R=\lceil\sqrt Q\rceil$.
Keep for each time its total count of supplied pairs and
for each operand and time its count of such pairs containing
that operand. Initially all counts are zero. A time reaching
$G$ is marked globally. An operand--time count reaching $d$
adds a private mark at that operand, unless the time is already
or simultaneously marked globally. Whenever an operand reaches
$R$ private marks, cap its list there and declare it inactive
for this tolerance. It retains its marks. Global marks are
always available for all operands.

A batch trial uses the current global and private marks, with
a fixed time limit given by the conditional algorithm. Verify
the permutation, group membership and exact order within
each requested group in linear time. On failure sort the whole
batch by comparisons and distribute this order to its groups.
All pairs supplied for updates come from
failed trials, are disjoint matches within the batch, and
are unmarked on all four operands for the family receiving
the update. No match contains an inactive operand for that
family. All updates are performed at the end of the batch.

Under these rules the total count per time is at most $2G$,
since it stops increasing once marked globally, and the last
batch adds at most $G$. Similarly the count per operand and
time is at most $2d$. Since the matches are disjoint across
all batches, Lemma~\ref{d:lem:dq-dispersion} bounds the total
number for this family by
\begin{equation}\label{d:eq:dq-trial-count}
                     O(Nw^2/Q).
\end{equation}
This bound applies to every partial run. Thus the number of
global marks is $O(Qw^2)$, and the total number of private
marks over all operands is $O(nw^2)$ by charging at most
four operands per supplied pair. The list bounds follow for
large $n$. The number of records in all batches having an
operand ever inactive for this family is $O(Nw^2/R)$.

Keep the global and operand--time counters and mark flags
throughout the application, in direct-addressed arrays
initialized just once in $O(nL+n)=O(N)$ time. Each supplied pair
changes at most five counters. Queue threshold crossings during
these updates and install global marks first. Only the lists of marks actually
installed and their restrictions need be reconstructed for a
new batch, in $n^{1+o(1)}$ time by the mark counts. If many
private marks are due simultaneously on a capped operand,
install them in fixed order only until it reaches its cap.

For clarity the conditional procedure must be run as a bounded
trial even on inputs violating its promises. Guard array
indices and undefined operations and use fresh scratch space
with lazy initialization and bounded addresses. A timeout,
malformed operation, or incorrect permutation or order counts
as failure. The conditional time bound can use the same fixed
constant for all batches. Thus a failure implies insufficiency
of some family, without any need to identify the error
set or the failing premise during the trial.
In a recovery use precisely the hierarchy fixed in the
preliminary phase of that trial. Its choices may be retained
in protected storage or reconstructed within the same budget.
No common choice of shifts or resolution across batches is
assumed in Lemma~\ref{d:lem:dq-dispersion}.

First check whether a failed batch has more than
$\eta_r m/2$ records with an inactive operand for some
$r$. If it does, keep the exact recovery order and make no
updates. The sum of the nominal sizes of all such batches is
at most
\[
              O\left(\sum_r\frac{Nw^2}
                       {\eta_r\sqrt{Q_r}}\right).
\]
Their comparison costs are $O(N)$ since
$w^3/(\eta_r\sqrt{Q_r})\le 2Q_r^{-1/4}$.

For all other failures, consider the families in nondecreasing
order of $Q_r$. For each, ignoring records containing inactive
operands, construct a maximal disjoint matching of pairs whose
first separating ordinary time is unmarked by both endpoints.
Stop at the first family for which there are more than
$\eta_r m/4$ matches and supply these pairs to that
family alone. There is such a family. Otherwise for each
family the ignored records together with the endpoints of
its matching witness sufficiency, by maximality.

We describe the matching implementation to ensure the count of
global marks does not enter its cost. The sorted records and
adjacent common lengths give the compressed tree of the batch
in $O(m)$ work by a stack. In particular, to append one leaf
climb the previous rightmost path down to the common depth,
splitting an edge there if necessary, and add the leaf as the
last child. Each completed node is left at most once. At each
vertex keep a concatenable list of the unmatched active records
in its subtree. Process vertices in postorder. A globally
marked split, including the terminal one, needs only list
concatenations. At every other split time $t$, maintain a
stack of nonempty child lists. To obtain the next unmarked
record of a child, pop its marked prefix onto a temporary list,
then expose the first remaining record if any. If two distinct
children have such a record, match and remove one from each
and continue. Drop exhausted children. Stop when at most one
child can still contribute an unmarked record. Restore all
temporary lists by concatenation. No two surviving records
of distinct children could have been matched at that vertex.
Removing more records above cannot create an unmatched pair,
so the final matching is maximal.

All tests of individual marks use direct addressing. Apart
from matched pairs and constant work per child, each record
examined and set aside pays for a distinct private mark on
one of its operands. There are at most $2R$ such marks per
record. The work through the family selected for updates is
therefore $O(m\sqrt{Q_r})$ for that batch, since there are
only constantly many families. By \eqref{d:eq:dq-trial-count}
the sum of nominal sizes charged to family $r$ is
$O(Nw^2/(Q_r\eta_r))$. The sum of all recovery work,
including comparison sorts, is
\[
 O\left(\sum_r \frac{Nw^2(w+\sqrt{Q_r})}
                         {Q_r\eta_r}\right)=O(N).
\]
Indeed $w^2(w+\sqrt{Q_r})/(Q_r\eta_r)$ is at most
$2Q_r^{-3/4}+2Q_r^{-1/4}/w$. All trial costs and
overheads also sum to $O(N)$, as required.
\end{proof}

\paragraph{Parameters and rectangular panels.}
For tolerances $\varepsilon_r=p^{-A_r}$ with $p\ge w$ and
$p=n^{o(1)}$, one can take $Q_r$ the next power of two
above $p^{4A_r+12}$. This gives lengths at most
$p^{4A_r+16}$. The same argument permits different rates
$p$ for different families. To use the theorem on rectangular
panels take $f\ge 2Q_*$ with $f=n^{o(1)}$, split both sides
into $f$ parts of nearly equal size, and use their products.
The nominal size is the product of the two side sizes,
including any invalid records. All bounds hold for large
$n$. Length parameters of later families may be chosen after
fixing the lengths of earlier ones. A conditional algorithm on
a panel must use bounds uniform for panel sizes $n^{1-o(1)}$.
In particular it must account for all dense tables depending
on its supplied lists within its stated time bound.

\subsection{Restricting the levels to a rectangular panel}
\label{d:sec:dq-panel-levels}

\begin{lemma}\label{d:lem:dq-panel-levels}
In the setting of \eqref{d:eq:dq-cover-gap}, let a panel have
$s$ operands on each side. Given the classified sorted array
$D$ of all within-side differences, one can retain $O(s)$
of the shared ordinary levels for this panel in $O(s^2+n)$
time. These levels retain every first split of valid records
in this panel and a covering level for every positive panel
gap. Common lengths and conversions of levels in either
direction take constant time. In particular the original
shifted digits can be used unchanged.
\end{lemma}

\begin{proof}
Form the subsequence $D'$ of the occurrences of differences
whose two operands belong to the same side of this panel.
The positions in $D$ are available from a shared inverse
table prepared once in $O(N)$ time. Radix sort these
$2s^2$ occurrences by position in $D$.
For every positive adjacent gap in $D'$ take the covering
index of \eqref{d:eq:dq-cover-gap}, the smallest marker index
on the corresponding interval in $D$. The set of such
indices contains the covering index of every positive
distance between two members of $D'$, since the range
minimum is attained on some adjacent interval of $D'$.
Every positive gap between panel sums is such a distance.

There are $O(s)$ different indices obtained. For each take
one associated adjacent gap of $D'$. Within either parity
of the indices, the positive gaps in successive order
decrease by factors at least $2^{28w}$, by
\eqref{d:eq:dq-cover-gap} and the separation of scales.
Thus their subset sums are all distinct. For $u$ such gaps
of one parity each subset sum is an integral linear form
on $2s$ operands of coefficient $\ell_1$ norm at most $4u$.
Counting signs and weak compositions gives
\[
                 2^u\le 2^{2s}\binom{2s+4u}{2s}.
\]
The standard binomial upper bound implies $u=O(s)$.

For each retained index $h$, include the preceding two
indices when present. For a positive gap covered by $h$
the first split occurs in this set of at most three indices
by Lemma~\ref{d:lem:dq-intrinsic}. Indeed distinct valid
records at the covered positive distance already disagree
at $h$, and at all $t\le h-3$ their gap is at most
$2^{-108w}T_t$. Equal values separate only at the terminal
index split, also retained. Every other step is unary on
the restriction. Thus existing classes, including those
at omitted depths, remain classes at the corresponding
retained depths. In particular a class of the whole product
restricted to this panel is still a single class, except
when empty. The retained scales are still separated.

Store both the increasing map from local to original indices
and, for each original depth, the number of retained ordinary
indices at or before that depth. They take $O(n)$ work.
Apply the latter to a shared common length to get the
restricted common length, taking care of the terminal
depth separately. Use the original indices for private-list
counters, including those for failed panel trials, and
restrict the supplied marks to the retained indices for the
conditional algorithm. All first split times correspond
to their original indices. Any additional intrinsic or
auxiliary code using the preceding steps may now use only
retained steps, with the same projected coordinates at each
such step. The local identity, covering and separation
hypotheses still hold. If no ordinary index is retained the
panel order follows from the terminal keys alone.
\end{proof}

\subsection{What remains after the rectangular panels}
\label{d:sec:dq-panel-merge}

\begin{lemma}\label{d:lem:dq-panel-merge}
Fix one global hierarchy with the common lengths and ordered
child keys of Proposition~\ref{d:prop:dq-interface}. Given the
$f^2$ panels above sorted in the same indexed order, even if their
internal hierarchies differed, in $O(N)$ work one can
partition the valid product into an ordered sequence of
singletons and disjoint full prefix classes of size at most
$f^2 k$, for any integer $k\ge f^2+w$ with $k=n^{o(1)}$.
Each class comes with its records and depth.
\end{lemma}
\begin{proof}
Take every $k$th valid record in each nonempty panel, numbering
from one. Sort these at most $N/k$ pivots by comparisons. Merge
each panel with the pivot list by comparisons, costing altogether
$O(N+f^2 N/k)=O(N)$. This identifies both adjacent pivots of
each nonpivot whenever present. Each gap of the global pivots
has fewer than $k$ records from any panel. If there are no
pivots, take the root class.

Otherwise each nonpivot $z$ attains its maximum common length
$h$ with any pivot at one of its two neighbors by convexity.
Use its first pivot-free class, at depth $h+1$. These classes
are disjoint and lie in single gaps. Within a gap, the common
length with the left neighbor is nonincreasing in order, and
that with the right neighbor nondecreasing. Assign to the side
with greater length, breaking ties to the left, using an
existing neighbor at either extreme. Left choices precede
right choices. Order the left choices by decreasing $h$ and
the right choices by increasing $h$, breaking remaining ties
by the ordered key of the child at $h+1$ relative to the
corresponding pivot. Records in one pivot-free class make
identical choices, and distinct classes have distinct resulting
keys. Thus a bounded number of radix sorts suffice.
\end{proof}

\subsection{Balanced batches of whole small classes}
\label{d:sec:dq-whole-batches}

\begin{lemma}\label{d:lem:dq-whole-batches}
For $Q_*$ and $g$ bounded by fixed polynomials in $w$, a
partition of any subset of the grid into groups of sizes at
most $g$ can be scheduled into $\operatorname{poly}(w)$
batches of whole groups satisfying the size and incidence
conditions of Theorem~\ref{d:thm:dq-trials}. This takes
deterministic $O(N)$ time. The nominal sizes can be taken
equal to the actual sizes.
\end{lemma}
\begin{proof}
Reserve $B$ batches where $B$ is a power of
$h=2^{\lfloor(\log_2 w)/2\rfloor}$ with
\[
                 8gQ_*+4Q_*^2<B\le h(8gQ_*+4Q_*^2).
\]
For an operand, forbid a batch as soon as its occupancy on
that operand reaches $n/(2Q_*)$. Globally forbid a batch at
total occupancy $N/(2Q_*^2)$. There are at most $2Q_*$
forbidden batches per operand and $2Q_*^2$ globally. A new
group of size $u\le g$ touches at most $2u$ operands, so
there is always a batch avoiding all these prohibitions.
One group can increase any occupancy by at most $g$.
Both size conditions therefore hold for large $n$.

To find an available batch in $O(u)$ work use the complete
$h$-ary tree on batches, of constant height. For each
operand and the global restriction, store at every internal
node the counts of forbidden leaves below each child as one
packed vector. Give each field enough bits for the sum of
all $2u+1$ vectors, even with repeated operands. Thus
$O(\log w)$ bits per field suffice, and the vector fits
in $o(w)$ bits. All tables and counter arrays are initialized
in $n\operatorname{poly}(w)$ time.

Start at the root, where the summed count is less than the
number of leaves. At a visited node add its $2u+1$ vectors
by ordinary word addition, with no carry between fields.
Descend to a child minimizing its summed count. Its count
remains below its number of leaves by averaging. The
minimum field index is a table operation on $o(w)$ bits,
with table cost $2^{o(w)}$. The final leaf has count zero.
After assignment update the occupancy counters. Each new
prohibition needs only one upward path of updates on the
corresponding tree. Thus the total work over all groups
is $O(N)$.
\end{proof}

\section{Deterministic sampling on all scalar classes}
\label{d:sec:dq-anchors}

The sample in Lemma~\ref{r:lem:tries-pilot} supplied estimates of
counts along a path. Here later searches may select whole classes
after inspecting earlier counts. The useful replacement controls a
sum of errors over disjoint classes, with a separately chosen
selector in each class. This permits charges to maximal failing
classes even when their depths differ.

Write $N=n^2$, $w=\lceil\log_2(2n)\rceil$, and
$\rho=2^{-\lceil w^{0.03}\rceil}$. Use the true order of
$s(i,j)=X_i+Y_j$ with fixed index ties. The construction of this
section requires no access to the sorted order of all $N$ records,
nor to the order of all within-list differences.

\paragraph{Hypotheses.}
Let $V$ be a set of valid records missing $E\le n^{2-\delta}$
records for a fixed $\delta>0$. On $V$ let $P_0,\ldots,P_L$ be
nested convex classes, with $P_0$ constant and $L=n^{O(1)}$.
Write $P_t(z)$ also for the class of $z$ in $V$. Suppose there
are positive real scales $T_t$ such that every nonroot class
at $t$ has true diameter at most $2^{-70w}T_t$ and members
of distinct classes at $t$ have absolute distance greater
than $2^{-92w}T_t$. These constants allow the scalar conditions
of Lemma~\ref{d:lem:dq-intrinsic}. Numerical values of the scales
and class labels are not needed when constructing the sample.

Suppose that for each required fixed positive integer $A$ we
can obtain a private list of at most $q(A)=\rho^{-O_A(1)}$
levels per operand. A record marks all levels on either of
its operands. For some $E_A\subseteq V$, $|E_A|\le N\rho^A$,
any two records of $V\setminus E_A$ first differing at $t$
have at least one record marking $t$. We do not need to know
$E_A$. Only two values of $A$ will be used.

We allow fixed additional selectors $\mathcal H$ consisting of
the full grid and sets of rows or sets of columns, interpreted
as subsets of the grid. Every operand is in at most
$\rho^{-O(1)}$ of its corresponding sets. Store the selectors
by incidence lists with polynomial-size integer identifiers.
For $H\in\mathcal H$, write $m_H(C)=|C\cap H|$ and
$c_H(C)=|C\cap H\cap S|$, where $S$ will be the sample.
These counts exclude the invalid records.

\begin{lemma}[Discrepancy on scalar classes]\label{d:lem:dq-anchor}
For any fixed $D>0$ one can choose the two list parameters and
construct in $O(N)$ time, given the lists, a sample $S$ of size
$\rho N+O(n2^{\lceil w^{0.035}\rceil})$. For any collection
$\mathcal C$ of disjoint classes, at possibly different depths,
and arbitrary $H_C\in\mathcal H$, one has
\begin{equation}\label{d:eq:dq-front}
 \sum_{C\in\mathcal C}|c_{H_C}(C)-\rho m_{H_C}(C)|
 \ \le\
     \sqrt{|\mathcal C|\,N\,2^{w^{0.036}}}+N\rho^D .
\end{equation}
For fixed lists and selectors the same sample works simultaneously
for all hierarchies and valid sets satisfying these hypotheses.
The stated size is before deleting invalid records. If the
algorithm keeps only $S\cap V$, the counts in \eqref{d:eq:dq-front}
are unchanged and
\[
             |S\cap V|=\rho N+O(n2^{\lceil w^{.035}\rceil}+E)
                       =(1+o(1))\rho N .
\]
This last estimate follows from balanced colors alone, even if
the supplied lists are insufficient.
\end{lemma}

We give three ingredients before proving the lemma.

\subsection{A signing procedure for one operand block}
\label{d:sec:dq-signs}
Take a set $B$ of $m$ indices of one input list denoted by $X$.
Let $\mathcal A$ be subsets of $B$, counted with multiplicity and
including $B$ itself, with each index in at most $r=n^{O(1)}$ sets.
Use incidence lists omitting empty sets. For
a nonempty $A\in\mathcal A$ form the $|A|^2$ ordered occurrences
of $X_i-X_p$, $i,p\in A$, sorted with arbitrary fixed index ties.
On these positions take the binary dyadic tree after padding
the array on the right to a power of two. For a signing
$\epsilon_i\in\{-1,1\}$ set
\[
 \Psi_X(A)=\sum_{J}
       \left(\sum_{(i,p)\in J}\epsilon_i\epsilon_p\right)^2,
 \qquad R_X(A)=\sqrt{\Psi_X(A)} ,
\]
where $J$ ranges over all tree nodes. Ignore padded positions
and take both quantities to be zero for empty sets.

\begin{lemma}\label{d:lem:dq-signs}
One can assign the signs with the two sign classes differing
in size by at most one, in $O(m^2r\operatorname{poly}(w))$
time, so that
\begin{equation}\label{d:eq:dq-signs}
                   \sum_{A\in\mathcal A} R_X(A)
                       = O(mr\sqrt w).
\end{equation}
For any disjoint real intervals $I_j$, the signed mass of the
occurrences in each interval satisfies
\begin{equation}\label{d:eq:dq-signs-variation}
 \sum_j\left(\sum_{\substack{i,p\in A\\X_i-X_p\in I_j}}
                         \epsilon_i\epsilon_p\right)^2
                    \le O(w)\Psi_X(A).
\end{equation}
\end{lemma}
\begin{proof}
Pair the indices arbitrarily, with one leftover if $m$ is odd.
Use opposite signs in each pair, taking an independent fair sign
$\xi_h$ for its first member and for each leftover. These draws
are only a device for the construction. Every dyadic test mass
is then
\[
       Z_J=d_J+\sum_{h<k}a_{J,hk}\xi_h\xi_k .
\]
The constant part comes from occurrences whose two endpoints
have the same variable. There are at most $2|A|$ such
occurrences in the whole array. Each unordered pair of distinct
variables occurs at most eight times. Orthogonality yields
$\mathbf E Z_J^2=d_J^2+\sum_{h<k}a_{J,hk}^2$. Summing first
over nodes at one fixed depth costs $O(|A|^2)$ and hence
$\mathbf E\Psi_X(A)=O(w|A|^2)$.

Minimize by conditional expectation the sum of
$\Psi_X(A)/2^{\lceil\log_2|A|\rceil}$ over nonempty $A$.
Its initial expectation is $O(wmr)$, so the resulting signs
have $\sum_A\Psi_X(A)/|A|=O(wmr)$ over nonempty sets.
Cauchy--Schwarz and $\sum_A|A|\le mr$ prove
\eqref{d:eq:dq-signs}. Each denominator can be cleared by the
same power of two. All integers used have $O(w)$ bits.

For the implementation, at each test keep the current constant
coefficient $d$ and the current linear coefficients $b_h$ in
its remaining variables. The remaining quadratic coefficients
are the fixed $a_{hk}$ for unassigned indices, written
symmetrically. On assigning $\xi_h=\sigma$ the change in the
conditional expected square for this test is precisely
\[
                   2\sigma\left(d b_h+\sum_{k\ne h}b_k a_{hk}\right)
\]
with the sum over other unassigned indices. This follows by
replacing $d$ by $d+\sigma b_h$, $b_k$ by $b_k+\sigma a_{hk}$,
and removing the terms involving $h$. For each test store one
linear slot per endpoint of its nonzero quadratic terms, shared
among terms at the same variable. Link each term to both slots
and each variable to its incident tests. Retain the slots when
neighbors are assigned. To choose a sign scan its slots and
incident edges, skipping assigned neighbors, then scan again to
update. Each edge is scanned at most twice per endpoint. Before
combining coefficients there are $O(w\sum_A |A|^2)$ occurrences
over all tests, since each difference lies on one tree path.
Sorting and building the coefficient lists takes
$O(\operatorname{poly}(w)\sum_A |A|^2)$ work, at most the claimed
bound. Finally every real interval cuts out an interval of
positions, decomposable into $O(w)$ dyadic nodes. The decompositions
of disjoint intervals use distinct nodes, so Cauchy--Schwarz proves
\eqref{d:eq:dq-signs-variation}.
\end{proof}

\subsection{Transferring signed masses at a fixed depth}
\label{d:sec:dq-kernel}
For any fixed row set $A$ and column set $B$ from the respective
signing procedures, give $(i,j)\in A\times B$ mass
$\epsilon_i\epsilon'_j$, zero elsewhere. Let $Z(I)$ denote its
total over records whose sums lie in a real interval $I$,
including invalid records for now. For $u>0$ take the partition
$\mathcal I_u$ of the real line into half-open intervals of width
$u$ with uniformly random common translate modulo $u$. Then
\begin{equation}\label{d:eq:dq-triangle}
 \mathbf E\sum_{I\in\mathcal I_u}Z(I)^2
                    \le O(w)R_X(A) R_Y(B).
\end{equation}
Indeed two reals of distance $g$ are in a common interval with
probability $(1-g/u)_+$. For the records $(i,j),(p,q)$ this
distance is also the distance of $X_i-X_p$ from $Y_q-Y_j$.
Expand the expected squares and apply the common translate
instead to both arrays of differences. The answer is exactly
\[
 \mathbf E\sum_{I\in\mathcal I_u}
    \left(\sum_{\substack{i,p\in A\\X_i-X_p\in I}}\epsilon_i\epsilon_p\right)
    \left(\sum_{\substack{q,j\in B\\Y_q-Y_j\in I}}\epsilon'_q\epsilon'_j\right).
\]
Apply Cauchy--Schwarz and \eqref{d:eq:dq-signs-variation}. No
operation on a random translate is needed by the algorithm.

For each depth $t\ge1$ use widths
$u_h=2^{-70w-h}T_t$, $0\le h\le24w$. Choose one common
translate uniformly modulo $u_0$, making all the partitions
nested. Extend each valid class $C$ to the union $I(C)$ of all
finest intervals meeting its closed span. These extensions are
disjoint, cover exactly the required valid records in each class,
and have width at most $3u_0$. Each extension decomposes into
$O(w)$ cells from the nested partitions, by taking whole
coarsest cells and decomposing at most two partial end cells
dyadically. Use the whole line for the root.
Thus at any fixed $t$,
\begin{equation}\label{d:eq:dq-fixed}
               \sum_{C\text{ at }t}
                    |\mathbf E Z(I(C))|^2
                     \le O(w^3)R_X(A)R_Y(B).
\end{equation}
Use Jensen's inequality, then Cauchy--Schwarz on each decomposition,
then sum \eqref{d:eq:dq-triangle} over the $O(w)$ widths.
For the root use the full dyadic node in each array of
differences, whose signed mass is the square of the sum of the
corresponding operand signs. All extensions at any given depth
can use the same translates for all signings.

\subsection{One sample, many restricted tests}
\label{d:sec:dq-masks}
Choose fixed integers $A_0>D+10$ and $A_1$ large enough that
$q(A_0)\rho^{A_1}\le\rho^{D+10}$. Denote the corresponding
exception sets by $E_0,E_1$ and lengths by $q_0,q_1$. Here these
symbols denote only the local private-list parameters.
Combine the two families by taking unions of marks. On the time
axis $1,\ldots,L$ use the binary dyadic intervals after padding
on the right to a power of two. Retain intervals $I=(a,b]$ with
$b\le L$. For each let $M_I$ be the indicator that at least one
of a record's two operands marks at least one time in $I$. This
is the indicator of a union of rows and columns, indexed by
$A_I$ and $B_I$ respectively.
Build only the lists reached by tracing each marked time to
the root of the dyadic tree, deduplicating operand incidences.
Thus each operand enters $O((q_0+q_1)w)$ lists even for
$L>N$. Unreached masks vanish. For $L=0$ use no masks.

Prepare the signing families as follows. Include the full operand
set, the sets $A_I$ on the row side and $B_I$ on the column side,
and their intersections with every extra selector on that side.
Include also the selectors themselves. Ignore empty sets, retaining
multiplicities of identifiers for nonempty sets. The incidence
bound on either side is $r=\rho^{-O(1)}$. One can form the
incidence lists in $n\rho^{-O(1)}$ time by traversing the two
incidence lists of each operand and their Cartesian product, and
sorting the resulting identifiers. On restricting to an operand
block use just its members to build the restricted families, still
with incidence at most $r$.

Let $b_*=2^{\lceil w^{0.035}\rceil}$ and $p_*=1/\rho$. On each side
partition the operands into $b_*$ initial blocks of as nearly equal
size as possible. Recursively split each block into two nearly
equal parts by Lemma~\ref{d:lem:dq-signs}, using the restricted
families above. Use exactly $\log_2 p_*$ generations of splits.
The resulting color is the binary string of sides chosen, one
color from $p_*$ possibilities, with the same color names on
all blocks. Take $S$ to consist of all records with equal colors.
Each color occurs $n/p_*+O(b_*)$ times on each side, so the
sample size is $\rho N+O(nb_*)$. The sum of squared block
sizes through these splits is $O(N/b_*)$ by near-halving, hence
the construction cost is $O((N/b_*)r\operatorname{poly}(w))=o(N)$
before listing the sample. Grouping each side by color and
enumerating just the matching products costs $O(n+\rho N)$,
including validity checks when flags are supplied.

Let $D(z)=\mathbf1_S(z)-\rho$ for the moment, using the symbol
$D(z)$ only for this centered weight. Within one product of
initial blocks it is the sum over the internal color-tree nodes
$h$ of
\[
             \frac{2^{|h|}}{p_*}\,\epsilon_i^{h}{\epsilon'}_j^{h}.
\]
Here $h$ is the binary prefix at the node, the signs are those of
the split at that node and are set to zero outside the node.
This identity follows by telescoping the successive indicators
of equal prefixes weighted by $2^{|h|}/p_*$. It does not depend
on the actual sizes of the sign classes.

Consider the list of all tests
\[
 (I,t,C,H),\qquad I=(a,b],\quad t\in\{a,b\},\quad
             C\text{ a class at }t,\quad H\in\mathcal H .
\]
Use weight $D(z)M_I(z)\mathbf1_H(z)$ in the extension $I(C)$
of the preceding subsection. Also include the unmasked root
once per selector. We bound the squared Euclidean norm over this
list of the expected extended test sums. These tests are only
for the proof.

First use a single product signing on nodes of sizes $m_X,m_Y$.
Decompose $M_I$ by inclusion-exclusion into a row restriction,
a column restriction and a rectangular restriction. Intersect
each with $H$. Each nonempty rectangle is indexed by one
row set $A$ and one column set $B$ in the restricted families
above. With multiplicities of identifiers retained, a given
pair of identifiers occurs at most a constant number of times
before choosing $C$. For example the column restriction
intersected with a row selector uses that selector on the
row side and the interval identifier on the column side.
A row restriction intersected with a row selector uses their
joint identifier and the full column set. Thus the squared norm
is bounded by
\[
 O(w^3)\left(\sum_A R_X(A)\right)
        \left(\sum_B R_Y(B)\right)
             =O(w^4r^2m_Xm_Y),
\]
by \eqref{d:eq:dq-fixed} and \eqref{d:eq:dq-signs}. Summing the norms
by the triangle inequality over block pairs and color nodes, using
coefficients at most one and $m_X,m_Y\le 2n/b_*$, shows that the
squared norm for $D(z)$ is
\begin{equation}\label{d:eq:dq-alltests}
              O(w^4r^2 n^2 b_*^2p_*^2)
                         \le N\,2^{o(w^{0.036})}.
\end{equation}
The sum of absolute errors across the entire test list from
replacing these expected extended masses by the actual masses
on valid classes is at most $E\rho^{-O(1)}$. Indeed at each
endpoint depth an invalid record belongs to at most one extended
class, and can contribute only for its own marked dyadic intervals
and its own selectors. For the unmasked root use just its
selectors. This estimate uses $|D(z)|\le1$ directly.

\subsection{Composing the designated children}
\label{d:sec:dq-compose}
\begin{proof}[Proof of Lemma~\ref{d:lem:dq-anchor}]
We work entirely on $V$ in this argument. The following child
choices are for analysis. At a parent $A$ splitting at a single
time $t$, include the one child in case of a unary step. Let
\emph{unmarked} without qualification refer to both lists together.
Use the first applicable rule below to designate a child.
\begin{enumerate}
\item If a child of size greater than $|A|/2$ has an unmarked
member outside $E_1$, designate that child.
\item If a child has a member outside $E_0$ not marking $t$
in the first family, designate that child.
\item Otherwise designate a largest child, breaking ties arbitrarily.
\end{enumerate}
The second rule is unambiguous, by the first-family hypothesis.

Call a step of a record a departure if it is unmarked and its
own child was not designated. A departure into a child of size
at most half its parent can occur only on $E_0\cup E_1$.
Indeed under the first rule it must be on $E_1$, and in the
other cases it must be on $E_0$. There are at most $2w$ such
steps per path. A departure into a child $B$ of size greater
than half is possible only under the second rule, is on $E_1$,
and every member of $B\setminus E_0$ marks $t$ in the first
family.

Call a parent dense if at least one quarter of its members
lie in $E_0$. The union of the dense parents has size at most
$4|E_0|$, by taking maximal such classes. Remove from
$\mathcal C$ all targets contained in a dense parent,
paying at most $4|E_0|$ in \eqref{d:eq:dq-front}.
At all remaining ancestors, a departure into a child of size
greater than half forces more than one quarter of the parent's
size in first-family marks in that child. Along a fixed path,
group the parent sizes by powers of two. In one group the
largest parent contains all the others and has at most twice
their sizes. Summing the forced marks in this largest parent
bounds these departures by $O(q_0)$ in the group, since each
record has at most $2q_0$ first-family marks. There are
$O(w)$ groups. The number of departures at nondense parents
summed over records and times is consequently
\begin{equation}\label{d:eq:dq-depart}
        O\bigl(w(|E_0|+(1+q_0)|E_1|)\bigr).
\end{equation}

For each target at time $t$ decompose $(0,t]$ into $O(w)$
dyadic intervals and process them backwards. At $I=(a,b]$ let
$C$ be the current class at $b$ and $A$ its ancestor at $a$.
Let $f_I(A)$ be the descendant at $b$ obtained by following
the designated child at every step. The choices are made
at single times and then composed, so they agree across all
decompositions. Use the following identity up to an error:
\[
 \mathbf1_C=\mathbf1_C M_I+
  [C=f_I(A)]\bigl(\mathbf1_A-\mathbf1_A M_I\bigr)
     +e_{I,C}.
\]
Here $e_{I,C}$ is zero on all marked records. On the unmarked
records it has absolute value one precisely on $A\setminus C$
if $C=f_I(A)$, and on $C$ otherwise.
Continue with $A$ only when $C=f_I(A)$, stopping at the
unmasked root if reached.

Charge an occurrence of nonzero $e_{I,C}(x)$ to the first
departure of $x$ on $I$. Its parent contains the current
class $C$, either because the designated path leads to $C$
or because $x\in C$. It therefore contains the original target
and is nondense. For a fixed interval $I$ each class at $b$
can occur as current class at most once over all targets.
Indeed after $b$ its designated path could lead to only one
of the disjoint targets. Similarly each class at $a$ occurs
as a continuing ancestor at most once. Thus for fixed $I$ a
given record can be charged once in a current class containing
it and once for the designated descendant of its ancestor.
Every time is in $O(w)$ dyadic intervals. By
\eqref{d:eq:dq-depart}, all the error terms cost
$O(w^2(|E_0|+(1+q_0)|E_1|))$ in absolute mass.

Multiply these expansions by $D(z)\mathbf1_{H_C}(z)$,
using the original target's selector throughout each
expansion. Apart from the charged errors, the expansions
use $O(w|\mathcal C|)$ tests from \eqref{d:eq:dq-alltests},
each at most once, by the same uniqueness of the designated
path. Their total absolute mass is at most
\[
    \sqrt{O(w|\mathcal C|)\,N\,2^{o(w^{0.036})}}
                   + E\rho^{-O(1)}
\]
by Cauchy--Schwarz and the invalid-record estimate.
The choices of $A_0,A_1$ absorb all error terms in
$N\rho^D$, proving \eqref{d:eq:dq-front}.
\end{proof}

\paragraph{Other rates.}
The same proof works with any dyadic reciprocal rate
$p_*=n^{o(1)}$ satisfying $p_*\ge w$. Use list lengths and
selector incidences $p_*^{O(1)}$ and exception counts $Np_*^{-A}$
at the two required values of $A$. Take $b_*=p_*^F$ with
$F$ sufficiently large after the incidence exponent is fixed.
The bound becomes
$\sqrt{|\mathcal C|\,N\,p_*^{O(1)}}+Np_*^{-D}$, while the
running time remains $O(N)$.

In particular one may use $p_*=\rho^{-P}$ for any fixed positive
integer $P$ while keeping all list parameters $A_0,A_1$, the block
count $b_*$ and the incidence bound $r$ as in the main construction.
Then the centering in \eqref{d:eq:dq-front} is $\rho^P m_{H_C}(C)$,
and the right side is unchanged, including the term $N\rho^D$.
Indeed the dependence on $p_*$ in \eqref{d:eq:dq-alltests} is still
$2^{o(w^{0.036})}$ and the absolute errors used only the bound one
on each centered weight.

\paragraph{Rectangles, intersections and terminal classes.}
One may include selectors of the form $A_h\times B_h$ with
a common index $h$ if the incidence on each operand side has the
same allowed bound. Include the side sets with their identifiers
and their intersections with every corresponding mask on that
side in the signing families. In the expansion of a masked
rectangle the two restricted factors both carry identifier $h$,
and at least one carries the interval identifier. Thus each
pair of signing identifiers is still used only a constant number
of times before choosing a class, and all the bounds follow
unchanged after increasing fixed incidence exponents.
For a union of rows and columns apply the discrepancy estimate
separately to the two sides and their intersection, after choosing
one union per class. The factor three is absorbed by the slack
in both error terms.
For the product of two fixed block partitions all combinations
of block indices are possible if the number of blocks on each
side meets the incidence bound.

The conclusion on disjoint classes allows including classes
at an extra terminal index split. Their count error in absolute
value is at most one per class. For $u$ terminal singletons this
costs at most $u\le\sqrt{u N}$, absorbed in the existing square-root
term by its exponent slack. The same extension applies to any
fixed number of selectors per such class.

Fix the two side families before signing, including a full set
on each side. Their identifiers $u,v$ may be paired independently
after signing. Write $(u,I)$ for the intersection of side set $u$
with its side of mask $I$, and $(u,*)$ for the side set alone.
For the product with identifiers $u,v$ the three masked terms use
\[
 ((u,I),(v,*)),\qquad ((u,*),(v,I)),\qquad ((u,I),(v,I)).
\]
Each pair specifies $u,v,I$, leaving just two endpoint depths.
The unmasked root uses $((u,*),(v,*))$. No product list is built.
An invalid record has at most the product of the two incidence
bounds in selector choices, still $\rho^{-O(1)}$.

\paragraph{Scope of adaptive selection.}
Each class may choose a covered product after seeing the sample.
This does not extend to arbitrary new side sets. Take $X=Y=0$,
all records valid, one constant ordinary level and empty mark
lists. After coloring, let $H$ be the product of the two sets
of indices of one observed color. Both sides have size
$\rho n+O(b_*)=(1+o(1))\rho n$. Since $H\subseteq S$, the root
discrepancy is $(1-\rho)|H|=\Theta(N\rho^2)$, whereas
\eqref{d:eq:dq-front} for one class and $D=4$ gives
$n2^{w^{.036}/2}+N\rho^4=o(N\rho^2)$. Even one new rectangle
can thus violate the estimate.

In Section~\ref{d:sec:dq-incidence} the active rows and cutoffs
are fixed before each fresh signing. In
Section~\ref{d:sec:dq-fresh-preferences} the two marking tests
are fixed before training. Later additions to the query marks
can only remove unmarked departures for the fixed preferences.
No count estimate for the enlarged marks is needed.

\subsection{Choice of a single resolution}\label{d:sec:dq-padding}
Use the numerical inputs of Lemma~\ref{d:lem:dq-intrinsic},
including $L=O(n)$, the separated scales and the local displacement
bound. Assume access to validity flags. With the supplied lists
and the full grid as selector, construct the sample with fixed
$D>2$ in Lemma~\ref{d:lem:dq-anchor} before choosing the hierarchy.
The time bound uses only the bounds on list
length, independently of the sufficiency of the marks.
After fixing the hierarchy, apply \eqref{d:eq:dq-front} if the
lists are sufficient for that hierarchy. For new selectors whose side sets are not already covered,
repeat the signing with the updated families.
Sort $S$ (after deleting invalid records) by comparison
sorting in $O(\rho Nw)$ time. Write
\[
 H=2^{\lceil w^{.08}\rceil},\quad B=\lceil w^{.047}\rceil,
 \qquad \tau_z=\max\{t\le L:m_t(z)\ge H\}.
\]
Use zero when the set is empty.

\begin{lemma}\label{d:lem:dq-padding}
In deterministic $O(N)$ time one can choose a single $q$
and all the scalar shifts for Lemma~\ref{d:lem:dq-intrinsic}
such that, if the two supplied families are sufficient for
the resulting hierarchy, then all but $O(N/w^{.04})$ valid
records satisfy
\begin{equation}\label{d:eq:dq-padding}
       \log_2(m_t^+(z)/m_t(z))\le B
           \qquad (1\le t\le \tau_z).
\end{equation}
The construction always finishes within the bound and always
yields an admissible hierarchy, including on insufficient lists.
\end{lemma}
\begin{proof}
For an empty sample choose arbitrary allowed parameters. This
case cannot occur for large $n$ under the hypotheses. In the
following selection rule use unit weights. We give the
slightly more general weighted selection bound.

\paragraph{One weighted trial.}
Give anchors arbitrary nonnegative integer weights of $O(w)$
bits, and denote their sum by $W$. For any anchor $v$ put
\[
 M_v(r)=|\{u\in S:|s(u)-s(v)|\le r\}|.
\]
Write $c_t(v),c_t^+(v)$ for the intrinsic and padded counts
within $S$. We will explicitly flag anchors of total weight
$O(w^{-.04} W)$ so that every unflagged anchor satisfies
$c_t^+(v)/c_t(v)\le2^{\lfloor B/2\rfloor}$ at all times.

Write $b=\lfloor B/2\rfloor$. For every integer resolution
$78w\le q\le80w$ and shifts as in Lemma~\ref{d:lem:dq-shift},
\[
 M_v(2^{-91w}T_t)\le c_t(v)\le c_t^+(v)
                     \le M_v(2^{9-q}T_t).
\]
Indeed all padded members lie in a common parent, so the
unrounded phase displacement there is at most $13/Q$ modulo
one and \eqref{d:eq:dq-local} applies. Call $t$ dangerous at $v$
if the ratio of the rightmost count at $q=78w$ to the leftmost
count exceeds $2^b$. These distance bands are disjoint, so there
are at most $2w/b$ dangerous times at each anchor.

Put $e=6\lceil\log_2 w\rceil$. For candidate resolution $q$
charge $v$ if at some dangerous time $t$
\[
        M_v(2^{9-q}T_t)>2^b M_v(2^{-q-e}T_t).
\]
Summing the logarithms of these count ratios without the factor
$2^b$, over all $t$ and $q$, gives at most
$(e+10)\log_2 |S|$ at $v$. Each positive distance lies in
bands from just one level and at most $e+10$ consecutive
resolution translates. Charge the jumps of $\log_2 M_v$ with
these multiplicities. Select a resolution with least charged
weight and flag its charged anchors. Their weight is at most
$O((e+10)W/b)=O(w^{-.04}W)$.

For each $t$ independently, partition the possible fractional
parts of $Q\rho_t$ into $2^e$ equal closed cells, allowing
the common endpoints. Each anchor where $t$ is dangerous
forbids every cell permitting its shifted phase to come within
$2^{-e}$ bin units of a boundary. There are at most four such
cells per anchor. Select a cell of minimum forbidden weight and
flag its forbidding anchors. Use Lemma~\ref{d:lem:dq-shift}
inside that cell. The total additional flagged weight is
$O(2^{-e}wW/b)$. At dangerous levels of an unflagged anchor
the margin now implies
\[
                    M_v(2^{-q-e}T_t)\le c_t(v)
\]
since the circular displacement in bin units is at most
$2^{-e}/16+2^{q-290w}<2^{-e}$ and the true gap is in the
local range. The shift lemma applies since $e\le w$ for large
$n$. At other levels the definition of danger already gives
the desired count ratio.
This proves the one-trial guarantee.

All dangerous levels can be found in $|S|\poly(w)$ time.
For each anchor take the smallest radius containing $2^i$
anchors, for every $0\le i\le\lfloor\log_2 |S|\rfloor$.
The distances to the left and to the right give two sorted
arrays, counting the anchor itself once. Select any specified
rank in their union by binary searching the number of elements
taken from the first array and checking both neighboring
inequalities. Every dangerous band contains one such positive
radius, since the integer counts cross a power of two. Locate
its band by binary search in the separated scales. The required
counts at all candidate times and resolutions are obtained by
two binary searches in $S$. Powers of two in tests of real
quantities cost $O(w)$ doublings when needed. The histograms
for the forbidden cells take $O(L2^e+|S|\poly(w))$ work,
and the final shift choices take $O(nL)$. Thus one weighted
trial costs $O(N)$.

\paragraph{Transfer to valid records.}
Write $c(C)=|C\cap S|$. For every disjoint family
of at most $N/H$ classes, the sum of the absolute errors
$|c(C)-\rho |C||$ is $o(\rho N/w^A)$ for any fixed $A$,
by \eqref{d:eq:dq-front} with $D>2$. This applies to the
chosen hierarchy under the sufficiency promise.
Consider all classes $C$ of size at least $H$ violating
\eqref{d:eq:dq-padding}. If $c(C^+)\ge\rho|C^+|/2$, then
$c(C)\le |C|$ gives $c(C^+)>2^b c(C)$ for large $n$.
Thus every anchor in $C$ has been flagged. Keep maximal
such $C$, retaining just one copy in case of equality.
Their total size is at most the number of flagged anchors
divided by $\rho$, plus $o(N/w^A)$, by the disjoint-family
bound. For the other violations choose a child $U\subseteq C^+$
with
\[
 |U|-c(U)/\rho\ \ge\ |C^+|/50\ >\ 2^B |C|/50 .
\]
It exists since there are at most 25 children in the
neighborhood. Take the maximal classes of size at least
$H$ whose counts are below $0.99\rho$ times the size.
Their total size is $o(N/w^A)$. Every chosen $U$ is
contained in one of these classes, since
$|U|-c(U)/\rho\ge |U|/50$. If the parent of $U$ is
contained there, so is $C$. Otherwise $U$ itself is
such a maximal class at the first step where it occurs
as a distinct child. Charge the at most 25 neighboring
children $C$ to it at that step. Each costs at most
$50\,2^{-B}|U|$. This proves the lemma with one choice
of resolution. No union bound over the levels or trials
is used.
\end{proof}

\subsection{An aggregate cost shared by the whole class}
\label{d:sec:tries-padded}

We now return to the three-index argument of
Lemma~\ref{r:lem:tries-padded}. The new construction must give the
same interval cost to every member of a prototype class for a fixed
opposite index. We therefore retain a finer aggregate prefix
before taking the ordinary bin at the right endpoint. The
unconditioned triple distribution is again used only in the proof.

Write $m_t(z)=|P_t(z)|$ for the size of the valid class and
$m_t^+(z)$ for the number of valid records in its parent
with circular $\chi_t$-distance at most twelve from its child
bin. At depth zero use all valid records for both counts.
For a nonempty interval $I=(a,b]$ write
\[
 h_z(I)=\log_2\frac{m_a(z)}{m_b(z)},\qquad
 h_*^z(I)=\log_2\frac{m_a(z)}{m_b^+(z)} .
\]
Set all interval costs to zero on empty intervals. The
ordinary loss is additive. The padded loss is nonnegative
and superadditive, since $m_{t-1}\ge m_t^+\ge m_t$. In
particular it dominates the sum on any collection of disjoint
subintervals. All statements in this subsection apply also
with rows and columns interchanged. These costs are for
analysis only.

Take independent uniform $i,l,j$ in $[n]$, calling $(i,l)$
the prototype and $(i,j)$ the target. Use $U_t,V_t$ from
Lemma~\ref{d:lem:dq-intrinsic}, writing
$\chi_t(i,j)=\lfloor Q\{U_t(i)+V_t(j)\}\rfloor$. Put
\[
 W_t=\lfloor Q'\{U_t(i)+V_t(l)+V_t(j)+\theta_t\}\rfloor,
 \qquad Q'=2^{96w},\qquad Z_t=\lfloor W_tQ/Q'\rfloor .
\]
Choose auxiliary shifts $\theta_t$ so that every indicated
triple phase has distance greater than $2^{-106w}$ from
the nearest boundary of the $Q'$ bins. Choose the shifts separately by level. At each level
a uniform shift fails with probability $O(n^3 2^{-10w})<1$. The $Z_t$ are the ordinary $Q$-bin
numbers for the same phases. Write $\nu$ for the law of
$W=(W_1,\ldots,W_L)$ in the full experiment, including all
indices regardless of validity.

For a valid prototype, $P_b(i,l)$ and $j$ determine $W_{<b}$,
the ordered tuple through $b-1$. Indeed the displacement of
two such phases at $t<b$ is at most
\[
       17T_b/(16QT_t)+2^{-290w}<2^{-106w}
\]
by \eqref{d:eq:dq-local}. The same statement holds for
a valid target and fixed $l$. Conversely for fixed $l$,
two valid targets with different parents at $b$ yield
distinct $W_{<b}$. At their first disagreement $r<b$
the gap lies in $(2^{-91w}T_r,2^{-18w}T_r]$, by
Lemma~\ref{d:lem:dq-intrinsic}. Their phase displacement
therefore exceeds $2^{-95w}-2^{-290w}>1/Q'$, separating
$W_r$ even after adding the same auxiliary term.

For a realized triple use the adjacent-symbol sets, modulo $Q$,
\begin{align*}
 \Gamma_t^v&=\chi_t(i,l)+\lfloor Q\{V_t(j)+\theta_t\}\rfloor+\{0,1\},\\
 \Gamma_t^x&=\chi_t(i,j)+\lfloor Q\{V_t(l)+\theta_t\}\rfloor+\{0,1\}.
\end{align*}
Both contain $Z_t$ by the single carry in the sum of fractions.
Write $B_c(S)$ for the circular neighborhood of radius $c$
in the integer bins and use a singleton argument for one bin.
Define the following subsets of the space of sequences $W'$,
using $Z'_t=\lfloor W'_t Q/Q'\rfloor$.
\begin{align*}
 N_t&=\{W'_{<t}=W_{<t},\ Z'_t\in B_2(Z_t)\},\\
 M_t^v&=\{W'_{<t}=W_{<t},\ Z'_t\in B_3(\Gamma_t^v)\},\\
 M_t^x&=\{W'_{<t}=W_{<t},\ Z'_t\in B_2(\Gamma_t^x)\}.
\end{align*}
Use the whole space at zero. On $I=(a,b]$ with $a<b$ let
\[
        D^v(I)=\log_2\frac{\nu(N_a)}{\nu(M_b^v)},\qquad
        D^x(I)=\log_2\frac{\nu(N_a)}{\nu(M_b^x)}.
\]

Set both costs to zero on the empty interval.

\begin{lemma}\label{d:lem:tries-padded}
The costs $D^v,D^x$ are nonnegative and superadditive, each
with total at most $3w$. For a valid prototype class $A$ at
depth $r$ and a fixed $j$, the cost $D^v_{A,j}$ on all
subintervals of $(0,r]$ is common to that whole class.
For a valid target $z$ and a fixed $l$, the cost
$D^x_{z,l}((a,b])$ depends on $z$ only through $P_b(z)$.
When $(i,l)\in A$ and $z=(i,j)$ is valid,
\begin{equation}\label{d:eq:boot-transfer}
        D^v_{A,j}(I)\le D^x_{z,l}(I)
                         \qquad(I\subseteq(0,r]).
\end{equation}
\end{lemma}
\begin{proof}
The adjacent sets contain the same bin and are within
distance one of one another. Therefore
$N_t\subseteq M_t^x\subseteq M_t^v\subseteq N_{t-1}$.
Every set contains the original triple, of probability
at least $n^{-3}$. The bounds follow by telescoping.
For either valid view its class at $b$ and the opposite
index determine $W_{<b}$ and its own adjacent-symbol set
at $b$. Since $a<b$, this determines both the numerator
and the denominator.
\end{proof}

\begin{lemma}[Simultaneous bound on all intervals]
\label{d:lem:tries-kraft}
For any $B_0>0$, except on a fraction at most
$(3w+1)2^{1-B_0}$ of the triples, all valid targets
$z=(i,j)$ satisfy
\begin{equation}\label{d:eq:boot-padding}
                 h_*^z(I)\le D^v(I)+B_0
                      \qquad(I\subseteq(0,L]).
\end{equation}
The bound also holds among valid targets with fixed auxiliary
index $l$. For a valid prototype the right side can be
read using any prototype class at or beyond the right
endpoint of $I$.
\end{lemma}
\begin{proof}
Fix $l$ and draw a uniform target from $V$. Keep the
unconditioned law $\nu$ above. Put
\[
   K_t=\{W'_{<t}=W_{<t},\ Z'_t\in\Gamma_t^x\},\qquad
   k_t=-\log_2\nu(K_t).
\]
Here $K_0$ is the full space. These nested events depend
only on $P_t(z)$ and $l$ and satisfy $K_t\subseteq N_t$
and $0\le k_t\le3w$.

Given a violation at $(a,b]$, take $s=\lfloor k_a\rfloor$
and let $r$ be the first depth with $k_r\ge s$.
Then $r\le a$ and
\[
           \nu(K_r)<2\nu(K_a)\le2\nu(N_a).
\]
At fixed $s$ the first-crossing classes are disjoint.
Fix one such class $A$ at depth $r$ and condition the
target to lie in $A$. For a descendant target class $C$
at depth $b>r$, let $C^+$ be its padded class. It is
contained in $A$. Define
\[
 U_C=\{W'_{<b}=W_{<b},\ Z'_b\in B_4(\Gamma_b^x)\},\qquad
                         q_C=\nu(U_C)/\nu(K_r).
\]
This event is well defined from $C,l$ and is contained
in $K_r$ by equality of the preceding tuple. It contains
$M_b^v$ for every associated triple, even one with invalid
prototype. A violation ending here with this crossing gives
\[
    \frac{|C^+|}{|A|}\le \frac{m_b^+}{m_a}
       <2^{-B_0}\frac{\nu(M_b^v)}{\nu(N_a)}
       \le 2^{1-B_0} q_C .
\]
Process all classes satisfying this last strict bound
in increasing depth, ordering ties arbitrarily. On selecting
$C$, cover the targets in $C^+$ and skip every later class
contained therein, including later classes at the same depth.

The selected events $U_C$ are disjoint. Indeed suppose
two meet for classes $C,C'$ at depths $b\le b'$. Agreement
on the preceding high-precision tuple forces a common
parent at $b$. If $b=b'$, the radius-four neighborhoods
of the adjacent-symbol sets must meet. If $b<b'$ the
later tuple specifies $Z_b$ itself and this bin is in
the corresponding adjacent-symbol set. Either way the
two relevant target bins $\chi_b$ have circular distance
at most nine, since the index $l$ is fixed. The later
class would have been skipped as it lies in $C^+$.
Consequently the total conditional mass of violating
targets is at most $2^{1-B_0}\sum_C q_C\le2^{1-B_0}$.
Sum over first-crossing classes with their probabilities
and then over $0\le s\le3w$. This proves the bound.
\end{proof}

\section{Tools for accessing private lists}\label{d:sec:access}

The packed queries of Sections~\ref{r:sec:fresh-gather}
and~\ref{r:sec:packed-lcp} used random choices to limit collisions.
For the deterministic search, the relevant groups and their weights
can change between epochs. We first select a multiplier for the
given weighted groups, then explain how to gather the requested
fields and how to recover a missed answer.

\subsection{Deterministically choosing an additive fingerprint}
\label{d:sec:dq-multiplier}

Consider an explicit family of groups of integers in $[0,2^m)$,
where $m=O(w)$. The integers in any one group are distinct.
An integer $x$ in group $g$ has an integral nonnegative weight
$W_{g,x}$ of $O(w)$ bits. There are $s=n^{O(1)}$ entries across
all groups, with repetitions between groups allowed.
Fix integer widths $1\le b_g\le m$.
For $0\le\alpha<2^m$ put
\[
 H_g(x)=\operatorname{top}_{b_g}(\alpha x\bmod 2^m).
\]

\begin{lemma}[Choosing one multiplier]\label{d:lem:dq-multiplier}
A deterministic algorithm taking $O((s+1)w^3)$
time finds one odd $\alpha$ such that the total weight of entries
colliding with any other entry in their own group is at most
\[
 \sum_g 2^{1-b_g} (|g|-1)\sum_{x\in g} W_{g,x}.
\]
The same bound holds when marking every entry $x$ having
any other $y$ in its group with
$\operatorname{dist}_{2^m}(\alpha(x-y),0)<2^{m-b_g}$.
The algorithm can list the marked entries under either rule.
\end{lemma}

\begin{proof}
For a group of width $b$ set $R=2^{m-b}$. Majorize the
collision indicator at $x$ by the sum over other $y$ in the
group of
\[
   [\,\alpha(x-y)\bmod 2^m\in[-R,R)\bmod 2^m\,].
\]
Equality of the leading bits implies this event even with the
asymmetric interval convention. Use the sum of these indicators
weighted by $W_{g,x}$ as the objective.

Start with a uniform odd $m$-bit multiplier. Fix its remaining
bits from the least significant upwards. If the low $h$ bits are
fixed to $r$, write $v=\nu_2(x-y)$ and $e=\min(m,h+v)$.
Conditional on these bits the modular difference is uniform on
the coset $r(x-y)+2^e\mathbb Z$ modulo $2^m$. When $e\le m-b$
the conditional probability of the displayed event is exactly
$2^{1-b}$. When $e>m-b$, the probability is $2^{e-m}$ if
\[
          r(x-y)\bmod 2^e \in [-R,R)\bmod 2^e
\]
and zero otherwise. In fact $2R\le 2^e$, so there is at most
one admissible residue in the original coset.
Initially $h=1$ and $r=1$. For $v=m-b$ the latter case gives
probability $2^{1-b}$, and for $v>m-b$ the probability is zero.
Thus the initial expectation is at most the stated bound.

Compute the conditional expectation for either setting of each
next bit without enumerating pairs. For every $v=0,\ldots,m-1$
group the entries by the original group and their $v$ low bits.
Split each such group according to bit $v$, numbered from zero.
Ordered pairs between opposite sides are precisely those of
valuation $v$. For $e\le m-b$ use the count on the opposite
side. Otherwise sort the two sides by $u_x=rx\bmod 2^e$.
For each $x$ count opposite-side residues in the circular
interval $(u_x-R,u_x+R]$ by binary searches, including
multiplicities. An interval of length $2^e$ contains the
whole opposite side. Weight this count by $W_{g,x}$ and the
corresponding probability. All arithmetic is exact on
$O(w)$-bit integers after multiplying expectations by $2^m$.
Sorting and searching use $O((s+1)w^3)$ time over all valuations
and bits, with one-word or constant-word group identifiers.
Choosing the bit with smaller conditional expectation never
increases the objective. At completion the initial expectation
gives the claimed bound. A final sort by group and modular product followed by
a test of distinct cyclic neighbors lists the marked entries.
A singleton group marks nothing. Test equality of the leading
fields for the first rule and the strict circular distance for
the second. The asymmetric interval was only a majorant.
\end{proof}

In the application to wide fingerprints a time and name pair
is written $x=P+2^q t$, with $0\le P<2^q$ and $m$ large
enough to contain the pair and the largest requested width.
Multiplication by the common $\alpha$ then uses coefficients
$\alpha$ for the name and $2^q\alpha\bmod 2^m$ for the time,
with zero shift. Alternatively, a separate application with
$m=q$ works for fingerprints of the name alone. No assumption
about the distribution of queried records is required.

\subsection{Predecessors in a polynomial-size local menu}
\label{d:sec:dq-menu}

\begin{lemma}\label{d:lem:dq-menu}
For a static menu of $w^{O(1)}$ distinct integers of $O(w)$ bits
there is a deterministic constant-time predecessor structure
with $\operatorname{poly}(w)$ preparation per menu and shared
tables of construction time $2^{w/8+o(w)}$.
\end{lemma}

\begin{proof}
Use a balanced tree of degree at most
$f=\lceil w^{1/8}\rceil$ and constant height, using consecutive
groups of up to $f$ children at each level, with the last
group possibly short. At a node let $y_1<\cdots<y_b$ be the
child minima. Collect the most significant differing bit of
every adjacent pair, obtaining at most $f-1$ bit positions in
a set $D$. The most significant differing bit of any two
minima belongs to $D$, by taking the adjacent pair at the
boundary between their two sides in the common prefix.
Write $\pi(x)$ for the bits of $x$ in these positions, in their
original order. The $\pi(y_i)$ are distinct and increasing.

The predecessor and successor of $\pi(x)$, including an equal
entry, contain the projection of some $y$ having a longest
true common prefix with $x$ among all the minima. Indeed, if
this true prefix has length $u$, projections agreeing with
$x$ on the tested positions among the first $u$ bits form a
nonempty consecutive block adjoining or containing $\pi(x)$.
Every minimum in the block has that whole true prefix, since
the first difference between two minima is always a tested
bit. Thus it suffices to read the two original neighbors and
choose a longest true common prefix. If the entire integer
agrees we have found the answer. Otherwise all minima with
that prefix have, at position $u+1$, the bit opposite to
$x$. The block precedes $x$ when this bit of $x$ is one and
follows it otherwise. Its endpoints can be found in the
projected list by comparing just the tested bits of the common
prefix. This determines the true predecessor among the child
minima and hence the next child.

The positions in $D$ use $O(f\log w)$ bits and all projected
minima use $O(f^2)$ bits. These are $o(w)$, so searches on
the projections, including finding the block endpoints, are
table operations with $2^{o(w)}$ construction time. Extract
the query bits with a table on the positions and one chunk
of at most $w/8$ bits of $x$ at a time, combining partial answers
by bitwise OR. A constant number of chunks also suffices to find
the most significant differing bit of any two full integers.
Simulating the table operations directly gives the stated
shared construction bound. The tree itself takes polynomial
time in $w$ per menu.
\end{proof}

\subsection{Private scalar gathering in adaptive epochs}
\label{d:sec:dq-epoch-gather}

Use $N=n^2$, $w=\lceil\log_2(2n)\rceil$ and the shared
sparse coordinates of Lemma~\ref{d:lem:dq-sparse-levels}.
The intrinsic hierarchy remains fixed throughout. Write
$\operatorname{top}_b$ for the leading $b$ bits of an
$m$-bit residue, including leading zeros.

\begin{lemma}[Private gathering with a new code per epoch]
\label{d:lem:dq-epoch-gather}
After the $O(N)$ shared preprocessing in
Lemma~\ref{d:lem:dq-static-panel}, consider a fresh epoch with
the two-symbol codes $R_t$ of Lemma~\ref{d:lem:dq-static}
built using the block construction of
Lemma~\ref{d:lem:dq-static-panel},
an arbitrary common multiplier $\alpha$ modulo $2^m$ with
$m=O(w)$, and $n$ private menus $L_i$ on the row side.
Each menu has length at most $w^a$ for a fixed $a$ and
specifies numerical levels. Also allow the root of name zero
and the terminal level of name $(i-1)n+j-1$. The codes, multiplier
and menus may all change between epochs.

For any fixed $D>0$, a batch of $M=O(N)$ queries can be
answered exactly in deterministic time
\[
                           O(M+N/w^D).
\]
Each query gives $(i,j)$ and up to $k$ packed positions $e$
in $L_i$. The replies in the same packed order are
\[
  \operatorname{top}_b\!\left(
       \alpha\big(R_{L_i[e]}(i,j)+A(i,e)\big)\bmod 2^m
                         \right),
\]
where $A(i,e)$ is any supplied $O(w)$-bit integer depending
on the row and its menu position. One may also return a
constant number of arbitrary $b$-bit fields of $(i,e)$,
such as time fingerprints. The bounds apply to
\[
  1\le b\le m,\qquad k(b+\log w)\log^2 w=O(w),
\]
in particular $k=O(w^{.00002})$ and $b=O(w^{.9999})$.
The same holds for column menus. Repetitions of positions
and pairs are unrestricted.

The code construction on $J$ targets for this epoch is
separate and costs $O(n^{1.7}+J\poly(w))$. Thus $w^{O(1)}$
adaptive batches, with fresh codes if desired, cost
$O(N)$ in all when the query total is $O(N)$ and the target
total times the required polynomial is $O(N)$. Choose $D$
after fixing the polynomial number of batches.
\end{lemma}

\begin{proof}
Specify row menus, moving all common phase shifts to the row
side modulo one. Use the blocks of
Lemma~\ref{d:lem:dq-static-panel}. Each dense level is a
singleton. Each sparse block has at most $2\lceil n^{.9}\rceil$
nonzero operand incidences, and there are at most $n^{.7}$
blocks in all. At every menu position $e$ in a sparse block
list as exceptions its row paired with all columns having a
nonzero incidence in that block. There are
$O(n^{1.9}w^a)$ listed pairs with repetitions. For every
other pair at this position, the unshifted column phases
of \emph{both} digits depend only on the block and column.
Indeed the intrinsic column term vanishes, and $H_1-H_{t+1}$
is constant throughout the block on that column by the
suffix recurrence. Dense singletons have the same
block-dependence trivially. Thus at most $n^{.7}$ distinct
column tables are needed. We can use a single endpoint
representative per block for these tables.

\paragraph{Local packing.}
Put $h=O(b+\log w)$, allowing a constant number of payloads
and identifiers of polynomial size in $w$. Pad queries to
$k$ lanes with a zero reply for a dummy position.
On $X=\poly(w)$ records of $h$ bits, sorting by fixed fields,
scanning sorted records for a preceding source, and other
fixed local conversions cost
\[
                     O\big((1+Xh/w)\log^2 w\big).
\]
Indeed take the largest power of two $\nu$ with
$\nu h\le\varepsilon w$ for a sufficiently small fixed
$\varepsilon$. Pack $\nu$ records per word, and use a bitonic
sorting network padded to a power of two. Each layer acts
within words or on aligned pairs of words and is tabulated
on at most $2\varepsilon w+O(\log w)$ bits, including local
control. A forward scan uses the preceding source value
as its incoming state. All tables cost $n^{O(\varepsilon)+o(1)}$
time by direct simulation. Splitting, tagging and packing
one query with its local identifiers is also a table
operation since $kh=o(w)$.

\paragraph{Grouping.}
Take $P$ a power of two between $w^{a+D+6}$ and
$2w^{a+D+6}$. Radix group the queries by pair, retaining
their original indices. For a pair of multiplicity greater
than $P$, use consecutive batches of $P$ queries, allowing
only the last batch of that pair to be short. In each
batch compute the exact replies directly for every menu
position once. Route these values to the queries by local
packed sorting by position, scanning and sorting back by
query and lane. Each batch costs
$O(P+(1+Pkh/w)\log^2 w)=O(P)$, giving linear time in the
multiplicity. Among the remaining queries answer the listed
exceptional pairs directly in $O(k)$ time per query by exact
digit evaluation. Their total cost, including identification
by a radix join, is
$O(M+n^{1.9}\poly(w))$ since the remaining multiplicities
are at most $P$.

For each block divide its menu occurrences $(i,e)$ into
groups of $P$, allowing only the last group of each block
to be short. Group the dummy occurrences by the same rule.
The number of groups is
\[
                   O(n^{.7}+n(w^a+1)/P).
\]
Each occurrence is assigned its group and its local number
in that group. At each group the row argument is specified
by its local number, and each of the two column phases
depends only on the group and column.

\paragraph{Exact carries.}
For a digit $l=1,2$ of modulus $Q_l$, scale the two phases
by $Q_l$ and write them as $X_l+x_l$ and $Y_l+y_l$, with
integral parts $X_l,Y_l$ and fractional parts $x_l,y_l$.
The digit is
\[
 X_l+Y_l+c_l-Q_l d_l,\qquad
 c_l=[x_l\ge 1-y_l],\qquad
 d_l=[X_l\ge Q_l-Y_l-c_l].
\]
These bits are determined by three comparisons per digit,
trying both possible values of $c_l$.
For each of the constantly many choices
$\omega=(c_1,d_1,c_2,d_2)$ form the owner residue
\[
  U_\omega=\alpha\Big(A(i,e)+
       \sum_{l=1}^2\theta_l(X_l+c_l-Q_l d_l)\Big)\bmod 2^m
\]
and form the opposite residue
$V=\alpha\sum_l\theta_lY_l\bmod 2^m$.
With $B=2^{m-b}$ one further comparison per choice,
\[
       [\, U_\omega\bmod B\ \ge B-(V\bmod B)\,],
\]
supplies the carry for the sum of the leading fields.
This covers $B=1$ too. The requested reply is this carry
plus $\operatorname{top}_b(U_\omega)$ and
$\operatorname{top}_b(V)$ modulo $2^b$ at the actual choice.

Every comparison is between an owner key and an opposite key.
For each comparison in each group radix sort all owner keys
with the $n$ opposite keys in $O(P+n)$ time, placing
opposite keys first on equality for the displayed weak
inequalities. Store at an owner its one-based rank within
the owners, and at an opposite key the number of owners
preceding it. The comparison is true precisely when the
rank exceeds the count. These fields take $O(\log w)$
bits each. Together with the leading fields and optional
payloads they fit the local record bound $h$. For root and terminal names include two additional
singleton blocks. The name is already a sum of two
integers, so only the last comparison is needed for the
product with its owner addition. The argument works also
for original panel indices, using the global side $n_0$
as radix in $(i-1)n_0+j-1$. This preparation takes
\[
  O\big((P+n)(n^{.7}+n(w^a+1)/P)\big)=O(N/w^D)
\]
time over the groups. It uses only word dyadics and
$O(w)$-bit integer operations.

\paragraph{Routing.}
Divide the columns into chunks of exactly $P$ except
possibly the last. Within a row and chunk each query has local column
and copy numbers at most $P$. Expand its packed lanes with
these two fields and the lane index. Sort by menu position
and split into one packed run per occurrence in the chunk.
Forward each run to the corresponding group and chunk with
its local occurrence number in place of the menu position,
inserting the owner fields. Use one full-word header per
run, with endpoints found by binary search on the local
array in $O(\log w)$ time. All transferred local identifiers
have $O(\log w)$ bits.

Each group and chunk receives at most $P^3 k$ records.
Generate one source per column in the chunk, supplying
the opposite fields prepared above. Sort by local column
with sources first, scan to supply their fields to all
requests, and reduce each record to its exact reply using
the comparison and carry rules. Tabulation handles these
reductions per packed word. Sort back by local occurrence
and send each run to its row and chunk. There sort by local
column, copy number and lane and return the packed replies
using the retained original query indices.

The total cost of headers, run endpoints and collection
overheads is
\[
 O\big(n(w^a+1)\lceil n/P\rceil\log^2 w\big)
                                               =O(N/w^D).
\]
Source generation and packed processing of the sources
fit the same bound as their preparation. All actual requests
together involve $O(Mk)$ local records, whose packed work
is $O(Mkh\log^2 w/w)=O(M)$. Radix grouping on full-word
indices takes $O(M+n)$ by a constant number of passes.
This proves the stated per-batch bound, including all
exceptional pairs and all changes of menus.
\end{proof}

\subsection{A sparse exact fallback against the anchor order}
\label{d:sec:dq-fallback}

The following observation reduces the accuracy required of
localization when its outputs can be certified. It uses a static
tree on the anchors and the private lists from
Section~\ref{d:sec:dq-anchors}. It does not need any regularity
condition on the anchor set beyond scalar validity.

\begin{lemma}[Sparse fallback]\label{d:lem:dq-fallback}
Let $S$ be an ordered set of valid anchors with
$|S|\operatorname{poly}(w)=O(N)$ for every fixed polynomial
needed below. Assume constant time longest common prefix tests
between valid records and anchors, the local ordered keys of
Lemma~\ref{d:lem:dq-intrinsic}, and the sparse name construction of
Lemma~\ref{d:lem:dq-static}. Suppose we have private operand lists
of length at most $q=n^{o(1)}$ marking the first split of each
pair of valid records at one member or the other outside a set
of at most $N/w^{10}$ records. Then an arbitrary online sequence
of $U$ distinct valid nonanchors can be placed in their exact
gaps in $S$ deterministically in
\[
                 O\left(N+U\log(2+wq)\right)
\]
total time, including preprocessing. In particular $U=O(N/\log w)$
is enough for a linear bound when $q$ is polynomial in $w$.
If $q\le 2^{O(w^{0.03})}$ then $U=O(N/w^{0.03})$ suffices.
\end{lemma}

\begin{proof}
Include a terminal split on index pairs at level $L+1$, adding
it to every private list. The root has level zero. The cases of
zero or one anchor use only comparisons. Use the compressed tree
of anchor classes, retaining the root, leaves and vertices just
before branching splits. For every dyadic interval $[a,b]$ of
levels in the padded binary subdivision, clipped to $[1,L+1]$,
store two types of entries.
\begin{enumerate}
\item Store a start for each anchor class at $a-1$ that has at
least two anchor subclasses at $b$.
\item For every such start store an end for each of those
subclasses at $b$.
\end{enumerate}
Use vertices for these entries, adding unary vertices if necessary.
The number of entries is $O(|S|w)$ since two consecutive anchors
first differing at $t$ supply the start and the two ends for all
dyadic intervals containing $t$. Every required end is supplied
this way by adjacency of distinct subclasses. Build the tree
from adjacent common prefix lengths by merging anchor runs in
decreasing common depth and inserting the additional vertices
on the relevant compressed edges. For example binary ancestor
tables locate each extra vertex's edge in $O(w)$ time. Sort the
extra vertices on each edge and coalesce equal ones. Prepare
the sparse names using one anchor representative per entry as
a target. The root and the terminal index use direct names.
Use direct addressing by the interval, type and name, checking
any positive answer by a common prefix test with its representative.
A rejected hit certifies a miss, since a true match would
be represented and distinct represented classes have distinct
names at that depth. Keep this $O(N)$ preparation, including
its own code, and the evolving preferences below across all
batches of the online sequence.

For a nonanchor $z$ put $h=\max_{v\in S}\operatorname{lcp}(z,v)$.
Call a split at $t$ followed if $t\le h$ and the class of $z$
just before $t$ has at least two anchor children at $t$. First
verify the root, and retain the deepest verified vertex as the
search proceeds. For each of the two operand lists maintain a
candidate set $C$, starting with that whole list. It includes
every followed time in the list beyond the verified depth.
If $|C|\ge2$ take a binary cell $[a,b]$ containing between one
third and two thirds of $C$. This exists by descending through
the more populated child until the upper bound is reached.
An end hit verifies the end vertex and we keep only times above
$b$. A start miss removes all candidates in $[a,b]$, since any
followed time there implies a start. A start hit with an end
miss verifies through $a-1$ and implies $h<b$, so we keep just
the candidates in $[a,b]$. A singleton candidate uses only
its singleton end test and finishes, verifying this vertex
on a hit. The verified depth never decreases, so the invariant
holds when moving from the first list to the second. The
search ends with no followed marked split beyond the verified
vertex. The decision tree for each operand can be precomputed
in $(2+q)^{O(1)}\operatorname{poly}(w)$ time by enumerating
the three outcomes to depth $O(\log(2+q))$. The sum of these
costs over the operands is $n^{1+o(1)}$.

Initially prefer any child at each internal vertex. From the
verified vertex take the terminal preferred anchor $v$ and put
$t=\operatorname{lcp}(z,v)+1$. Find the first vertex on this
continuation at depth at least $t-1$. Its descendants are the
anchors agreeing through $t-1$. If there is no split at $t$
among them, all are on the same side of $z$ by convexity,
and comparison with $v$ places $z$ at the appropriate end of
the run. Otherwise use the local ordered key to find the
insertion position among children, obtaining the gap from
extreme descendants if no child matches. Keep all the extreme
indices and the sorted anchor array. If a child matches it must
differ from the preferred child, and this is a followed split.
Since $t$ is beyond the verified vertex, $z$ does not mark $t$.
In this case change the preference to the matching child and
place $z$ by comparison binary search in the whole anchor order.

Among the queries changing a preference at this split, all
nonexceptional ones match one and the same child. Two different
such children would give an unmarked first disagreement. A
second change to that child needs an intervening change by an
exceptional query. Each query changes at most one preference.
Thus there are $O(|S|+N/w^{10})$ changes altogether, since
there are fewer than $|S|$ branching vertices.

For completeness the continuations support the two searches
in $O(\log w)$ time per query and $O(w^3)$ time per change.
Form structural paths by following a child of largest anchor
count, independently of preferences. Every root to leaf path
meets $O(w)$ structural paths by halving. On each structural
path keep ordered dictionaries by depth for all vertices and
for exits. An exit is a leaf or a vertex whose preferred child
is on another path. The bottom is always an exit. In addition
keep a link from each path head to the head reached through
its first exit unless that exit is a leaf. These links form
disjoint chains, since every head has a unique incoming tree
edge except at the root, and they move strictly down the tree.
At each head store its chain to the end, with the exit depths
and the terminal leaf. Starting inside a path, use successor
search for the next exit to reach a leaf or a stored chain.
For an intermediate depth first check the initial segment,
then binary search on the chain for the first segment reaching
that depth and perform a successor search on that segment's
structural path. If the desired depth is on a compressed edge
to the next head the successor on the next segment is that head.

Use binary tries of the $O(w)$-bit ordered keys, with every
prefix directly addressed by its length and digits, storing
the two extreme leaves at each vertex and linking leaves in
order. Binary search for the longest existing prefix answers
a predecessor or successor query in $O(\log w)$ time, with
$O(w)$ update cost. These same dictionaries serve for ordered
child lookups. A preference change affects one exit dictionary
and at most one head link. Follow reverse links to rebuild
the chains at the $O(w)$ affected heads, with $O(w)$ entries
per chain. This fits the stated update bound. Preprocessing
these structures takes $|S|\operatorname{poly}(w)$ operations.
The total cost of changes and binary-search placements is
$O((|S|+N/w^{10})w^3)=O(N)$. All other work per query is
$O(\log(2+q)+\log w)$, as claimed.
\end{proof}

In particular one can use this search at the final certification
step for all complete misses, without identifying them in advance.
When scalar invalid records are explicitly known one may first
remove them and handle them separately by comparisons.

For $E\le n^{2-\epsilon}$ unknown invalid records, with
$\epsilon>0$ fixed, the same conclusion holds for arbitrary
distinct nonanchor queries when all anchors are valid.
A malformed query is clipped to the prescribed state bounds,
with at most one preference change at an actual branching vertex
to one of its children. Count each such query as exceptional
in the change analysis. Verify every resulting gap against the
two neighboring anchors in the true order, ignoring absent
neighbors at the two extremes. Failure or any inconsistency
triggers comparison binary search. On valid queries these
tests pass by the argument above, so this adds
$O(U+Ew+Ew^3)=O(N)$ operations, including the extra changes.

\section{Partitioning the levels and certifying private cuts}\label{d:sec:cuts}

The independent forecasts in Section~\ref{r:sec:common-cuts}
allowed the same cut to be identified from several descriptions.
Here a cut on a single operand can be learned after previous
queries. To store it for later use we need evidence that survives
both a change of representative and a change of depth. The next
bounds control the cost of establishing this evidence.

\subsection{Loss bounds on arbitrary panels}
\label{d:sec:dq-panels}

Use the classes and scales of Lemma~\ref{d:lem:dq-intrinsic}
and let $N=n^2$, $w=\lceil\log_2(2n)\rceil$.
For a valid record $z$, let $m_a(z)$ be the size on $V$
of its depth-$a$ class. Use
\[
                 h_z((a,b])=\log_2(m_a(z)/m_b(z)).
\]
All the assertions below remain valid after replacing
$h_z$ by any nonnegative additive loss dominated by it,
independently on each record. We will use this for truncation
at a stopping depth.

Take $s$ independent uniform row indices and $s$ independent
uniform column indices, all with replacement. Their $s^2$
pairwise combinations form a panel. For the proof only let
$Z$ be the real sum of the $2s$ sampled operands, counting
occurrences with multiplicity. Write $\nu$ for its law.
At depth $t>0$ use as coarse width $U_t$ the least dyadic
power at least $2^{-68w}T_t$, and as fine width $D_t$
the largest dyadic power at most $2^{-93w}T_t$.
Use nested half-open intervals of these widths on the
real line, with common translate $e$ uniform modulo the
largest width. Write $\nu_a(Z)$ for the $\nu$-mass of
the interval of width $a$ containing $Z$, with the
convention $\nu_{U_0}(Z)=1$ at the root. Define
\[
        D_Z(a,b)=\log_2\frac{\nu_{U_a}(Z)}{\nu_{D_b}(Z)} .
\]
For any disjoint intervals $(a,b]$ the sum of these costs
is at most $4sw$. Indeed after sorting the intervals,
separate the even and odd positions. In either subsequence
the next coarse width is at most the preceding fine width
because $U_{b+1}\le D_b$. Nesting makes the bounds telescope
and the realized tuple has probability $n^{-2s}$.
\begin{lemma}\label{d:lem:dq-panel}
For $B>0$, except with probability
\[
                 s^2\big(L2^{-2w}+(2sw+1)2^{1-B}\big)
\]
over these draws and the common translate, simultaneously
for every one of the $s^2$ valid panel cells $z$ and every
interval $(a,b]$ one has
\[
                     h_z((a,b])\le D_Z(a,b)+B .
\]
Here $B>0$ and $L$ is the number of numerical levels. In
particular, except for at most this probability over the panel
alone, for all disjoint interval families $\mathcal J$ we have
\[
 \sum_{I\in\mathcal J}
       \max_{\text{valid }z\text{ in the panel}}
          (h_z(I)-B)_+\ \le\ 4sw ,
\]
using zero for a maximum over no valid cells.

\end{lemma}
\begin{proof}
Fix the two slots defining a particular panel cell and fix the
other operand draws. Write $d$ for the sum of the other
operands, so $Z=s(z)+d$, where $s(z)$ denotes the value of
the chosen pair. Continue using the law $\nu$ of the original
unconditioned tuple. For any valid target $z$, with probability
at least $1-L2^{-2w}$ over the translate, its entire shifted class
at every depth $t$ lies in the coarse bin of width $U_t$
containing $Z$. This follows from the class diameters by a
union bound. Call such a target good for this choice of the
other operands and the translate.

Now fix the translate and use a uniform target among valid
pairs. A class on a good path determines its coarse bin,
including for all its members, and hence also the quantity
$k_t=-\log_2\nu_{U_t}(Z)$. Along the path these quantities
are nondecreasing in $[0,2sw]$. For a violating interval
$(a,b]$ on a good path take $h=\lfloor k_a\rfloor$ and let
$r$ be the first depth at which $k_r\ge h$. Then $r\le a$
and $\nu_{U_r}(Z)<2\nu_{U_a}(Z)$.
At fixed $h$ the first crossing classes reached by good
paths are pairwise disjoint, since an ancestor class on any
good path has its coarse bin prescribed for every member.

Condition on a first crossing class $A$ of depth $r$.
For each descendant $C$ of depth $b>r$ define $F_C$ to be
the union of depth-$b$ fine bins meeting shifted values
$s(z)+d$ for $z\in C$. All these bins lie inside the fixed
coarse bin of $A$. For any violation with endpoint $C$,
\[
 \frac{|C|}{|A|}
      \le \frac{m_b(z)}{m_a(z)}
      <2^{-B}\frac{\nu_{D_b}(Z)}{\nu_{U_a}(Z)}
      \le 2^{1-B}\frac{\nu(F_C)}{\nu_{U_r}(Z)} .
\]
Take the earliest such classes on each path, or equivalently
take all inclusion-maximal qualifying descendants with ties
resolved in favor of the first appearance. Their sets $F_C$
are disjoint. For if their depths satisfy $b\le b'$, a common
point of the fine-bin unions would put a member of the later
class in a depth-$b$ fine bin with a member of the earlier
class. This contradicts the depth-$b$ separation of distinct
classes. Thus these classes cover at most a $2^{1-B}$
fraction of $A$.
Sum over first crossings and the at most $2sw+1$ choices of $h$.
Returning to the uniform full grid, retaining only valid
targets, cannot increase this failure estimate. Union over
the slot choices and include the margin failures.
The second assertion follows from the common disjoint
interval budget. A panel violating that assertion cannot
admit a successful translate.
\end{proof}
\subsection{Private and sparse losses on adaptive intervals}
\label{d:sec:dq-adapt-panels}

For an interval $I$ define
\[
 E(I)=\{(i,j)\in V:h_{(i,j)}(I)\ge R/2\},\quad
 p(I)=|E(I)|/N .
\]
Let $p_i^X(I)$ and $p_j^Y(I)$ be its row and column degrees
divided by $n$. A given interval may be chosen differently
for every row or even for every pair. Set
$B=\lceil w^{0.047}\rceil$, let $2B\le R\le 2w$, and take
$1\le s\le w^4$. Require $L=O(n)$.

\begin{lemma}[Adaptive sparse loss]\label{d:lem:dq-adapt-sparse}
For each valid record $z=(i,j)$ let $\mathcal I_z$ be any
pairwise disjoint family of intervals $I$ satisfying
\[
 h_z(I)\ge R,\quad p(I)\le 1/(16s^2),\qquad
     p_i^X(I),\,p_j^Y(I)\le 1/(16s).
\]
Then
\[
               \frac1N\sum_z\sum_{I\in\mathcal I_z}h_z(I)
                         =O(w/s).
\]
\end{lemma}
\begin{proof}
Independently sample the indices of an $s$ by $s$ panel as in
Lemma~\ref{d:lem:dq-panel}. For each sampled cell take the
prescribed intervals of its own record, using none if invalid.
Retain an interval at a particular slot pair only if none of
the other $s^2-1$ slot pairs is in $E(I)$. Conditional on this
cell's operand indices the probability of retention is at least
\[
                 1-\frac{2(s-1)}{16s}
                    -\frac{(s-1)^2}{16s^2}\ge \frac34 .
\]
This uses only a union bound, allowing repetitions of indices.

At any time $t$ contained in a retained interval $I=(a,b]$,
the loss in either $(a,t]$ or $(t,b]$ is at least $R/2$.
Among intervals containing $t$ at most one has the first
property. Otherwise that with the earlier start contains
the high-loss left segment of the other interval, contradicting
retention. They cannot be from the same slot pair by
disjointness. Likewise at most one has the second property
by comparing right endpoints. Thus the retained intervals
have depth at most two and can be split into two disjoint
families, for instance by chronological greedy coloring.
On a successful panel Lemma~\ref{d:lem:dq-panel} bounds
their total loss by $16sw$, since $h_z(I)\le2(h_z(I)-B)$.
On any panel it is at most $2s^2w$. The failure probability in
that lemma is smaller than every inverse power of $w$.
Taking expectations, the retained loss is at least
$3s^2/(4N)$ times the stated sum. This proves the claim.
\end{proof}

\begin{lemma}[Cost of row-private intervals]\label{d:lem:dq-adapt-row}
For each row $i$ let $\mathcal I_i$ be any disjoint family
of intervals with weights $u_{i,I}\in[R,2w]$ satisfying
\[
       p(I)\le 1/(16s^2),\qquad
       \Pr_j[(i,j)\in V,\ h_{(i,j)}(I)\ge u_{i,I}]\ge1/(16s).
\]
Then $n^{-1}\sum_i \sum_{I\in\mathcal I_i} u_{i,I}=O(w)$.
The same result holds for columns.
\end{lemma}
\begin{proof}
Use a panel with $s'=\max(1,\lfloor s/8\rfloor)$ rows and
$s$ columns. For one sampled row slot and one of its prescribed
intervals, the probability of finding a witnessing column is at
least $1-e^{-1/16}$. The chance that some cell of another
row slot lies in $E(I)$ is at most
$(s'-1)s/(16s^2)\le1/128$ conditional only on the given row
index. Retain the interval when a witness exists and no other
row slot has such an interfering cell. The retention probability
is bounded below by a positive constant. Use one witness cell
for each retained interval.

The depth-two argument of Lemma~\ref{d:lem:dq-adapt-sparse}
applies because intervals in one row slot are disjoint.
Extend the panel by independent extra rows to make it square
for Lemma~\ref{d:lem:dq-panel}. On success the total weight is
at most $16sw$. Without this guarantee a deterministic bound
for the prescribed weight per row is $32sw$, since
\[
  \frac1{16s}\sum_{I\in\mathcal I_i}u_{i,I}
        \le \mathbf E_j\sum_{I\in\mathcal I_i}
                h_{(i,j)}(I)\mathbf1_{(i,j)\in V}\le2w ,
\]
using zero for invalid losses. The failure contribution is
therefore negligible. Taking expectations and using
$s'=\Omega(s)$ proves the bound.
\end{proof}

\subsection{Learning row and column activities from missed intervals}
\label{d:sec:dq-private-activities}

We first count the feedback records needed by a rule which
keeps subdividing a gap whenever enough records report a
large loss in it. The placement of a cut within a central
range will also be used to give it a certificate.
Recall
$h_z((a,b])=\log_2(m_a(z)/m_b(z))$ on valid records.
Use the hypotheses of Lemmas~\ref{d:lem:dq-adapt-sparse}
and~\ref{d:lem:dq-adapt-row}. For an interval $I$ put
\[
 p_u(I)=N^{-1}\#\{z\in V:h_z(I)\ge u\},
 \qquad
 p_{i,u}^X(I)=n^{-1}\#\{j:(i,j)\in V,\ h_{(i,j)}(I)\ge u\},
\]
and define $p_{j,u}^Y$ symmetrically. Use the parameters
\[
   B=\lceil w^{.047}\rceil,\qquad
   R=\lceil w^{.9999}\rceil,\qquad s=\lceil w^{.002}\rceil .
\]
Allow the notation $h_z$ in this subsection to stand for
any fixed truncation of the ordinary loss as above.
A cut is a level. A gap is a maximal
nonempty interval of levels containing no cut. Initially give
every row and column the same $\operatorname{poly}(w)$ cuts,
such that each initial gap $I$ satisfies
\begin{equation}\label{d:eq:dq-private-activities-global}
                 p_{R/8}(I)\le 1/(16s^2).
\end{equation}

\begin{lemma}[Median cuts]\label{d:lem:dq-median-cuts}
Process the records in any order, each at most once.
Each record can report one missed interval $I=(a,b]$ and
a center $t\in I$. A correct report by $z=(i,j)$ requires
that $I$ contains no cut of row $i$ or column $j$ and that
\[
       h_z(I)\ge R,\qquad h_z((a,t])\ge R/4,\qquad
                           h_z((t-1,b])\ge R/4 .
\]
Allow arbitrary reports on $E$ records. There is a
deterministic rule adding private cuts so that the number
of reports, including incorrect ones, is
$O(Nw/(sR)+E)$. There are at most $s$ added cuts on any one
operand and $O(nw/R+sE/n)$ in total. The rule also works
in $n^{o(1)}$ adaptive batches, with updates postponed
to the end of each batch, provided each batch uses at most
$\lceil n/s\rceil$ records on any one row or column.
Processing the reports costs linear work in their number
plus $n^{1+o(1)}$, apart from generating the reports.
\end{lemma}

\begin{proof}
Put $d=\lceil n/s\rceil$. Maintain an empty list in
each new gap of each operand. A report appends its center
to the lists of its row and column gaps. Ignore visibly
malformed reports, but count them among the errors.
When a list reaches size at least $d$, split the gap by
adding any level between the centers of ranks
$\lceil m/3\rceil$ and $\lfloor 2m/3\rfloor+1$ inclusive,
where $m$ is the list size and ranks start at one. Discard the list
and start the resulting nonempty gaps with empty lists.
With batching, each discarded list has fewer than $2d$
entries at the time of the split. Each record supplies at
most one report on each side, so each operand has at most
$n/d\le s$ splits.

Consider the row splits, with a separate tree for each
initial gap on each row. The vertices of a tree are just
the gaps which split. A vertex has zero, one or two children
according to how many of its resulting gaps ever split.
A vertex with at least $d/6$ errors in its discarded list
is exceptional. There are at most $6E/d$ such row vertices.

For every nonexceptional leaf charge its whole gap.
For every nonexceptional unary vertex charge the complement
of its unique child in the gap. This complement is an
interval including the new cut, since a child occupies
one end of its parent gap. All charged intervals on a row
are disjoint. No charge is needed at a binary vertex,
since the number of binary vertices is at most the
number of leaves, summed over the forest.

Each charged interval $J$ has
\[
       p_{R/8}(J)\le 1/(16s^2),\qquad
       p_{i,R/4}^X(J)\ge 1/(16s).
\]
The first inequality follows from containment in an
initial gap. For a leaf the second follows from at least
$3d/4$ correct reports. If the unique child is to the
left of the new cut, at least $d/3-O(1)$ centers are at
or to the right of the cut. At least $d/8$ of those
reports are correct, and each has loss at least $R/4$
in its suffix starting at its center. That suffix is
contained in $J$. The opposite case uses the prefixes
ending at the centers. Each contributing column on this
row is distinct.

Apply Lemma~\ref{d:lem:dq-adapt-row} at threshold $R/4$
and weight $R/4$ to the charged intervals. Their number
is $O(nw/R)$ over all rows, so the number of split vertices
is $O(nw/R+E/d)$. The same argument works on columns.
The reports discarded at any split thus number
$O(dnw/R+E)$.

Among correct reports left at the end, a report for which
$p_{i,R/2}^X(I)\ge 1/(16s)$ lies in a final row gap with
$p_{i,R/4}^X$ at least that large. These final gaps are
disjoint on a row and satisfy \eqref{d:eq:dq-private-activities-global}.
Lemma~\ref{d:lem:dq-adapt-row} bounds their number by
$O(nw/R)$ again. Each retained list has length less than
$d$. Apply the same reasoning on the column side.
Every remaining correct report has both corresponding
degrees below $1/(16s)$ at threshold $R/2$, with global
frequency at most $1/(16s^2)$ at that threshold by
\eqref{d:eq:dq-private-activities-global}. Apply
Lemma~\ref{d:lem:dq-adapt-sparse} using at most one reported
interval per record. There are $O(Nw/(sR))$ such reports,
as required.

Maintain the current cuts of each row and column in static
predecessor tables on polynomially many word indices.
They may be rebuilt after each split with
$\operatorname{poly}(w)$ work per split and
$n^{1+o(1)}$ shared preparation, using for example
Lemma~\ref{d:lem:dq-menu}. This gives constant-time routing
of each report to its lists. Use linear-time selection
on a discarded list to find its two quantiles. The work on all
such lists is linear in the number of reports. This suffices
to choose, for example, the lower endpoint of the central range.
The counts hold for any choice in that range.
\end{proof}

\subsection{Eligible reporters and the grid alternative}
\label{d:sec:dq-transfer}

Use $B=\lceil w^{.047}\rceil$ and $H=2^{\lceil w^{.08}\rceil}$.
All counts here are on the valid set $V$. For a valid record $z$,
let $\tau_z$ be its last depth of class size at least $H$,
assuming the root has at least $H$ records. Put
\[
 r_z=\min\left\{t\in[0,\tau_z]:
       \lfloor\log_2 m_t(z)\rfloor=
       \lfloor\log_2 m_{\tau_z}(z)\rfloor\right\},
 \qquad v_z=P_{r_z}(z).
\]
Here $v_z$ includes its depth. Then
$h_z((r_z,\tau_z])<1$. Each valid record belongs to at most
$2w+1$ distinct classes $v_z$, because on its own path each
size bucket has only one first occurrence.
Call $z=(i,j)$ eligible in its row if
\begin{equation}\label{d:eq:dq-eligible}
       |v_z\cap (\{i\}\times[n])|
                \le 2^{-w^{.08}/2}|v_z| .
\end{equation}
The column condition is symmetric.

\paragraph{Handling ineligibility.}
Use the grid of columns of spacing
$K_0=2^{\lceil w^{.04}\rceil}$ in sorted column order,
including the two extreme positions. If \eqref{d:eq:dq-eligible}
fails, then $v_z$ contains more than $2K_0$ valid members
of this row, for sufficiently large $n$. Its span in that row
contains one of the nearest grid points to $j$ on either
side, including $j$ if present. By convexity any such valid
point in the span agrees through $r_z$. Each grid point of
a row can be used by at most $2K_0+1$ records, so exceptions
from invalid grid points cost
$O(K_0|[n]^2\setminus V|)$ records altogether. Thus if a
grid-surrogate procedure has already handled all such records
up to an allowed error set, it suffices to require eligibility
of correct reports. Neither $r_z$ nor eligibility needs to be
computed by this reduction.

\subsection{Private cut certificates available at the cut itself}
\label{d:sec:dq-ending}

Use the values of $R,s,B,H$ fixed above. Put
\[
 b=\lceil w^{.054}\rceil,\qquad D=\lceil 500wb/R\rceil
          =O(w^{.0541}).
\]
Use the event and count hypotheses of
Lemma~\ref{d:lem:dq-median-cuts}. Assume each correct report
is on a valid record $z$, has its interval contained in
$(0,\tau_z]$, and provides a consecutive range of legal
centers with loss at least $R/3$ on that range. Here legal
means that the two inclusive side losses in the report
interval are at least $R/4$. Require eligibility of each correct reporter in both
orientations. The only extra hypothesis on its padding is
$\log_2(m_t^+(z)/m_t(z))\le3B$ at the supplied center $t$
when using the singleton case below.
As before use $E$ for the number
of incorrect reports.

\paragraph{The certificate family.}
Take a binary dyadic tree on doubled positions $1,\ldots,2L$,
padded on the right to a power of two. Position $k$ designates
level $\pi(k)=\lfloor k/2\rfloor+1$. For a tree cell $J$ use
the interval $\pi(J)$, clipped to the actual levels.
A cell $J$ has a list of permissible cut times
\[
      \mathcal T_J=
        \{\pi(\max U): U\subseteq J\text{ is a dyadic cell
          at most }D\text{ generations below }J\}
            \cap [1,L].
\]
This list has length $O(2^D)$. At each tree depth the projected
intervals overlap at most twice at any level.

\begin{lemma}[Certificates at the selected depth]\label{d:lem:dq-ending}
The numerical bounds on the numbers of reports and cuts in
Lemma~\ref{d:lem:dq-median-cuts} remain true, up to absolute
constant factors. The split rule supplies the following certificates. Apart from
$O(swE/n)$ added row cuts, each added cut $t$ on row $i$
has a certificate $J$ with $t\in\mathcal T_J$ such that at
least $n/(1000sw)$ distinct correct reporters $z=(i,j)$ obey
\begin{equation}\label{d:eq:dq-end-certificate}
 h_*^z(\pi(J)\cap(0,t]\cap(0,r_z])\ge b ,
\end{equation}
with $r_z$ from Section~\ref{d:sec:dq-transfer}. The same holds
on columns. Computing a certificate position for a report
takes $O(\log w)$ operations and $O(\log w)$ evaluations of
an additive nonnegative staircase approximating its true loss
with additive error at most three on any interval through the
end of the report. Processing the resulting positions to
obtain the cuts costs linear work in the number of reports
plus $n^{1+o(1)}$.
\end{lemma}
\begin{proof}
For one correct report let $[u,v]$ be its legal range of
centers. Every such center is at most $r_z$, since its
inclusive suffix through the report end has loss at least
$R/4>1$ but the entire loss after $r_z$ through $\tau_z$ is
less than one. If the estimated singleton loss at $v$ is at least
$B+4b$, use $k=2v-1$ and let both $U$ and $J$ be its
singleton cell. Then
$h_*^z(\pi(J))\ge4b-2B-3>2b$, since $B=o(b)$.
Otherwise discard $v$, leaving estimated loss at least $R/4$
on $[u,v-1]$. Consider the doubled interval
$A=[2u-1,2(v-1)]$. At depths $0,D,2D,\ldots$ through
the penultimate tree depth, including that depth as a
final possibly shorter step, form the union of the dyadic
cells of that depth wholly inside $A$. Each nonempty union is a
single interval, and its two endpoints
are obtained by rounding to the current cell boundaries.
The unions increase from the empty set to $A$, using full
two-position blocks throughout. Measure the gain of full
blocks $[2a-1,2b]$ on the ordinary levels $[a,b]$.
The last position permits the center
$\pi(2b)=b+1$. Each increment consists
of at most two groups of consecutive new cells, one in
each old cell partially intersecting $A$. Each group
therefore has a common ancestor $J$ at most $D$ generations
above it.

The number of steps is at most $(\log_2(2L)+1)/D+1$.
Bisect the step range and keep a half having at least the
old average estimated increment, evaluating cumulative
estimated losses at the dividing boundary. Each cumulative
value uses one interval evaluation on ordinary levels.
After $O(\log w)$ evaluations the winning step has estimated
gain at least $8b$ for large $n$, by the choice of $D$.
Evaluate the two groups and take one of estimated gain
at least $4b$. Let $U$ be its rightmost cell and
$k=\max U=2t_0$. The center is $t_0+1=\pi(k)\in[u,v]$.
The interval $\pi(J)$ contains all ordinary levels of
the group and also this center. For every $e$ one has
$m_e^+(z)\le m_{e-1}(z)$. Consequently the padded loss
on $\pi(J)\cap(0,\pi(k)]$ is at least $4b-3$, since it
includes in full the ordinary loss on the group through $t_0$.
This bound is already on $(0,r_z]$, because the new
center is in $[u,v]$.

Before selection, require even an incorrect report to have
dyadic cells $U\subseteq J$ with depth difference at most $D$,
$k=\max U$ and $\pi(k)$ in its reported interval inside both
gaps. For a malformed certificate on a syntactically valid
interval choose any level $a$ of that interval and replace both
cells by $\{2a-1\}$, setting $k=2a-1$. Ignore malformed
intervals as in Lemma~\ref{d:lem:dq-median-cuts}. This check
uses no unknown true losses. Let $d=\lceil n/s\rceil$. For the
split of a list of $m\ge d$ reports, take the interval
between the positions of ranks $\lceil m/3\rceil$ and
$\lfloor2m/3\rfloor+1$, including endpoints, with positions
sorted in nondecreasing order. Decompose this interval into
maximal dyadic cells. There are at most $4w$ cells for
large $n$. Choose a cell $U_*$ containing the most supplied
positions, so at least $d/(12w)$, counting repetitions.
The selected cut is $t=\pi(\max U_*)$ and it lies in the gap.
There are at least $m/3-O(1)$ centers on either side of $t$,
allowing equality. Since $\pi$ is nondecreasing,
the selected level lies between the indicated center ranks.
Thus Lemma~\ref{d:lem:dq-median-cuts} applies unchanged.

Take first the ancestor of $U_*$ exactly $D$ generations
above it, or the root if reached sooner. For every supplied
position in $U_*$ whose associated $U$ is contained in $U_*$,
this ancestor contains the corresponding $J$. Otherwise
$U$ strictly contains $U_*$, and since $\max U\in U_*$,
$\max U=\max U_*$. In this case the certificate $J$ of
the report contains $U_*$ and also permits the selected
time $t$. Choose the largest by inclusion of the first
ancestor and all these latter certificates. It permits
$t$, contains every relevant certificate, and all
contributing centers are at most $t$. Store the identifier
of this largest cell with the cut. This choice takes all
supplied positions in $U_*$ into account, without knowing
which reports are correct. At each correct contributor the
old center is at most both $t$ and $r_z$. Nonnegative
superadditivity of the padded loss therefore proves
\eqref{d:eq:dq-end-certificate} at the promoted cut. The only cuts we now exclude have
at least $d/(24w)$ incorrect reports in the entire list.
They number $O(swE/n)$ because the discarded lists are
disjoint on each side. On any other split at least
$d/(12w)-d/(24w)\ge n/(1000sw)$ correct contributors remain.

Find the two quantiles by linear-time selection. Within
the quantile interval, find the maximal contained dyadic
cell for each position in constant time using the lowest
common ancestors with the two excluded neighboring positions,
when present. Take the child toward the position below
the deeper of these two ancestors, or the root if neither
neighbor exists. This gives exactly the largest dyadic cell
containing the position and neither excluded neighbor.
Ordinary exclusive-or and the highest set bit of a word
suffice for the ancestors, using a shared chunk table.
Count positions by cell in a reusable array with a list of
touched entries. The remaining scans are linear as claimed.
\end{proof}

\subsection{Sharing data for long private queries}
\label{d:sec:dq-long}

The operation of Lemma~\ref{d:lem:dq-epoch-gather} allows long
menus but has a logarithmic overhead per payload bit. For the
coarse search a single query may require a full word of bits.
We exploit the certificates to prepare tables shared by rows
even when the levels are chosen from several private cuts.
All statements apply equally with rows and columns interchanged.

\begin{lemma}[Frequent combinations of cuts]\label{d:lem:dq-trajectory-count}
Consider $\poly(w)$ epochs and at most $s$ private cuts per
row over all epochs. Suppose all but $O(swE/n)$ cuts have the
certificate of Lemma~\ref{d:lem:dq-ending}, including row eligibility
of their witnessing records. A row description is an ordered list
of at most $w^{.006}$ times selected from its cuts and a fixed
common set of $\poly(w)$ levels, with $O(w^{.006}\log w)$ extra
bits, including an epoch identifier. Include only times available
at the given epoch. Let $K=2^{\lceil w^{.069}\rceil}$.
The number of rows admitting any description admitted by fewer
than $K$ distinct rows is
\begin{equation}\label{d:eq:dq-trajectory-rare}
                     O(swE/n)+n2^{-\Omega(w^{.054})}.
\end{equation}
\end{lemma}
\begin{proof}
Discard rows with any uncertified cut, costing $O(swE/n)$.
For a remaining row $i$ with cuts, put
$h=\lfloor n/(4000sw)\rfloor$. There are at least $4h$
distinct witnessing columns for each cut. Take $r_i$ to be the
$h$-th largest $r_{(i,l)}$ among the union of these columns,
with one occurrence per column. Thus at least $3h$ witnesses
for each cut satisfy $r_{(i,j)}\le r_i$. Also at least $h$
eligible prototype pairs $(i,l)$ have $r_{(i,l)}\ge r_i$.

Use Lemma~\ref{d:lem:tries-kraft} with allowance $b/2$ and put
$\epsilon=(3w+1)2^{1-b/2}$. Delete every prototype pair for
which more than $h$ choices of target column $j$ violate the
simultaneous estimate. This deletes at most $\epsilon n^3/h$
pairs. Discard rows losing more than $h/2$ pairs, costing
$O(\epsilon n^3/h^2)=n2^{-\Omega(w^{.054})}$ rows.

Consider a surviving qualifying pair $(i,l)$ and its class
$v=v_{(i,l)}$ at depth $r_v=r_{(i,l)}$. The cost
\[
    \overline D_v(I)=\frac1n\sum_j D^v_{v,j}(I\cap(0,r_v])
\]
is common to the class by Lemma~\ref{d:lem:tries-padded},
superadditive and of total at most $3w$. For each cut, at
least $2h$ witnesses remain on which \eqref{d:eq:dq-end-certificate}
and \eqref{d:eq:boot-padding} hold and $r_{(i,j)}\le r_v$.
Consequently its cell $J$ satisfies
$\overline D_v(\pi(J))\ge bh/n$. At a fixed tree depth the
projected intervals are the union of two disjoint families
since the overlap is at most two. Over $O(w)$ depths there
are only $\poly(w)$ qualifying cells, each allowing $O(2^D)$
times. For this single $v$, all the descriptions of all its
surviving rows are thus drawn from at most
\[
               2^{O(w^{.006}(D+\log w))}=2^{o(w^{.069})}
\]
possibilities. Each rare description occurs on fewer than
$K$ rows in the entire problem. By \eqref{d:eq:dq-eligible}
the number of qualifying pairs in $v$ on rows having any
rare description is at most
$|v|2^{-w^{.08}/2}K2^{o(w^{.069})}$.
Sum over $v$ using $\sum_v|v|\le (2w+1)N$ and divide by
$h/2$, the guaranteed number of surviving qualifying pairs
per row. This adds at most $n2^{-\Omega(w^{.08})}$ rows.
Rows without private cuts use only $2^{O(w^{.006}\log w)}$
possible descriptions globally. Multiplying by $K$ absorbs
their rare descriptions in the same bound.
\end{proof}

\begin{lemma}[Unilateral access]\label{d:lem:dq-trajectory-gather}
Under Lemma~\ref{d:lem:dq-trajectory-count} let an epoch use a
fresh code $R_t$ of Lemma~\ref{d:lem:dq-static-panel} and one
common multiplier $\alpha$ modulo $2^m$ with $m=O(w)$.
Let $A_t$ be a given $O(w)$-bit integer for each level.
A description specifies a positive width $b_t\le m$ for each
of its fields with sum $O(w)$. Given $(i,j)$ and the packed
local indices and widths of a description of row $i$, return
in the specified order the exact fields
\[
         \operatorname{top}_{b_t}
            \big(\alpha(R_t(i,j)+A_t)\bmod 2^m\big).
\]
The total time beyond the code constructions is
$O(N+\poly(w)E)$ for $O(N)$ queries, with at most
$\poly(w)$ queries per pair over all epochs. There is no
access to the column menu. Menus and codes within an epoch
are fixed before its queries.
\end{lemma}
\begin{proof}
In each epoch enumerate all descriptions for every row by
local indices. Group them by the actual times, widths and
auxiliary bits, counting distinct rows. Store a pointer
indexed by each local description. The total number of
entries per row across epochs is $2^{O(w^{.006}\log w)}$.
Thus sorting the uncompressed descriptions, computing
their fields on the owner side and preparing these indices
costs only $n^{1+o(1)}$ work. On descriptions occurring on
fewer than $K$ rows, answer directly in $\poly(w)$ time per
query. Equation~\eqref{d:eq:dq-trajectory-rare} bounds the work
by $O(\poly(w)E)+o(N)$ since each row has at most $n\poly(w)$
queries. For each remaining description build a packed
table for all $n$ opposite indices in $O(n\poly(w))$ time.
All such builds together cost at most
\[
                  N2^{O(w^{.006}\log w)}/K=o(N).
\]

Here are the field data. Use the grouping into at most
$n^{.7}$ blocks of Lemma~\ref{d:lem:dq-static-panel}, with
all shifts on the owner side. In a sparse block mark the
at most $2\lceil n^{.9}\rceil$ opposite indices having
any nonzero incidence there. As in the proof of
Lemma~\ref{d:lem:dq-epoch-gather}, for every unmarked
opposite index both opposite phases are constant throughout
the block. Keep their values from a single representative
level and a flag for each marked index. Dense singleton
blocks need no flags. At any flagged field answer the
whole query directly. Each owner uses only $\poly(w)$
levels per epoch, so the flags cost $O(n^{1.9}\poly(w))$
in all, including repeated queries.

Use the exact carry comparisons from
Lemma~\ref{d:lem:dq-epoch-gather}, with owner addition $A_t$.
Each compares a row key to an opposite key. This includes
the comparison of discarded tails at each possible width
and choice of digit carries. The opposite keys depend only
on the block, the opposite index and the width, since
$\alpha$ is fixed. For each block and width sort the $n$
opposite keys for each comparison, numbering positions
from zero. Find the owner's threshold position by binary
search, using the appropriate convention on equality.
These sorts cost $O(n^{1.7}\poly(w))$ per epoch. Store
only the leading $\lceil w^{.2}\rceil$ bits of positions
and thresholds written in $\lceil\log_2 n\rceil+1$ bits
for the local side $n$. An inconclusive tie occurs for
$O(1+n2^{-w^{.2}})$ opposite indices for any given owner,
time, width and comparison. Answer all such queries directly.
Even with all choices of widths and the polynomial bounds
on levels per owner, epochs and repetitions, their total
cost is $o(N)$.

The owner's table stores these thresholds and the leading
fields of its products at every possible carry choice.
The opposite table stores the positions, leading product
fields and flags. The field widths sum to $O(w)$, and the
extra rank and position data use
$O(w^{.006}(w^{.2}+\log w))=o(w)$ bits.
For a small fixed $\kappa>0$ handle the bounded number
of fields wider than $\kappa w$ individually. Divide the
rest in order into a bounded number of packets of total
field width at most $2\kappa w$ each. For small enough
$\kappa$ the two inputs of a packet together have length
below $w/2$ including the metadata. A shared table taking
$2^{w/2}\poly(w)$ time to prepare handles every such input,
reporting a flag or tie, or evaluating all comparisons,
selecting the products and adding the exact carries.
All packet divisions are precomputed from the description.
The outputs concatenate by a bounded number of shifts.
\end{proof}

\subsection{Registering cuts from certificates}
\label{d:sec:dq-register}

A search needs the list of times at which an anchor can
answer a query. A class at a cut might not yet reveal why
that cut is useful. We allow the evidence to come from
any later endpoint. This formulation will serve both the
coarse search and the refinement.

A certificate cell $J$ has an interval $I_J$ of levels and
a prescribed list $\mathcal T_J\subseteq I_J$ of at most
$M_*$ possible cuts. Suppose each level belongs to at most
$O(w)$ intervals $I_J$, counting cells with multiplicity.
Use word identifiers for the cells, with the lists generable
in $O(M_*\poly(w))$ time per cell. Assume $1\le M_*\le
2^{O(w^{.0541})}$. An owner is a row or column. An entry
of its menu specifies a cell $J$ and a witness endpoint
$e\in[1,L]$. A cell can have several entries.

\begin{lemma}[Registration by endpoint classes]\label{d:lem:dq-register}
Let $S'$ be a sorted set of valid anchors of size
$O(N2^{-w^{.068}})$. Use Proposition~\ref{d:prop:dq-interface}
with explicit validity flags, the aggregate bounds of
Section~\ref{d:sec:tries-padded} and the signing hypotheses of
Lemma~\ref{d:lem:dq-anchor}. At each of $\poly(w)$ epochs give
every owner a menu with $\poly(w)$ entries, possibly chosen
from preceding computations. Let $F>0$ be fixed and
$0<\eta\le1$ with $\eta^{-1}=\poly(w)$.
In deterministic total time $O(N)$ one can prepare lists
of at most $M_*\poly(w)$ cut times at every anchor of
$S'$ in every epoch.

Consider a valid query $z=(i,j)$ and a row entry $(J,e)$
of $i$ meeting the following conditions.
\begin{enumerate}
\item At least $\eta n$ columns $l$ satisfy $(i,l)\in V$ and
$h_*^{(i,l)}(I_J\cap(0,e])\ge B$.
\item $m_e(z)\ge H$.
\end{enumerate}
Except on $O(N/w^F)$ record--entry incidences in total over
the epochs, every anchor of $S'$ in $P_e(z)$ has all times
in $\mathcal T_J$ on its list. The column assertion holds
simultaneously. Neither condition needs to be tested.
\end{lemma}
\begin{proof}
Use $z$ as prototype and $(i,l)$ as target. By
Lemma~\ref{d:lem:tries-kraft} at allowance $B/2$, except on
$O(Nw2^{-B/2}/\eta)$ prototypes at most $\eta/2$ of the
columns violate the comparison on any interval.
This charge is negligible even times the polynomial number
of entries and epochs. Define the nonnegative measure
\[
  \mu_z(u)=\mathbf E_l
   \big[D^v_{z;l}((0,u])-D^v_{z;l}((0,u-1])\big] .
\]
Its total is at most $3w$. Its mass on any interval dominates
the average cost on that interval by superadditivity.
At each remaining required incidence at least $\eta/2$ of
the columns contribute cost at least $B/2$, so
\[
                   \mu_z(I_J\cap(0,e])\ge B\eta/4.
\]
This inequality holds for every valid member of $P_e(z)$,
since the measure through $e$ depends only on its prototype
class at $e$. Each record has $\mu_z(I_J)\ge B\eta/4$ for
at most $O(w^2/\eta)$ cells by the overlap bound on
the intervals.

Freeze the menus at the start of each epoch. Take a selector
$A_J$ of all rows carrying an entry for cell $J$, with separate
selectors for columns. In taking maximal classes below,
coalesce repeated occurrences of the same set.
Consider the remaining required endpoint classes $C=P_e(z)$ for
which $|C\cap(A_J\times[n])|<\delta |C|$, with
$\delta=w^{-K}$ for a sufficiently large fixed $K$.
For each $J$ keep just the maximal such classes. They are
disjoint for that cell, and their sizes sum to $O(Nw^2/\eta)$
over all cells by the preceding measure estimate. Every
affected query with this cell belongs to the selector within
one of the maximal classes. Hence these queries cost at most
$O(\delta N w^2/\eta)$ in this epoch, before multiplication
by the polynomial number of entries per owner.
Choose $K$ after the bounds on entries, epochs, $\eta^{-1}$
and $F$. Crucially, this estimate has no factor $M_*$.

Build a fresh auxiliary sample with rate
$\rho=2^{-\lceil w^{.03}\rceil}$ by Lemma~\ref{d:lem:dq-anchor}
with error exponent four, using these selectors and the
full grid. Each operand belongs to only $\poly(w)$ selectors.
Exclude every class of size at least $H$ having discrepancy
greater than $\rho\delta/8$ times its size for some selector.
Take the maximal such classes and a witnessing selector on
each. They are disjoint and number at most $N/H$, so their
union costs at most
\[
 O\left(\frac{N}{\rho\delta}
      \left(\sqrt{2^{w^{.036}}/H}+\rho^4\right)\right).
\]
This is negligible after multiplication by any polynomial
in $w$. For each remaining required class $C$, the full-grid
selector gives $0<(1-\delta/8)\rho|C|\le c\le(1+\delta/8)\rho|C|$
auxiliary anchors. At least $(7/8)\rho\delta |C|\ge\delta c/2$
of them carry the cell, by the estimate for $A_J$.

Sort the valid auxiliary anchors and merge them with $S'$.
For every power of two $d$ through twice the auxiliary sample
size, partition the auxiliary order into blocks of $d$
positions. Give a main anchor the block of the next auxiliary
position at or after it, or the last block if none exists.
Use a window of this block and its two neighbors, truncated
at the ends. Select every cell whose selector contains at
least $\delta/16$ of this window. For a main anchor in a
required class, take $c\le d<2c$. Its window contains the
entire auxiliary interval of the class and has length at
most $3d<6c$. This holds also if the main anchor follows
the last auxiliary member of the class. Thus the required
cell is selected. There are $O(w)$ windows per main anchor
and only $\poly(w)$ selected cells per window by the
incidence bound. Insert all their permitted times in the
main anchor's list, removing repetitions.

The signing before listing pairs takes
$O(N2^{-w^{.035}}\rho^{-O(1)})$ work per epoch by the
squared block-size estimate in Lemma~\ref{d:lem:dq-anchor}.
List equal-color pairs by color, skipping known invalid
records by their stored flags. Count selector incidences
once per block window by sorting occurrences by window and
selector. Each auxiliary anchor belongs to at most three
windows at each block size. Copy the selected cells to
the corresponding main anchors. All remaining work per
epoch costs
\[
     O\big((\rho N+|S'|M_*)\poly(w)+n^{1+o(1)}\big).
\]
This proves the claimed time bound.
\end{proof}

\begin{corollary}[Immediate registration]\label{d:lem:dq-ending-register}
Under Lemma~\ref{d:lem:dq-register}, take the current private cuts
of Lemma~\ref{d:lem:dq-trajectory-count} in both orientations.
Apart from $O(N/w^F+swE)$ records, simultaneously in all
epochs, at every such cut $t$ of either operand with
$m_t(z)\ge H$ all anchors of $S'$ in $P_t(z)$ have $t$
on their lists. The lists have length $2^{O(w^{.0541})}$
even with $\poly(w)$ additional common times. The total
cost is $O(N)$.
\end{corollary}
\begin{proof}
Exclude records on owners with any uncertified cut, at
cost $O(swE)$. Take $I_J=\pi(J)$ for each doubled cell,
with the list $\mathcal T_J$ defined there. The overlap at
most two per depth suffices. Give the owner an entry
$(J,t)$ for each current private cut $t$ with cell $J$.
By \eqref{d:eq:dq-end-certificate} and monotonicity of the padded
loss the first condition holds with $\eta=1/(1000sw)$,
since $b\ge B$. Use Lemma~\ref{d:lem:dq-register}, and insert
the common levels on every list.
\end{proof}

\section{Learning the costs of common intervals}\label{d:sec:costs}

We implement the change of quantifiers in
Section~\ref{sec:correspondence}. We first construct many usable
incidences per active row. We then show how to reduce the number
of rows used to predict future updates. The cost argument treats
the Boolean tests as supplied data, and its final implementation
specifies how to produce all these tests within the time bound.

\subsection{A sparse stochastic incidence matrix and row horizons}
\label{d:sec:dq-incidence}

Use $N=n^2$ and $w=\lceil\log_2(2n)\rceil$, with the current
panel size as $n$ and the original word parameter if applied
inside a panel. Fix the intrinsic hierarchy of one choice
of shifts and resolution, with $L=O(n)$ ordinary levels.
The valid set $V$ is explicitly recognized, with
$|V^c|\le n^{2-\delta}$ for a fixed $\delta>0$.
Let
\[
  \rho=2^{-\lceil w^{.03}\rceil},\qquad
  H=2^{\lceil w^{.08}\rceil},\qquad
  K_0=2^{\lceil w^{.04}\rceil},\qquad
  M_0=2^{\lceil w^{.065}\rceil}.
\]
All counts below are on $V$. Take
$\tau(z)=\max\{t:m_t(z)\ge H\}$, with the root at depth zero.
As usual a valid class $C$ at depth $t$ has diameter at most
$17T_t/Q$, and a gap at most $2^{-91w}T_t$ forces equality
at $t$. We assume the private-list hypotheses of
Lemma~\ref{d:lem:dq-anchor} for finitely many fixed exponents.

\begin{lemma}[Sparse stochastic incidences]\label{d:lem:dq-incidence}
For any fixed $A>0$ one can construct the following data in
deterministic $O(N)$ time.
\begin{enumerate}
\item Each row $i$ has a horizon $r_i\in[0,L]$.
A family of at most $O(Nw/H)$ prototypes $v$ consists of
valid prefix classes $C_v$ at specified depths $t_v$.
A dummy root is allowed. A matrix $G=(g_{iv})$ is row
stochastic, with nonnegative dyadic entries of $O(w)$ bits and
at most $N/2^{w^{.025}}$ nonzero entries. The column mass
$p_v$ rounded upwards to a power of two satisfies
\[
       0<p_v/2<\sum_i g_{iv}\le p_v,\qquad
                         g_{iv}/p_v\le 2^{-w^{.06}} .
\]
Every positive entry has $t_v\ge r_i$. For $t_v>0$ it
is supported on actual incidences $(i,l)\in C_v$. We can
retain all these witnesses with positive weights $g_{ivl}$
summing over $l$ to $g_{iv}$, within the same storage bound.
For $t_v=0$ the horizon is zero and no witness is required.

\item For every set $\mathcal E$ of triples $(i,l,j)$, even
chosen after construction, the weights satisfy
\begin{equation}\label{d:eq:dq-incidence-dom}
 \sum_{i,j}\sum_{v:t_v>0}\sum_{l:(i,l,j)\in\mathcal E}
             g_{ivl}
          \le \frac{\operatorname{poly}(w)}{\rho n}
                        |\mathcal E| .
\end{equation}
In particular the simultaneous padded aggregate inequalities
with failure probability $(3w+1)2^{1-B}$ on uniform triples,
$B=\lceil w^{.047}\rceil$, lose at most
$N2^{-(1-o(1))B}$ in total weight over row--column pairs
and assigned prototypes. This applies directly to any failure
which is a property of $i,j,v$, since all its witnesses
then fail.

\item Apart from $O(N/w^A)$ records $z=(i,j)$, a depth exists
$r_*(z)\le\tau(z)$ with
$m_{r_*}(z)=O(m_\tau(z))$ such that
$r_i\ge r_*(z)$, or a grid surrogate supplies an anchor
agreeing with $z$ at least through $r_*(z)$.
The latter assertion uses only the two nearest grid
columns on the two sides of $j$ and possibly one further
child lookup. The grid has size $O(n/K_0)$. The procedure
can be run on every record, without recognizing the
alternative that applies.
\end{enumerate}
The construction with rows and columns interchanged has
the same bounds.
\end{lemma}

\begin{proof}
\noindent\textbf{Occurrences.}
Obtain ordered valid anchors $S$ of nominal density $\rho$
by Lemma~\ref{d:lem:dq-anchor} with any fixed exponent at
least $10$. For any class $C$ write $c(C)=|C\cap S|$.
Except on $o(N/w^A)$ records, all classes containing the
record with true count at least $H$ have counts within
$10\%$ of their nominal counts. Indeed, take the maximal
inaccurate classes, at most $N/H$ disjoint classes, and
use \eqref{d:eq:dq-front}. Their total size is at most
\[
     O\left(\frac{N}{\rho}
       \left(\sqrt{2^{w^{.036}}/H}+\rho^{10}\right)\right).
\]

At each positive depth $t$ on an anchor path, take the
class as an occurrence $v$ when
\[
 c_t\ge \rho H/2,\qquad
      \lfloor\log_2 c_t\rfloor < \lfloor\log_2 c_{t-1}\rfloor .
\]
Use each class--depth pair just once. Each path meets at most
$R=2w+2$ occurrences, also on the full valid product.
There are at most $2R|S|/(\rho H)=O(RN/H)$ in total.
They are explicit in the compressed anchor tree built
from adjacent common lengths. A valid record's occurrences
are obtained in $\operatorname{poly}(w)$ time by finding a
nearest anchor in agreement and retaining its list through
that agreement. The two order neighbors suffice by convexity
and the anchor itself is allowed.

For $z$ let $r_*$ be its last occurrence depth through $\tau$,
using zero if none. For a record with the preceding count
estimates, the integer logarithms of anchor counts at $r_*$
and $\tau$ agree, since a decrease in between would have
produced an occurrence. Thus $m_{r_*}/m_\tau=O(1)$.

\paragraph{A column cutoff for each grid position.}
Sort the columns by their actual values, and take the
grid of positions $1,1+K_0,1+2K_0,\ldots$ together with the
last position. For $j$ use its two adjacent grid positions,
including itself if present. Put $d_j$ equal to the smaller
absolute difference between $Y_j$ and their values.
For each $j$ let $b_j$ be the first positive level $t$ with
\[
                           d_j>17T_t/Q,
\]
using $L+1$ when absent. This is a binary search after
scaling by known powers of two. A valid incidence $(i,j)$
of an occurrence at level $t$ is eligible when $b_j\le t$.
For fixed $i,v$ there are at most $2K_0$ eligible columns.
In fact if a member has another member in that row whose
sorted column position differs by at least $K_0$, an
intermediate grid position gives $d_j\le 17T_t/Q$.
The argument uses the diameter bound on the two valid
members even when the intermediate position is invalid.

\paragraph{Testing many row cutoffs at once.}
For $1\le a\le L+1$ define
\[
 T_i(a)=\sum_{v:t_v\ge a}
             |\{l:(i,l)\in C_v,\ b_l\le t_v\}|
\]
on the just constructed ordinary occurrences. These
nonincreasing functions are used for analysis. They need
not be tabulated. For an arbitrary active set $U$ of rows
and arbitrary positive cutoffs $a_i$ on $U$, a fresh
deterministic sample of nominal density $\rho$ supplies the
sampled counts $\widehat T_i(a_i)$ with
\begin{equation}\label{d:eq:dq-incidence-tail}
 \left|\sum_{i\in U}
       \left(\widehat T_i(a_i)-\rho T_i(a_i)\right)\right|
                 \le o(\rho N/w^C)
\end{equation}
for every fixed $C$. This is an aggregate estimate only.
The sample may depend on $U$ and the cutoffs.

To prove this, use binary dyadic intervals $I$ of
$[1,L+1]$ after padding. Use the row selectors
$\{i\in U:a_i\in I\}$ and column selectors
$\{l:b_l\in I\}$. The product of any such row and column
selector is allowed in the discrepancy lemma. At $t_v$
the test $a_i,b_l\le t_v$ with $i\in U$ is a disjoint
union of $O(w^2)$ such products, by decomposing $[1,t_v]$
twice. Partition the occurrences by their ordinal on a path.
At each ordinal their classes are disjoint. Apply
\eqref{d:eq:dq-front} separately to each ordinal and each
position in the list of products, using zero for missing
positions. The total error is at most
\[
 O\left(w^3 N\left(
        \sqrt{R2^{w^{.036}}/H}+\rho^{10}\right)\right),
\]
which proves \eqref{d:eq:dq-incidence-tail}.

This test costs $o(N/w^C)$ operations for every fixed $C$.
Indeed in the construction of Section~\ref{d:sec:dq-masks}
the signing work is at most
$N2^{-\lceil w^{.035}\rceil}\rho^{-O(1)}
\operatorname{poly}(w)+n^{1+o(1)}$. Generate the full list
of selected pairs directly from the products of equal-color
lists and check validity only on these pairs. This costs
$O(n+\rho N)$ before the searches for occurrences, which
cost $\operatorname{poly}(w)$ per selected pair. Each row
has at most $\rho n+O(2^{\lceil w^{.035}\rceil})\le 2\rho n$
sampled columns by balanced coloring. The entire test may
be repeated a fixed polynomial number of times with new
selectors, always with the same supplied private lists.

\paragraph{Adaptive binary searches.}
Take $\eta$ a dyadic number between $w^{-A-5}/2$ and
$w^{-A-5}$ and let $D$ be the largest power of two at most
$\eta\rho n$. Reserve $\lceil\rho n\rceil$ arbitrary rows
for the dummy root. For every other row maintain a successful
lower depth, initially zero, and an upper depth, initially
$L+1$. For one binary search step use the midpoints $a_i$
of all unfinished rows. While some remain undecided in this
step use them as $U$ in \eqref{d:eq:dq-incidence-tail}.
For every $i$ with $\widehat T_i(a_i)\ge D$ accept this
midpoint as new lower depth, save any $D$ of its sampled
incidences at depths at least $a_i$, replacing old saved
incidences, and remove the row from the current step.
An incidence specifies both the column and the occurrence.
It is never repeated in one saved list.

If fewer than $\eta n/R$ rows were accepted in this test,
declare all remaining midpoints upper depths and end the step.
The rows just accepted have total sampled count at most
$2\rho nR\cdot\eta n/R$ and the remaining ones at most $nD$.
Thus the total true count at these new upper depths is bounded
by $4\eta N$ for large $n$ by \eqref{d:eq:dq-incidence-tail}.
If instead at least $\eta n/R$ rows were accepted, repeat with
the remaining rows and the same midpoints. This needs
$O(1+R/\eta)$ tests per step.

After $O(w)$ steps use the final lower depth as $r_i$.
The last upper depth is $r_i+1$. It is either the initial
$L+1$, giving zero count, or one of the upper depths just
charged. Thus on all the searched rows
\begin{equation}\label{d:eq:dq-incidence-leftover}
              \sum_i T_i(r_i+1)=O(w\eta N).
\end{equation}
Every positive lower depth has its $D$ saved incidences.
The aggregate estimate was used only when the sampled total
over the entire current test was small. In particular the
choice of which rows to remove in one test requires no
individual accuracy guarantee from that test.

\paragraph{Removing sparse columns and forming the weights.}
Consider the multigraph of saved incidences between rows
with positive lower depth and occurrences. Delete any
occurrence of current degree below $M_0$, and any row of
current degree below $D/2$, until stable. This is implemented
by a queue and incidence lists. Occurrence deletions remove at
most $O(RNM_0/H)$ edges in all. A row that is deleted must
already have lost more than $D/2$ edges this way. Consequently
the number of such rows is
\[
 O\left(\frac{RN M_0}{H D}\right)=o(n/w^A).
\]
On deleted and reserved rows reset $r_i=0$, and charge their
whole volume as exceptions to the coverage claim.

For a surviving row with $d$ remaining incidences, assign
weight $1/D$ to each of them, doubling any $D-d$ of these
weights. This gives a row sum of one. The column mass at
a remaining occurrence is at least $M_0/D$, and the
contribution of one row is at most $4K_0/D$ by eligibility.
All rows with final horizon zero use the dummy root alone,
to which they give weight one. There are at least
$\lceil\rho n\rceil$ of them. Hence both kinds of columns
obey the stated ratio bound after rounding their masses.
All weights use $O(w)$ bits, and $nD+n\le N/2^{w^{.025}}$
bounds the number of stored incidences for large $n$.

Each valid pair $(i,l)$ belongs to at most $R$ occurrences.
All its saved weights sum to at most $2R/D$. Applying this
fact to the witnesses at each $j$ proves
\eqref{d:eq:dq-incidence-dom}. It also shows that the estimate
allows arbitrary additional restrictions on the assigned
incidences.

\paragraph{Recovering the grid cases.}
Apart from the charged records, take $z=(i,j)$ with
$r_*>r_i$. If $b_j\le r_*$, the incidence of $z$ at
$r_*$ is counted by \eqref{d:eq:dq-incidence-leftover}.
Exclude all these records. Otherwise a neighboring grid
column $j'$ gives
\[
                 |Y_j-Y_{j'}|\le17T_{r_*}/Q .
\]
Exclude any target with an invalid grid neighbor. Each
position is a neighbor of at most $2K_0+1$ columns, so
this costs $O(K_0 n^{2-\delta})=o(N/w^A)$ records.
The valid records $z$ and $(i,j')$ agree through $r_*-1$,
since at a positive preceding level the gap is less than
$2^{-91w}T_{r_*-1}$ by scale spacing.

Precompute a maximum-agreement anchor for each valid grid
record by searching the ordered anchors. This takes
$O((N/K_0+n)\operatorname{poly}(w))$ time. The anchor set
used here may be $S$, or any second ordered valid anchor
list of the requisite sparse size that meets every class
through $\tau$ of each target under consideration. Such
classes include the parent at $r_*-1$, so the precomputed
anchor $u$ of the successful grid neighbor also agrees
with $z$ through this parent.

For each valid target skip invalid grid neighbors, using a
root anchor as default if none remain. The charge above covers
all targets losing a needed neighbor. For each remaining candidate
use the precomputed anchor and its actual agreement depth $h$
with the target.
If $h<L$ try one further step, looking up the target's
child at $h+1$ among the anchor children. At an explicit
branch this uses the ordered child key relative to its
fixed anchor representative, by a radix join on the branch
identifier and the full key. If there is no anchor branch
there is no other matching child. Use the ordered tree of
the anchors and the decreasing-depth joins of adjacent
anchors to find each anchor class at $h$ in linear batch
time, with $O(|S|\operatorname{poly}(w))$ additional time
on the anchor list. In this sweep use direct component
labels, relabeling the smaller anchor list at each binary
join before answering queries of the current depth. Any successful step returns a new
representative of the matching child. The only case where
the successful grid neighbor needs this step is $h=r_*-1$,
and then its target child has an anchor by hypothesis.
Thus the best verified agreement reaches $r_*$ or deeper.
For a positive threshold met at the root, let $\theta(x)$
be the last qualifying depth on the path of $x$. Precompute
this depth for each anchor. For any verified agreement $h$
with anchor $v$, the counts coincide through $h$, so
$\min(h,\theta(v))=\min(h,\theta(z))$. Capping this way
guarantees at least $\min(r_*,\theta(z))$ in the grid case,
even when the threshold fails before $\tau$.
All resulting operations cost $O(N)$ in total.
\end{proof}

\subsection{Thinning a Boolean matrix by whole rows}
\label{d:sec:dq-halving}

\begin{lemma}[Thinning rows]\label{d:lem:dq-halving}
Put $w=\lceil\log_2(2n)\rceil$, $N=n^2$, and
$H=2^{\lceil w^{.025}\rceil}$.
Let $G$ be a nonnegative matrix with $n$ rows of sums at most
one, given by its $M\le N/H$ nonzero entries, with no empty
columns. Its dyadic entries have numerators and denominators
of $O(w)$ bits. Let $D$ be diagonal with the column sums
of $G$ rounded upwards to powers of two, and suppose
$K=GD^{-1}G^\top$ has $K_{ii}\le1/H$.
Zero rows are allowed. Given a Boolean $n$ by $n$ matrix $W$
as a list of its $m$ ones, let $J$ be the all-ones matrix.
For any fixed positive integer $C$ and sufficiently large $n$,
one can deterministically
retain a set of at most $n/w^C$ rows and multiply them by a
common power of two at most $4w^C$, setting all other rows
to zero. Applying the same operation to $W,J$ gives $W',J'$
satisfying
\[
        \|D^{-1/2}G^\top(W-W')\|_F^2+
        \|D^{-1/2}G^\top(J-J')\|_F^2\le N/w^C.
\]
The time is $O(m+(M+n)\poly(w))$.
\end{lemma}

\begin{proof}
Put $k=\lceil\log_2(2w^C)\rceil$ and $a=2^k$.
Choose a prime $p$ between $w^{2C+4}$ and $w^{4C+8}$ by
trial division, using the binomial argument in
Lemma~\ref{d:lem:dq-probe}. For each row
write the bits of its zero-based index $i$ as coefficients
of a polynomial $f_i$ of degree below $w$.
For each triple $(x,u,v)\in\mathbb F_p^3$ retain the rows
\[
       P=\{i:(u f_i(x)+v)\bmod p < \lfloor p/a\rfloor\},
       \qquad \gamma_i=1-a[i\in P].
\]
The list has $s=p^3=\poly(w)$ choices. Under its uniform
law each row is retained with probability
$\pi=\lfloor p/a\rfloor/p\le1/a$, so
$\mathbf E|P|\le n/(2w^C)$. Also
\[
     0\le\mathbf E\gamma_i=1-a\pi<a/p,\qquad
     \mathbf E\gamma_i^2=1+a(a-2)\pi\le a.
\]
For $i\ne j$ the two polynomials agree at fewer than $w$
arguments. At any other fixed argument the two affine
values are independent and uniform over the choices of
$u,v$, by invertibility of the corresponding linear map.
Consequently
\[
             \mathbf E(\gamma_i\gamma_j)
                 \le aw/p+(a/p)^2 .
\]

For $U=W,J$ define
\[
      L(U,\gamma)=\sum_{i,j}K_{ij}\gamma_i\gamma_j
                              \langle U_{i,*},U_{j,*}\rangle .
\]
This is the squared error in the conclusion for $U$,
since $U-U'=\operatorname{diag}(\gamma)U$.
The nonnegative matrix $K$ has row sums at most one.
Using the diagonal bound separately gives
\[
   \mathbf E\bigl(L(W,\gamma)+L(J,\gamma)\bigr)
       \le 2N\bigl(a/H+aw/p+(a/p)^2\bigr)=o(N/w^C).
\]
For sufficiently large $n$, fewer than half the choices
have combined error exceeding $N/w^C$. At most half have
$|P|>n/w^C$. We find a choice passing both tests by direct
inspection of the following computed lists.

Index the choices by $r=0,\ldots,s-1$, and write
$\gamma_{ir}$ for row $i$ in choice $r$.
Compute these entries and retained row counts in
$n\poly(w)$ time. Choose $b=O(w)$ so $2^bG$ and
$2^bD^{-1}$ have $O(w)$-bit integral entries. Put
\[
       Q=2^{3b+2w+2k+5},\qquad R=Q^{s^2}.
\]
Number columns from zero as well. For each of $U=W,J$ form in exact registers
\[
 \begin{aligned}
 & x_j=R^j,\quad z=Ux,\quad
 y_i=z_i\sum_{r<s}\gamma_{ir}Q^r,\quad
 h=2^{3b}Ky,\\
 & t_i=h_i\sum_{r<s}\gamma_{ir}Q^{sr},\quad
 d=U^\top t,\quad V=\sum_{j<n}R^{n-1-j}d_j .
 \end{aligned}
\]
The powers $R^j$ use repeated doubling, and $V$ uses
Horner evaluation. The two sums of multipliers on each
row are known integers of $\poly(w)$ bits. For $h$ apply
the three sparse integer factors $2^bG^\top,2^bD^{-1},2^bG$
in that order. All these multiplications use doubling and
signed addition in $(M+n)\poly(w)$ time. The two products
with $W,W^\top$ take one addition per listed one in each
pass. For $J,J^\top$ just repeat one sum in all positions.

In the formal expansion of $V$ in powers of $Q$, the
coefficient at $(n-1)s^2+r+sr$ is precisely
$2^{3b}L(U,\gamma_{*,r})$. The central block equates the
column indices of $U$, and the two base-$s$ positions select
the same choice. Every coefficient has absolute value at most
$2^{3b}a^2N$ because there are at most $n$ column pairs of
a given difference, $\sum_{i,j}K_{ij}\le n$, and
$|\gamma_{ir}|\le a$. Thus adding
$(Q/2)\sum_{h<(2n-1)s^2}Q^h$ biases all the digits into
$[0,Q)$. Forming the bias and decoding by comparisons and
subtractions against descending powers of two cost
$n\poly(w)$ time. The expanded integers have
$O(ns^2\log Q)=n\poly(w)$ bits each, including intermediate
packets since the sparse factors have $O(w)$-bit entries and
polynomial dimensions. Each packet occupies one exact register.
All addresses have $O(w)$ bits. The selected scores
and row counts are ordinary $O(w)$-bit integers after scaling. After checking the
two thresholds, mark the selected rows in an array of length
$n$ and filter the input list once in $O(n+m)$ time, grouping
the retained entries by row. This pass is included in thinning,
so later operations need never rescan the discarded ones.
\end{proof}

\subsection{Charging feedback on disjoint global intervals}
\label{d:sec:dq-dense-cost}

Let $N=n^2$ and $w=\lceil\log_2(2n)\rceil$. Fix a partition of
the numerical levels into $d$ consecutive nonempty intervals
$I_1,\ldots,I_d$, including any desired singleton cuts. Set
\[
      L_0=\lceil R/d\rceil,\qquad
      \mathcal U=\{2^k L_0:k\ge0,\ 2^k L_0\le 2w\}.
\]
Here $1\le d\le R\le w$. A label for record $z=(i,j)$ on
$I_l$ is a nonnegative value $h_{zl}\le2w$. We need no label
access until a request for feedback. A request names one $l$
and one $u\in\mathcal U$.

\paragraph{Incidence and costs.}
For each row $i$ let $g_{iv}$ be a probability distribution
on prototype indices $v$. Omit empty prototype columns. Write
\[
 p_v=2^{\lceil\log_2\sum_i g_{iv}\rceil},\qquad
 M_{vi}=\frac{g_{iv}}{p_v},\qquad
 K_{ik}=\sum_v g_{iv}M_{vk}.
\]
The matrix $K$ is symmetric and
substochastic. Write $\bar p_v=p_v/n$, so
$\sum_v\bar p_v\le2$. It is positive semidefinite since
\[
          n^{-1}x^\top Kx=\sum_v \bar p_v(Mx)_v^2.
\]
Rows to be ignored may have zero instead of unit total weight,
in which case $K$ is substochastic. Such rows make no correct
requests. The proof also works on a rectangular array of
queries, with normalization by the product of its dimensions.

For each $(v,j)$ assume there are nonnegative costs $D_{vjl}$
of total at most $C_D w$ over $l$. Use only the following
condition, with no algorithm to evaluate these costs. For a
correct request $(l,u)$ from $(i,j)$ require $h_{zl}\ge u$.
Require
\begin{equation}\label{d:eq:dq-dense-majorization}
                         D_{vjl}\ge u/2
\end{equation}
except on triples of total mass at most $\lambda_{\rm err}$
over the entire realized sequence of correct requests. A triple
$(i,j,v)$ has mass $g_{iv}/N$ and can be charged at most once.
A common exception set for all potential requests suffices. This is
an average over the fixed row distributions, without any
assumption on how the requests are selected.

\paragraph{Example of the cost condition.}
Let $\theta_z$ be a horizon on the valid path of $z$, and use
$h_{zl}=h_z(I_l\cap(0,\theta_z])$, with zero on empty intervals.
Suppose that $v$ is a prototype class at $r_v$ admitting
$\theta_z\le r_v$ for a correct request. A nonnegative
superadditive prototype cost of total at most $3w$ gives
\[
               D_{vjl}=D^v_{v,j}(I_l\cap(0,r_v]).
\]
Indeed the transfer $h_*^z(I)\le D^v_{v,j}(I)+B$ for
$I\subseteq(0,\theta_z]$, together with
$h_z(I)\le h_*^z(I)+B$, implies
\eqref{d:eq:dq-dense-majorization} for $L_0\ge4B$ by
monotonicity. This applies to a partial last interval as well.
It suffices more generally to clip a requested interval
to a prefix ending by $r_v$, if the clipping costs at most
a constant and the same two bounds hold on this prefix, with
$L_0$ larger than twice the total additive loss. We will
use this version with an explicit padding test in
Section~\ref{d:sec:dq-calibration}.
If $g_{iv}=\sum_a g_{iva}$ comes from assigned incidences
with combined mass $\sum_v g_{iva}\le C/n$ for each $(i,a)$,
counting all its prototype classes, then
$\epsilon n^3$ bad triples $(i,a,j)$ cost at most
$C\epsilon$ in $\lambda_{\rm err}$. Eligibility or horizon failures in
whole records can instead be charged as incorrect reports.

\paragraph{Update and forecast.}
Choose $r\ge1$, the update magnitude. For each channel
$c=(j,l,u)$ keep a vector $W_c$, initially zero. At the beginning
of a batch put $F_c=KW_c$. Assume access to the Boolean tests
$T_{ic}$, subject to the following accuracy requirement
except on at most $E_{\rm a}$ query records over all batches:
\[
        T_{ic}=1\implies F_c(i)\ge 1/4,\qquad
        T_{ic}=0\implies F_c(i)\le 1.
\]
For instance a threshold of $1/2$ after an additive error at
most $1/4$ suffices. On each query at $z=(i,j)$ assign to $I_l$
the integer budget
\begin{equation}\label{d:eq:dq-dense-budget}
 b_{zl}=\min\left\{4w,\ 4L_0+
               4\sum_{u\in\mathcal U}u T_{i,(j,l,u)}\right\}.
\end{equation}
If feedback requests $(l,u)$, require $T_{i,(j,l,u)}=0$.
Only one request is allowed from a record. Increment
$W_{(j,l,u)}(i)$ by $r$ at the end of this batch. Each record is queried at most once across all batches, and
only on that query may make its one request. Suppose
that for the rows $B_j$ queried in a batch at a column $j$,
\begin{equation}\label{d:eq:dq-dense-batch}
                  \sum_{i,k\in A} K_{ik}
                                     \le C_b |A|/r\qquad\text{for every }A\subseteq B_j .
\end{equation}

\begin{lemma}[Weighted update bound]\label{d:lem:dq-dense-cost}
Suppose at most $E_{\rm r}$ feedback requests are incorrect,
and write
\[
             \Xi=1+r(\lambda_{\rm err}+E_{\rm r}/N)+r^2 E_{\rm a}/N .
\]
Then the number of feedback requests and the sum of all budgets
satisfy, respectively,
\[
          O\left(\frac{Nw}{r L_0}\Xi\right),
 \qquad    O\left(Nw(\Xi+dE_{\rm a}/N)\right).
\]
The constants depend only on $C_D,C_b$. The bounds also apply
to every initial sequence of batches.
\end{lemma}
\begin{proof}
Use the final weights of the sequence considered and put
\[
 S=\frac1N\sum_{c=(j,l,u)}u\sum_i W_c(i),\qquad
 Q=\frac1N\sum_{c=(j,l,u)}u W_c^\top K W_c .
\]
A batch increment $r\mathbf1_A$ at a given channel has
cross term $2r\sum_{i\in A}F_c(i)$ in its quadratic form.
This is at most $2r|A|$ plus $2r^2$ per inaccurate query
in $A$, because $0\le W_c(i)\le r$ and $K$ is substochastic.
The self term is at most $C_b r |A|$ by
\eqref{d:eq:dq-dense-batch}. Only one channel can charge a
request, and $u\le2w$, giving
\begin{equation}\label{d:eq:dq-dense-Q}
               Q\le (2+C_b)S+4wr^2 E_{\rm a}/N.
\end{equation}

In the expansion of $S$ with each row entry split among
prototypes with weights $g_{iv}$, the total mass from incorrect
reports and bad triples is at most
$2wr(E_{\rm r}/N+\lambda_{\rm err})$. This bound includes incorrect
reports on rows of zero mass. The remainder of $S$ is at most
\[
 \frac1n \sum_{c=(j,l,u)}u\sum_v \bar p_v
              [D_{vjl}\ge u/2](M W_c)_v .
\]
All the entries here are nonnegative. The squared norm of
$MW_c$ with the indicated weights $u\bar p_v/n$, summed over $c$,
is exactly $Q$. The squared norm of the indicators is at most
$8C_D w$, since $\sum_{u\in\mathcal U:\,u\le2D}u\le4D$ and
the intervals are disjoint. By Cauchy--Schwarz,
\[
        S\le 2wr(E_{\rm r}/N+\lambda_{\rm err})+\sqrt{8C_D w Q}.
\]
Substitution of \eqref{d:eq:dq-dense-Q} and the elementary
inequality $2xy\le x^2+y^2$ give $S=O(w\Xi)$.
Each request contributes at least $rL_0/N$ to $S$.

At an accurate query every positive test is bounded by four
times the corresponding final entry of $KW_c$, by monotonicity.
Summing these entries over all rows cannot increase the
sum of the entries of $W_c$. Thus the variable terms in
\eqref{d:eq:dq-dense-budget} sum to at most $16NS$ on accurate
queries. The others cost at most $4wd E_{\rm a}$, and the
base terms at most $4NdL_0\le8NR$. This proves both claims.
\end{proof}

\paragraph{Producing a request from an underestimated loss.}
Suppose an estimate $\widetilde h_{zl}$ differs from the true
clipped loss by at most $L_0/8$. If it exceeds
$b_{zl}-L_0/2$, then $b_{zl}<4w$ and
$\widetilde h_{zl}-L_0/8>3L_0$. Take the largest
$u\in\mathcal U$ at most $\widetilde h_{zl}-L_0/8$.
Then
\[
 u\le h_{zl},\qquad
 4u>2(\widetilde h_{zl}-L_0/8)>b_{zl}.
\]
Hence the corresponding test must be zero and this is a
correct request. This rule includes every $h_{zl}\ge
b_{zl}-L_0/4$. Exact clipping is unnecessary when the
estimated path extends past the horizon. In that case take
only intervals whose right endpoints are known to be at
or before a certified depth. The argument requires the
error bound there and applies only to those intervals.

\paragraph{Parameters.}
For example take
\[
 R=\lceil w^{.9999}\rceil,\quad s=\lceil w^{.002}\rceil,\quad
 d=O(s^2w/R),\quad r=\lceil w^{.01}\rceil .
\]
Then $d=O(w^{.0041})$, $w/L_0=O(w^{.0042})$.
Errors $E_{\rm a}\le N/w^{.15}$, $E_{\rm r}\le N/w^{.03}$ and
$\lambda_{\rm err}\le w^{-.1}$ give $O(Nw)$ total budget and
$O(N/w^{.0058})$ requests. In particular the request
bound pays for $O((d+w/L_0)\operatorname{polylog}(w))$
work per such request.

\subsection{Access to all tests of a batch}
\label{d:sec:dq-predict}

We implement the threshold tests of the cost argument.
The product $KW$ can have $N$ entries even for one threshold and
one interval. We avoid reading a separate matrix of that size
for each threshold.

Let $G,D,K,H$ have the meaning of Lemma~\ref{d:lem:dq-halving}.
Thus $H$ in this subsection is $2^{\lceil w^{.025}\rceil}$.
Put $r=\lceil w^{.01}\rceil$ and let $\mathcal A$ be a set
of at most $w^{.005}$ types. Each type $\alpha$ will be one
choice of interval and threshold. At a record $(i,j)$ a
request for any one type inserts a one at $(i,j)$ in a
Boolean matrix $U_\alpha$, initially zero. A record is used
at most once and may make no request.

\begin{lemma}[Predicting from earlier requests]\label{d:lem:dq-predict}
One can partition the rows into $O(r)$ batches of size at most
$\lceil n/r\rceil$ so that for each batch $B$,
\[
             \sum_{i,k\in A}K_{ik}\le 3|A|/r
                         \qquad(A\subseteq B).
\]
At entry to $B$ the matrices $U_\alpha$ contain the requests
of all earlier batches. In deterministic $O(N)$ total time
one can give every $(i,j)$ with $i\in B$ a packed vector of
tests $T_{ij\alpha}$, before receiving any requests in $B$.
Except on $O(N/w^{.2})$ records over the entire computation,
simultaneously for all $\alpha$,
\[
 T_{ij\alpha}=1\ \Longrightarrow\ r(KU_\alpha)_{ij}\ge1/4,
 \qquad
 T_{ij\alpha}=0\ \Longrightarrow\ r(KU_\alpha)_{ij}\le1.
\]
The requests can be adaptive. Within one row batch one can
process successive blocks of columns with these same tests.
\end{lemma}

\begin{proof}
\noindent\textbf{Balancing.}
Give rows one of $r$ colors. For each prototype and color
keep the sum of the corresponding entries of $G$ already
inserted. Visit the rows in order. At row $i$ choose a color
minimizing $\sum_{k<i}K_{ik}[\mathrm{color}(k)=\mathrm{color}(i)]$.
The prototype sums give all these values in
$O(r(1+\#\{v:g_{iv}>0\}))$ operations by the formula for
$K$. They are dyadics of $O(w)$ bits after clearing a
common denominator. The minimum is at most $1/r$.
Split each color into batches of the stated size, for at most
$2r$ batches. For any subset $A$ of a batch, sum the
backward interactions in $A$ and double. Adding the diagonal
cost at most $|A|/H$ proves the bound.

\paragraph{Thinning completed updates.}
Let $U$ denote the Boolean matrix of the requests in one
completed row batch for one type. It may be empty.
Apply Lemma~\ref{d:lem:dq-halving} with $C=20$, writing $P$
for its retained row set, $p=|P|\le n/w^C$, $a\le4w^C$
for its multiplier and $U'$ for the result. The nonnegative
symmetric matrix $K$ has operator norm at most one, so
$\|GD^{-1/2}\|_2\le1$. Thus
\[
 \|K(U-U')\|_F^2\le N/w^C,\qquad
 \sum_i \left(a\sum_{k\in P} K_{ik}-\sum_k K_{ik}\right)^2
          \le n/w^C.
\]
The second inequality uses the all-ones estimate, divided by
$n$. Call a row excessive if $a\sum_{k\in P}K_{ik}>2$.
There are at most $n/w^C$ excessive rows. Their identity is needed only in the analysis.

\paragraph{Computing short lists of rows.}
Add to the retained rows the dummy row $U_{\bot,*}=0$.
For each $i$ put
\[
             x_i=\tfrac12 (KU')_{i,*}
                 =\tfrac a2\sum_{k\in P}K_{ik}U_{k,*}.
\]
On every nonexcessive row this is a convex combination of
the available rows, giving the remaining weight to the dummy.
In particular this covers $P=\varnothing$.
With $t=\lceil w^{.36}\rceil$ choose $t$ indices
$k_1(i),\dots,k_t(i)$ in $P\cup\{\bot\}$, with repetitions
allowed, as follows. At step $h$ put
$e=\sum_{\ell<h}(U_{k_\ell(i),*}-x_i)$ and minimize
$\|e+U_{k,*}-x_i\|_2^2$ over the available rows.
For nonexcessive $i$ averaging over the convex combination
gives a value at most $\|e\|_2^2+n$. Consequently the
approximation
\[
          V_{i,*}=\frac2t\sum_{\ell=1}^t U_{k_\ell(i),*}
\]
satisfies $\|V_{i,*}-(KU')_{i,*}\|_2^2\le 4n/t$ on those
rows. On every excessive row $\|V_{i,*}-(KU)_{i,*}\|_2^2
\le4n$ because $V$ and $KU$ have entries in $[0,2]$.
Combining with the thinning bound gives
$\|V-KU\|_F^2=O(N/t)$.

For the greedy choice ignore a common additive term and
minimize the score
\[
 \|U_{k,*}\|_2^2+
 2\sum_{\ell<h}\langle U_{k_\ell(i),*},U_{k,*}\rangle
           -2h\langle x_i,U_{k,*}\rangle .
\]
The dummy has score zero. All scalar products can be
made available in $O((M+n+np)w^3)$ time. Choose $b=O(w)$
clearing all denominators in $G,D^{-1}$ by $2^b$ and a
power $Q$ of two larger than $2^{3b}n$, with $O(w)$ bits.
Number $P$ from zero, writing $q(k)$ for the number of $k$.
To get the Gram matrix $Z$ of the retained rows, sum the
powers $Q^{q(k)}$ over the retained rows having a one at each
column, then sum these packets over columns with a one in
each retained row. The $p$ packets encode the rows of $Z$.
Applying $2^{3b}K$ to these packets at $P$, and zeros
elsewhere, gives the $p$ inner products with $x_i$ at each
row after multiplying each decoded coefficient by
$a/(2\cdot 2^{3b})$.
This application uses the three scaled integer factors
at cost $O((M+n)w)$ by doublings and additions. All
coefficients before scaling are at most $2^{3b}n$
by substochasticity. Hence there is no carry. Digit
extractions take $O(npw)$ comparisons and subtractions
using precomputed powers of two. Forming the scores with
the common denominators cleared takes $O(n(1+p)t^2)$
ordinary word operations. No arbitrary real products
are required.

The index list is the only query data needed per row
besides the retained Boolean rows and the shared zero row.
All steps after thinning up to this representation take
$O((M+n+np)w^3)$ time. The thinning costs sum to
$O(N+(M+n)\poly(w))$ because a record inserts at most one
entry in the entire sequence of batch and type matrices.
The other costs also sum to $O(N)$ by $p\le n/w^{20}$,
$M\le N/H$, and $O(r|\mathcal A|)$ applications.

\paragraph{Packed evaluation at query time.}
Upon entering a row batch, for each $\alpha$ estimate
$r(KU_\alpha)_{ij}$ by $r$ times the sum of the preceding
approximations for type $\alpha$. If $c$ of the listed
bits for this type and column are one, counting repetitions,
the estimate is $2rc/t$. Test $4rc\ge t$ exactly.
By Cauchy--Schwarz the sum of squared errors of all
these estimates, over records and types, is
\[
 O\left(r^3 \sum_{\text{batch, type}}\|V-KU\|_F^2\right)
                  =O(Nr^4|\mathcal A|/t).
\]
Indeed there are at most $2r$ summands for a record and
each previous error matrix is charged on subsets of its
rows at most once altogether. The displayed bound is
$O(Nw^{.04+.005-.36})=O(N/w^{.315})$, so the number of records with an error
above $1/4$ in any field is within the claimed bound.
This estimate holds for every realized sequence. For a fixed
earlier batch the later query sets are disjoint, so summing
the restriction of its squared errors to these sets never
costs another factor equal to the number of later batches.

Put $B_*=2r|\mathcal A|t$, allowing a dummy field if needed.
This is $O(w^{.375})$. Use consecutive blocks of
$u=\lfloor w/(8B_*)\rfloor$ columns with zero padding.
Store each retained Boolean row in this order, one word
per block. For an actual query row and block read at most
$B_*$ such words by the prescribed lists. Their concatenation
has at most $w/8$ bits. Pad missing lists
by the dummy row. A common table returns all tests for the block, in column order, packed with
one short vector per record. Explicit simulation of all
arguments costs at most $2^{w/4}\poly(w)$ for large $n$.
Preparations of retained rows can simply scan $np$ positions
per application. The total time for reading and packing is
\[
 O\big(n(1+n/u) B_*+N\big)=O(N)
\]
since $B_*^2=o(w)$. Lists built for a completed batch
may be used at all later batches without modification. All
estimates concern the actual matrices, so no independence is
needed between requests and past approximations.
\end{proof}

\section{The coarse search}\label{d:sec:coarse}

\subsection{A prefix dictionary for interleaved cuts}
\label{d:sec:dq-interleave}

We describe a search in which the total number of bits is
bounded \emph{on average}. Individual searches may use many
words. A long search is divided into independent shorter
ones, using a new first field in each part. We can process all
of them in one radix sort.

Use the valid hierarchy and its numerical common prefix lengths.
Write $m_t(z)$ for the class sizes on $V$ and use
\[
 H=2^{\lceil w^{.08}\rceil},\qquad
 p'=2^{-\lceil w^{.068}\rceil},\qquad
 \lambda=2p'H,\qquad G=\lceil w^{.09}\rceil .
\]
In an epoch take an ordered sample $S'$ of $O(p'N)$ valid
anchors, with $|S'|\ge\lambda$. Write
$c'_t(z)=|S'\cap P_t(z)|$, using $P_t$ also for its class.
Each anchor has at most $J=2^{O(w^{.056})}$ registered
times. The registrations and menus are fixed in the epoch.
A record $z=(i,j)$ has available the common cuts, those
of row $i$ and those of column $j$. The number of available
cuts counting all three lists is at most $q\le w^{.006}$.
Take the upper bounds $q,J$ to be at least one.
The query selects an increasing sublist
$t_1,\ldots,t_\ell$ of their union and integer budgets
$a_1,\ldots,a_\ell\in[1,2w+4]$, with $t_0=0$.
The selections and budgets may be computed from the
interleaving, local list indices and $o(w)$ additional
packed bits by a rule taking $\poly(w)$ time on these
short data. In particular the budgets need not be the
same on different records having the same cuts.

Use the unilateral access of Lemma~\ref{d:lem:dq-trajectory-gather},
with the within-epoch codes constructed by
Lemma~\ref{d:lem:dq-static-panel}. We count the cost of access
separately if its exceptional-report term is nonzero. In
particular assume the private cuts have the frequency
guarantees for that lemma outside the stated exceptional
cuts. The full query data used for interleaving do not
enter an access description, which consists only of the
epoch, ordered local choices and final widths.
There may be $\poly(w)$ successive epochs, with
$O(N)$ queries altogether, at most $\poly(w)$ per record.
Within an epoch one may also use $\poly(w)$ batches,
each supplied before its radix scan. Later batches may depend
on earlier answers. Suppose
\begin{equation}\label{d:eq:dq-interleave-total}
                 \sum_{\text{queries}}\ \sum_{r=1}^{\ell}a_r
                         =O(Nw).
\end{equation}

\begin{lemma}[Interleaved search]\label{d:lem:dq-interleave}
There is a deterministic algorithm with total cost $O(N)$
apart from the stated access cost. On a valid query it returns
an anchor $v\in S'$ and a depth $a$ with
\[
                    v\in P_a(z),\qquad c'_a(z)\ge\lambda .
\]
Apart from $N2^{-\Omega(G)}$ records, it has the following
guarantee simultaneously for every query. If $j\le\ell$
satisfies all three conditions below for every $1\le r\le j$,
then $a\ge t_j$.
\begin{enumerate}
\item $c'_{t_r}(z)\ge\max\{\lambda,p'm_{t_r}(z)/2\}$.
\item $c'_{t_{r-1}}(z)/c'_{t_r}(z)\le 2^{a_r}$.
\item Every anchor agreeing with $z$ through $t_r$ has
      $t_r$ registered.
\end{enumerate}
The depth may optionally be restricted to the queried
times and zero. If an ordered larger sample $S\supseteq S'$
is retained, its interval at the answer can be obtained by
one sweep, in time linear in the number of answers plus
$O(n+|S|\log(2+|S|))$ per sweep.
\end{lemma}

\begin{proof}
We first prepare short descriptions of independent searches.
\paragraph{Ordering the three menus.}
Include the common times in the row menus and remove local
duplicates. Sort all entries of the column menus together,
counting every occurrence and numbering them from zero.
For each row entry $t$ compute the counts of column entries
strictly below $t$ and at most $t$. Comparisons of these
two counts with a column entry's position determine the order
of the two times, including equality. Put
$r_*=\lceil w^{.2}\rceil$ and
$D=\max\{1,\lceil nq/2^{r_*}\rceil\}$.
Replace each position and count by its integer quotient by
$D$. An inconclusive comparison, with two equal quotients,
can occur for at most $2D$ opposite entries per row entry.
The number of record pairs requiring any such comparison
in an epoch is at most $2nqD$. Compute their interleavings
directly in $\poly(w)$ time per query. Even summed over
all epochs and all repetitions, the cost is $o(N)$.
The preparation uses $n\poly(w)$ time per epoch.
For every other query a shared table computes the exact
interleaving. When merging duplicates keep all owner flags
and local indices for budget computation, and choose one
owner to supply the field. All quotients, local ranks and flags occupy
$O(q(r_*+\log w))=o(w)$ bits. Together with the short query
data they permit tabulation of all required operations in
$2^{o(w)}$ time.

\paragraph{Dividing the search.}
Split the list greedily into maximal consecutive pieces of
budget sum at most $4w+8$. The empty list needs no piece.
Every nonlast piece has sum greater than $2w+4$. The number
of pieces over all queries is $O(N)$ by
\eqref{d:eq:dq-interleave-total}. The indices of all piece
boundaries are also short table outputs. A piece can thus be
emitted in constant time by its index, without a scan of the
fields. Locally renumber the piece from one, write $t_0=0$,
and use $\bar a_r=a_r+2w[r=1]$. The first ratio bound with
this allowance always holds as soon as the endpoint count
is positive, because $|S'|\le n^2$. Each piece has
$\sum_r(\bar a_r+G)=O(w)$, since $qG=o(w)$. Later pieces
do not need answers from earlier pieces.

\paragraph{The stored paths.}
Use every registered anchor--time pair as a target of
Lemma~\ref{d:lem:dq-static-panel}. Thus its scalar word $R_t$
distinguishes all represented classes at the same time,
and every valid member of a represented class has its word.
The cost of constructing fresh codes in all epochs, after
shared preparation, is
$O((n^{1.7}+p'NJ)\poly(w))=o(N)$.

Enumerate at each anchor every nonempty list of at most $q$
increasing registered times, with every positive budget list
as above of sum at most $4w+8$. A path of length $r$ is
the sequence
\[
                  (a_i,t_i,R_{t_i})_{1\le i\le r}.
\]
Group equal paths and count the supporting anchors. For a
path supported by $v$ let $c=c'_{t_r}(v)$ and
$c_-=c'_{t_{r-1}}(v)$. These are determined by the path,
by representation and nesting. Compute them by binary
searches on the ordered anchors using their common prefix
lengths. Keep this path when
\[
         c\ge\lambda,\qquad c_-\le2^{\bar a_r}c,\qquad
               \text{support}\ \ge c/2
\]
and all its nonempty proper prefixes also pass. Retain a
supporting anchor for each kept path and give the empty
path an arbitrary anchor. Sorting and processing even the uncompressed lists
costs $O(|S'|(Jw)^{O(q)})$ in the epoch.

\paragraph{Separating stored children.}
Group the nonempty paths by their exact immediate prefix
and their last budget $a_r$. For each member use weight
$c$ as above. All supports of such a group are inside
one parent class of sample size $c_-$. Each anchor supports
at most $(Jw)^{O(q)}$ paths in all, and each child has
at least $2^{-1-\bar a_r}c_-$ supporting anchors. Hence each
group contains at most $(Jw)^{O(q)}2^{\bar a_r}$ children.
The sum of weights over all groups is at most
$|S'|(Jw)^{O(q)}$, by the support test.

Set $b_r=4(\bar a_r+G)$. In each group the
last pairs $(t_r,R_{t_r})$ are distinct. Encode each by
$x=2^{150w}t_r+R_{t_r}$, using the $148w$-bit bound on
the scalar code. Apply Lemma~\ref{d:lem:dq-multiplier}
to all groups together at these widths, with weights $c$.
Use one fixed modulus length $m=O(w)$ large enough both for
the keys and for every permitted query width,
including widths absent from the stored paths.
Remove a child marked by the collision
test and all its descendants. The weight sum of marked
children, before removing descendants, is at most
\[
       |S'|(Jw)^{O(q)}2^{-4G}=|S'|2^{-\Omega(G)}.
\]
Indeed $q\log(Jw)=O(w^{.062})=o(G)$. Charge a marked
child all valid records in its terminal class satisfying
the first condition of the lemma there. Their number
is at most $2c/p'$. The total charge over all epochs is
$N2^{-\Omega(G)}$.

Encode a retained field by a presence bit one, a fixed
$O(\log w)$-bit budget, and the $b_r$-bit hash of $x$. Sibling encodings are disjoint.
Different budgets have distinct metadata, and children
with the same budget survived the collision test. Thus
by induction from the root each stored encoding identifies
a unique exact path. The lengths of fields are known from
the budgets and their positions.

\paragraph{Searching and verifying.}
For each piece, request its fields owned by each side in
one call on that side to Lemma~\ref{d:lem:dq-trajectory-gather}.
The local indices and widths for both calls are obtained
by the short tables above. Use
$A_t=2^{150w}t$ in both orientations. Thus each hash is
obtained exactly. Combining the returned
fields in the prescribed order takes constant time per piece.
For example, allocate the two returned strings to disjoint
parts of an $O(w)$-bit input. The packed list of source and
destination offsets and lengths has $O(q\log w)=o(w)$ bits.
A table indexed by that list and at most $w/4$ input bits
routes these bits to their output positions, with other
positions zero. Combine the outputs of the bounded number
of chunks by bitwise OR and add the metadata fields.
The shared table takes $2^{w/4+o(w)}$ time to prepare.

Find a longest stored prefix of each piece by a single
radix scan. Pad queries to a common $O(w)$ bits with zeros.
A stored string defines the interval of completions of its
prefix. Process starts before queries and ends after queries
at ties, with outer intervals starting first and ending last.
The intervals are nested or disjoint, so a stack yields
the longest match. The presence bit prevents a padding
suffix from matching another field. With $M$ pieces this
costs $O(n+M+|S'|(Jw)^{O(q)})$ time, using digits of at
most $w$ bits. All the dictionary entries and the multiplier
construction fit the same preparation bound, increasing
the absolute constant in $O(q)$ if necessary. Since
$p'=2^{-\lceil w^{.068}\rceil}$, all preparations and scans
over epochs and batches take $O(N)$ time in total.

For the representative $v$ of a match return the smaller
of its numerical common prefix length with $z$ and its last
depth with $c'_t(v)\ge\lambda$. The latter is precomputed by
binary search. Take the deepest of these answers, with any
anchor at zero as a default. This always gives the required
agreement and count. If desired, round down to a queried
time by predecessor searches in the two operand menus and
a table on local indices, using Lemma~\ref{d:lem:dq-menu}.

Consider an uncharged query and an index $j$ as in the lemma.
In the piece containing $t_j$, its true prefix through $t_j$
and all earlier prefixes of that piece pass the tests.
For each such prefix, all anchors at its last time support
it, by nesting and registration at each time. No prefix
was removed, since a marked one would have charged $z$.
The query's encoding of this prefix is present exactly.
Therefore the longest match extends at least this far and
its representative agrees with $z$ through $t_j$, by
uniqueness of the stored path. The representative's count
there is at least $\lambda$, so verification preserves the
lower bound even when the rest of the match was spurious.

Finally, sweep the adjacent common prefix lengths of $S$
and the answer depths in decreasing order, merging before
answering at each tie. The component of $v$ at the answer
depth is the required interval by convexity. Maintain direct
component labels and endpoints, relabeling the smaller list
at each merge. Radix sorting and the sweep have the claimed
cost.
\end{proof}

\subsection{Testing and certifying the coarse budgets}
\label{d:sec:dq-calibration}

We use the parameters of
Section~\ref{d:sec:dq-ending}. Fix
\[
 R=\lceil w^{.9999}\rceil,\qquad s=\lceil w^{.002}\rceil,
 \qquad r=\lceil w^{.01}\rceil,\qquad
 B=\lceil w^{.047}\rceil,\quad b=\lceil w^{.054}\rceil .
\]
Set $\rho=2^{-\lceil w^{.03}\rceil}$ and
$p'=2^{-\lceil w^{.068}\rceil}$. Take every
$(\rho/p')$-th valid anchor in the ordered sample of
Lemma~\ref{d:lem:dq-anchor} with error exponent ten,
giving $|S'|=(1+o(1))p'N$. Use $H=2^{\lceil w^{.08}\rceil}$
and a fixed sufficiently large exponent $A$.
Write $c_t=c'_t$ for the counts in $S'$.
The union of the maximal classes of true size at least
$p'H/4$ which fail
\[
               .8p'm_t\le c_t\le1.2p'm_t
\]
has size $O(N/w^A)$. Indeed the maximal failures form
an antichain $\mathcal C$ of size $m\le 4N/(p'H)$. Each
class occupies an interval, so thinning costs at most one
rounding error per class. By \eqref{d:eq:dq-front},
\[
 \sum_{C\in\mathcal C}\big|\,|C\cap S'|-p'|C|\,\big|
 \le \frac{p'}{\rho}\left(\sqrt{mN\,2^{w^{.036}}}
       +N\rho^{10}\right)+m=o(p'N/w^A).
\]
Each failure contributes more than $.2p'|C|$ to the left side.

\paragraph{A trusted stopping depth.}
For a valid $z$ put
\[
 \theta_z=\max\{t:c_t(z)\ge 2p'H\}.
\]
Root and terminal conventions apply if every level qualifies.
After excluding those maximal failures, every remaining record
satisfies
\begin{equation}\label{d:eq:dq-trusted}
       \theta_z\le\tau_z,\qquad
       m_{\theta_z+1}(z)<3H\quad\text{if }\theta_z<L .
\end{equation}
Indeed smaller classes of size below $p'H/4$ cannot qualify.

\paragraph{Padded counts at a requested depth.}
Use padded counts $m_t^+(z)$ and $c_t^+(z)$, formed within the
same parent by the fixed neighborhood of the current symbol.
The neighborhood contains the queried child and has at most
$C_0$ children. A child belongs to at most $C_0$ such
neighborhoods in its parent. We may exclude $O(N/w^A)$
more records so that
\begin{equation}\label{d:eq:dq-cal-padded}
          c_t^+(z)=\Theta(p'm_t^+(z))\qquad(1\le t\le\theta_z).
\end{equation}
Indeed mark the maximal failures above.
These marked classes are disjoint. Their total sample count is $O(p'N/w^A)$
by the discrepancy bound on this same antichain, and their
total true size is $O(N/w^A)$ as above.

On an unexcluded heavy path through $z$, any such marked
neighbor $U$ at depth $t$ is necessarily a first error, since
its parent is on this path. Also exclude the neighboring
queried children $C$ with
$|C|\le |U|+|S'\cap U|/p'$, over all marked $U$ and depths.
At later copies of the same class in a unary chain there are
no sibling charges, as a neighbor outside the class can
occur only on its first appearance. Thus bounded multiplicity
costs at most another $O(N/w^A)$ records. Every remaining marked neighbor has
both count and true size controlled by the queried child's
count and size. Unmarked neighbors either have accurate
counts or have size below $p'H/4$ and fewer than $p'H/4$
sample members. Summing over at most $C_0$ neighbors and
using the queried child's own density proves
\eqref{d:eq:dq-cal-padded}.

Use a fixed set of exceptions of size $O(N/w^A)$ for these
failures and any other required high-accuracy assumptions.
Padding at each endpoint used for a feedback certificate
is tested by requiring the difference of the two
integer logarithms of the padded and ordinary anchor counts
be at most $2B$. Outside the fixed exceptions, for every
$1\le t\le\theta_z$, a record satisfying
$\log_2(m_t^+/m_t)\le B$ passes the test and a pass implies
$\log_2(m_t^+/m_t)\le3B$. Consequently
no large power of $w$ multiplies the loss from an unfavorable
global resolution in counting erroneous feedback. A failed
test suppresses the feedback. Such a suppression can cost
an unresolved query on each affected record.

\paragraph{Representing a recovered path.}
For every anchor store the at most $2w+1$ levels at which
the integer part of the binary logarithm of its count decreases,
with the new logarithm. At such a step also store the integer
logarithm of the padded count. These lists are obtained in
$|S'|\poly(w)$ work from the compressed trie built by adjacent
common prefix lengths. At a branch sort the children by
their symbols in the parent and add the counts of the bounded
neighbor set for each. The sum of branch degrees is $O(|S'|)$.
The nondecreasing-depth order along all copied lists can
be obtained by traversing the trie, pushing and popping a
level only on a decrease. At other levels the padded count
lies between the preceding and current ordinary counts,
whose integer logarithms agree.

Once a query has been located in the anchor order, one of
its two neighbors attains its longest common depth with any
anchor, using the record itself if present. Use that anchor's
path truncated at this common depth. The integer logarithms of
$c_t,c_t^+$ through $\theta_z$ are then available in
$O(\log w)$ time by binary search, as is $\theta_z$ since
$2p'H$ is a power of two. The staircase
\[
  \widehat h_z((a,b'])=
  \lfloor\log_2 c_{\min(a,\theta_z)}(z)\rfloor-
  \lfloor\log_2 c_{\min(b',\theta_z)}(z)\rfloor
\]
is additive and nonnegative even on exceptional paths.
Outside the fixed exceptions its error on every interval
compared to the true loss clipped to $(0,\theta_z]$ is
at most $1+\log_2(1.2/.8)<3$, by the two endpoint estimates. Given an integer threshold one may also
locate the first depth reaching that much cumulative loss in
$O(\log w)$. No data structure over all uncompressed depths
of the hierarchy is needed.

\paragraph{An initial partition.}
For all valid records, even those on which the clipped path
is inaccurate, use for analysis the additive loss
$f_z(I)=h_z(I\cap(0,\theta_z])$ on the full numerical axis.
The assertions of Lemmas~\ref{d:lem:dq-adapt-sparse}
and~\ref{d:lem:dq-adapt-row} apply with $f$ throughout.
Their proofs use only nonnegativity, additivity, the bound
on total loss, and Lemma~\ref{d:lem:dq-panel}. These properties
are preserved by a fixed clipping on each record.

Use the \emph{unclipped} anchor loss
$\lfloor\log_2 c_a(v)\rfloor-\lfloor\log_2 c_{b'}(v)\rfloor$
on $I=(a,b']$ at each $v\in S'$.
Call an interval frequent if the fraction of anchors having
integer-logarithm drop at least $\lfloor R/10\rfloor$
is at least $1/(100s^2)$. Starting at the first unused level,
find the shortest nonempty frequent prefix of what remains.
Designate its final level as a common singleton. The part
before this level is one gap, possibly empty. Repeat after
the singleton. If no such prefix remains, use the whole
remainder as one gap and stop. The frequent prefixes are
disjoint. Each contributes $\Omega(R/s^2)$ to the mean
integer-logarithm drop, so the total number $d$ of
nonempty parts, including the singletons, is
$O(s^2w/R)=O(w^{.0041})$. Each search uses binary search and
scans of the stored anchor lists, totaling $|S'|\poly(w)$
time.

Each resulting gap $I$ satisfies
\begin{equation}\label{d:eq:dq-cal-sparse}
   N^{-1}\#\{z\in V:f_z(I)\ge R/8\}\le 1/(16s^2).
\end{equation}
Indeed for an unexcluded record in this event, the count
drop to depth $\min(b',\theta_z)$ is already at least
$\lfloor R/10\rfloor$ in integer logarithms. Take the first
depth in the gap attaining the latter drop. Its class has
at least $.8p'$ times its size in anchors, every one
contributing to the tested event. The first-crossing classes
meeting such records are disjoint, since whether the drop
has occurred is determined by the path through that depth.
Thus the true fraction is at most
$(1+o(1))/(80s^2)+O(w^{-A})$.
This proves \eqref{d:eq:dq-cal-sparse} and deals in particular
with a final jump beyond the heavy horizon.

\paragraph{The two sorts of private reports.}
A gap of the initial partition is called a global gap.
The common singletons are excluded from all private reports.
The first procedure inside global gaps is the median algorithm
of Lemma~\ref{d:lem:dq-ending}, using the clipped losses $f$.
A correct missed interval ends at or before $\theta_z$.
We supply the legal range of centers by the estimated
staircase, using reports with estimated loss exceeding $2R$.
Take the earliest prefix endpoint reaching $.4R$ and
the latest start of a suffix reaching $.4R$, both inside
the report interval and both inclusive. The range between
them is legal, since the two side losses there are at least
$R/4$. Its estimated loss exceeds $1.2R$, by the bounds on
the discarded portions. Integer rounding by one has no
effect for large $w$. Use the end certificates of that lemma.

In addition, maintain counters of private singleton jumps.
At any private cut $t$ in a global gap a query can report
a threshold $u=2^k R$, $k\ge0$, $u\le2w$, when
\[
               t\le\theta_z,\qquad f_z(\{t\})\ge u .
\]
A report at this threshold is permitted only when neither
operand has a promoted threshold of size at least $u$ at $t$.
Send it to both operands. On accumulating
$D_0=\lceil n/s\rceil$ reports at the same $(t,u)$ on an
operand, promote $u$ there. Keep a list of these promotions,
using the largest at each $t$ for budgets. If $t$ was absent
from this operand's private cuts, add it as a singleton cut.
The median procedure continues to maintain its own gaps and
cuts independently, ignoring these added cuts. An interval
reported to that procedure contains no private cuts of either
kind, so in particular is still available in its own state.

Use batches of at most $D_0$ queries per row and per column,
with updates after the batch. Each record makes at most one
report among the two procedures and the dense updates of
Lemma~\ref{d:lem:dq-dense-cost}. Thus there are at most $s$
cuts or promotions per operand, since each consumes at least
$D_0$ distinct reports there. This bound counts median cuts
and singleton promotions together.

\begin{lemma}[Private jump budgets]\label{d:lem:dq-cal-jumps}
Allow $E$ incorrect reports in the two private procedures.
The number of private reports is
$O(Nw/(sR)+E)$. The number of distinct private cuts over
all operands is $O(nw/R+sE/n)$, and the sum of the largest
promoted thresholds over all operand--cut pairs is
$O(nw+wsE/n)$. Provided correct singleton reports have
padding and eligibility as specified below, the resulting
private cuts are permitted in the registration and access
lemmas for median cuts.
\end{lemma}
\begin{proof}
The median bounds follow from Lemma~\ref{d:lem:dq-ending}.
For each row and each promoted time choose the largest
threshold $u$ ever promoted there. If its promoting list
contains at least $D_0/2$ incorrect reports, charge the
promotion to these errors, using at most $2w$ for its
weight. Otherwise that row sees loss at least $u$ on
the singleton for a fraction at least $1/(2s)$ of its
columns. These singletons are disjoint on a row. The
global rarity condition at $R/8$ follows from
\eqref{d:eq:dq-cal-sparse}. Apply
Lemma~\ref{d:lem:dq-adapt-row} at threshold $R/4$, weighted
by the respective $u$, to obtain the asserted weight
sum. The column proof is identical. Each distinct promoted
time has weight at least $R$, and the total number of
promotions, even counting thresholds separately, is at
most the sum of largest thresholds divided by $R$, since
$1+k\le2^k$. For the exceptional largest thresholds one
can instead charge each individual erroneous promotion to
$D_0/2$ errors and apply the same weight argument to the
largest of the nonerroneous thresholds at each time. This
gives $O(nw/R+sE/n)$ promotions in all.

A list discarded upon promotion has fewer than $2D_0$
reports. Discard all lists reaching the threshold in a
batch, including ones newly dominated by a larger promotion
in that same batch. Other lists at dominated thresholds may
be left untouched and treated as final lists. Among correct reports in final
lists, consider first those for which the singleton has
row frequency at least $1/(16s)$ at loss $u/2$.
On each row use the greatest such $u$ per singleton and
apply the same weighted row bound, with $u/2$ as weight.
This gives $O(nw/R)$ lists over all rows, even counting
the dyadic thresholds separately. Each costs at most
$D_0$ reports. Treat column frequencies in the same way.
For all remaining correct reports, at each fixed $u$ both
frequencies at loss $u/2$ are smaller than $1/(16s)$
and global rarity holds at this loss. Apply
Lemma~\ref{d:lem:dq-adapt-sparse} at threshold $u$.
The number of reports is $O(Nw/(su))$. Summing over
dyadic $u$ gives $O(Nw/(sR))$. This proves the count.

For a nonerroneous promotion at $t$ the singleton itself
is an end certificate, using position $2t-1$ of the
doubled tree. Every correct reporter has $t\le r_z$
in the notation of Section~\ref{d:sec:dq-transfer}, as
the ordinary loss after $r_z$ is less than one. A tested
padding bound $3B$ at $t$ therefore gives padded loss
at least $R-3B>b$ in that certificate. At least $D_0/2$
distinct correct reporters supply it. If a cut was first
introduced by an erroneous promotion, include the owner
among those with an exceptional split. This costs
$O(sE/n)$ owners and is covered by the bound of
Lemma~\ref{d:lem:dq-ending}. The proofs of registration
and menu multiplicity use just such certificates,
their frequency, eligibility in the corresponding operand,
and the bound on the total number of cuts per operand.
\end{proof}

\paragraph{Actual budgets in the dictionary.}
Use the interleaving of Lemma~\ref{d:lem:dq-interleave}. Include
the right endpoints of all initial parts and all private cuts
of both operands, removing repetitions. A cut within a global
gap can coincide with its right endpoint. Preserve the
private flag and both owners on ties. A common gap endpoint
used only by the dictionary does not split the gap in the
median procedure. Write $U_z(t)$
for the larger of the promoted thresholds at $t$ on the two
operands, or zero if there is none. Use the following
budgets, always capped at $2w+4$.
\begin{enumerate}
\item In a common singleton, or in a global gap with no
private cuts of either operand, use $b_{zl}+4$ at the
right endpoint, with $b_{zl}$ from
\eqref{d:eq:dq-dense-budget}.
\item In a global gap with private cuts, use
$8R+4U_z(t)+4$ at each private cut. If its right endpoint
is not private, use $4R+4$ there.
\end{enumerate}
The first rule costs $O(Nw)$ in total by
Lemma~\ref{d:lem:dq-dense-cost}. The second costs at most
a constant times $n$ times the sum over distinct
operand--cut pairs of $R$ plus their eventual maximum
promotions. Thus it costs $O(Nw+wsE)$ in total by
Lemma~\ref{d:lem:dq-cal-jumps}. All decisions here are made
from the current lists and the packed budget tests.
The length of the interleaving is $O(d+2s)\le w^{.006}$.

\paragraph{Feedback from a certified failure.}
On an arbitrary subset of queries, possibly chosen adaptively
and called the checked queries, suppose that the true anchor
location and maximum depth of agreement are supplied. Invoke the
following test on every checked query for which the answer of
the coarse dictionary,
of agreement depth $a$, still has
\begin{equation}\label{d:eq:dq-cal-miss}
            \log_2(c_a(z)/c_{\theta_z}(z))> 4R .
\end{equation}
If a grid surrogate or other answer already supplies a
better depth, include that depth in taking the maximum.
Use the decreasing-depth sweep of
Lemma~\ref{d:lem:dq-interleave} on $S'$ itself for the two
verified depths on each checked path. This yields their exact
counts in total time $O(N)$ over the polynomially many batches.
Test $c_a(z)>2^{4R}c_{\theta_z}(z)$ with $O(w)$ bits. The difference of rounded logarithms alone would
not settle the boundary case. Records need not be
identified as good in advance.

First inspect the clipped path for the following private
failures. Split each global gap by its private cuts into
singletons at those cuts and the remaining open intervals,
all truncated at $\theta_z$. Even a gap with no private
cuts is included in this inspection.
\begin{enumerate}
\item At an open interval of estimated loss exceeding $2R$,
make a median report as above.
\item At a private singleton of estimated loss exceeding $2R$,
let $u$ be the largest power-of-two multiple of $R$ not
exceeding its estimated loss minus four. If $U_z(t)<u$,
make a singleton report.
\end{enumerate}
Take the first applicable private rule in milestone order.
Test padding at $t$ for a singleton report and at the
reporter's own selected center for a median report, including
both cases of Lemma~\ref{d:lem:dq-ending}. End this query's
feedback after this test, sending just that report on success
and none on failure. A successful test supplies the required
$3B$ bound outside the fixed exceptions. Eligibility on both
operands is a condition on correct reports in the analysis.
The algorithm need not determine it. Ineligibility supplies a
grid witness with residual log drop $O(1)$ through
$\theta_z$, hence is incompatible with
\eqref{d:eq:dq-cal-miss} apart from the known failures of the
grid and sample guarantees.

There is no need to scan the $d$ initial parts in this
first step. Take the first level reaching each cumulative
estimated loss that is a positive multiple of $R$.
Every interval or singleton of estimated loss above $2R$
contains at least one such level. There are $O(w/R)$
milestones, allowing repetitions. For each, predecessor
and successor searches in the three current cut lists
identify its part and its private interval or singleton.
Use the lists as they stood in the failed query. The time
is $O((w/R)\operatorname{polylog}(w))$, including the
certificate construction when needed. The common singleton
versus global gap distinction is stored explicitly.

Only if neither private rule applies, inspect the whole
initial parts ending by $\theta_z$ with no private cuts.
For the first such part with
$\widehat h_z(I_l)> b_{zl}-L_0/2$, use its request rule
in Section~\ref{d:sec:dq-dense-cost}. Enforce the zero-test
condition even on anomalous paths, suppressing any malformed
request. Indeed the estimated loss is always in $[0,2w]$, so
the dyadic choice and zero-test implication there already
follow arithmetically without any estimate of its true error.
This additional work costs
$O(d\operatorname{polylog}(w))$ per invocation.
Test padding at $\min(\max I_l,r_i)$ if that level is
inside $I_l$, where $r_i$ is the row horizon of
Lemma~\ref{d:lem:dq-incidence}. Suppress the request if the
test fails or the level is outside $I_l$. In either case
stop without updating. If no part triggers the rule there
is also no update.

To verify the majorization for this request, use
$D_{vjl}=D^v_{v,j}(I_l\cap(0,t_v])$ for each nondummy
prototype, with zero cost for a dummy. Write $r_*=r_*(z)$
and $\tau=\tau_z$ as in Lemma~\ref{d:lem:dq-incidence}.
On a miss outside the fixed exceptions the grid cannot have reached
$\min(r_*,\theta_z)$. Indeed $m_{r_*}=O(m_\tau)$ and
$\theta_z\le\tau_z$ would then give $c_a/c_{\theta_z}=O(1)$
by the count estimates, contradicting \eqref{d:eq:dq-cal-miss}.
Thus $r_i\ge r_*$ and clipping to $r_i$ removes at most
$O(1)$ of the true loss through $\theta_z$. The request requires at least
$u\ge L_0$ before clipping. In particular, the tested level
is inside $I_l$, and every positive incidence satisfies
$t_v\ge r_i$ and is nondummy. Put $I'=I_l\cap(0,r_i]$.
Outside the fixed exceptions and the exceptional triples,
monotonicity, \eqref{d:eq:boot-padding} and the tested padding give
\[
 D_{vjl}\ge D^v_{v,j}(I')\ge h_*^z(I')-B
       \ge h_z(I')-4B\ge u-O(1)-4B\ge u/2 ,
\]
since $u\ge L_0\gg B$. This proves
\eqref{d:eq:dq-dense-majorization}. The simultaneity
and weighting assertion in Lemma~\ref{d:lem:dq-incidence}
gives $\lambda_{\rm err}\le w^{-.1}$ for large $n$. This is the only
place where the horizon of the row enters the dense
updates.

\begin{proposition}[Calibration guarantee]\label{d:prop:dq-calibrate}
Assume the incidence and grid alternatives above, the batch
bounds for the dense and private learners and the access and
registration hypotheses of the coarse dictionary. Assume
at most $O(N/w^{.04})$ records violate the ordinary
padding bound through $\tau_z$ in this trial, and at most
$N/w^{.15}$ dense queries have inaccurate tests. Take the
fixed exception and grid bounds with arbitrarily high
fixed polynomial accuracy. Then, on the checked queries apart from
$O(N/w^{.0019})$ records, the maximum returned agreement
$a$ satisfies
\[
    a\ge\theta_z\quad\hbox{or}\quad
    \log_2(c_a(z)/c_{\theta_z}(z))\le 4R .
\]
Unchecked queries make no updates and need no guarantee on
the returned agreement. The bound on inaccurate Boolean tests
applies to all queries, since all their budgets are charged.
The sum of the budgets on all queries is $O(Nw)$, the feedback after
anchor location costs $O(N)$, and all private procedures
have enough accuracy to use Corollary~\ref{d:lem:dq-ending-register}
and Lemma~\ref{d:lem:dq-trajectory-gather}.
\end{proposition}
\begin{proof}
First check completeness of the feedback. Consider an
unexcluded checked record satisfying the padding bound, for which
registration and dictionary search succeed. If no private
feedback is indicated, every open interval inside a global
gap has estimated loss at most $2R$ through $\theta_z$.
At each private cut through this depth the estimated
singleton loss is at most $2R+2U_z(t)+4$.
Indeed, above $2R$ the rounded threshold $u$ obeys
$\widehat h_z(\{t\})-4<2u\le 2U_z(t)$.
A field ending there combines just the preceding open
piece and this singleton, with total estimated loss at most
$4R+2U_z(t)+4$. Hence every interleaved field ending at a private cut, and
the last field of a privately split gap ending by
$\theta_z$, meet the required anchor-count ratio bound.
One unit suffices to pass from differences of integer
logarithms to logarithms of ratios. If the dense test also
indicates no feedback, the same holds on every remaining
whole part ending by $\theta_z$. The cap $2w+4$ cannot
invalidate a ratio bound since $|S'|\le N$.

Every listed time through $\theta_z$ meets the count
threshold and has the required registration.
Lemma~\ref{d:lem:dq-interleave} therefore supplies agreement
through the last such time, allowing the root if there
is none. The remaining interval through $\theta_z$, if
nonempty, is inside an open piece of a global gap and
has estimated loss at most $2R$. This contradicts
\eqref{d:eq:dq-cal-miss}.

For the counts, on \emph{every} reported record the tests
that justify a private certificate have already been
performed, independently of any failures of registration,
access or search. Thus actual incorrect private reports
number $E=O(N/w^A)$ for arbitrarily large fixed $A$.
The same reasoning bounds incorrect dense updates, using
the additional incidence alternatives. In particular
suppressions on poor resolutions are not erroneous reports.
This order of charging avoids using the quality of the
registrations to prove that of the reports on which they
are based.

By Lemma~\ref{d:lem:dq-cal-jumps}, private requests number
$O(Nw/(sR)+E)=O(N/w^{.0019})$. By
Lemma~\ref{d:lem:dq-dense-cost} dense requests number
$O(N/w^{.0058})$. Suppressions, except for the fixed exceptions
and grid errors, are possible only on records violating
the padding bound. Any remaining miss must belong to the
bounded set of registration or dictionary exceptions.
The latter estimates use the already established
high-accuracy bound on incorrect private reports. Taking
$A$ sufficiently large absorbs all fixed polynomial
factors on these errors.

The first step of the feedback test costs
$O(w^{.0001}\operatorname{polylog}(w))$ on a miss. The
second step is taken only for dense requests, suppressions
or the other exceptional cases, so its
$O(w^{.0041}\operatorname{polylog}(w))$ cost is also
absorbed. Lists of unpromoted singleton counters can be
stored in lists as follows. For each
$(\text{operand},t)$ keep a head pointer, initialized once in
$O(nL)$ time. At that pointer keep a list of the distinct
threshold indices $k$ encountered, each with a counter and
a batch stamp. Linear search costs $O(\log w)$ per report,
absorbed by the private report bound. A touched-counter list
allows processing just the modified counters after a batch,
including simultaneous promotions before discarding dominated
entries. At most two new counters are needed per report.
The owner need not yet have a cut at $t$. All per-operand menu updates
cost $n\poly(w)$ in total. The budget estimate was proved
above, completing the proof.
\end{proof}

\section{Refinement by delayed registration}\label{d:sec:refine}

The distinction between a proposed split and its later witness
already occurs in Lemma~\ref{r:lem:scale-learn}. Here the search
starts from the answer actually verified by the coarse procedure.
We keep the starting window fixed for a query and justify a cut
by a whole class at a later endpoint. This permits recovery when
the initial guess was too shallow.

\paragraph{A bound for unmarked losses.}
Call a record regular if it lies in the valid set $V$ and
outside a specified exceptional set $E_{\rm m}\subseteq V$.
Assume that each record marks at most $q$ levels, and that for
every pair of regular records their first disagreement, if any,
is marked by at least one member of the pair. For a valid $z$
write $m_a(z)=|P_a(z)|$ for its class size in $V$.

\begin{lemma}\label{d:lem:dq-unmarked}
For $R>2$, except for
\[
 O\bigl(|E_{\rm m}|+Nw(q+1)2^{-R}\bigr)
\]
valid records $z$, every interval $(a,b]$ with
$\log_2(m_a(z)/m_b(z))\ge R$ contains a level marked by $z$.
\end{lemma}
\begin{proof}
At each parent, all regular records not marking the next
level belong to one child. Designate that child, or any child if
there are no such records. This includes unary steps.
A regular record unmarked on an interval follows designated
children throughout it.

Exclude $E_{\rm m}$ and all records in any class with at least
one half of its members in $E_{\rm m}$. Maximal such classes
are disjoint, so the excluded union costs at most $3|E_{\rm m}|$.
In a bucket $p\le m<2p$, with $p$ a power of two, the classes
on the remaining paths form disjoint chains under containment,
using all repeated levels along a chain. Two incomparable
descendants of one class in the bucket would require $2p$
members. A step to the next class in a chain which does not
take the designated child forces all regular members of that
next class to mark this level. There are more than $p/2$
such members, all inside the largest class of the chain.
There are fewer than $2p q$ marks there, counting all levels
of all members. Thus the chain separates into at most $4q+1$
runs following designated children.

Start an interval at any depth of one run. A regular record
unmarked on the entire interval whose size drops by a factor
$2^R$ must leave the bucket by the interval end. It follows
the unique designated path to a descendant of size at most
$2p\,2^{-R}$. The first such descendant, if it exists, is
the same for all starts in this run since the intermediate
classes of the run are designated children. Thus all these
records occupy at most $2p\,2^{-R}$ positions. Summing over
runs and disjoint largest classes, then over $O(w)$ buckets,
gives the bound. This accounts for all intervals at once,
including ones chosen after inspecting the marks.
\end{proof}

\subsection{Cuts supported by a later endpoint}
\label{d:sec:dq-lag-register}

Fix a balanced binary search tree of height $O(w)$ on the
ordinary levels in their natural order. For a nonempty
interval $I=(a,e]$ write $t(I)$ for its shallowest time
in the tree. It is the lowest common ancestor of the two
extreme levels in $I$, so its subtree interval $J_{t(I)}$
contains $I$.

\begin{corollary}[Delayed registration]\label{d:lem:dq-lag-register}
Under Lemma~\ref{d:lem:dq-register}, let each owner supply
$\poly(w)$ potential nonempty intervals $I=(a,e]$. For any
fixed $F>0$ and $\eta^{-1}=\poly(w)$, prepare lists of
$\poly(w)$ cut times at all anchors of $S'$ in $O(N)$ time.
For a valid record $z=(i,j)$ and potential interval of its
row assume $m_e(z)\ge H$ and at least $\eta n$ columns $l$
with $(i,l)\in V$ and $h_*^{(i,l)}(I)\ge B$. Apart from
$O(N/w^F)$ record--interval incidences every anchor in
$P_e(z)$ has $t(I)$ registered. This holds for columns too
and simultaneously for all later activations of the supplied
intervals.
\end{corollary}
\begin{proof}
Use one epoch with all potential intervals. The cell
indexed by $t$ has interval $J_t$ and permits just the cut
$t$. These intervals overlap at most once per tree depth.
Each supplied $I=(a,e]$ gives the entry with cell $t(I)$
and endpoint $e$. Since $I\subseteq J_{t(I)}\cap(0,e]$,
the first condition of Lemma~\ref{d:lem:dq-register} follows
by monotonicity. The registration is made throughout the
class at $e$, which can be strictly smaller than the class
at $t(I)$.
\end{proof}

\subsection{Refining a verified prefix with delayed registrations}
\label{d:sec:dq-delayed}

A cut may become supported only at a later depth. The
following search pays for this delay from the entire remaining
budget. There is no separate bound on the drop at a single cut.

Write $S'$ for a fixed ordered sample of valid anchors,
$|S'|=O(N2^{-w^{.068}})$, and let
$c'_t(z)=|S'\cap P_t(z)|$ in the valid hierarchy. In each of
$\poly(w)$ epochs give every anchor a list of at most
$J=2^{O(w^{.056})}$ distinct
registered ordinary depths. Supply each row and column with a
menu of $\poly(w)$ ordinary depths. Include common depths on
one side, and use each distinct depth just once per menu.
All these lists may be chosen afresh in each epoch. Fix
\[
       W=\lceil C w^{.9999}\rceil,\qquad
       k=\lceil w^{.00002}\rceil
\]
for any fixed $C>0$. The algorithm is given a query batch
in each epoch. Assume total size $O(N)$, constant-time
numerical common prefix tests, and the code construction
and access operations of Lemmas~\ref{d:lem:dq-static-panel}
and~\ref{d:lem:dq-epoch-gather}.

\begin{lemma}[Delayed registrations]\label{d:lem:dq-delayed}
A query gives a valid record $z$, a depth $0\le\ell\le L$, an
anchor $v\in S'\cap P_\ell(z)$ and an integer
$1\le\lambda\le c'_\ell(z)$. It returns an anchor in
$P_a(z)$ at some $a\ge\ell$ with $c'_a(z)\ge\lambda$.
In either of the two menus at $z$ list the depths greater
than $\ell$ as $t_1<\cdots<t_m$. Call index $j$ covered
if there exists $t_j\le b\le L$ with
\begin{equation}\label{d:eq:dq-delayed-support}
 c'_b(z)\ge\max\{\lambda,2^{-W} c'_\ell(z)\},
 \qquad
 \text{all anchors in }P_b(z)
              \text{ have }t_1,\ldots,t_j\text{ registered}.
\end{equation}
Except on $O(N2^{-\Omega(W)})$ queries, the answer has
$a\ge t_j$ for every covered index on either side.
The witnesses $b$ need not be known, and there is no
requirement after the last covered index. The algorithm is
deterministic. With $M$ queries in an epoch its cost is
$O(M+N/w^A)$ for any prescribed fixed $A$ after shared
$O(N)$ preparation.
\end{lemma}

\begin{proof}
We apply the search once per side, taking the deeper
verified answer, with the original witness retained throughout.

\paragraph{Assigning windows.}
Use the decreasing-depth sweep on consecutive anchor agreements
and query depths to obtain the interval of $v$ at $\ell$ and
its count $c'_\ell$. For all powers of two $D$ from one
through the first power at least $|S'|$, partition the
anchor order into successive blocks of $D$ positions, with
a possible short last block. A window consists of a block
and the next block if present. Each anchor belongs to $O(w)$
windows in total. Assign a query to the window $U$ starting
at the block containing its left interval endpoint for the
power $D$ satisfying
\[
                       D/2<c'_\ell\le D .
\]
The entire interval is in $U$, which has at most $2D$
anchors. Retain the same assignment throughout the epoch
for that query, and let $M_U$ be the number of queries
assigned to $U$.

\paragraph{Selecting the keys.}
At every registered anchor--depth pair use the scalar code
$R_t$ of Lemma~\ref{d:lem:dq-static-panel}, with these pairs
as its targets. The code is constant on a valid class at
that depth and distinguishes all classes represented by
those targets there. In a window $U$ define the support
of a pair $(t,P_t)$ as the number of anchors of that
class in $U$ having $t$ registered. Keep the pair if
its support is at least $D2^{-W-2}$. There are at most
$8J2^W$ kept pairs in $U$, by counting at most $2DJ$
registrations. Compute the supports by sorting occurrences
using $t$ and $R_t$.

For a covered $j$ choose $b$ as in
\eqref{d:eq:dq-delayed-support}. All $c'_b$ matching anchors
are in $U$ and each has all the specified registrations.
In particular, for every $r\le j$ the pair $(t_r,P_{t_r}(z))$
is kept, since
\[
               c'_b\ge 2^{-W}c'_\ell>D2^{-W-1}.
\]
Moreover, any ordered subsequence of up to $k$ such
pairs occurs on a \emph{single} anchor of the window.
It would not suffice to assume only separate large supports
for the individual pairs.

\paragraph{Window dictionaries.}
Write $x=R_t+2^{150w}t$, increasing the fixed constant
$150$ if necessary to accommodate the scalar code.
Fix a common modulus length $m_0=O(w)$ large enough for
these keys. Choose $b_0=4W+10$. In each window form a
group of its distinct kept keys, each with weight $M_U$.
Apply Lemma~\ref{d:lem:dq-multiplier} at width $b_0$ to all
windows, obtaining a common odd multiplier $\alpha$. Charge
the queries of a window whenever any two of its kept keys
have equal hashes. The number charged is at most
\[
 \sum_U M_U\,2^{1-b_0}(8J2^W)^2
                  =M2^{-\Omega(W)} .
\]
On all other windows the hashes identify the kept pairs
uniquely within that window. The weights $M_U$ are fixed
before choosing the multiplier and count queries, irrespective
of the later adaptive rounds. A charged window may simply
return its starting witnesses.

At each anchor in a window enumerate every increasing
subsequence of at most $k$ registered times whose pairs
are kept there. Store the resulting sequences of hashes,
with a representative anchor for each. Include the
empty sequence and allow any representative on duplicates.
These sequences are closed under prefixes. We store
the window identifier at the front of a key and precede
each field by a presence bit one. The number of bits
beyond the window identifier is $O(kW)=o(w)$.

\paragraph{Verification at a variable threshold.}
For any batch of pairs $(u,\lambda)$ with $u\in S'$
we can obtain the largest depth $d$ for which
$c'_d(u)\ge\lambda$. Construct the compressed anchor
hierarchy by joining adjacent anchors in decreasing
order of their common depths, making simultaneous joins
at one depth a single branching vertex per joined
component. Use an artificial final split into individual
anchors after depth $L$. Thus leaves have size one
and every internal vertex has the anchor count of its
subtree. For $\lambda=1$ the answer is $L$. For a larger
threshold, join the children of every vertex having count
strictly less than $\lambda$, in increasing order of counts.
Answer queries at a given threshold before joining vertices
of that count. The component of $u$ is the largest subtree
containing $u$ of count less than $\lambda$. The depth of
its parent is the answer, since at the next level the count
is already smaller than the threshold. This includes the
case of the artificial split. Suppressed unary levels do not
affect this rule. Radix order and direct component labels,
relabeling the smaller component in each binary join, cost
$O(n+|S'|\log(2+|S'|))$ in addition to linear time in the
number of requests. The same costs suffice for the initial
interval sweep.

\paragraph{One search round.}
Take the available menu suffix after $\ell$ by static
predecessor search, using Lemma~\ref{d:lem:dq-menu}. For a
current sublist of length zero stop with the saved answer.
For length $h>k$ choose $k$ positions
in order with the gaps, including the two outer gaps,
of length at most $\lceil h/(k+1)\rceil$. If $h\le k$
choose all positions. Tabulate these packed local choices
for all sublist endpoints of each menu. Obtain the selected
hashes from Lemma~\ref{d:lem:dq-epoch-gather} using the
owner addition $2^{150w}t$, modulus length $m_0$ and
width $b_0$. Indeed
$k(b_0+\log w)\log^2w=o(w)$. Presence bits and padding
zeros are inserted by a short table.

Look up a longest stored prefix of this query. In detail,
each stored prefix gives an interval of all binary suffixes
at a fixed full length. Radix order starts, query points
and ends, putting starts before queries and ends after
queries, with more inclusive intervals opening earlier and
closing later at ties. The intervals in each window are
nested or disjoint, so a stack gives the longest prefix.
A missing field cannot match the padding of a shorter
query. For the representative $u$ of this match compute
\[
      d'=\min\{\operatorname{lcp}(u,z),
                   \max\{d:c'_d(u)\ge\lambda\}\}.
\]
Save $(d',u)$ only if it improves the current answer.
The paths agree through $d'$, so $c'_{d'}(z)=c'_{d'}(u)\ge\lambda$.
Even an empty match with $d'<\ell$ leaves the verified start
available.

On an uncharged query let $p$ be the number of selected
times through the last covered index, or zero if none.
If $p>0$, the genuine prefix of length $p$ is stored,
by the common support in \eqref{d:eq:dq-delayed-support}.
Hence the matched path has at least this length and its
representative agrees through the $p$-th selected time,
by injectivity among kept pairs. Indeed the supporting
anchors make the query class represented at every one of
these times, so equality of its code with the stored code
implies class equality. The count there is at least $\lambda$,
so $d'$ reaches that time even with spurious later fields.

Find the last selected time at most $d'$ by one predecessor
search in the menu and a table operation on the selected
indices. Continue on the gap immediately after this time,
using the first gap if there is no such time. If the desired
last covered index has not yet been reached, it lies in
that gap, since the next selected time, if present, is
beyond the last covered index. The remaining length shrinks
by a factor at least $k/2$ until all positions are selected.
A polynomial menu therefore takes only a constant number
of rounds. This proves the guarantee, allowing a return
beyond the covered prefix.

\paragraph{Cost.}
Including all short tables, scalar code construction,
hash selection, dictionary enumeration, repeated scans
and verification, the overhead in an epoch apart from
gathering and $O(M)$ processing is at most
\[
 O\bigl(n^{1.7}+n^{1+o(1)}
                 +|S'|(Jw)^{O(k)}\bigr)=o(N/w^A)
\]
for every fixed $A$. Here $k\log(Jw)=o(w^{.068})$.
The gathering calls have the required bound as well.
Summing the collision charges proves the exception count.
\end{proof}

\paragraph{Two choices of menu.}
An ordinary mark $t$ may be queried at $t+1$ when that
is an ordinary level. If every such depth through a horizon
$\tau$ is registered throughout its class and
$c'_\tau\ge\max\{\lambda,2^{-W}c'_\ell\}$, use $b=\tau$.
Alternatively, suppose the menu is obtained from an
inclusion-minimal family of intervals with increasing right
endpoints. Take the shallowest level of each interval in
a fixed binary search tree of the levels. These cuts are
nondecreasing. Indeed both interval endpoints are ordered,
and a reversed pair of cuts would put both cuts in the
intersection, contradicting uniqueness of the shallowest
level on each interval. Keep the first occurrence of each
cut. If a cut is registered throughout the class at the
right endpoint of its own interval, then the entire prefix
through any right endpoint $b$ is registered on $P_b(z)$,
by nesting. Thus the same search reaches every such cut
whose right endpoint meets the stated count requirement.

\subsection{Learning private intervals with a later registration depth}
\label{d:sec:dq-learn-lag}

Set $N=n^2$, $w=\lceil\log_2(2n)\rceil$ and write
\[
 \rho=2^{-\lceil w^{.03}\rceil},\quad
 p'=2^{-\lceil w^{.068}\rceil},\quad
 B=\lceil w^{.047}\rceil,\quad
 H=2^{\lceil w^{.08}\rceil},\quad
 F=\lceil w^{.9999}\rceil,\quad k=\lceil w^{.00002}\rceil.
\]
Use the ordered valid anchors $S'$ of density $p'$ obtained
by stride thinning from density $\rho$. Write $c'_t,c'{}^+_t$
for their exact and padded counts, taking $c'{}^+_0=c'_0$
and $m^+_0=m_0$ at the root. Use
\[
 X_t=\lfloor\log_2\max(1,c'_t)\rfloor,\qquad
 Y_t=\lfloor\log_2\max(1,c'{}^+_t)\rfloor,\qquad
 \theta(z)=\max\{t:c'_t(z)\ge\lambda\},\qquad
 \lambda=2p'H .
\]
Round $\lambda$ up if necessary. A missing threshold uses
the small-count case. The hypotheses are as follows.
\begin{enumerate}
\item Except for at most $N/w^{D_0}$ records, every
$t\le\theta(z)$ has $m_t(z)\ge H$,
$0.8p'm_t(z)\le c'_t(z)\le1.2p'm_t(z)$, and $X_t,Y_t$
have error $O(1)$ from $\log_2(p'm_t),\log_2(p'm_t^+)$
respectively. Call records with these properties reliable.
We seek a guarantee for a target only if
$\log_2(m_t^+/m_t)\le B$ at every such depth.
This last condition is not imposed on trainers.
\item Each operand has a list of at most $q=w^a$ numerical levels.
Ignore any terminal index mark here.
Outside a set of at most $N/w^A$ valid records,
each pair first differing at a numerical level has that level
on at least one of its four operand lists.
Use the aggregate estimate, class discrepancy, and one-sided
access of the preceding sections. We specify below the
precise consequences needed for this search.
\end{enumerate}

The reliability estimate follows from the exact class estimates
and \eqref{d:eq:dq-cal-padded} in
Section~\ref{d:sec:dq-calibration}, using the accuracy exponent
$D_0+1$. A qualifying depth has $m_t\ge p'H/4$ even before
the estimates, by counting the qualifying anchors. The
factor $p'$ cancels in all differences of logarithms.

\begin{lemma}[Adaptive private times]\label{d:lem:dq-learn-lag}
Fix a desired exponent $J>0$, with the mark and reliability
accuracies chosen in the order specified below. All queries
are on valid records with a defined threshold. The verified
output and time bound hold even for queries violating the
ratio promise. The error bound concerns only reliable targets
satisfying the padding and ratio promises. A query at
$z=(i,j)$ has a verified witness in $S'$ at
depth $a_0\le\theta(z)$ and is promised
\[
                   c'_{a_0}(z)/c'_{\theta(z)}(z)\le2^{C F}
\]
for an absolute constant $C$. A verified start $(a,v)$
with no threshold guarantee is first clipped to
$a_0=\min(a,\theta(v))$. If $a>\theta(z)$ then
$a_0=\theta(z)$ by the shared path. If $a\le\theta(z)$
the clipping leaves it unchanged. Given several verified
starts it suffices to use the deepest clipped one, since
the exact counts do not increase with depth.
For each query we supply a verified witness at depth $d$
between $a_0$ and $\theta(z)$, allowing the original witness
as answer. A subsequent test may
request feedback for any query. For at most $O(N/w^J)$
of the requests for feedback from targets satisfying the
promises, the returned depth $d$ fails
\[
                 c'_d(z)/c'_{\theta(z)}(z)\le 2^{100 B}.
\]
There is at most one query per record in a run.
The construction is deterministic in $O(N)$ time and uses
a polynomial number of panels in $w$. Within each panel
the queries are processed before its feedback.
Each feedback needs $\theta(z)$ and an anchor in
$S'\cap P_{\theta(z)}(z)$. Given this pair, identifying the training
interval takes $O(\log w)$ time. Charges for missing initial
witnesses, padding failures, or violations of the initial
ratio concern only their own queries.
\end{lemma}

\begin{proof}
Take $A>J+10$ in the private-list hypothesis.
Once the resulting degree $a$ is fixed, choose
$\eta=w^{-2a-J-10}$, and take the pilot accuracy exponent
$D_0$ sufficiently large that $w^{-D_0}/\eta\le w^{-J-4}$.

\paragraph{Candidate intervals and feedback.}
For each operand list make all nonempty intervals
$I=(u-1,b]$ with both $u$ and $b$ on this list,
including singletons. Take the cut $t(I)$ to be the
shallowest time in $I$ as in Corollary~\ref{d:lem:dq-lag-register}.
An interval becomes permanently active at the first panel
boundary at which its owner has assigned at least
$\lceil\eta n\rceil$ feedback records to it. Only assign an interval on which
the observed counts pass the tests
\begin{equation}\label{d:eq:dq-lag-observed}
     b\le\theta(z),\qquad
     Y_b-X_b\le2B,\qquad X_{u-1}-Y_b\ge6B .
\end{equation}
Apply these tests on every assignment, regardless of the
initial ratio or padding. On a reliable record with $b\le\theta(z)$,
$X_{u-1}-Y_b=h_*^z(I)+O(1)$, so every assignment on such a
record witnesses $h_*^z(I)\ge 2B$ for large $w$.

Exclude from the guarantee the owners with at least
$\eta n/2$ unreliable records. They account for
$O(N w^{-D_0}/\eta)$ records in the two orientations.
On every other owner each active interval has at least
$\eta n/2$ distinct opposite indices with valid records
and the indicated true padded loss. Use
Corollary~\ref{d:lem:dq-lag-register} with threshold $\eta/2$
and accuracy exponent $J+3$, in its static version on
all potential intervals. This signing and all registrations
can be computed before any activations.
Indeed the defining witness-count condition uses the true
loss on a fixed interval, independently of whether it will
be activated. Projecting the exceptional incidences to
records therefore covers even activations chosen after
inspecting earlier answers, without another union bound.
For a reliable target $z$ on the remaining owners,
$b\le\theta(z)$ gives $m_b(z)\ge H$. Thus outside $O(N/w^{J+3})$
additional records, for every active $I$ on either owner with
$b\le\theta(z)$, the time $t(I)$ is registered at every anchor
in $P_b(z)\cap S'$. No positive loss on $I$ is required of $z$.
All these exclusions are solely for the analysis.

\paragraph{Searching the active intervals.}
For each owner keep the inclusion-minimal active intervals
as its search menu, without erasing other activations.
In order of increasing left endpoints the minimal intervals
have strictly increasing right endpoints. Their cut times
are nondecreasing: if a later cut were strictly earlier as
a time, both cuts would lie in both intervals, impossible
by uniqueness of the shallowest time. For repeated cut
times keep just the earliest right endpoint.

Discard times at most $a_0$ during lookup. In each menu
every cut whose retained right endpoint is at most $\theta(z)$
now satisfies the covered-prefix hypothesis
\eqref{d:eq:dq-delayed-support} of Lemma~\ref{d:lem:dq-delayed},
taking $b=\theta(z)$ and using the initial ratio promise,
with the constant in its width adjusted for rounding.
Indeed the class at $\theta(z)$ lies in all the preceding
witness endpoint classes. Invoke that lemma and let $d$ be
its returned depth. Apart from its stated exceptions, no
active interval on either owner can lie wholly in
$(d,\theta(z)]$. Such an interval would contain a minimal
one with cut after $d$, and the retained occurrence of
this cut has a right endpoint no later than the minimal
one's endpoint. This would contradict the search guarantee.

\paragraph{Finding an interval on failure.}
Precompute for each anchor $v\in S'$ its threshold depth
and the two integer staircases $X,Y$ as in
Section~\ref{d:sec:dq-calibration} in $|S'|\poly(w)$ time.
Where $X$ does not drop, $Y$ equals $X$ since the padded
count lies between successive exact counts. For a feedback
record the supplied anchor $v$ agrees through $\theta(z)$.
Both staircases of $z$ up to this depth are thus the ones at
$v$, since also the padded class is determined by the
exact class at its endpoint. If a maximum-agreement anchor
with agreement $h$ is provided instead, use
$\theta(z)=\min(h,\theta(v))$. There is no matching anchor
above $h$, and through $h$ the two paths coincide.

Apply Lemma~\ref{d:lem:dq-unmarked} with $R=4B$ and at most
$2q$ marks per record. Apart from
$O(N/w^A+Nw(q+1)2^{-4B})$ targets, every interval on
which the true log loss is at least $4B$ contains a mark
from one of the target's two operands.
Consider an unexcluded reliable target with the padding
guarantee. If the claimed final ratio fails, then
$X_d-X_{\theta(z)}\ge90B$ by rounding the two logarithms.
Starting at $d$, take the shortest interval ending by
$\theta(z)$ with $X$-drop at least $8B$, repeating from
its end for at most five intervals. Stop immediately if
the final step has drop at least $8B$ and use this singleton. It contains a mark
by the true loss estimate. Otherwise each of the first
five successive intervals has drop less than $16B$,
so all five exist and each contains a mark. Choose one
mark per interval, and one of its two owners when both
are possible. One owner occurs at least three times.
Take $u,b$ to be its first and last chosen times.
The interval $(u-1,b]$ contains the whole interval of
the middle chosen mark, so its $X$-drop is at least $8B$.
Use $u=b$ in the singleton case. The padding promise gives
$Y_b-X_b\le2B$, so in either case the proposed interval
passes \eqref{d:eq:dq-lag-observed}. Assign the feedback
record to this interval. It was inactive at search time
because it lies wholly in $(d,\theta(z)]$.

Run the same bounded procedure on every feedback request.
If the next $8B$ drop cannot be reached by $\theta(z)$ before
five intervals have been obtained and no singleton has been
selected, make no assignment. Also leave a request unassigned
if a required test fails, a mark is missing, or the proposed
interval was active at panel entry. Each lookup is a predecessor or successor in an
array of length $\poly(w)$, or a direct table access by
the obtained endpoint positions. Thus it takes at most
$O(\log w)$ time by binary search, or $O(1)$ using
Lemma~\ref{d:lem:dq-menu}, which we use when charging
arbitrarily many feedback requests. All needed lists and
staircases are fixed before the first panel.

\paragraph{Panels and accounting.}
Split each side into consecutive parts of size at most
$\lfloor\eta n\rfloor$. Process each product of parts as
one panel in a fixed order, ignoring missing queries.
We may further intersect these panels with the epochs of
another adaptive procedure, finishing all intersections
in the current epoch before starting its next epoch.
Use the active intervals at the start of the panel
throughout that panel. Request feedback only for records
of that panel, and perform activations before the next one.
Before any further intersections there are
$O(\eta^{-2})=\poly(w)$ panels, and after them there
are still polynomially many.
Each owner has at most $\eta n$ records in a panel.
Consequently at most $2\eta n+1$ records are ever assigned
to each interval before or during its activation, including
all simultaneous assignments. Over the $2n$ owners and at
most $q^2$ intervals each, these charges total
$O(N\eta q^2+nq^2)=O(N/w^J)$.
Every genuine ratio failure receiving feedback outside the
earlier exceptions incurs this charge. No charge to all
future users of a trained interval is necessary.
Registration is simultaneous over the polynomial number
of panels. In the time bound of Lemma~\ref{d:lem:dq-delayed}
choose the exponent on the per-panel overhead larger than
the degree of their number. Rebuilding the menus by scanning
the $n\poly(w)$ candidates in each panel also fits the bound.
This proves the claim, with the cost of supplying the nearest
anchors or supplying the threshold witnesses charged separately.

\paragraph{Interface to the residual search.}
For $P=2^{\lceil w^{.095}\rceil}$ the successful ratio gives
$c'_d(z)\le P c'_{\theta(z)}(z)$, the sufficient condition
\eqref{d:eq:dq-gate-test} of Lemma~\ref{d:lem:dq-gate}.
Accordingly request feedback once the residual certification
rejects all proposed candidates, unless the flag has
already been assigned to an earlier search. Then ratio failure is
necessary on a query with the initial promises, apart from
the independently charged residual exceptions. By that
lemma, the flagged queries in each panel receive both an
exact cutoff and the required feedback witness, with
$O(N+U\log w)$ total work for $U$ flags. Charging the
flags separately by their causes gives linear total work
whenever the independent exceptions and unpromised queries
sum to $O(N/\log w)$ and $J>0$.
\end{proof}

\section{Verifying the proposed class and finding small groups}\label{d:sec:verify}

Lemma~\ref{r:lem:fresh-finish} used two comparisons to validate a
rank estimate after the search. Our output here is a class. The
pivot search must identify its exact place among the other classes,
including the case in which it contains no sampled record.
A failed certification also requires the true depth used by the
feedback calculation. We prepare the pivot operations first.

\subsection{Deterministic calibration on prescribed incidences}
\label{d:sec:dq-fresh-calibration}

Here $w=\lceil\log_2(2n)\rceil$ and $N=n^2$. The following
calculation uses large exact linear combinations of one
positive unit. Their construction and decoding are charged.
Take the unit to be the real constant $1$ of
Section~\ref{sec:model}, also on panels with only zero inputs.

\begin{lemma}[Two sums per group]\label{d:lem:dq-fresh-histogram}
There are at most $n^{1+o(1)}$ indexed vectors
$V_i\in\mathbb Z_{\ge0}^d$ with $d=n^{o(1)}$, each entry
using $O(w)$ bits. For each group $g$ give two lists
$I_g,J_g$ of indices and a nonnegative $O(w)$-bit
integer weight $a_g$. The total list size is $L=O(N)$.
Ignoring groups with an empty list, one can compute all
\[
          F_t=\sum_g a_g
                \left(\sum_{i\in I_g} V_i(t)\right)
                \left(\sum_{j\in J_g} V_j(t)\right),
                 \qquad t=1,\ldots,d ,
\]
in deterministic time
$O(L+\sum_g\log(2+a_g)+n^{1+o(1)})$, with multiplicities.
\end{lemma}

\begin{proof}
Choose $B=2^{Cw}$ with $C$ a sufficiently large fixed
integer. All intermediate digit sums below are polynomial
in $n$, by $L=O(N)$ and the bounds on weights and entries,
so they are below $B$. With a positive real unit $u$
prepare
\[
              P_i=u\sum_{t=1}^d V_i(t) B^{t-1}
\]
by doublings and additions, in $n^{1+o(1)}$ work.
Form
\[
        G_g=a_g\sum_{i\in I_g}P_i,\qquad
        S_j=\sum_{g:\,j\in J_g}G_g
\]
using one real addition per list incidence and ordinary
doubling and addition for each $a_g$. The second formula
also counts repeated incidences. Decode only the
$n^{1+o(1)}$ numbers $S_j$, by comparisons and
subtractions with doubled units in decreasing order.
Each needs $O(wd)$ operations. There is no carry between
digits, and the desired $F_t$ is the sum over $j$ of
$V_j(t)$ times the $t$-th decoded digit of $S_j$.
The final arithmetic uses only word integers. No
multiplication or bit operation on exact real registers
is used.
\end{proof}

\begin{lemma}[Simultaneous time fingerprints]
\label{d:lem:dq-fresh-calibration}
Fix $0<\nu<\mu<1$. Let there be $n^{1+o(1)}$ menus
of at most $q=2^{O(w^\nu)}$ time identifiers each,
from a universe of $n^{1+o(1)}$ times.
For group $g$ give a list $U_g$ of at most $2^{O(w^\nu)}$
time identifiers and $m_g$ explicit requests, each specifying
at most two menus. Assume $\sum_g |U_g|=O(N)$ and
$M=\sum_g m_g=O(N)$. For any fixed $J>0$ there is a
deterministic construction taking $O(M+\sum_g |U_g|+n^{1+o(1)})$
time with the following guarantee. Except on at most
$M/w^J$ requests, one common $O(w^\mu)$-bit fingerprint
is injective on the distinct times in $U_g$, and distinguishes
each of those times from every different entry of both
specified menus. The chosen fingerprints are returned on
all times. No distributional assumption is made on the
requests or groups.
\end{lemma}

\begin{proof}
Take a field with $R=2^{\lceil w^\mu\rceil}$ elements.
A representation can be constructed by exhaustive
irreducibility testing in $n^{o(1)}$ time. Let $h_s(x)$
evaluate at $s$ the polynomial with coefficients the
successive $\log_2 R$-bit digits of the integer $x$, using
common padding. Distinct times collide for at most $O(w)$
seeds by the root bound.

For each menu index $i$ use the histogram
\[
           V_i(s,b)=\#\{x\text{ in menu }i:h_s(x)=b\}
\]
with multiplicity. Include a singleton menu for every
time identifier. There are $R^2=n^{o(1)}$ coordinates,
and all these vectors take $n^{1+o(1)}$ time to prepare.
Write $A_g$ for the sum of singleton vectors in $U_g$
and $B_g$ for the sum of the menu vectors in the requests
of $g$. Minimize over $s$ the score
\[
           \sum_{g,b} \left(
               m_g A_g(s,b)^2 + A_g(s,b)B_g(s,b)\right).
\]
All scores are obtained by two uses of
Lemma~\ref{d:lem:dq-fresh-histogram} and summing the returned
values by seed. Empty-request groups are ignored and
$\sum_{g:m_g>0}\log(2+m_g)=O(M)$.

The contribution of pairs of equal times is independent of
the seed. The remaining terms have mean at most
\[
   \frac{O(w)}R\sum_g
            m_g\bigl(|U_g|^2+2q|U_g|\bigr)
          \le M\,2^{-\lceil w^\mu\rceil+O(w^\nu)}
\]
over all seeds. A collision between distinct times of $U_g$
costs at least $m_g$ of these terms, and any request losing
the second guarantee contributes at least one. The minimizing
seed gives the asserted result.
\end{proof}

\subsection{Deterministic preferences from two private-list accuracies}
\label{d:sec:dq-fresh-preferences}

Let $N=n^2$ and $w=\lceil\log_2(2n)\rceil$.
Consider $O(w)$ families of pairwise disjoint valid scalar
classes. Each class has an ordered set of valid pivots.
Only classes with at least one pivot need be supplied to training.
With no pivots, an insertion request returns the unique gap. Its
compressed pivot trie is defined by the nested equivalences
with a final split for index ties. Order, prefix tests and
child keys are as in the static refinement.
Assume at most $E\le n^{2-\delta}$ invalid records for a
fixed positive $\delta$. Let $B>0$ be a fixed desired
accuracy exponent. The following construction assumes the
polynomial-rate version of the private-list hypothesis of
Section~\ref{d:sec:dq-anchors}. In particular, at any specified
fixed accuracy $N/w^J$ a list length $\operatorname{poly}(w)$
is allowed, with degree possibly depending on $J$.

\begin{lemma}\label{d:lem:dq-fresh-preferences}
There are fixed private-list accuracies and a constant $A$
such that when the total pivot count is at most $N/w^A$ the
following is possible in deterministic time $O(N)$, given
the corresponding lists. Use the union of two of the
private-list families as the query marks, including a
universal mark at the terminal depth. At every pivot branch
choose one preferred pivot child. With at most $O(N/w^B)$
record--class exceptions, each valid record in a class
agrees with this preference at every branch at which it
takes an actual pivot child but does not mark the split.
The preferences and the lists remain fixed during searches.
The exception estimate is unchanged if further marks are added.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{d:lem:dq-fresh-preferences}]
Take a first list system, with at most $q_0=w^{a_0}$
marks per record and an exceptional set
$E_0\subseteq V$ of size at most $N/w^{B+5}$.
Choose $c>a_0+15$ and put
$\eta=2^{-\lceil c\log_2w\rceil}$.
Take a second list system with
\[
          |E_1|\le N/w^{c+a_0+B+15}.
\]
The length $q_1$ of this system is allowed to be an
arbitrarily large fixed polynomial in $w$. We will
never enumerate these longer lists on the sample.
Let $M_0(z,t)$ indicate a first-system mark on $z$
and $M(z,t)$ a mark in either system.

Construct a training sample of nominal density $\eta$.
For every disjoint collection of at most $O(N/w^A)$ scalar
classes, using any one of the preceding selectors in each
class, its summed absolute count errors shall be at most
\[
                  \Delta=\eta N/w^{B+a_0+8}.
\]
Use the polynomial rates and the rectangular-selector
extension of Lemma~\ref{d:lem:dq-anchor}. For each time and each
of $M_0,M$ the marking test is a union of the rows and
columns marking that time. Include both side sets and their
paired rectangle. Their incidence per operand is polynomial
in $w$. By inclusion--exclusion, also allowing subtraction
from the full selector, all required discrepancy sums are at
most
\[
         O\left(\sqrt{(N/w^A)Nw^{K_0}}+N/w^{d_0}\right)
\]
for any specified $d_0$ and a fixed $K_0$ independent of $A$.
Take $d_0>c+B+a_0+10$, then take $A$ sufficiently large.
This application uses two additional private-list families
at polynomial rates. Their lengths have no influence on $c$.

Within each family of classes add one copy of every pivot to
the training records, tagged even if it was already sampled.
We shall count these extra records separately for each family.
Terminal times are universally marked, so choose any pivot child and omit these splits from
the following training and error calculations.
This changes the disjoint error sum by at most the total
pivot count. Invalid training records can be discarded if
known or treated as follows. In each family assign a record
to at most one root class by the neighboring-representative
test. For a record in a class use its true order to locate
the neighboring pivots and the maximum agreement depth
with them. Assign it to the corresponding pivot path through
that depth, using a single such pivot as witness, with
deterministic choices and clamping on malformed results.
Every valid record is assigned correctly by convexity.
Thus a vertex or a pivot child receives exactly the valid
sample records in its scalar class, plus extra pivots and
possibly some invalid records following consistent truncated
paths. Disjoint classes charge a given invalid record at
most once per family. Enlarging $\Delta$ by a factor two
absorbs these perturbations for sufficiently large $A$.
Write $s(C)$ for the resulting training count in a class,
and $s(C,H)$ for the count under selector $H$.

\paragraph{Which vertices to train.}
Consider the scalar class $U$ just before a pivot branch
of time $t$, and each pivot child class $J$ just after it.
The assigned training records of the children are disjoint
subsets of those at the parent. Some records of $U$ might
follow no pivot child.
If there is a child $J$ with
\[
 s(J)>s(U)/2,\qquad s(J,\{M_0(\cdot,t)=0\})>s(J)/2 ,
\]
choose that child as preferred, and call this branch automatic.
At every other branch, called trained, choose the child
maximizing $s(J,\{M(\cdot,t)=0\})$, using deterministic ties.

On every pivot path the number of trained branches is
$O((q_0+1)w)$. A step into a child of at most half the
parent sample count occurs $O(w)$ times by halving, since
sample counts are nonincreasing and positive on pivot
classes. At a remaining trained step the chosen path child
has at least half of its training records first-system
marked at that split time. Group the parent counts by dyadic
size. Within one bucket the largest parent contains all
these training records, and at each such step more than
one eighth of that largest count must be marked. Since the
times on the path are distinct and a record has at most
$q_0$ marks, there are at most $8q_0$ such steps in a bucket.
There are $O(w)$ buckets. Every assigned path is a truncated
pivot path and has the same bound.

\paragraph{Implementation.}
Each assigned record ends its path at the last visited node,
including an extra unary node at each actual child depth
if necessary. Find this place by binary lifting, in $O(w)$
operations after choosing the witness pivot. Store the
records in depth-first order of these places so each vertex
and each pivot child has one training interval. At each
record enumerate only first-system marks, sorting the
resulting $(t,\text{position})$ pairs. Range counts by binary
search give all automatic tests. For the trained vertices
scan their child intervals, testing each operand's mark
membership by direct lookup at the single specified time.
The preceding depth bound limits the total number of
scanned positions in one family to
$O((q_0+1)w(\eta N+\sum_C p_C))$, where $p_C$ counts
pivots in the given root classes. The two unweighted
mark membership tables take $n\operatorname{poly}(w)$ time.
All sample work fits $O(N)$ by $c>a_0+15$, and a polynomial
in $w$ per pivot fits by increasing $A$.

\paragraph{Errors on automatic branches.}
Exclude $E_0\cup E_1$. Suppose some remaining record takes
a nonpreferred actual child at an automatic branch and is
unmarked. Then every first-system unmarked valid member of
the preferred child $J$ belongs to $E_0$, by the first
pair guarantee. Take the maximal offending parents $U$ of
one family. They are disjoint, as are the respective chosen
children. Since $s(J,\{M_0(\cdot,t)=0\})>s(U)/4$, the two
discrepancy estimates give
\[
            \eta\sum_U |U|
                      \le 4\eta |E_0|+O(\Delta).
\]
All records affected below these parents are covered.

\paragraph{Errors on trained branches.}
Organize the trained vertices by their ordinal among trained
vertices on a pivot path. Vertices of the same ordinal have
disjoint parent classes, so their child classes are also
disjoint. Fix one ordinal. At a branch where an unmarked
record outside the exclusions takes a nonpreferred child,
all such records take the same child $J$, by the
second-system pair guarantee. In particular every valid
unmarked training member of the preferred child lies in $E_1$.
By maximality of the preferred count, the sum of training
unmarked counts in the corresponding $J$ is therefore
at most $2|E_1|+E$. This includes the extra pivot copies,
with any one record occurring at most twice in the family.
Apply the discrepancy estimate to these $J$ with their own
unmarked selectors. The number of affected records is at
most
\[
              (2|E_1|+E+O(\Delta))/\eta .
\]
Summing over $O((q_0+1)w)$ ordinals and $O(w)$ families,
and adding the automatic charges and original exclusions,
gives $O(N/w^B)$. The choices remain valid for any subset
of requests and any additional marks, since unmarked
departures can only be removed.
\end{proof}

\subsection{Searching almost linear total numbers of pivots}
\label{d:sec:dq-fresh-tournament}

Use $0<\nu<\mu<1$ with $2\nu+\mu<1$ and fix
$0<\gamma<.004$ so that $2\gamma+2\nu+\mu<1$.
Write $k=\lceil w^\gamma\rceil$. The intended application has
$\nu=.095$ and $\mu=1/8$.
Consider the families of scalar classes of
Lemma~\ref{d:lem:dq-fresh-preferences} with
$p_C\le2^{O(w^\nu)}$ ordered valid pivots per class.
There is a constant multiplicity of requests per valid
record--class incidence. Each request names its class.
All pivots and valid requests assigned to a class are members
of it. Comparisons, prefix lengths and ordered child keys are
available in constant time. Numerical prefix classes are
nested and convex with the terminal index split appended.
Assume the polynomial-rate private-list hypothesis and the
discrepancy construction used in
Lemma~\ref{d:lem:dq-fresh-preferences}.

\paragraph{Sparse scalar target requirement.}
For each group we will supply $p_C\operatorname{poly}(w)$
targets consisting of a pivot record and an endpoint depth.
Names at one depth must be constant within valid target
classes and distinct between them. The one-sided operation
of Lemma~\ref{d:lem:dq-epoch-gather} at widths
$O(w^\mu)$ is needed on up to $O(k^2)$ arbitrary private
depths per request, over a bounded number of batches.
Lemma~\ref{d:lem:dq-static} together with
Lemma~\ref{d:lem:dq-epoch-gather} gives this operation.

\begin{theorem}[Deterministic pivot searches]
\label{d:thm:dq-fresh-tournament}
For any fixed $B>0$ one can choose the private-list
accuracies and then $A$ sufficiently large so that when
$\sum_C p_C\le N/w^A$ and the sparse scalar requirement
holds, all $O(N)$ requests can be answered in deterministic
$O(N)$ time. Except for $O(N/w^B)$ requests the result
is a pivot of maximum agreement together with the correct
depth of agreement. If the insertion gap in the pivot
order is wanted instead, it can be recovered and verified
in the same total time, including exact comparison fallback.
We omit empty pivot sets.
\end{theorem}

\begin{proof}
Make the marks and preferred children of
Lemma~\ref{d:lem:dq-fresh-preferences}, with exponent $B+2$.
Apply Lemma~\ref{d:lem:dq-fresh-calibration} to the numerical
and terminal times of every pivot branch as the listed keys,
and the marked times of the operands as their private menus.
Use exponent $J=B+2$ here also, with the requests of the theorem. A query receiving both guarantees
can recognize any given pivot split time from its short
fingerprint if the time is marked. It can also certify that
the time is unmarked. All later uses of these two properties
are simultaneous for such a query.

\paragraph{Sparse endpoint records.}
Use the binary subdivision of the split times, with the
usual padding and clipping. An interval $I=[a,b]$ has
a start entry for each pivot class of depth $a-1$ with some
pivot branch of split time in $I$ below it. Include an end
entry for every pivot class at depth $b$ under that start
class. An entry stores a representative leaf. Emit these
entries by iterating over the adjacent pairs of pivots with
first difference $t$, the $O(w)$ intervals containing $t$,
and the representatives of both sides of the adjacent link.
Every required end class is adjacent to another end class
under the same start, so it is included. Deduplication uses
prefix tests or the target names. Also emit a child entry for
every pivot child of each actual branch, tagged by the branch
and storing its leaf interval. The targets consist of the
representatives at all these endpoint and child depths.
Their total count is $O(\sum_C p_C w)$. In particular
one does not replicate every pivot at every other pivot's
branch times.

\paragraph{Weak replies.}
Use the collision rule of Lemma~\ref{d:lem:dq-multiplier}
at width $b=\lceil w^\mu\rceil$ twice. In the first application
put all tagged endpoint records of each pivot group into one
hash group and use a single common multiplier over all those
groups. In the second application put all child records of each
pivot branch into one hash group and use a single common
multiplier over all those branches.
For the first key concatenate the interval identifier and
endpoint type with the name. For children use the name alone
and keep the local branch number as an exact tag.
Let $m_C$ be the input request count for pivot group $C$
before any probes. Give each of its endpoint keys and
every child key at each of its branches weight $m_C$.
Omit groups with $m_C=0$. Discard every pivot group touched by any marked
collision in either application, returning an arbitrary pivot
of that group and its actual agreement on all its requests.
The number of their requests is at most
\[
             N\,2^{-\lceil w^\mu\rceil+O(w^\nu)}
                         =O(N/w^{B+2})
\]
by the per-group key count. All lookups use
exact leading fields of width $b$, with a modulus length
$m=O(w)$ large enough for every tagged key and the width.
For the endpoint application, expand each owner's menu
by all states of its list reduction below and, in each state,
all probed nodes with both start and end tags. This gives
only $\poly(w)$ positions per owner. At each ordinary position
use the shifted interval and endpoint-type identifier as the
owner addition of Lemma~\ref{d:lem:dq-epoch-gather}. In the
child application use the original numerical marks with
zero owner addition. Each call uses the common multiplier of
its application, so the numerical fields are exact.
Apply the same operation at the root and terminal level
using their constant and index-pair names.

A weak lookup returns the representative or interval of the
unique matching key, with an arbitrary answer or miss if
there is no such key. All hits on stored classes are exact.
We do not test activity, and allow arbitrary spurious hits
on absent interval identifiers as well as absent names.

\paragraph{Comparing the agreements of many supplied leaves.}
We describe a deterministic operation on $O(k)$ supplied
pivot leaves for each query $z$, whose choices may depend on
earlier lookups. It returns a supplied leaf with maximum true
agreement for any query receiving the stated guarantees.

For each pair $u,v$ of distinct supplied leaves find their
first split and the local number of its pivot branch. This
is a range minimum query for the times of first difference
on the adjacent links between them. Ties give the same
branch. Store a table for all starts and power-of-two
lengths of adjacent subarrays, using $O(p_C\log(2p_C))$
entries. Each entry gives the minimum in local time rank,
the branch number, its calibrated split-time fingerprint,
and the leaf interval of its preferred child. Two overlapping
power-of-two subarrays give the required result using only
these short fields.

For a pair with split time $t$, a longest-agreement decision
is necessary only if the two agreements differ. In that case
$z$ takes one of their two actual children at $t$, agreeing
longer with the leaf below that child. If $z$ does not mark
$t$, the preferred child is the right one. If it marks $t$,
recover the corresponding menu position by the calibrated
time fingerprint and submit the child lookup of the name at
that position. On unequal agreements the reply is genuine.
In either case the child interval distinguishes the winner
whenever a decision was necessary. Otherwise either winner
is allowed. Resolve misses, malformed replies and choices
outside both children deterministically, always choosing one
of the two leaves. All these pair decisions suffice for a
tournament on the supplied leaves, since each individual
decision selects a maximum of its pair. A deterministic
tournament bracket is permitted also in case of tied
agreements. The common length of the winning leaf itself is
evaluated by the full scalar operation.

For the simultaneous menu position lookups, enumerate per
operand all $O(k^2)$-tuples of fields of $O(w^\mu)$ bits.
This costs $n2^{O(k^2w^\mu)}\operatorname{poly}(w)=o(N)$.
At each argument report the position of a matching time or
absence. A query uses the tables of both its operands, taking
either position on a double hit. All needed positions and
absences are correct by the calibrated incidence guarantee.
Thus even when a leaf came from a completely spurious hit the
comparison method applies to it as a genuine pivot.

\paragraph{Reducing the marked lists.}
Recognize queries equal to pivots by a radix join on pivot
group and index pair. These have their answers immediately.
Take a query distinct from the pivots. Let $h$ be its
greatest agreement with any pivot. A time $t\le h$ is
\emph{followed} if the class of the query just before $t$
has at least two pivot children. All followed branches lie
on every pivot path attaining $h$. Keep one pivot and its
actual agreement $d$, initially using any pivot. Maintain
one candidate set $C_i$ in each of the two private lists,
initially the complete list. Its invariant is that every
followed time marked in this list and above $d$ is in $C_i$.

Probe both lists in every round. For a set of $s>k$ remaining
times use the following family of at most $k+1$ dyadic nodes.
Count the candidate times at leaves. Materialize only
the root and paths to these candidates, treating missing
siblings as having count zero. The $O(1+sw)$ represented
nodes per state can be generated in $\poly(w)$ time
by sorting depth and prefix pairs. Process nodes from
the bottom up, selecting a node and returning zero whenever
the accumulated count reaches $r=\lceil s/k\rceil$.
An unselected node returns its count. Also select the root
if necessary. The \emph{residue} of a selected node is its
interval minus the maximal proper selected subintervals.
The residue has at most $2r$ candidates, since each child
passed less than $r$. The selector count bound follows
because each selection except possibly the last consumes
at least $r$ new times. For a set of $s\le k$ simply
take all its singleton intervals. Submit both weak endpoint
probes of every selected interval.

Use the tournament on all returned representatives together
with the retained pivot. The number of leaves is $O(k)$.
Compute the winner's actual agreement and replace the
retained pivot and $d$ only if that agreement is at least
$d$. Thus $d$ never decreases, even on a query lacking
one of the guarantees.
For each list with any followed candidate still above $d$,
all such candidates are now in \emph{one} selected residue.
To prove this, take their last time $t_*$ and the minimal
selected node $I$ containing it. Its start lookup is genuine
because a followed split occurs in $I$. Thus $d$ is at least
the depth just before $I$. Any proper selected descendant of
$I$ containing an earlier followed candidate and disjoint
from $t_*$ ends strictly before $t_*\le h$. Its end lookup
is therefore genuine, making $d$ at least that endpoint.
No such earlier candidate can still remain above $d$.
For singleton probes every followed time has a genuine end
lookup, so that case has no remaining followed candidates.

To identify one residue for the update, find the class of
the retained pivot at $d$ in its pivot tree. Its preferred
continuation gives another leaf, whose actual agreement
$d'$ is at least $d$. Keep this leaf and replace $d$ by
$d'$. If $d'<h$, the next time $t=d'+1$ is a followed
branch with a child different from the preference. It must
be marked on at least one operand. In particular one list
with $s>k$ has $t$ in its current set. Find such a list
and replace only its current set by the candidates in the
selected residue containing $t$. The preceding argument
proves the invariant. If no such list is found we must
already have $d'=h$. Even if $d'=h$ but such a list is
found, arbitrary further reductions cannot cause a loss
because all subsequent tournaments retain the current pivot
among their candidates.

Every reduction on a list with $s>k$ leaves at most
$2\lceil s/k\rceil\le 4s/k$ candidates. Hence after a bounded
number of rounds we have maximum agreement. Precompute the
states of each list by branching over the possible chosen
residues. There are at most $k+1$ choices per reduction
and $O(1+\log_k q)$ reductions within a list, where $q$
is the fixed polynomial list length bound. Thus per owner
the entire tree, including the endpoint menus and every
transition, has polynomial size in $w$. In particular one
can tabulate for every state the transition or absence for
each actual candidate time, using direct addressing.
The menus are determined by the lists alone.

\paragraph{Implementation and accounting.}
Find the preferred continuation at a requested prefix by
joining adjacent pivot links in decreasing agreement depth,
as in the static refinement. Complete equal-depth joins
before answering. The component is a compressed pivot vertex
or a singleton, so one stored continuation suffices. Explicit
small-to-large relabeling uses $O(\sum_C p_C\log(2p_C))$
work over a sweep apart from the radix sort and the queries.
This is a bounded number of sweeps. Building the pivot tries,
all dictionaries and all range minimum tables takes a fixed
polynomial in $w$ per pivot, including the construction of
the ordered child keys and continuations.

For packed local work set $B_*=2^{\lceil D w^\nu\rceil}$
with $D$ large enough that $p_C\le 2^{D w^\nu/2}$. Divide the
$m_C>0$ requests of class $C$ into batches of $B_*$, allowing
only the last batch to be shorter. Copy the local tables
once per batch. Since $\lceil m_C/B_*\rceil\le1+m_C/B_*$,
the sum of pivot counts including copies is
$O(\sum_C p_C+N2^{-D w^\nu/2})$.
All ranks, local times, branch numbers and fingerprints are
$O(w^\mu)$-bit fields. The range minimum lookups, endpoint
probes and child probes are a bounded number of local sorted
joins. A range minimum position and length can be computed
from the two packed leaf numbers. The two retrieved minima
are compared by local time rank. Each join sorts sources and
requests by the short key, copies answers by a scan and sorts
the replies back by local query and lane. Per query at most
$O(k^2)$ records are sent, requiring only $o(w)$ bits.
All local transformations, including forming pairs of leaves,
selecting range minimum positions, resolving the tournament
and preparing the operand menu accesses, are table operations
on $O(k^2(w^\mu+\log w))=o(w)$ bits. The tables cost
$2^{o(w)}$ operations by simulation. A winning leaf's actual
full identifier can be read by its local number.

For a batch of $m$ requests and $p$ pivots, the packed
bitonic sort and scan implementation has
$X=O(mk^2+p\operatorname{poly}(w))$ records and costs
\[
 O\big((1+X w^\mu/w)\log^2(2+X)\big)
        =O\big(m+p\operatorname{poly}(w)\big),
\]
since $\log(2+X)=O(w^\nu)$ and
$2\gamma+\mu+2\nu<1$. Local control for simulation of
one layer is still $o(w)$ bits, so tables using small chunks
of a word have construction time $o(n)$. The scalar
fingerprint accesses themselves use the assumed one-sided
operation on combined batches, never rebuilding the dense
source tables per group. Choosing $A$ last pays for the
fixed polynomial degrees. It suffices throughout to clip
malformed replies to bounded local states and arbitrary
pivots of the proper group. The simultaneous exceptions
of the preference, calibration and fingerprint steps sum
to $O(N/w^B)$, also covering invalid records.

For exact insertion, if necessary run this construction
with exponent $B+2$. At the first time after the reported
maximum depth use the full ordered child keys of the branch
in the corresponding parent. Sort query keys and the actual
child keys by radix sort and find insertion gaps by a scan.
For a suppressed split compare against the representative
pivot to choose the side of its entire class. Test every
proposed gap by its bracketing pivots and use comparison
binary search on any failure. Pivot queries are recognized
at the outset, and any equal-value ties use the index rule.
The fallback cost is $O((N/w^{B+2})w)=O(N)$.
\end{proof}

\subsection{Certification in an adaptive sequence of epochs}
\label{d:sec:dq-gate}

We use the valid hierarchy of Lemma~\ref{d:lem:dq-intrinsic}
including the terminal split at $L+1$. Comparisons, numerical
prefix lengths and ordered child keys take constant time.
The fixed polynomial-rate private-list assumptions of
Theorem~\ref{d:thm:dq-fresh-tournament} are in force, as are
the sparse static names and the per-epoch gathering operation
of Lemma~\ref{d:lem:dq-epoch-gather}. All lists needed to form
the preferences are fixed before processing the epochs.
Write $N=n^2$ and $w=\lceil\log_2(2n)\rceil$.

\begin{lemma}[Adaptive batches of pivot searches]
\label{d:lem:dq-epoch-pivots}
Fix the families of disjoint scalar classes and their pivots
as in Theorem~\ref{d:thm:dq-fresh-tournament}, with
$\nu=.095$, $\mu=1/8$, total pivot count $T$ satisfying
$T\poly(w)=O(N)$ for every required fixed polynomial, and at
most $2^{O(w^\nu)}$ pivots in each class. The requests may
be split over $w^{O(1)}$ adaptive epochs. In total there are
$O(N)$ requests, each record appearing at most a bounded
number of times. For each fixed $B>0$, in $O(N)$ total
deterministic time one may return a pivot of greatest
agreement in the requested class and its agreement depth,
with at most $O(N/w^B)$ exceptions. Each reply, including an
exceptional one, uses an actual pivot and its actual agreement.
Only nonempty pivot sets are queried.
\end{lemma}

\begin{proof}
Use Lemma~\ref{d:lem:dq-fresh-preferences} once, with exponent
$B+2$. Its guarantee covers all valid record--class incidences
before any choice of requests, so the total number of exceptions
is still $O(N/w^{B+2})$. Build the compressed pivot trees, the
dyadic start and end entries, the child entries and the static
scalar names of Theorem~\ref{d:thm:dq-fresh-tournament} just once.
The total target count is $O(Tw)$. The preferred continuations
and the decision states for each operand's menu are fixed as
well. Preprocessing uses $O(N)$ operations.

For an epoch of $m$ requests, rerun
Lemma~\ref{d:lem:dq-fresh-calibration} on precisely these requests
with exponent $B+2$. The time is $O(m+T\poly(w)+n^{1+o(1)})$.
Recompute both multipliers for the weak replies of
Theorem~\ref{d:thm:dq-fresh-tournament} using the current counts
of requests in the pivot groups as weights. The cost is
$O(m+T\poly(w)+n^{1+o(1)})$. The time calibration loses at most
$m/w^{B+2}$ requests. The multiplier estimate loses at most
$m2^{-\lceil w^\mu\rceil+O(w^\nu)}$ requests, since each group
has at most $2^{O(w^\nu)}$ stored keys. Both estimates concern
the actual requests of this epoch and sum to $O(N/w^{B+2})$.
They require no independence between epochs.

The local packed joins and decreasing-depth sweeps can be
run on just the current requests. More explicitly, for
$k=\lceil w^\gamma\rceil$ with $\gamma=.001$, split a
large group into parts of $2^{\lceil Cw^\nu\rceil}$ requests,
allowing only the last part to be shorter. Take $C$ so that the
group's pivot count is at most $2^{Cw^\nu/2}$. Copy the local
pivot tables once per part.
In this epoch the sum of pivot counts with copies is
$O(T+m2^{-Cw^\nu/2})$, up to rounding. In a part with
$m_0$ requests and $p_0$ pivots, the number of packed
records per join is $X=O(m_0 k^2+p_0\poly(w))$ at width
$O(w^\mu)$. The packed sorting and scanning time is
\[
 O\big((1+Xw^{\mu-1})\log^2(2+X)\big)
       =O\big(m_0+p_0\poly(w)\big)
\]
by $2\gamma+\mu+2\nu<1$. Empty parts are omitted.
In the sweeps the smaller component can be relabeled at
every merge of two pivot intervals, taking at most
$O(T\log(2+T))$ work besides radix sorting and querying.
A bounded number of joins and sweeps suffices.

For numerical menu entries, invoke Lemma~\ref{d:lem:dq-epoch-gather}
on all requests of the epoch together at each successive step.
A dyadic interval identifier and endpoint type are known from
the owner and menu position and form the additive term of that
lemma, with the appropriate shift above the static name.
Child probes use no such term. Apply the two extra blocks
of the gathering lemma at the root and terminal levels.
Each call needs $O(k^2)$
positions per request, with
$k^2(w^\mu+\log w)\log^2 w=o(w)$.
Use the lemma with any fixed exponent $D_0$ for the additive
cost $N/w^{D_0}$. No per-group reconstruction of the gather
tables occurs. Including the bounded number of steps, the
work after preprocessing is therefore
\[
        O(m+T\poly(w)+n^{1+o(1)}+N/w^{D_0})
\]
per epoch. Choosing $D_0$ above the exponent of the number
of epochs gives the total time bound. Clipping malformed
replies to an actual pivot and computing its agreement by
the full prefix operation gives the unconditional reply
property. All other claims now follow from the tournament
argument.
\end{proof}

\paragraph{The cutoff.}
Take a fixed ordered valid sample $S'$ of size $O(p'N)$,
where
\[
 p'=2^{-\lceil w^{.068}\rceil},\qquad
 H=2^{\lceil w^{.08}\rceil},\qquad
 \lambda=\lceil 2p'H\rceil,\qquad P=2^{\lceil w^{.095}\rceil}.
\]
Assume $|S'|\ge\lambda$ and put
\[
 c'_t(z)=|S'\cap P_t(z)|,\qquad
 \theta(z)=\max\{t:c'_t(z)\ge\lambda\}.
\]
For large $n$ one has $1<\lambda<P^3$.
The canonical cutoff of a valid $z$ is its first class with
at most $P^3$ anchors in $S'$, searching depths $0,\ldots,L+1$.
At depth $L+1$ each index pair is alone, so the count is at
most one even if all numerical values coincide. Thus a cutoff
exists and $\theta(z)\le L$. A class
with no anchors is allowed, as is the root when it qualifies.
These first classes are pairwise equal or disjoint by nesting.

\begin{lemma}[Certification and feedback]\label{d:lem:dq-gate}
For any fixed $B>0$, over a polynomial number of adaptive
epochs, process each valid record at most once. Supply at
most a constant number of candidates $(\ell,v)$ per record,
purporting to give $v\in S'\cap P_\ell(z)$. In total
deterministic time $O(N)$, one can return in each epoch
either the exact canonical cutoff of each record or a failure
flag. Apart from $O(N/w^B)$ records in all, a failure is
impossible when some valid candidate satisfies
\begin{equation}\label{d:eq:dq-gate-test}
                     c'_\ell(z)\le P\,c'_{\theta(z)}(z).
\end{equation}
In particular this covers a ratio of $2^{O(w^{.09})}$.
The flag need not distinguish the possible reasons for
failure. If the number of flagged records is $U$, one can
additionally recover their exact cutoffs and their exact
$\theta(z)$ with a matching anchor in the same epochs,
in $O(N+U\log w)$ total deterministic time.
\end{lemma}

\begin{proof}
The sparse pivot sets and their preferences are fixed in advance.
\paragraph{Fixed pivot families.}
Use all powers of two $D$ with $P^3<D<2|S'|+1$.
For each $D$ take the first class on each anchor path having
at most $D$ anchors. Keep one copy of each such class having
more than $D/2$ anchors. These full scalar classes are
disjoint for fixed $D$, with $O(w)$ families.
In a kept class $C$ use every
$\lfloor D/(4P)\rfloor$-th anchor in order as a pivot.
Every run of more than $D/(2P)$ anchors of $C$ contains a
pivot. There are $O(P)$ pivots per class, with a grand
total $T=O(w|S'|/P^2)$. Thus Lemma~\ref{d:lem:dq-epoch-pivots}
applies. Build the classes and their anchor-to-class maps
by traversing the compressed anchor trie once per $D$,
including the root when appropriate and recording the first
depth with the reduced count on a compressed edge. Precompute
in the same manner the first cutoff class on each anchor
path, storing its depth and contiguous anchor interval. Use
separate tags for these intervals and the empty cutoffs below.
At depth $L+1$ use the original index pair as the child key,
even when the panel uses different local indices.

\paragraph{Requests within an epoch.}
Recognize anchors and return their precomputed answers.
Reject malformed candidates and verify every proposed
agreement of the other queries using the actual common
length. Get the anchor interval and count for a verified
agreement by sweeping adjacent links of the sorted anchors
in decreasing common depth with all requested depths,
doing the links first at a tie. At every depth the connected
components are precisely the anchor classes, by convexity.
Use direct component labels, relabeling the smaller component
at each merge. With radix sorting the cost for $m$ queries
is $O(m+|S'|\poly(w)+n)$ per sweep.

If $c'_\ell\le P^3$, the first cutoff on the candidate's
anchor path contains $z$. Otherwise let $D$ be the smallest
power of two at least $c'_\ell$. The first class along this
path with at most $D$ anchors contains the whole class at
$\ell$, and has more than $D/2$ anchors. Use its precomputed
map to request a pivot of greatest agreement with $z$ in it.
If \eqref{d:eq:dq-gate-test} holds, $\ell\le\theta(z)$ since
$c'_\ell>P^3>\lambda$. There are at least
$c'_\ell/P>D/(2P)$ anchors in the class at $\theta(z)$.
They form a consecutive run inside the pivot class. Hence
a correct pivot answer has agreement $h\ge\theta(z)$ and
\[
                     c'_{h+1}(z)<\lambda<P^3 .
\]

\paragraph{Certifying any reported pivot.}
At the true agreement $h$ obtain the entire anchor interval
$W$ of the pivot's class by a sweep. If $|W|\le P^3$ take
the pivot's first cutoff. Otherwise find the class of $z$
at $h+1$ among the children with anchors of this parent.
Use the ordered child key relative to the first anchor of
$W$, including the terminal index key when applicable.
If the parent has several anchor children at this depth,
a radix join by branch and full child key gives its anchor
count, setting the count to zero on a miss. If the parent
has just one anchor child, the count is zero because the
agreement with the reported pivot ends at $h$. One detects
a branch from the interval endpoints, whose common length
equals $h$ exactly in the branching case.
Since $|W|>P^3$ in this case, every ancestor through
$h$ exceeds the threshold. Thus a child count at most $P^3$
certifies depth $h+1$ even for a pivot of suboptimal agreement.
For a positive count at most $P^3$ use any matching anchor's
cutoff. For a zero count identify the empty cutoff by $W,h$
and the ordered child key. This
identifier is independent of the reported pivot, because
the parent interval and its first anchor are canonical.
Reject any count greater than $P^3$.

All returned cutoffs are therefore correct. Choose any
acceptance and issue a flag only when none was obtained.
The sufficient candidate cannot be rejected unless a
greatest-agreement request was exceptional, which proves
the failure bound. The sweeps and joins over all epochs
cost $O(N)$ since $|S'|\poly(w)=O(N)$ for every fixed
polynomial. No request for a future epoch was used.

\paragraph{Recovering the flagged cases.}
Use Lemma~\ref{d:lem:dq-fallback} on the distinct flagged
nonanchors with a polynomial-length private family, fixed
throughout. Reserve this family before the trials with tolerance
at most $w^{-10}$, so its exceptional set has size at most
$N/w^{10}$ on a sufficient trial. This is a global bound, with
no assumption on the fraction of flags in that set. Since
$|S'|=O(p'N)$, the sparse size hypothesis holds for every
fixed polynomial overhead. Among the two neighboring anchors of the exact
insertion gap, including the sole neighbor at an extreme,
choose one of maximum agreement $h_*$ with $z$. Convexity
gives maximum agreement with the entire set $S'$. Thus
$c'_{h_*+1}=0$ and the same certification always succeeds.
Retain the gap, the chosen anchor $v_*$ and $h_*$ for the
coarse feedback test. They also give the exact threshold depth
\[
                \theta(z)=\min\{h_*,\theta(v_*)\}.
\]
This holds since the counts on their paths agree through
$h_*$ and the next count of $z$ vanishes. Precompute the
threshold depth $\theta(v)$ on every anchor path. We can
also store each path's staircase of $\lfloor\log_2 c'_d\rfloor$
in $|S'|\poly(w)$ time in total, using the first depths
with count at most $2^r-1$ for each integer $r$ in range.
Its $O(w)$ entries admit constant-time predecessor queries
by Lemma~\ref{d:lem:dq-menu}. Consequently through $\theta(z)$
the integer logarithms at any requested depths are available
in constant time for feedback. Exact counts at any linear
number of specified depths are available by another sweep.
The preparation and certification fit $O(N)$ and the sparse
fallback takes $O(N+U\log w)$ as asserted.
\end{proof}

\subsection{Ordering the cutoffs and refining to polynomial sizes}
\label{d:sec:dq-second}

Use $S',p',P$ and the canonical cutoffs of
Lemma~\ref{d:lem:dq-gate}. Assume the polynomial-rate
sampling and private-list hypotheses of
Theorem~\ref{d:thm:dq-fresh-tournament}, as well as the
following discrepancy estimate for any collection
$\mathcal C$ of disjoint scalar classes,
\begin{equation}\label{d:eq:dq-second-discrepancy}
  \sum_{C\in\mathcal C}\big|\,|S'\cap C|-p'|C|\,\big|
       \le O\left(\sqrt{|\mathcal C|N P^{o(1)}}
                       +p'N/w^3+|\mathcal C|\right).
\end{equation}
This estimate allows strided thinning. In particular take
every $D'$-th member of an ordered sample of nominal density
$p$ with $p/D'=p'$. In every scalar class the resulting count
differs from the old count divided by $D'$ by at most one.
Thus the estimate follows from Lemma~\ref{d:lem:dq-anchor} at
$p=2^{-\lceil w^{.03}\rceil}$ and any sufficiently large
fixed error exponent, since $2^{w^{.036}}=P^{o(1)}$.

\begin{lemma}[Second refinement]\label{d:lem:dq-second}
Given for every valid record the canonical cutoff of
Lemma~\ref{d:lem:dq-gate}, one can partition the valid records
in deterministic $O(N)$ time into a correctly ordered list
of singletons and full scalar classes of sizes at most
$w^K$ for a fixed $K$. Each remaining class is given with
its depth and explicit membership.
\end{lemma}

\begin{proof}
We first order all cutoff classes and then refine each class independently.
\paragraph{Ordering the cutoffs.}
Group records by their canonical identifiers using radix
sorting. Cutoffs having anchors are ordered by their
disjoint anchor intervals. For a cutoff without anchors,
let $W$ be its parent anchor interval, and $h$ its parent
depth. This is the largest agreement with any anchor.
The class lies in one gap of the ordered anchors, which can
be determined for all empty cutoffs by a radix join of
child keys at each parent and the extreme indices of actual
anchor children. When $W$ has only one child containing
anchors, compare with the first member of $W$ to choose
before or after the whole interval. An occupied gap of
this kind cannot be internal to a cutoff with anchors, by
convexity and disjointness.

Within one such gap compare an arbitrary representative
of each cutoff with the two adjacent anchors. Select the
neighbor giving longer agreement, choosing the left on
ties or using the sole existing neighbor. The agreement with
the left neighbor is nonincreasing along the gap, that with
the right is nondecreasing. Both statements follow from
convexity. Thus the left choices precede the right choices,
and the selected agreement equals $h$. Order the left choices
by decreasing $h$ and the right choices by increasing $h$.
For the same choice and depth use the ordered child key at
$h+1$ relative to that neighbor. These keys distinguish and
order the remaining classes since their common parent
contains that neighbor. These operations are a bounded number
of radix sorts. In particular the batch in which a class
was recognized plays no part in its order.

\paragraph{A denser sample.}
The cutoff classes with more than $P^4$ records are disjoint
and number at most $N/P^4$. Each has discrepancy at least
half its nominal count, since its anchor count is at most
$P^3$ and $1/p'=P^{o(1)}$. By
\eqref{d:eq:dq-second-discrepancy} they have total mass
$O(N/w^3)$. Sort these classes directly by comparisons.

For the other classes first choose the fixed list accuracies
and pivot budget exponent $A$ required for
Theorem~\ref{d:thm:dq-fresh-tournament} with $\nu=.095$,
$\mu=1/8$ and accuracy exponent four. Then choose
$A'>A+2$ and a new sample of density
$\eta=2^{-\lceil A'\log_2 w\rceil}$. By the polynomial-rate
version of Lemma~\ref{d:lem:dq-anchor} it may be taken to
satisfy $|S''|=O(\eta N)$ and
\[
 \sum_{C\in\mathcal C}\big|\,|S''\cap C|-\eta|C|\,\big|
 \le O\left(\sqrt{|\mathcal C|N w^{K_0}}
                         +\eta N/w^3\right)
\]
for disjoint scalar classes, with a fixed $K_0$ chosen
after $A'$. Use only valid records of this sample. All
sample members already have cutoff identifiers. Sort the
sample by comparisons and use the sample members in each
remaining cutoff as its pivots. Each such group has at
most $P^4=2^{O(w^{.095})}$ pivots. The total pivot count
is at most $N/w^A$ for large $n$, so the theorem gives
exact insertion gaps including its verification and
fallback in $O(N)$ time. Its scalar operations use only
this one new batch. In particular none of the pivot or
preference preparations for this refinement is repeated
in the earlier feedback epochs.

Keep any cutoff without these pivots as one class. Otherwise
emit each pivot as a singleton. In its insertion gap group
each nonpivot into its first class containing no pivot.
The same two-neighbor calculation gives the maximum agreement
$h$ with pivots in the cutoff, the classifier at depth $h+1$
and the correct local order. The resulting classes are
full scalar classes, since they are descendants of the
cutoff. Apart from the emitted singletons all classes in
this step have zero members of $S''$.

Take $K>K_0+2A'+10$. The classes without pivots of size
greater than $w^K$ number at most $N/w^K$. By the new
discrepancy bound their total mass is at most
\[
 O\left(\eta^{-1}N w^{(K_0-K)/2}+N/w^3\right)
             =O(N/w^3).
\]
Sort these by comparisons. The other operations all take
linear time, proving the lemma. The parameter $K$ was
chosen last and has no influence on the preceding choice
of $A$ or $A'$.
\end{proof}

\section{Ordering small groups}\label{d:sec:small}

The conditional problem in Theorem~\ref{r:thm:groups} recurs
here with stronger numerical data and with additional accounting
for calls on a small fraction of the grid. We first order very
small groups. Theorem~\ref{d:thm:dq-fresh-poly} then extends the
construction to groups of any fixed polynomial size in \(w\).

\subsection{Deterministic tiny sorts}
\label{d:sec:dq-fresh-tiny}

Assume valid scalar order, constant-time common lengths and
the intrinsic digit $\chi_t$ at a common parent as in
Lemma~\ref{d:lem:dq-intrinsic}. Append the index split to make
all records distinct. Suppose the sparse-level conclusion of
Lemma~\ref{d:lem:dq-sparse-levels} holds. In this section, for any fixed $D_1>0$, use
\[
    k=\lfloor w^{.01}\rfloor,\qquad
    q=\poly(w),\qquad
    \mathcal B=N/w^{D_1}.
\]
Here $q$ bounds the length of each operand's mark list. Each
record marks the union of its two lists, and all records mark
the terminal time. We include this time in $q$. At every level
assume the marking guarantee outside a set of exceptional
records, namely, for any two nonexceptional records in one
group the time of their first split is marked on at least
one of them. The exceptional set need not be known.

The only scalar gathering needed by the tiny sorts is one
specified bit of a digit at each menu position. We give the
extension of the epoch operation explicitly.

\begin{lemma}[Packed queries for individual bits]
\label{d:lem:dq-fresh-bits}
Under Lemma~\ref{d:lem:dq-epoch-gather}, let each of the at
most $w^{.04}$ lanes of a request specify a private menu
position and the index of one bit of the intrinsic digit
$\chi_t$ there. The exact answers on a batch of $m$ requests
can be computed in deterministic time $O(m+N/w^D)$ for
any fixed $D>0$, after the same shared preparation.
\end{lemma}
\begin{proof}
Use any one static code of Lemma~\ref{d:lem:dq-static},
including the code with no targets. It has $\chi_t$
as its second digit, shifted by $68w$ positions with the
other digit strictly below that place. Choose a common
modulus length $m_0=150w$ for all requested bits. Expand every menu position
to one position for each possible bit index $a$ of
$\chi_t$, numbered from the least significant bit at zero.
Use the one-bit leading field of the product modulo $2^{m_0}$
with multiplier $2^{m_0-1-68w-a}$ and owner addition zero.
This field is exactly the desired bit.

To allow these different multipliers, split each source
block in the proof of Lemma~\ref{d:lem:dq-epoch-gather}
into copies indexed by $a$. Each resulting group has a
single multiplier. All carry comparisons, group ranks
and column data in that proof are constructed independently
per group, so this is their only change. There are at most
$O(n^{.7}w)$ different source indices, and the polynomial
bound on menu length increases by a factor $O(w)$. Increase
the exponent used to set the group size $P$ there accordingly.
The additive costs for the source-count term and the
exceptional pairs are $O(n^{1.9}\poly(w))$, within $O(N/w^D)$.
The lane condition holds since
$w^{.04}\log^3w=o(w)$. Forming the packed expanded
positions from the original local ranks and bit indices
is one table operation on $O(w^{.04}\log w)$ bits.
This proves the result for arbitrary multiplicities.
\end{proof}

\begin{lemma}[Fingerprints by addition only]\label{d:lem:dq-fresh-time}
For any prescribed groups of size at most $k$ with $M=O(N)$
record occurrences in total, and any fixed $J>0$, we can
deterministically choose an $O(w^{.12})$-bit fingerprint
of times which is injective on the union of the operand
lists in each group except in groups of total size at
most $M/w^J$. The time is $O(M+n^{1+o(1)})$.
\end{lemma}

\begin{proof}
Use the field of $R=2^{\lceil4w^{.12}\rceil}$ elements.
For $s$ in the field let $h_s(x)$ be the evaluation at
$s$ of the polynomial whose coefficients are successive
$\log_2 R$-bit digits of the time $x$, padded to common length.
The field can be constructed by exhaustive irreducibility
testing in $n^{o(1)}$ work. Two different times have equal
images for at most $O(w)$ seeds, by the polynomial root
bound.

For an operand $i$ write $V_i(s,b)$ for the count of
entries of its list with image $b$ at $s$. For a group $g$
put $V_g=\sum_{i\in g}V_i$, where this sum takes both
operands of every occurrence, with repetition. Minimize
the score
\[
                F(s)=\sum_g\sum_b V_g(s,b)^2 .
\]
The contribution of ordered pairs of equal times to this
score is independent of $s$. The other terms have mean
$O(Mkq^2w/R)$ over $s$, because a group of size $m$ has
at most $2mq$ entries. Each group with a collision between
distinct times contributes at least one such term.
Therefore the size of all groups with any such collision
at a minimizing seed is $O(Mk^2q^2w/R)\le M/w^J$.

The scores for all seeds are obtained by one application
of Lemma~\ref{d:lem:dq-fresh-histogram}, using $V_i$ as
above, $d=R^2=n^{o(1)}$, both lists equal to the repeated
operand indices of the group and all weights one.
Sum its outputs over $b$ for each $s$. This uses only
$O(M+n^{1+o(1)})$ time and does not expand any Cartesian
product of two lists.
\end{proof}

\paragraph{Short descriptions of binary tries.}
For at most $O(k)$ distinct $O(w)$-bit keys use a compressed
binary trie, storing the bit position at every split. Full
keys are in a separate array indexed by leaves. The topology,
positions, and all local references fit in $O(k\log w)$ bits.
A \emph{blind descent} uses only the bits at the recorded
positions, skipping the suppressed portions. If $x$ is a
stored key the descent reaches its leaf. Otherwise let $v$
be its returned leaf and let $b$ be the most significant
position where $x$ and $v$ differ. Every split on the
path above $b$ agrees with $x$, and $b$ itself cannot be a
split on that path. No other leaf can agree longer with
$x$. Thus inserting $x$ requires just a new split at $b$
on that path with the old subtree on one side. Its location,
and also the rank of $x$ among the stored keys, are determined
by the topology, the returned leaf, $b$ and the bit of $x$
there. For equality the rank is the leaf rank. The assertion
also applies with a singleton trie.

For a full word available directly we can extract any
packed $O(k)$ bit positions simultaneously in constant
time. Split the word into a constant number of pieces of
at most $\epsilon w$ bits and use tables indexed by one
piece and the packed list of bit positions, combining the
extracted bits. The same kind of tables locates a most
significant difference. Together with tabulation of all
short descriptions this gives insertion and rank in
constant time, using only $O(1)$ changes to the full-word
array per insertion. Taking $\epsilon$ small gives $o(n)$
construction cost.

\begin{lemma}[Incremental sorting]\label{d:lem:dq-fresh-tiny}
Disjoint or overlapping groups of at most $k$ records each
and $M=O(N)$ total occurrences can be sorted deterministically
in
\[
          O\big(M+\mathcal B+E k\log(2k)\big)
\]
time, where $E$ is the number of exceptional occurrences
for marking. Assume each group contains distinct records.
\end{lemma}

\begin{proof}
Choose the time fingerprint of Lemma~\ref{d:lem:dq-fresh-time}
with $J=10$. Tabulate the chosen fingerprint on all $L+1$ times in
$n^{1+o(1)}$ work, so even a newly created split gets its
fingerprint in constant time. For each operand tabulate on
a sequence of at most $k$ such fingerprints a matching position or absence in
its list in each lane, resolving ambiguities arbitrarily.
There are $n2^{O(kw^{.12})}=n^{1+o(1)}$ entries, with
$n^{o(1)}$ construction cost per entry. We first prove
correctness in groups with no exceptional occurrence and
with no time-fingerprint collision. Every split in a
compressed trie of any subset of such a group is the first
difference of some two group members and consequently
belongs to the union of their lists. Hence all tests of
marks by these tables are exact.

\paragraph{Data structure.}
Insert the group records one by one in their original
order. Maintain the compressed trie for the intrinsic
classes and the terminal split, with no ordering required
yet among children. Call this the primary trie.
At each split store its time, its child collection,
a representative leaf below it, and a designated child
or an unset flag. The designation is installed only upon
reaching this actual parent with a record not marking the
time. All unmarked records in this parent take the same
child by the marking guarantee. Old subtrees keep their
representatives.

Keep a compressed binary trie of all distinct current
split times, and at each primary split of time $t$ another
compressed binary trie whose keys are the exact digits
$\chi_t$ of the children. These digits distinguish all
children in this parent. For a terminal split use the
index pair instead. The sum of sizes of all these binary
tries is $O(k)$ because every primary edge supplies only
one child key. A packed description contains their short
data, the primary topology, time ranks and fingerprints,
representative indices, and designations. It takes at
most $O(k^2(w^{.12}+\log w))=o(w)$ bits even with redundant
fields. Full time words, keys and records occupy separate
arrays. All operations on the short descriptions below
admit tabulation in $2^{o(w)}$ work by direct simulation.

\paragraph{One walk.}
For the next record $z$ get its mark flags and positions
for every primary split, by one lookup on each operand.
At each marked split collect all the bit positions of
that split's child trie. Ask for those bits of the digit
of $z$ by Lemma~\ref{d:lem:dq-fresh-bits}, assigning each
position to a marking operand. Terminal bits are supplied
directly from the index pair. The total number of bit
queries is $O(k)$, since the child tries have linear
combined size. This supplies every blind descent at
a marked split, including splits whose parent $z$ may
never reach.

Simulate a walk by tabulation, starting at the root or
at the subtree specified by the resumption below. At a
marked split take the child returned by its blind descent.
At an unmarked split with a designation take the designated
child. Stop at a leaf or at an unset unmarked split.
The walk never tests skipped portions of compressed edges.
For a representative $v$ below the stop get the true common
length $h$ of $z$ and $v$ in constant time.

If the stop is an unset split of time $t$ and $h\ge t-1$,
then $z$ is in the actual parent at that split. Obtain its
full digit by one scalar evaluation. The binary trie of
the children tests exact membership by blind descent
followed by a full-key comparison. On a match designate
that child and resume the walk from it. Otherwise insert
a new leaf at this split and designate that leaf. Each
resumption installs a permanent designation.

In every other case $h$ is the maximum agreement with
any inserted leaf. Indeed while $z$ is in the actual parent
of a visited split and an agreeing child exists, the walk
takes that child by the binary trie or the designation.
A disagreement first encountered at a suppressed level
applies to every leaf in that compressed edge. A disagreement
at a visited split with no agreeing child applies to all
leaves of that parent, even when the blind descent returned
an arbitrary child there. In both cases all leaves outside
the matched parent have no longer agreement. This also
shows that a walk cannot incorrectly resume after making
such a disagreement, since a later stop would have $h<t-1$.
Any earlier resumptions were through confirmed edges.

Insert at time $t'=h+1$. The binary trie on full times
provides its rank or insertion rank, which, with the
packed topology and the path of $v$, gives the position
in the primary trie by a table. At an existing split
add the new leaf and its child key. In the interior of
a compressed edge create a new split with the old subtree
and new leaf as children, using the full digits supplied
by $v$ and $z$. The new designation may be left unset.
The first record in an empty trie is inserted directly.
All updates use only a constant number of full-key accesses
and binary-trie changes. In particular when a new bit position
is created there is no need to read the full keys of other
children. Their entire old subtree stays on one side of
the new bit test. Update the packed description, including
all ranks, by tables. If a primary edge is subdivided, its
old designation at the upper endpoint is understood as
referring to the same immediate class.

\paragraph{Accounting and certification.}
Advance the active groups one walk each per round, compacting
them after each round. A group of size $m$ has at most $m-1$
primary splits and thus at most $2m$ walks, counting all
resumptions. There are $O(k)$ successive batches, with
$O(M)$ requests in total across all groups.
Apply Lemma~\ref{d:lem:dq-fresh-bits} with $D=D_1+2$, so the
sum of all its additive costs is $O(\mathcal B)$. Once all tries
are built, order the child lists of all primary splits in
one radix sort by split identifier and ordered child key
relative to the fixed representative of that parent.
Each edge contributes one key. A traversal then outputs
the sorted orders.

Impose the above size and walk limits on every group, reject
malformed states and keep all references within the allocated
arrays. Check every reported permutation by local indices
and verify adjacent order by exact comparisons. Sort each
rejected group by comparisons. Its total cost is bounded
by $O((Ek+M/w^{10})\log(2k))$, since other groups were
proved correct. These checks and the actual time limits
also apply when testing a conditional algorithm on a trial.
This proves the lemma.
\end{proof}

\begin{theorem}[Polynomial-size groups]\label{d:thm:dq-fresh-poly}
For any fixed $K>0$, disjoint groups of at most $w^K$
valid records each, of total size $M=O(N)$, can be sorted
in deterministic time
\[
                O\big(M+\mathcal B+E w^{.1}\big)
\]
when there are at most $E$ exceptional records for marking.
There is no restriction on how these records are distributed
among rows and columns. All required marking lists may be
chosen specifically for this instance.
\end{theorem}

\begin{proof}
At a stage set aside groups of size at most $k$ for
Lemma~\ref{d:lem:dq-fresh-tiny}. For a larger group of size
$m$ use
\[
                  b=\lfloor k/2\rfloor,\qquad
                  p=\lfloor w^{.002}\rfloor .
\]
Sort its chunks of $b$ records, allowing one shorter chunk,
by that lemma. From each sorted chunk sample every $p$-th
record. The number $s$ of samples is at most $m/p$ and
at least $m/p-\lceil m/b\rceil$, hence at least $p$
for large $w$. Sort all these samples together within the
group by comparisons. The time is $O((m/p)\log w)=O(m)$.

\paragraph{Distinct pivots for the chunks.}
Put $a=\lceil s/p\rceil$ and partition the sample order
into consecutive buckets of $a$ samples, allowing one
last shorter bucket. Number these buckets from one.
There are at most $p$ full buckets. Since
$b/p^2$ tends to infinity and $m>k$,
\[
              a\ge \lceil m/b\rceil
\]
for large $w$. To chunk number $r$ assign the $r$-th
sample from each full bucket as its pivots. In particular
no sample is assigned twice. Use another batched application
of Lemma~\ref{d:lem:dq-fresh-tiny} on each chunk with
\emph{all} its samples removed and the assigned pivots
added. Each such list has size at most $b+p\le k$.
These lists are disjoint, so no occurrence of an exceptional
record is amplified.

Assign a nonsample to the number of the bucket of its
last preceding assigned pivot, or to zero if none. Assign
a sample to its own bucket number. Every record assigned
to $j\ge1$ lies at or after the first sample of bucket
$j$. Unless $j$ is the last full bucket or later, each
record assigned to $j$ lies strictly before the last
sample of bucket $j+1$, using the next assigned pivot
for nonsamples. For the exceptional case at the end there
is at most one more bucket. Consequently records assigned
to $j$ precede all records assigned to $j+2$ or greater.
The same conclusion holds for $j=0$, since the first
full bucket exists.

The records of each assigned number are contained in an
interval with at most $2a$ samples, including either extreme
tail if appropriate. In a sorted chunk an interval with
$u$ sampled records has at most $p(u+1)$ records, by
the initial regular sampling. Summing this bound over
the chunks gives at most
\[
            p\left(2a+\lceil m/b\rceil\right)=O(m/p)
\]
records of one number. Recurse on these disjoint groups.
Once sorted, concatenate the even numbers in order, and
likewise the odd numbers. One linear merge gives the full
order of the parent.

Batch all groups at one recursion depth together, using one
tiny-sort call for the set-aside groups, one for the initial
chunks and one for the chunks with assigned pivots. Thus
each stage costs $O(M+\mathcal B+E k\log(2k))$, and the number
of stages is bounded
by a constant depending only on $K$. Correctness and the
claimed time follow.
\end{proof}

\section{The conditional algorithm on a full product}\label{d:sec:dq-schedule}

We assemble the operations in chronological order. Within this
section $n$ is the side size of a product and $N=n^2$ is its nominal
volume. When this is a panel of a larger product, the conventions
after Lemma~\ref{d:lem:dq-static-panel} about word length, levels and
invalid records apply. All uses of the letter $c$ for an anchor
count in the coarse feedback calculation refer to the thinner
sample $S'$, including its padded counts.

\begin{proposition}[Conditional product sorting]\label{d:prop:dq-product}
Given the numerical interface of Proposition~\ref{d:prop:dq-interface}
and sufficiently accurate private lists for the hierarchy selected
as below, the valid records can be sorted in deterministic $O(N)$
time. A fixed finite number of tolerances suffices. For each, it
suffices to use a tolerance $p^{-A}$ and maximum list length
$p^{4A+16}$, with a fixed positive integer $A$ and $p$ a power
of two at least $w$ with $\log_2 p=O(w^{.03})$. Each role may
use a different tolerance. The selection of the hierarchy and
the applicability of a bounded trial require no test of the
promises.
\end{proposition}

\begin{proof}
\noindent\textbf{Preparations.}
The case without ordinary levels uses the terminal keys.
Start from the supplied lists for a sample of density
$\rho=2^{-\lceil w^{.03}\rceil}$. Compute its colors, list its valid
members $S$ and sort them. Use Lemma~\ref{d:lem:dq-padding} to choose the
intrinsic hierarchy, including all its shifts. No step so far assumes
sufficiency, and the sample construction uses the supplied list
identifiers on the fixed level axis. By construction the resulting
hierarchy admits the dispersion estimate \eqref{d:eq:dq-mark-band}
even on a failed trial. In particular the procedure can record
this hierarchy before invoking any operations requiring sufficiency.
For the rest of this proof suppose all list promises hold for it.

Take every $\rho/p'$-th anchor of $S$ in order, with
$p'=2^{-\lceil w^{.068}\rceil}$, to form $S'$. For each set use
only its valid anchors. Use the constants
\[
  H=2^{\lceil w^{.08}\rceil},\qquad
  \lambda=2p'H,\qquad P=2^{\lceil w^{.095}\rceil},\qquad
  R=\lceil w^{.9999}\rceil,\qquad B=\lceil w^{.047}\rceil .
\]
For all sufficiently large $n$ the root has more than $P^3$
anchors of $S'$. The last depth $\theta(z)$ with at least $\lambda$
anchors of $S'$ and the first depth with at most $P^3$ such anchors
are different stopping rules. In particular a single large drop
can skip the whole range between the two thresholds. Neither
depth is assumed to be known on a general input query.

Build the sparse static structures, the exact fallback, the
anchor count staircases, the fixed pivot data for
Lemma~\ref{d:lem:dq-gate}, and the global partition of
Section~\ref{d:sec:dq-calibration}. Prepare the second, delayed
registration system of Lemma~\ref{d:lem:dq-learn-lag} for all
potential intervals. Build the matrix and row horizons of
Lemma~\ref{d:lem:dq-incidence} and form $K$ implicitly using its
rounded column masses. Its diagonal entries are at most
$2^{-w^{.06}}$ by the per-column ratio bound and unit row sums.
The stated sparsity bound also holds with $2^{\lceil w^{.025}\rceil}$
in the denominator for large $n$, by the bound $nD+n$ there.

Use the grids in both orientations. Sort operand indices with
index ties, and for each \emph{valid} grid record precompute an anchor
of $S'$ with maximum agreement. For each valid query take the
two neighbors in each orientation (including a coincident grid
point). Skip invalid neighbors before any prefix test and apply
the one-child extension of Lemma~\ref{d:lem:dq-incidence} to
the others. With spacing $K_0=2^{\lceil w^{.04}\rceil}$, one
grid point serves at most $2K_0+1$ positions in its row and
as many in its column, even with ties. Thus at most
$(4K_0+2)|V^c|=o(N/w^A)$ queries lose a neighbor for any
fixed $A$, including losses to invalid placeholders.
These sweeps may be done for the entire product before any
adaptive queries. Through $\tau_z$ all classes meet $S'$ outside
the high-accuracy exceptions, by the maximal class estimate
in Section~\ref{d:sec:dq-calibration}. Retain the deepest actual
agreement from these searches. This supplies both the required
grid alternative and coverage of ineligibility in
Section~\ref{d:sec:dq-transfer}. For a returned witness $(a,v)$
one can always replace $a$ by $\min(a,\theta(v))$, which equals
$\min(a,\theta(z))$. After clipping, any loss of coverage beyond
$\theta(z)$ is immaterial. On a target for which either grid
argument applies, the capped answer has residual count ratio
bounded by a constant, since $m_{r_*}=O(m_\tau)$ or
$m_{r_z}<2m_\tau$ respectively, and $\theta(z)\le\tau_z$.

\paragraph{Schedule.}
The $d=O(w^{.0041})$ initial parts and the dyadic thresholds of
Lemma~\ref{d:lem:dq-dense-cost} give $O(d\log w)\le w^{.005}$
types, for large $w$. Set $r=\lceil w^{.01}\rceil$.
Form the row batches of Lemma~\ref{d:lem:dq-predict}. At entry
to each such batch produce all its packed tests, using only
the dense requests of earlier row batches. Throughout this
batch freeze those tests. This gives
\eqref{d:eq:dq-dense-batch} and at most $O(N/w^{.2})$
inaccurate records overall. Here the Boolean matrix of past
requests is multiplied by $r$ in forming the forecast.

Intersect each row batch with fixed consecutive blocks
on the row side. Use such blocks also on the column side.
Take block length $\min(\lfloor\eta n\rfloor,\lceil n/s\rceil)$,
allowing a shorter last block, where
$s=\lceil w^{.002}\rceil$ and $\eta$ is the activation parameter
of Lemma~\ref{d:lem:dq-learn-lag}. Take products of those parts
as epochs, omitting empty intersections. There are at most
$O(r(1+s+\eta^{-1})^2)$ epochs, a polynomial bound known
before choosing the exponent in Lemma~\ref{d:lem:dq-epoch-gather}. In one epoch
perform the following steps.
\begin{enumerate}
\item Use the current private cuts and promotion levels,
and the already frozen Boolean tests. Register the cuts by
Corollary~\ref{d:lem:dq-ending-register}. Form the budgets of Section~\ref{d:sec:dq-calibration} and
run the search of Lemma~\ref{d:lem:dq-interleave}. Take
the deepest verified result including the grid alternatives
and a root default. Denote this depth by $a$. It satisfies
$a\le\theta(z)$ even on a record receiving no accuracy guarantee.
\item From that witness run Lemma~\ref{d:lem:dq-learn-lag} at
width sufficient for a ratio $2^{5R}$, with $J=3$.
Run this search on every record, including those on which the
initial ratio promise might fail. Its returned witness $(e,v)$
has actual agreement at least $e$ and $a\le e\le\theta(z)$,
by unconditional verification in Lemma~\ref{d:lem:dq-delayed}.
\item Submit this witness to Lemma~\ref{d:lem:dq-gate}, with
accuracy exponent four. Keep the returned cutoff when
certified. For every flag use its recovery procedure to get
the exact cutoff, insertion gap and maximum-agreement pair
$(h_*,v_*)$. Use $\theta(z)=\min\{h_*,\theta(v_*)\}$ and
retain $v_*$ as witness. A single sweep per epoch supplies
both counts at $a$ and $\theta(z)$ for the flags, using $v_*$
at both depths since $a\le\theta(z)\le h_*$. Only flags
invoke the sparse fallback.
\item On each flag with $c'_a>2^{4R} c'_{\theta(z)}$, execute
the coarse feedback test of Proposition~\ref{d:prop:dq-calibrate}.
On each other flag execute the interval feedback of
Lemma~\ref{d:lem:dq-learn-lag}. Test every required certificate
on the recovered path, including the endpoint padding checks.
Updates to private cuts, promotions and delayed activations
take effect at the end of this epoch. Accumulate the dense
requests for incorporation only at the end of the row batch.
\end{enumerate}
Represent the two private learners by separate lists. Reports
use the versions of all lists seen by their query.
Each query appears once. The degree cap for postponed private
updates is satisfied on both operands. The weaker condition
\eqref{d:eq:dq-dense-batch} for dense updates applies to every subset
requesting a particular type at a given column in the row batch.
This permits arbitrary changes to the private learners within
that batch.

\paragraph{Accounting without a prior bound on flags.}
First regard the recoveries as available at their actual cost
$O(N+U\log w)$ for an as yet unknown number $U$ of flags.
Use the flags as the checked subset in
Proposition~\ref{d:prop:dq-calibrate}. Only checked records with
ratio exceeding $2^{4R}$ require its inspections. The correctness
of any report is based on its own recovered counts, the grid,
and verified endpoint tests. No lower bound on the coverage of
the unflagged queries is used. The high-accuracy exceptions for
the empirical counts and the grid may be taken at any fixed
inverse polynomial. The unfavorable padding bound costs
$O(N/w^{.04})$ records by Lemma~\ref{d:lem:dq-padding}, and can
suppress reports, as accounted for in the proposition. The
inaccurate dense tests number $o(N/w^{.15})$. Thus the coarse
budget sum is $O(Nw)$, and only $O(N/w^{.0019})$ flags go to
coarse feedback. In applying the search-cost lemmas, one can
first analyze the finite execution without any clock limit.
The interleaved search emits at most one piece per cut,
hence $O(w^{.006})$ pieces per record before amortization.
Within an epoch one may process these in batches of $N$
pieces with a possibly shorter last batch, retaining the same
tables, multiplier and budgets. This defines the lookups and
verification before the linear bound is used. The estimates
on requests are proved from the accepted reports,
whether or not the searches were accurate. Hence the budget and
access-cost bounds do not assume the desired running time.

The flags outside coarse feedback have the initial ratio
promise for delayed search. First set aside the $O(N/w^{.04})$
possible padding failures, including those outside coarse
feedback. Also set aside the reliability and mark exceptions,
of total size $O(N/w^3)$ with the chosen accuracies. For
the remaining targets $\theta(z)\le\tau_z$, so the padding
guarantee reaches every required depth. The feedback bound
with $J=3$ now leaves at most $O(N/w^3)$ additional flags
with $c'_e>2^{100B}c'_{\theta(z)}$. For all other flags in this
set the verified witness satisfies \eqref{d:eq:dq-gate-test}
since $2^{100B}\le P$ for large $n$. They belong to the
$O(N/w^4)$ certification exceptions of Lemma~\ref{d:lem:dq-gate}.
This union bound, which requires no independence, gives
\[
 U=O\big(N(w^{-.0019}+w^{-.04}+w^{-3}+w^{-4})\big).
\]
It follows that the exact recoveries and all feedback cost $O(N)$.
Each lemma allowing a polynomial number of epochs is applied
with its preparation exponents chosen after the number of epochs
is fixed. In particular the additive $N/w^{D_0}$ costs per
gather are summable. All scalar targets in the repeated
dictionary constructions during the epochs number at most
$|S'|2^{O(w^{.062})}\poly(w)$ overall, leaving room for any
fixed polynomial overhead. Static intrinsic tables of size
$O(N)$ are built once.

\paragraph{Finishing the product and fixing parameters.}
All cutoffs are now correct. Use Lemma~\ref{d:lem:dq-second},
then Theorem~\ref{d:thm:dq-fresh-poly} on the remaining groups.
Reserve a separate polynomial-length family for this step
before the trial. Tolerance at most $w^{-1}$ gives $E\le N/w$. Sort the designated large
exceptional groups by comparisons as part of the second
refinement. The known group order now gives the entire valid
order.

For clarity, fix the lag accuracy and its first private-list
exponent first, then its list length and $\eta$. These determine
the polynomial epoch exponent. Choose count and grid accuracy
large enough for all private access and registration bounds,
including all fixed polynomial losses on erroneous reports.
The degree of the auxiliary signing lists only affects the
subpolynomial preparation factors, since
$2^{O(w^{.03})}=2^{o(w^{.035})}$. It has no effect on the
epoch count or the activation thresholds. For all applications
of Lemma~\ref{d:lem:dq-anchor} choose the second list exponent
after the length of the first is fixed. The preferences and
second refinement have their own polynomial-rate families
chosen in the order in those proofs. A rate $w^{-c}$ can be
implemented by a dyadic reciprocal within a factor two and with
the tolerance decreased by a further fixed power when needed.
All uses therefore require only the finite set of tolerances
specified in the proposition. These choices precede the eventual
panel partition of the original product.
\end{proof}

\section{Three applications of private-list learning}
\label{d:sec:dq-panel-assembly}

We explain the parameter order and the merging costs in the
deterministic algorithm. This argument takes as input the valid
set and the shared numerical structures. Fix one admissible global intrinsic hierarchy
for merging, the second application and the last application.
The hierarchies used for sorting panels in the first application
may use different resolutions and shifts. Their sorted output
is independent of this choice. For each application use Lemma~\ref{d:lem:dq-panel-levels} to remove unused steps,
using the retained numerical scales. In the first application
choose the new resolution and shifts on the retained levels and
use the new intrinsic equality for local common lengths. Retain
the original indices as the names of levels for private lists
and for all counters. A retained covering index still suffices
in the constant-time common-length calculation. Thus the ordinary times of all
panels obey the same band condition \eqref{d:eq:dq-mark-band}.

\paragraph{Panel sizes.}
A rectangular panel uses the global word parameter $w$ and
index ranges polynomial in $n$, and has both side sizes
$n^{1-o(1)}$. Sizes on the two sides may differ by one.
Equivalently one may use a dummy index on the shorter side,
counting all its records among the explicitly invalid ones.
For each panel all counts and tolerances are relative to the
panel product size, including these placeholders. In a
partition into $f^2$ panels the padded nominal sizes sum to
at most $f^2\lceil n/f\rceil^2\le(n+f)^2$. Local dense tables
of cost linear in these sizes may thus be rebuilt in every
panel. Global invalid sets of size $n^{2-\delta}$ remain negligible compared
to any such product, even if concentrated in a single panel.
An additive $n^{2-\delta}$ or $n^{1+o(1)}$ per trial, for a
fixed positive $\delta$, is allowed. We always verify the
entire panel order before accepting a trial. Thus we never
need to test the private-list hypothesis or a discrepancy
conclusion on a successful panel.

\paragraph{First application.}
Use the conditional general-product algorithm, including the
refinement of Lemma~\ref{d:lem:dq-second} and the
polynomial-size sorter of Theorem~\ref{d:thm:dq-fresh-poly}.
The extra lists required by any use of
Lemma~\ref{d:lem:dq-anchor} are included among the supplied
families. For a requested tolerance $p^{-A}$ take $Q_r$ to
be the least power of two at least $w^{12}p^{4A}$.
As $p\ge w$, the permitted length satisfies
$Q_rw^3<2w^{15}p^{4A}\le p^{4A+16}$ for large $w$.
For either rectangular application, $f\ge 2\max_r Q_r$
ensures $\lceil n/f\rceil\le n/\max_r Q_r$ for large $n$,
so even the padded square satisfies both trial size bounds.
Any later parameter depending on the supplied
length can therefore be fixed at that point. Take the final
panel count only after fixing the parameters. In each trial
supply all current families before choosing the local hierarchy.
The signing uses their ordinary level identifiers. Sufficiency
is required only for the resulting hierarchy. The universal
terminal mark is implicit and needs no learned counter.

Suppose all rates in this first application have
$\log_2 p=o(w^{.08})$, as for fixed powers of
$2^{\lceil w^{.03}\rceil}$. We can use
$f_0=2^{\lceil w^{.08}\rceil}$ parts on each side. Apply
Theorem~\ref{d:thm:dq-trials} to obtain all the sorted panels
in $O(N)$ work. In particular the successive trials do not
need to share any private lists in advance. Apply
Lemma~\ref{d:lem:dq-panel-merge} with $k=f_0^2+w$.
This leaves an ordered sequence of disjoint full classes of
size bounded by
\[
          f_0^2(f_0^2+w)< 2^{w^{.095}}.
\]
Keep every singleton as a class, with the terminal depth.
The orders of the individual panels are no longer needed.

\paragraph{Second application.}
Begin with new counters and use a new partition into
$f_1=w^{O(1)}$ parts on each side. Within each panel restrict
the ordered sequence of classes from the first application.
Each nonempty restricted class is a full class in the
panel hierarchy. Their records and depths can be supplied
to the appropriate panels by distributing the previous
ordered sequence, spending $O(N)$ time in total.
Only the \emph{denser second sample} portion of
Lemma~\ref{d:lem:dq-second} is needed now. In detail,
within this panel choose the polynomial-rate sample and
sort its valid pivots. Use the tournament of
Theorem~\ref{d:thm:dq-fresh-tournament} inside each of the
given classes to find exact insertion gaps, verifying and
correcting them. Split into first pivot-free classes,
retaining the pivots as singletons. By polynomial-rate
discrepancy all pivot-free classes larger than $w^K$ have
total panel volume $O(m/w^3)$ for a fixed $K$, where
$m$ is the nominal panel size. Sort these by comparisons,
and use Theorem~\ref{d:thm:dq-fresh-poly} on the others.

This conditional procedure requires only inverse-polynomial
tolerances with corresponding polynomial lengths. Its
parameter choices are made in local units of $m$, without
any loss from replicating the panel partition. In particular
a pilot and all its pivots are used solely inside their own
panel, and there is no cross-panel pivot search.
Choose $f_1$ after fixing these parameters, at least twice
the largest $Q_r$ needed in this application. The restricted
orders concatenate into the exact order of each panel.
By Theorem~\ref{d:thm:dq-trials} we obtain these orders in total
$O(N)$ work. Apply Lemma~\ref{d:lem:dq-panel-merge} again, now
with $k=f_1^2+w$. The remaining full classes have size
at most $g=f_1^2(f_1^2+w)=w^{O(1)}$.

\paragraph{Third application.}
For this fixed $g$ take the new tolerance $w^{-1}$,
with $Q_*$ the next power of two at least $w^{16}$.
The supplied lengths, including the terminal
convention of Theorem~\ref{d:thm:dq-fresh-poly}, are polynomial
in $w$ and a sufficient family gives $E\le m/w$ inside each
batch of $m$ records, so $Ew^{.1}\le m$. Use
Lemma~\ref{d:lem:dq-whole-batches} to schedule the remaining
whole classes with these parameters, then apply
Theorem~\ref{d:thm:dq-trials}. Here the sorter acts on an
arbitrary collection of small groups, of total size $m$,
without assuming that their union is a rectangular panel.
Choose the additive exponent $D_1$ in
Theorem~\ref{d:thm:dq-fresh-poly} above the polynomial exponent
on the number of whole-group batches. The additive term
$N/w^{D_1}$ can be included in each trial limit and sums
to $O(N)$. For this application the sparse event table
and one static code with no targets are prepared just once
on the global hierarchy.
Thus this last step gives all remaining group orders in
$O(N)$ work with new counters. In a failed batch keep
the whole comparison order for any matching required by the
trial rule. Number the nonempty groups of this batch locally
from one and store each record's group number. A stable
counting sort recovers all individual orders in $O(m)$ time. Concatenate the groups in the
known order, sort the explicitly invalid records by comparisons
and merge them into that order. The total is $O(N)$. No
successive comparison merging of all panel orders is needed.

\begin{proof}[Completion of Theorem~\ref{d:thm:dq-main}]
Given a classified difference merge, Proposition~\ref{d:prop:dq-interface}
supplies the input to the three applications above.
Proposition~\ref{d:prop:dq-product} supplies the conditional
algorithm in the first. All three use the bounded trials of
Theorem~\ref{d:thm:dq-trials}, and all recovered orders are exact.
Thus there is a deterministic $O(n^2)$ additional-time product
solver with the required interface. The merges of
Theorem~\ref{d:thm:dq-merge} are unconditional by
Lemmas~\ref{d:lem:dq-quartic}, \ref{d:lem:dq-probe}
and~\ref{d:lem:dq-light}. Apply the self-difference recursion
of Section~\ref{d:sec:dq-heavy}. Its costs over the recursion
tree are bounded by a constant times
$n^2\sum_{j\ge0}4^{-j}$. The two resulting within-list
arrays at the top suffice for one last classified merge and
product sort. This includes all auxiliary constructions,
recoveries, handling of repeated values and enumeration of the
output. Writing the permutation costs $\Omega(n^2)$, giving
the proposed bound.
\end{proof}

\paragraph{Uniform time limits.}
The constants in the choice of exponents above are independent
of the input. Even an explicit value of the initial size cutoff
or of the constant in the trial clock is unnecessary. Here is
one implementation if these two integers are unspecified. At
stage $t=1,2,\ldots,n$ try every pair of integers
$(s,c)\in[1,t]^2$. Restart the construction with
direct sorting for every call of $\mathrm{Self}$ or
$\mathrm{Product}$ of side at most $s$, including the top
product. Use clock $c\lceil m+\Delta_J+1\rceil$ on each
trial of a batch $J$. Take $\Delta_J=0$ for rectangles, whose
local budgets absorb the lower-order costs, and
$\Delta_J=\lceil N/w^{D_1}\rceil$ for whole-group batches,
using $N,w$ of the current product. In the direct base case classify also
the adjacent gaps by sorting them and using the greedy rule
of Lemma~\ref{d:lem:dq-normalize}. If the preliminary phase
of a trial times out or fails before its hierarchy is available,
abandon this entire $(s,c)$ attempt. A recovery requires that
hierarchy. Once it is available, apply the ordinary trial
failure rules. A small clock may interrupt even a sufficient
trial. Abandon this attempt also if the inactivity rule does
not apply and no family yields more than $\eta_r m/4$
matches, where $\eta_r$ is the working tolerance in the
proof of Theorem~\ref{d:thm:dq-trials}. Also abandon an
attempt if a list would exceed its allowed length.
Neither of these last two events is possible with the guaranteed constants, by
Theorem~\ref{d:thm:dq-trials}. Stop the whole attempt after
$tn^2$ operations, or on a malformed operation outside
the trial rules. Always verify its proposed
answer by checking the permutation and the comparisons of
consecutive records before returning it. For example, on
an address outside the fixed polynomial range, reject the
attempt. Restarting uses fresh logical tables, with resetting
charged to the cells accessed in that attempt.

If no attempt succeeded, sort by comparisons. All returned
answers are correct, including when one of the guessed
constants was too small. By the proof there exist fixed
integers $s_*,c_*$ for which the construction succeeds in
at most $C_*n^2$ operations for a fixed $C_*$. Take $s_*$
at least four times the largest required side cutoff, since
a nonbase call also merges at one quarter of its side.
Choose $c_*$ to cover every preliminary phase even on
insufficient lists and the full trial on sufficient ones.
Consequently
the number of stages reached is bounded by
$\max\{s_*,c_*,\lceil C_*\rceil\}$ and the final comparison
sort can be needed only for bounded $n$. This also gives a
deterministic $O(n^2)$ bound with the time spent on unsuccessful
guesses included.

\clearpage
\renewcommand{\runningpart}{Conclusions and references}
\bookmarksetup{startatroot}
\section*{Comparison of the two guarantees}
\phantomsection\addcontentsline{toc}{section}{Comparison of the two guarantees}
The two algorithms output the same uniquely specified permutation.
The logical difference concerns the cost of discovering it.
In Part~I a failed candidate can be discarded after an exact test.
The probability bound pays for the work on records that exhaust
their candidates. In Part~II the recovered record also supplies
evidence about the missing information. The bounds for that evidence
must hold for the history actually generated by the algorithm.

For clarity, the main cost calculations, omitting work already
bounded by \(O(N)\), are
\[
\begin{array}{ll}
\text{Part I} & w\,\mathbf E[U_{\rm R}\mathbf1_{\mathcal G}]=O(N),\\[2pt]
\text{Part II} & U_{\rm D}\log w
                =O\!\left(N\log w/w^{.0019}\right)=o(N).
\end{array}
\]
Here \(\mathcal G\) denotes the shared success events in
Section~\ref{r:sec:assembly}, \(U_{\rm R}\) counts valid records
lacking a sufficient candidate there, and \(U_{\rm D}\) counts
flagged records in one conditional product in
Section~\ref{d:sec:dq-schedule}. These counts have different
definitions. The randomized calculation also charges the timeout
and full fallback. The deterministic calculation additionally
charges the failed trials, panel assembly and self-difference
recursion. Tiny positive exponent gaps in these arguments imply
large asymptotic thresholds. We make no prediction about practical
speed or the cost of implementing the real registers in bits.

\medskip
\bookmarksetup{startatroot}
\phantomsection
\end{document}